\documentclass[10pt,twoside,openany]{book}
\usepackage{monograph}
\RequirePackage{amsmath,amssymb,amsthm,mathtools,bm}
\RequirePackage{xcolor,graphicx,tikz,booktabs,multirow,array,tabularx}
\newcommand{\bookname}{From Platonic Solids to the Standard Model}
\newcommand{\booksub}{Finite Symmetry, Chiral Matter and the Origin of Mass}
\newcommand{\bookauthor}{Daniele Corradetti}
\newcommand{\bookedition}{Manuscript edition}
\newcommand{\frontchapter}[1]{\chapter*{#1}\markboth{#1}{#1}\addcontentsline{toc}{chapter}{#1}}
\newcommand{\monoappendices}{\clearpage\appendix\linespread{1.018}\selectfont\phantomsection\addcontentsline{toc}{part}{Appendices}}
\newtheoremstyle{result}{8pt plus 2pt minus 2pt}{7pt plus 1pt minus 2pt}{\itshape}{}%
 {\normalfont\bfseries\color{Ink}}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheoremstyle{exposition}{8pt plus 2pt minus 1pt}{7pt plus 1pt minus 2pt}{\normalfont}{}%
 {\sffamily\bfseries\color{Sea}}{.}{.5em}{}
\theoremstyle{exposition}
\newtheorem{example}[theorem]{Example}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\newcommand{\plate}[3][1]{\begin{figure}[!htb]\centering
\includegraphics[width=#1\linewidth]{figures/#2.pdf}
\caption{#3}\label{fig:#2}\end{figure}}
\newcommand{\insight}[1]{\par\addvspace{8pt}\begingroup\leftskip=1.3em\rightskip=1.3em\noindent\itshape\color{Ink}#1\par\endgroup\addvspace{8pt}}
\newcommand{\chapterref}[1]{Chap.~\ref{#1}}
\newcommand{\sect}[1]{Sect.~\ref{#1}}
\newcommand{\apx}[1]{Appendix~\ref{#1}}
\newcommand{\fig}[1]{Fig.~\ref{fig:#1}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\ee}{\mathrm{e}}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\HH}{\mathbb H}
\newcommand{\F}{\mathbb F}
\newcommand{\one}{\boldsymbol{1}}
\newcommand{\trans}{\mathsf T}
\newcommand{\eps}{\varepsilon}
\newcommand{\calA}{\mathcal A}
\newcommand{\calB}{\mathcal B}
\newcommand{\calC}{\mathcal C}
\newcommand{\calD}{\mathcal D}
\newcommand{\calE}{\mathcal E}
\newcommand{\calF}{\mathcal F}
\newcommand{\calG}{\mathcal G}
\newcommand{\calH}{\mathcal H}
\newcommand{\calI}{\mathcal I}
\newcommand{\calJ}{\mathcal J}
\newcommand{\calK}{\mathcal K}
\newcommand{\calL}{\mathcal L}
\newcommand{\calM}{\mathcal M}
\newcommand{\calN}{\mathcal N}
\newcommand{\calP}{\mathcal P}
\newcommand{\calQ}{\mathcal Q}
\newcommand{\calR}{\mathcal R}
\newcommand{\calS}{\mathcal S}
\newcommand{\calT}{\mathcal T}
\newcommand{\calU}{\mathcal U}
\newcommand{\calV}{\mathcal V}
\newcommand{\calW}{\mathcal W}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\sgn}{sign}
\DeclareMathOperator{\SU}{SU}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\re}{Re}
\DeclareMathOperator{\imag}{Im}
\newcommand{\GeV}{\,\mathrm{GeV}}
\newcommand{\MeV}{\,\mathrm{MeV}}
\newcommand{\meV}{\,\mathrm{meV}}
\newcommand{\eV}{\,\mathrm{eV}}
\newcommand{\msbar}{\overline{\mathrm{MS}}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\vect}[1]{\boldsymbol{#1}}
\newcommand{\normop}[1]{\lVert #1\rVert_{\mathrm{op}}}
\newcommand{\GG}{\mathrm{S}(\mathrm{U}(3)\times\mathrm{U}(2))}
\DeclareMathOperator{\U}{U}
\newcommand{\lieu}{\mathfrak u}
\newcommand{\liesu}{\mathfrak{su}}
\newcommand{\hc}{\mathrm{h.c.}}
\newcommand{\typeoffset}{0mm}
\newcommand{\panelvariant}{geometry}
\newcommand{\paneldrawing}[1]{%
  \node[anchor=south west] at (0,0){%
  \includegraphics[width=\paperwidth,height=\paperheight]{figures/#1-\panelvariant.pdf}};}
\begin{document}
\frontmatter
\ifdefined\interioronly
\thispagestyle{empty}\pdfbookmark[0]{Half-title}{halftitle}
\vspace*{41mm}
\noindent{\color{Ink}\bfseries\fontsize{19}{23}\selectfont
  From Platonic Solids\\ to the Standard Model\par}
\vspace{7mm}{\color{Sea}\hrule height .9pt width 28pt}
\vfill\null\clearpage
\else
\clearpage\thispagestyle{empty}
\pdfbookmark[0]{Cover}{cover}
\begin{tikzpicture}[remember picture,overlay,x=1bp,y=1bp,inner sep=0pt,outer sep=0pt]
\begin{scope}[shift={(current page.south west)}]
\paneldrawing{front}
\begin{scope}[xshift=\typeoffset,yshift=\typeoffset]
\node[anchor=base west,text=Surf] at (34,614){\sffamily\fontsize{14}{16}\selectfont\bookauthor};
\draw[Gold,line width=1.2bp] (35,589)--(73,589);
\node[anchor=base west,text=Pearl] at (32,543){\fontsize{36.5}{40}\selectfont From Platonic Solids};
\node[anchor=base west,text=Pearl] at (32,501){\fontsize{36.5}{40}\selectfont to the Standard Model};
\node[anchor=base west,text=Gold] at (34,464){\sffamily\fontsize{13.9}{16}\selectfont\booksub};
\end{scope}
\end{scope}
\end{tikzpicture}\null\clearpage
\fi
\thispagestyle{empty}
\vspace*{\fill}
\begin{center}
  \includegraphics[width=.90\linewidth]{figures/frontispiece.pdf}
  \par\vspace{11mm}
  \begin{minipage}{.84\linewidth}
  \centering\small\itshape
  Four vertices, six edges, three independent differences.\\
  The same tetrahedron seen as a body, a network\\
  and a space of measurements.
  \end{minipage}
\end{center}
\vspace*{\fill}\clearpage
\thispagestyle{empty}
\pdfbookmark[0]{Title page}{title}
\noindent{\sffamily\large\color{Sea}\bookauthor\par}
\vspace{22mm}
\noindent{\bfseries\color{Ink}\fontsize{28}{34}\selectfont\raggedright
From Platonic Solids\\ to the Standard Model\par}
\vspace{7mm}
\noindent{\sffamily\fontsize{14}{19}\selectfont\color{Slate}\raggedright
Finite Symmetry, Chiral Matter\\and the Origin of Mass\par}
\vfill
\noindent\includegraphics[width=31mm]{figures/tetra.pdf}\par
\vspace{8mm}\noindent{\small\sffamily\color{Slate}December 2026}
\clearpage
\thispagestyle{empty}
\noindent{\bfseries\color{Ink}\bookauthor}\par
\noindent{\itshape\bookname}\par
\noindent\booksub
\vfill
\noindent\hbox to \linewidth{%
  \includegraphics[width=.16\linewidth]{figures/tetra.pdf}\hfil
  \includegraphics[width=.16\linewidth]{figures/cube.pdf}\hfil
  \includegraphics[width=.16\linewidth]{figures/octa.pdf}\hfil
  \includegraphics[width=.16\linewidth]{figures/dodeca.pdf}\hfil
  \includegraphics[width=.16\linewidth]{figures/icosa.pdf}}\par
\vfill
\begingroup\small\parindent=0pt
\textbf{About this edition}\par\medskip
This monograph develops a candidate theory of matter. It distinguishes geometric consequences, dynamical hypotheses and comparisons with experiment. Calculations refer to the specific models and parameter domains stated in the text.\par
\bigskip
\textbf{Cover}\par\medskip
Alternate corners of a cube, joined in gold, form a regular tetrahedron. The elliptical arcs are projections of great circles of the common circumsphere. The projection preserves incidence. Foreshortening changes lengths.\par
\bigskip
\textbf{Reading the mathematics}\par\medskip
Units are chosen so that \(c=\hbar=1\) except when a scale is restored. The spacetime metric in real time has signature \((+---)\). Euclidean arguments are identified explicitly. Numerical examples use the input conventions given alongside the calculations.\par
\bigskip
\textbf{Computational companion}\par\medskip
The accompanying source archive includes the numerical inputs and a collection of checks. The file \texttt{README.yaml} maps the calculations to their chapters. The note \texttt{frequency.tex} gives a second proof of the rank test in Sect.~\ref{s:strict}.\par
\bigskip
\noindent{\sffamily\color{Sea}\bookedition\quad\textbar\quad December 2026}
\endgroup\clearpage
\frontchapter{Preface}

Imagine a room whose dimensions you may determine with four extremely accurate rulers. Each ruler runs from a corner to the opposite corner through the centre. The room was built as a cube. During the night someone moves two pairs of walls. In the morning all four readings are exactly as you left them. Is the room still a cube?

If its original side was one, the new side lengths might be
\[
             \sqrt{1+s},\qquad \sqrt{1-s},\qquad 1.
\]
Every ruler still reads $\sqrt3$. Yet for $0<|s|<1$ the volume has decreased. A fifth ruler, laid along a suitable edge, would settle the question immediately.

There is a temptation in fundamental physics to suppose that, once a beautiful symmetry has furnished the right number of objects, the difficult part of an explanation is over. The room suggests a more demanding criterion. We ought to be able to say which experiments would distinguish the forms we have identified, and which change of the world could pass unnoticed. In this example we know both the hidden motion and how to find it.

The four diagonals of the cube acquire a second life if we mark one end of each. There is a choice for which the marked points form a regular tetrahedron. Send something along its six edges and count what each vertex gains. There are four answers, but their sum must vanish. Here, in a problem one can solve before learning any particle physics, is a natural place for three independent amplitudes. Can these amplitudes become the three families of quarks and leptons? If they do, why is one electron so much lighter than its two relatives? What chooses the strength of the field which an electron produces?

I shall pursue these questions by building a theory in the order in which the objects it needs can be defined. A permutation comes before a continuous gauge transformation. A pair of complex amplitudes comes before a light cone. A finite integral comes before a Hilbert space of states. At each step the freedom to make a different choice is part of the argument. Sometimes there is remarkably little freedom. Sometimes a single unmeasured coefficient can undo an apparent prediction.

One surprise of the construction is worth anticipating. Four routes can remain distinguishable to a particle that has only three internal differences. We shall compute a response in which two of the routes are changed at widely separated places. A loop drawn on the surface sees no curvature. A field attached to that surface can nevertheless detect the change. The issue is the same one that faced the observer in the room. Have we specified everything that can serve as a ruler?

The Standard Model is an exceptionally successful physical theory. The further claim explored here, that its structures may have a common origin in the regular solids, is a hypothesis. Certain theorems below concern exact finite geometries. Others concern a particular quantum model on a fixed lattice. The comparisons with masses and coupling strengths require additional assumptions about the relation of that model to continuum physics. Those distinctions are essential to reading the numerical results.

I have written for a reader familiar with linear algebra and calculus who is willing to work through a proof. Complex inner products, Fourier analysis and the variational principle will be useful. The book develops the specific representation theory, spinor identities and lattice methods it uses. A reader interested first in the physical proposal can follow the opening two parts, then turn to the chapters on masses and the final experimental tests. The intervening part asks the harder question of whether the proposed microscopic law can describe quantum states at all.

There is a reason for starting with the five solids even though one of them will do much of the work. They form a short enough list for us to examine the alternatives. We can ask precisely why a step works for a tetrahedron, changes its meaning on a cube, and fails on an icosahedron. An explanation acquires content when we know what would have happened had we chosen differently.

My other book with a similar title, \emph{From the Platonic Solids to the Standard Model: The motions of a tetrahedron, and the world that they make} \cite{corradettimotions}, starts from the same crystal. It derives the crystal from the requirement that the motions of a body can be added, and it does not determine any mass. The present book studies a different model, and it compares the masses and the mixing with experiment.

\medskip
\begin{flushright}
\textit{Daniele Corradetti}
\end{flushright}

\section*{Use of Generative AI}
This draft was developed, checked and polished with the aid of Codex GPT-6.3 Ultra following the specific requests of the Author.
\frontchapter{A Reader's Guide}
\begingroup\parindent=0pt
The central construction can be approached through five questions. Each has a short mathematical answer and a longer physical one. The references in parentheses lead to equations.

\medskip
\noindent\textbf{\color{Ink}Why three families?}\quad
An edge transfer changes two readings by opposite amounts \eqref{eq:receipt}. To make the three remaining differences light we need a rule for their partners \eqref{eq:cellmass}. The same count follows from a zero sum on each elementary tetrahedron of a crystal (Theorem~\ref{thm:tetrawaves}). The test for a moving chiral particle is in \chapterref{ch:propagation}.

\medskip
\noindent\textbf{\color{Ink}What decides a charge or a force?}\quad
Follow a single exchange around a closed path \eqref{eq:gate}. Six such operations give a charge generator \eqref{eq:Y}. See Theorems~\ref{thm:family} and \ref{thm:bothbands} for two routes to a family of fifteen chiral components. For the strength of a force compare \eqref{eq:kineticray} with the corrections required by the observed couplings \eqref{eq:requiredshifts}.

\medskip
\noindent\textbf{\color{Ink}How does a particle move?}\quad
A spinor gives a cone \eqref{eq:Qcone} and two waves give a clock \eqref{eq:massclock}. For the classical motion turn to the common field action \eqref{eq:Lagrangian}. For the microscopic proposal read the single-layer rule \eqref{eq:freeD}, the test of positivity \eqref{eq:OS} and the integral over fluctuating fields \eqref{eq:I}. The extra observable in \eqref{eq:rank48} is an obstacle to identifying their long-distance physics.

\medskip
\noindent\textbf{\color{Ink}Where do masses enter?}\quad
The charged leptons calibrate an ordered tetrahedron \eqref{eq:cubic}. A displacement of a cube transmits this information to the quark matrices \eqref{eq:eliminated}, \eqref{eq:qtexture}. The light neutrinos test a phase \eqref{eq:HHbeta}. The last chapter uses only a subset of the quark observations to ask what two rare decays could tell us \eqref{eq:rectangle}.

\medskip
\noindent\textbf{\color{Ink}Can the geometry gravitate?}\quad
Compare the area formed by three products of light signals \eqref{eq:skyarea} with the assumption of a common interval in Hypothesis~\ref{hyp:gravity}. Having obtained the metric equation \eqref{eq:Einstein}, try to induce its static part from one quantum field \eqref{eq:Gind}.

\clearpage
\markright{Symbols and conventions}
{\fontsize{17.2}{21}\selectfont\bfseries\color{Ink}Symbols and conventions\par}
\vspace{7pt}
The same letter can have a local meaning in different parts. In particular $G$ denotes a group, a covariance or a direction. The list below gives a point of entry for each use.
\par\medskip
\newcommand{\sympair}[2]{\par\noindent\begin{minipage}[t]{.247\linewidth}\raggedright $#1$\end{minipage}\hfill\begin{minipage}[t]{.75\linewidth}\raggedright #2\strut\end{minipage}\par\vspace{1.8pt}}
\small
\textbf{\color{Sea}Geometry and charges}\par\smallskip
\sympair{B,\ b_i,\ n_i}{Tetrahedral frame, its rows as columns and the four unit directions \eqref{eq:tetra-frame}.}
\sympair{V=\one^\perp}{Centred space of four receipts, the family index.}
\sympair{\calC,\calW}{The three and two complex quadrupole modes from \eqref{eq:CW}. Together they form $E$.}
\sympair{L,\ L^*,\ N}{The $D_4$ lattice, its dual and the sublattice $2L^*$. Momenta are taken modulo $2\pi L^*$.}
\sympair{G,\ Y,\ Q_{\rm em}}{The internal group \eqref{eq:G}, hypercharge and electric charge. We use $Q_{\rm em}=T_3+Y$.}
\sympair{\calF}{One family of charged matter \eqref{eq:family}.}
\sympair{g_1,\ g_2,\ g_3}{Gauge couplings with $g_1=\sqrt{5/3}\,g_Y$. The weak and colour generators have fundamental trace norm squared $1/2$.}
\medskip
\textbf{\color{Sea}The Euclidean construction}\par\smallskip
\sympair{c,d,\ w_{cd}}{Neighbouring chambers and their bond weight.}
\sympair{D,\ J,\ H}{Layer operator \eqref{eq:freeD}, chirality $\Gamma_5$ and the Hermitian transform \eqref{eq:H}.}
\sympair{D_{\rm b},\ G}{Boundary operator \eqref{eq:Db} and its free covariance with the contact removed \eqref{eq:Gwall}.}
\sympair{P_i,\ W_{cd,i}}{Four rank-one weights $b_i b_i^\trans$ and the corresponding route transports \eqref{eq:routes}.}
\sympair{\Theta,\ \calI_{M,N}}{Antilinear reflection and the finite integral. Here $M$ measures box size and $N$ counts layers.}
\medskip
\textbf{\color{Sea}Masses and scales}\par\smallskip
\sympair{s,h,t}{Opposite edge directions $s,t$ and the axis $h$ between their midpoints \eqref{eq:pathdirections}.}
\sympair{V,G,\ \tau,\ \eta}{Two directions in the $h,t$ plane, the stiffness and the scalar response \eqref{eq:alpha}, \eqref{eq:ell}, \eqref{eq:gain}.}
\sympair{Y_f,\ V_{\rm CKM},\ J}{Yukawa matrix, quark mixing matrix and signed area invariant \eqref{eq:Jq}.}
\sympair{M,\ M_Z,\ v}{Heavy matching scale, neutral weak boson mass and electroweak vacuum scale in \apx{app:running}.}
\sympair{M_{\rm P},\ G_{\rm N}}{Reduced Planck mass and Newton's constant \eqref{eq:newton}.}
\endgroup\clearpage
\tableofcontents
\mainmatter
\partpage{Shapes and Observations}{paired-solids}
{What remains the same when we change the way a solid is observed?}
{A vertex of one solid can be a face of another. A diagonal can be a direction of measurement or a label on a particle. We begin with the operations that make these identifications possible. Their limits will be as useful as their symmetries.}
\chapter{The Five Possibilities}\label{ch:solids}

Take twenty congruent equilateral triangles. Five of them can be made to meet at the tip of a shallow pyramid. Continue the construction, keeping five triangles at each new vertex, and the surface closes. The result is an icosahedron. If we had insisted on six triangles at a vertex, we could have covered an entire floor and would never have left its plane.

In this modest difference between five and six there is a lesson about physical explanation. A local requirement can have a global consequence. The angle at one vertex can decide whether a world built of triangles closes up, and even how many triangles it contains. We would like to know whether the number of families of matter, or the charges in a family, could follow from a local requirement with anything like that force.

Plato's \emph{Timaeus} associates the regular bodies with a theory of matter \cite{plato}. Much of the charm of the proposal lies in a particular detail. Three of the bodies have triangular faces. Their surfaces can be taken apart and rearranged using a common elementary material. A solid in this account carries information about the transformations open to it. We shall retain that question about transformations. Our elementary operations will be to exchange two marks, add amplitudes along edges, and compare what arrives along different paths.

\section{An angle that must be missing}\label{s:angles}
\index{regular polyhedron}\index{angular deficit}

Throughout this chapter a solid is a convex polyhedron in ordinary Euclidean three-space. A \emph{flag} consists of a vertex, an edge ending there and a face containing that edge. Regularity means that the symmetries of the whole solid can carry any flag to any other. This includes reflections. It follows that all faces are congruent regular polygons and that every vertex has the same number of incident edges. Write $\{p,q\}$ if each face has $p$ edges and each vertex meets $q$ faces.

Let $V,E,F$ be the numbers of vertices, edges and faces. Count an edge once from each end, then once from each side. This gives
\[
              qV=2E=pF .
\]
There is one more equation. Project the surface radially from an interior point to a sphere, then cut out the interior of a face and lay the remaining network in a plane. Count the unbounded region as a face. Removing an edge on a cycle merges two faces without disconnecting the network. Thus $V-E+F$ remains constant until only a tree is left. A tree has $V-1$ edges, as one sees by pruning its end vertices, and only the unbounded face remains. Hence
\begin{equation}\label{eq:euler}
          V-E+F=2,\qquad
          \frac1p+\frac1q-\frac12=\frac1E .
\end{equation}
The interior angle of a regular $p$-gon is $\pi(1-2/p)$. At each vertex the amount missing from a complete turn is
\begin{equation}\label{eq:deficit}
  \delta=2\pi-q\pi(1-2/p)=\frac{4\pi}{V}.
\end{equation}
The result $V\delta=4\pi$ is the simplest instance of integrated curvature we shall meet. It has been obtained by counting. It contains no assumption about the elastic cost of bending a face.

\plate{vertex-cuts}{Unfold the fan of equilateral triangles at a vertex. The gap decreases by one sixth of a turn with each added triangle. The last fan already fits in a plane.}

Since $p,q\ge3$ and $1/p+1/q>1/2$, at least one of the two integers is three. The other can only be three, four or five. The three gaps in \fig{vertex-cuts} give the corresponding deficits when the faces are triangles. In particular a hexagon, regular though it is, cannot be the sole face of a finite convex regular body. Euclid gives the exclusion by solid angles at the end of Book XIII of the \emph{Elements} \cite{euclid}.

\begin{table}[!htb]\centering
\caption{The five convex regular bodies. The last column is the number of proper rotations, including the identity.}\label{tab:solids}
\small
\begin{tabular}{@{}lcrrrcr@{}}
\toprule
Body & $\{p,q\}$ & $V$ & $E$ & $F$ & $\delta$ & $|G^+|$\\
\midrule
Tetrahedron  & $\{3,3\}$ &4&6&4 & $\pi$ &12\\
Cube         & $\{4,3\}$ &8&12&6 & $\pi/2$ &24\\
Octahedron   & $\{3,4\}$ &6&12&8 & $2\pi/3$ &24\\
Dodecahedron & $\{5,3\}$ &20&30&12 & $\pi/5$ &60\\
Icosahedron  & $\{3,5\}$ &12&30&20 & $\pi/3$ &60\\
\bottomrule
\end{tabular}
\end{table}

The counting argument establishes necessity. Two more things are needed. We have to build the objects, and we have to know that there is no second regular realisation of one of the five rows with a different shape.

\section{Construction by signs and by the golden ratio}
\index{tetrahedron}\index{cube}\index{octahedron}\index{icosahedron}\index{dodecahedron}

For the cube take the eight points $s=(s_1,s_2,s_3)$ with $s_i=\pm1$. Colour a corner according to the product $s_1s_2s_3$. Any two distinct vertices of the same colour differ in exactly two coordinates. Their distance is $2\sqrt2$. Each colour therefore gives a regular tetrahedron. The two tetrahedra have the same centre. Inversion through that centre interchanges them.

The centres of the six faces of the cube are the unit coordinate vectors and their negatives. Each has four neighbours at distance $\sqrt2$. Their convex hull is the regular octahedron. There is a reversal of incidence here. A face of the cube has become a vertex. The three faces meeting at a cube vertex give a triangular face of the octahedron. The twelve edges remain in one-to-one correspondence. In \fig{five-bodies} we have rescaled the two bodies to fit the same sphere.

\plate[.98]{five-bodies}{The regular solids at a common circumradius. The tetrahedron is its own dual up to orientation and scale. The cube and the octahedron form a dual pair, as do the dodecahedron and the icosahedron.}

For the remaining pair start with three mutually perpendicular rectangles. Use the twelve points
\begin{equation}\label{eq:ico}
 (0,\pm1,\pm t),\quad(\pm t,0,\pm1),\quad
                    (\pm1,\pm t,0),\qquad t>1 .
\end{equation}
The distance from $(0,1,t)$ to $(0,-1,t)$ is two. The squared distance to $(t,0,1)$ is $t^2+1+(t-1)^2$. Equality of these lengths gives
\[
                 t^2-t-1=0,\qquad
                 t=\varphi=\frac{1+\sqrt5}{2}.
\]
\index{golden ratio}
The golden ratio has appeared as the price of making the five neighbours equally distant from one vertex. The other four neighbours of $(0,1,\varphi)$ besides $(0,-1,\varphi)$ are $(\pm\varphi,0,1)$ and $(\pm1,\varphi,0)$. Every neighbour has the same dot product $\varphi$ with the vertex. In their common plane they form a pentagon. To check the order, begin with $(0,-1,\varphi)$, pass through $(\varphi,0,1)$, $(1,\varphi,0)$, $(-1,\varphi,0)$ and $(-\varphi,0,1)$, and return to the start. Consecutive distances are two and the points lie on one circle.

Each triangle formed by the original vertex and consecutive neighbours is a face. Indeed, call its vertices $a,b,c$. The linear functional with normal $a+b+c$ takes the same value $\varphi+2+2\varphi$ there, and at most $3\varphi$ at any other point of \eqref{eq:ico}. Thus a plane supports exactly that triangle. Signed coordinate changes and cyclic permutations carry the original vertex to all twelve points. We have found twenty faces, the maximum for a convex polyhedron with twelve vertices by \eqref{eq:euler} and $3F\le2E$. Rotation through one fifth of a turn about the chosen vertex preserves the pentagon, its negative and the two axial points. Reflection in a symmetry plane of the pentagon through the axis does the same. This proves regularity directly.

\subsection{Taking the dual}\label{s:polar}\index{duality!regular solids}

With the centre at the origin the polar of a solid $P$ is
\[
             P^\circ=\{u:u\cdot x\le1\hbox{ for every }x\in P\}.
\]
A face in the plane $u\cdot x=1$ determines a vertex $u$ of the polar. Three noncollinear points of that face already fix $u$. Conversely, at a vertex of the polar enough independent supporting equalities must hold to fix it. Otherwise a small displacement in their common null direction would be possible in both senses. These equalities give a face of $P$. This correspondence reverses inclusion, preserves all orthogonal symmetries and interchanges $p$ and $q$. Applying it to the icosahedron gives the dodecahedron.

Up to a common scale the twenty vertices of this dual are
\[
 \begin{gathered}
  (\pm1,\pm1,\pm1),\qquad
  (0,\pm\varphi,\pm\varphi^{-1})\ \hbox{and its cyclic permutations}.
 \end{gathered}
\]
To see this take the normals $a+b+c$ just found and divide by $1+\varphi$ for each face. Equivalently, normalise every sum to length $\sqrt3$. The eight sign triples form a cube inside the dodecahedron. Choosing alternate vertices once more produces a tetrahedron. The inclusions give ways of keeping track of directions when we pass between shapes.

\subsection{Why the list is rigid}

Take a flag and project its vertex, edge midpoint and face centre onto the unit sphere about the centre. Join their images by short great-circle arcs. Regularity makes all such triangles congruent. The angles at the three points are respectively $\pi/q,\pi/2,\pi/p$, as follows by counting the incident flags. The planes bounding the triangle have unit inward normals with mutual dot products $-\cos\alpha$ for the corresponding interior angles $\alpha$. These three dot products and the unit lengths determine their Gram matrix. Any two ordered triples with that nonsingular Gram matrix differ by an orthogonal transformation, since the linear map taking one triple to the other preserves inner products.

A neighbouring triangle is its mirror image across the shared side, since two labelled vertices are fixed and the third must lie on the other side. One can reach every flag by crossing sides. The initial triangle thus fixes all vertex directions. The original vertices have a common radius by transitivity, which leaves only overall scale. This proves uniqueness in the regular class. There are four flags per edge, and an isometry fixing a flag fixes the entire spherical triangle pointwise. Half the flags have either orientation. The proper rotation group consequently has order $2E$, giving the last column of Table~\ref{tab:solids}.

\section{Four lines and three pairs}\label{s:fourlines}
\index{rotation group!cube}\index{permutation group}

The proper rotations of a tetrahedron permute its four vertices. The sign of a permutation is the sign of the change in oriented volume, so that only even permutations occur. There are twelve of these, exactly the number of rotations. This identifies the group with $A_4$, the alternating group on four letters.

Now erase the colours of the eight corners of the cube. Every proper rotation permutes its four unoriented body diagonals. The action is faithful. In fact, a rotation fixing all four lines has an eigenvalue $+1$ or $-1$ on each of them. Vectors with different signs would have to be orthogonal. No two of these four lines are perpendicular, and they span space. Hence the rotation is $I$ or $-I$. Only the first has positive determinant in three dimensions. There are $24$ proper rotations, so the action gives every element of $S_4$.

There is a subtle gain in forgetting which end of each diagonal was marked. An odd permutation of the four marks reverses the orientation of a tetrahedron, yet the same permutation of the four lines is realised by a proper rotation of the cube. To achieve it the rotation interchanges the two colours. A symmetry of unoriented lines need not act in the same way on vectors along them.

Number the lines $1,2,3,4$. They admit three divisions into unordered pairs,
\begin{equation}\label{eq:pairs}
             12|34,\qquad 13|24,\qquad 14|23 .
\end{equation}
The transposition $(12)$ fixes the first division and exchanges the other two. Any division can be sent to any other. Conjugation therefore gives all three transpositions of the divisions. The action maps $S_4$ onto $S_3$, with kernel of order four,
\begin{equation}\label{eq:vier}
        K_4=\{1,(12)(34),(13)(24),(14)(23)\}.
\end{equation}
\index{Klein four group}
The three nonidentity elements square to one. The product of any two distinct ones is the third. In the cube they are half turns about the coordinate axes. On the marked tetrahedron these axes pass through the midpoints of pairs of opposite edges. On its dual description by the cube's face centres they are precisely the three lines through opposite vertices of the octahedron.

\begin{example}[A change that only one instrument sees]
An apparatus reports a number attached to each line. A second reports a number attached to each division in \eqref{eq:pairs}. Turn the cube by $\pi$ about a coordinate axis. The first list undergoes two simultaneous swaps. The second list is unchanged, whatever numbers were assigned to it. This difference is the reason a three-dimensional and a two-dimensional space will respond differently to one exchange.
\end{example}

\section{Why two and three occur together}\label{s:irreps}
\index{representation!irreducible}

A representation of a finite group assigns an invertible linear map to each group element in a way that respects multiplication. Its dimension is that of the vector space, which in the following argument is complex. One can take every map to be unitary by replacing an inner product with the average of its transforms. A representation is irreducible if its only invariant subspaces are zero and the whole space. Since orthogonal complements of invariant subspaces are invariant, every finite-dimensional representation splits into irreducible ones.

The permutation representation on $r$ objects always contains the constant vector. Its orthogonal complement is the space of differences
\[
             D_r=\{(a_1,\ldots,a_r)\in\C^r:\ \sum_i a_i=0\}.
\]
It is irreducible under all permutations. A nonzero vector in an invariant subspace of $D_r$ has two unequal entries. Subtracting its transform by their transposition gives a nonzero multiple of one elementary difference $e_i-e_j$. Permuting this difference gives a spanning set. Thus the four lines give an irreducible $D_4$ of dimension three, and their pairings give an irreducible $D_3$ of dimension two. We shall shortly rename these spaces so that $D_4$ can take its usual meaning as a four-dimensional lattice.

There is a modest sense in which the choice of the cube has already been made for us.

\begin{proposition}\label{prop:pair23}
Among the proper rotation groups of the five convex regular solids, only the group common to the cube and octahedron has irreducible complex representations of both dimensions two and three.
\end{proposition}

\begin{proof}
It remains to exclude an irreducible doublet for either of the other groups.

For the tetrahedron restrict a candidate doublet to $K_4$. The commuting involutions may be diagonalised simultaneously. Each common eigenspace is labelled by a choice of two signs, the third sign being their product. A threefold rotation cycles the three nontrivial sign choices. If one occurs they must all occur, already requiring dimension three. If only the trivial choice occurs, the representation factors through $A_4/K_4$, a cyclic group of order three. A unitary matrix generating a cyclic group has an eigenline, so this doublet is reducible.

For the icosahedron the nonidentity rotations fall into four conjugacy classes. The half turns about the fifteen edge axes form one class. The twenty rotations by a third of a turn about face axes form another. The rotations about vertex axes fall into two classes of twelve, with angles $2\pi/5$ and $4\pi/5$ up to sign. Indeed conjugation moves an oriented axis by the conjugating rotation. Either end can be reached by transitivity on vertices or faces, and the same holds for the edge midpoints. The two fivefold classes have different traces in ordinary space.

A normal subgroup is a union of classes including the identity. Of all sums of one and a subset of $15,20,12,12$, only one and sixty divide sixty. The group is therefore simple. Since it is noncommutative, the kernel of any nontrivial two-dimensional representation must be trivial, while its determinant character must be trivial on the entire group. We would have an embedding in $\SU(2)$. A nonidentity element of order two in $\SU(2)$ has both eigenvalues $-1$ and is uniquely $-I$. There is no room for fifteen distinct half turns.
\end{proof}

The word \emph{proper} and the choice of ordinary representations matter. Spinors transform under a double cover and can change sign under a full turn. They will enter by another route. Nor does Proposition~\ref{prop:pair23} explain why a doublet and a triplet should be wanted in the first place. It answers a selection question that can be asked once the dimensions have acquired a physical meaning.

\section{The information in a symmetry}

The regular solids give five bodies and only three proper rotation groups up to isomorphism. The passage from body to group discards information. Knowledge of the group of the cube does not tell us whether the experiment is being performed on six face centres, eight vertices, twelve edges or four long diagonals. These possibilities can have different spectra even when the same group acts exactly.

Here is a calculation of that difference. Put a real amplitude $x_v$ at each vertex and choose the elastic energy
\[
             U(x)=\frac{\kappa}{2}\sum_{\{v,w\}\ {\rm edge}}
                                      (x_v-x_w)^2 .
\]
Each unoriented edge occurs once. The matrix in this quadratic form, apart from $\kappa$, is the graph Laplacian $L$, with diagonal equal to the vertex degree and entry $-1$ between neighbours. On the cube use the eight functions
\[
              f_A(s)=\prod_{i\in A}s_i,\qquad A\subset\{1,2,3\}.
\]
These functions are orthogonal under the uniform sum, since the product of two distinct ones has at least one sign to the first power. Crossing an edge flips just one sign. Thus $Lf_A=2|A|f_A$. The four eigenvalues $0,2,4,6$ have multiplicities $1,3,3,1$.
\index{graph Laplacian}\index{cube!harmonics}

At the six octahedron vertices each point is adjacent to every other point except its opposite. Three functions odd under inversion have $Lx=4x$, since the sum over their four neighbours vanishes. An even function is constant on each of the three opposite pairs. If these three values sum to zero, the neighbour sum is $-2x_v$ and $Lx=6x$. The constant mode completes the count. The octahedron therefore has eigenvalues $0,4,6$ with multiplicities $1,3,2$.

With the same inertia at each site these are squared frequencies in common units. A listener could distinguish the dual bodies by the presence of the lowest nonzero cube tone. What made the distinction possible was the provision of an interaction on edges. The group restricted the form of that interaction without determining which sites the listener had coupled to.

We now choose our first physical operation. We shall preserve all four readings of the room in the preface and ask which properties of a small deformation they actually determine. The question is linear, and its answer will put the doublet and triplet in one space of five familiar mechanical quantities.
\chapter{Four Rulers in a Cube}\label{ch:rulers}

The room in the preface changed its volume without changing a single reading. We could detect the change by weighing the air displaced by the room at constant density. A little more thought shows why this fifth observation would be a poor way of measuring the deformation. If the edges are $\sqrt{1+t},\sqrt{1-t},1$, the volume is $\sqrt{1-t^2}$. Its derivative vanishes at zero and it cannot tell the sign of $t$. One well-placed length measurement would tell us both the sign and the magnitude.

This chapter describes the entire set of deformations compatible with any four readings. We shall learn to run the experiment in reverse, assigning a value to each ruler and asking what tensor it produces. The two versions of the experiment will serve quite different purposes in particle physics.

\section{Length as a quadratic observation}\label{s:strain}
\index{strain}\index{Gram matrix}

Consider homogeneous deformations. The new position of a point with old coordinates $X$ is $X'=DX+a$. Translation drops out of all lengths. A unit segment in direction $n$ changes its squared length from $1$ to $n^\trans D^\trans D n$. An overall rotation of the new room drops out too. Set
\[
             G=D^\trans D,\qquad Q=\tfrac12(G-I).
\]
For a nonsingular deformation $G$ is real symmetric positive definite. Conversely, diagonalise any such $G$ and take the positive square roots of its eigenvalues. The resulting $D=\sqrt G$ realises the metric. Any other solution differs on the left by an orthogonal matrix, as one sees by multiplying by $G^{-1/2}$ on the right.

If a ruler of original length $\ell_0$ now reads $\ell$, record
\begin{equation}\label{eq:finite-reading}
       r(n)=\tfrac12\left(\ell^2/\ell_0^2-1\right)=n^\trans Qn .
\end{equation}
This convention buys us an exact linear map in $Q$ at finite deformation. For a small displacement $D=I+u$ we have $Q=(u+u^\trans+u^\trans u)/2$ and $r=(\ell-\ell_0)/\ell_0$ to first order. The antisymmetric part of $u$ disappears at that order. A rigid infinitesimal rotation cannot stretch a segment. A shear can do so without changing the length of a single edge of the room, as in \fig{three-shears}.

\plate{three-shears}{The same four rulers in three rooms. In the middle room two edges have changed their squared lengths by opposite amounts. In the last room a right angle has changed, with all three edge lengths held fixed. The four readings split into two pairs.}

Choose the four marked corners in the order
\begin{equation}\label{eq:tetra-frame}
 B=\frac12
 \begin{pmatrix}
 1&1&1\\ 1&-1&-1\\-1&1&-1\\-1&-1&1
 \end{pmatrix},
 \qquad b_i=B^\trans e_i,\qquad n_i=\frac{2b_i}{\sqrt3}.
\end{equation}
Here $e_i$ are the four coordinate vectors of $\R^4$. The factor $1/2$ is intentional. The $n_i$ are unit vectors, while the columns of $B$ have unit length. With $\one=(1,1,1,1)^\trans$, put $s=\one/2$. Multiplication gives
\begin{equation}\label{eq:B}
 B^\trans B=I_3,\quad B^\trans s=0,\quad
 BB^\trans=P=I_4-ss^\trans,\quad b_i^\trans b_j=\delta_{ij}-\tfrac14 .
\end{equation}
The three columns of $B$ form an orthonormal basis for the hyperplane of zero sum in four coordinates. We shall denote this three-dimensional space by $V$. We use its complexification for complex amplitudes.
\index{tetrahedral frame}\index{projector!zero sum}

For a useful interpretation, imagine four springs directed from the centre to these four corners, each with stiffness $k$. On displacing the centre by $h$ and fixing the outer ends, the total potential energy to quadratic order is
\[
             \frac k2\sum_i(n_i^\trans h)^2=\frac{2k}3\,|h|^2 .
\]
The central point sees an isotropic harmonic trap. A probe that couples to length \emph{changes of the body} sees another symmetry. The difference is between a second moment of the directions and a fourth moment.

\section{Inverting the instrument}\label{s:inverting}

We use the trace inner product $\langle Q,Q'\rangle=\tr(Q Q')$ on real symmetric matrices and the ordinary dot product on lists of readings. Write $P_i=b_i b_i^\trans$. These four rank-one matrices sum to $I_3$. Their nonzero eigenvalue is $3/4$, so they are scaled projectors. Define a pair of maps
\begin{equation}\label{eq:LC}
   L(Q)_i=\tr(P_iQ),\qquad C(d)=\sum_{i=1}^4d_i P_i
                          =B^\trans\diag(d) B .
\end{equation}
Equation \eqref{eq:finite-reading} says $r=\tfrac43L(Q)$. Exchanging the order of summation in $\sum_i d_i L(Q)_i$ proves that $C$ is the adjoint of $L$. Thus one may also regard $C(d)$ as the mechanical response to four prescribed weights. For instance, $\sum_i d_i r_i$ is a work functional on strains.

\begin{theorem}[Four directions]\label{thm:4directions}
The readings determine the trace and the three off-diagonal entries of $Q$. At fixed readings the complete ambiguity is addition of a traceless diagonal matrix, subject to $I+2Q>0$. In the above inner products the nonzero squared singular values of $L$ are $3/4$ once and $1/2$ three times.
\end{theorem}
\begin{proof}
A reading made on the tensor produced by one weight is the square of an inner product. Thus
\[
     (LC)_{ij}=\tr(P_iP_j)=(\delta_{ij}-1/4)^2,\qquad
     LC=\tfrac12 P+\tfrac34 ss^\trans.
\]
Both eigenvalues are positive. The rank is four and the kernel of $L$ has dimension $6-4=2$. The three squared components of each $b_i$ equal $1/4$. Every traceless diagonal matrix therefore belongs to the kernel and these exhaust it. Finally $\sum_i L(Q)_i=\tr Q$, so traceless matrices map to $V$. The singular values follow from $LC=LL^*$.
\end{proof}
\index{singular value!of the measurement}

The representative perpendicular to the ambiguity has the least squared norm $\tr Q^2$. To find it, choose a combination $C(d)$ that reproduces the readings. The previous proof gives
\begin{equation}\label{eq:minimum}
             Q_{\rm vis}=\tfrac34 C\big((2P+\tfrac43 ss^\trans)r\big).
\end{equation}
The formula gives the least-norm solution in the linear space. If the deformation is large enough, this representative need not itself be a possible metric. The positivity condition in the theorem must be applied to the full answer.

\begin{example}[A finite shear]\label{ex:finite-shear}
Make the first two new unit edges meet at an angle with cosine $c$. Keep the third perpendicular to both. Then $G_{12}=G_{21}=c$, and all other entries of $G-I$ vanish. The readings are
\[
           r=\frac c3(1,-1,-1,1)^\trans.
\]
For $c=0.32$ the two diagonal lengths of each kind are $\sqrt{3+0.64}$ and $\sqrt{3-0.64}$ in units of the edge. Inverting returns $Q_{12}=c/2$. We can now change the first two diagonal entries of $G$ to $1+t$ and $1-t$ and leave the readings untouched. The allowed range is exactly $t^2+c^2<1$ by positivity of the upper block.
\end{example}

The qualification about the least-norm solution has observable content. Take $G$ with diagonal $(1.4,1.4,0.2)$, off-diagonal entry $G_{12}=1.2$ and its transpose, and zeros elsewhere off the diagonal. Its smallest eigenvalue is $0.2$. Replacing the diagonal by its mean, as in \eqref{eq:minimum}, gives an eigenvalue $-0.2$. A list of perfectly good readings would have produced an impossible room. The choice of how to fill in unobserved data is a physical assumption even when it minimises a simple invariant norm.

\begin{proposition}[Which readings describe a room?]\label{prop:room}
Put $l_i=\sqrt{1+2r_i}$. An invertible deformation exists precisely when the four lengths are real, strictly positive, and each is smaller than the sum of the others. Among compatible metrics there is a unique one of largest volume. Its inverse has constant diagonal.
\end{proposition}
\begin{proof}
The vectors $D n_i$ sum to zero and span space, so equality in the polygon inequality is impossible. Conversely, choose a length in the intersection of the intervals
\[
           (|l_1-l_2|,l_1+l_2),\qquad (|l_3-l_4|,l_3+l_4).
\]
The four strict inequalities ensure overlap. Make two triangles with this common side in different planes. Traverse their outer edges in order. The four displacement vectors have the prescribed lengths, sum to zero and span space. They are the images of the $n_i$ under an invertible linear map since the only relation on each list is the sum.

The closure of the compatible metrics is compact by positivity and fixed trace. The maximum of $\det G$ is positive, hence attained in the interior relative to the affine constraints. In a nonzero traceless diagonal direction $A$ the first two derivatives of $\log\det G$ are
\[
             \tr(G^{-1}A),\qquad
             -\tr\big((G^{-1/2}AG^{-1/2})^2\big)<0,
\]
by factoring out $G^{1/2}$ and diagonalising. Vanishing of the first gives the condition on the inverse. The second gives uniqueness.
\end{proof}
\index{strain!feasible readings}

With all four readings zero, $\tr G=3$ and the product of its eigenvalues is at most one by the arithmetic--geometric mean inequality. Equality requires $G=I$. If a separate perfect experiment confirmed the original volume, all ambiguity would disappear. The qualification \emph{perfect} matters because the volume first changes at second order. This example distinguishes uniqueness of an inverse from its sensitivity to error.

\section{How much of the cube was necessary?}\label{s:frame-choice}

Perhaps the four lines were planted in the problem by our choice of room. Could a less elaborate argument have \emph{selected} them? Consider a collection of equally sensitive unoriented unit probes $u_i$. Demand isotropy for the spring experiment, and require the probes to continue spanning space after the arbitrary loss of one of them.

\begin{proposition}[A minimal redundant instrument]\label{prop:minimalframe}
In three dimensions the least possible number of such probes is four. At that number the instrument is unique up to rotation, reversal of individual probes and relabelling. Its lines are the body diagonals of a cube.
\end{proposition}
\begin{proof}
After a loss there must remain at least three. In the case of four let $U$ have rows $u_i^\trans$. Isotropy means $U^\trans U=\alpha I$, and tracing gives $\alpha=4/3$. The columns of $F=\sqrt{3/4}\,U$ are orthonormal. The matrix $FF^\trans$ is a rank-three orthogonal projection with four diagonal entries $3/4$. Its complement has the form $vv^\trans$ with $v_i^2=1/4$. Reverse probes to make $v=s$. Then $FF^\trans=BB^\trans$, whence $F=B(B^\trans F)$ and $B^\trans F$ is orthogonal. A simultaneous reversal absorbs a negative determinant. Conversely the frame \eqref{eq:tetra-frame} works, since the only linear dependence among its rows has all four coefficients nonzero.
\end{proof}
\index{frame!minimal redundant}\index{isotropy}

There are two distinct economies here. Three mutually perpendicular axes suffice to measure the three components of a vector. To keep doing this after losing any one axis, it is better to start with four equally inclined directions. The price paid by a probe of strains is precisely the two-dimensional uncertainty of Theorem~\ref{thm:4directions}.

A more expensive design illustrates the force of the word \emph{minimal}. Join opposite vertices of an icosahedron and take the six resulting axes. From \eqref{eq:ico}, the unit representatives have $|u_i^\trans u_j|=1/\sqrt5$ for $i\ne j$. Indeed before normalisation each such inner product has magnitude $\varphi$, and $1+\varphi^2=\sqrt5\,\varphi$. The six tensors $u_i u_i^\trans$ have Gram matrix
\[
               \tfrac45 I_6+\tfrac15 {\bf 1}_6{\bf 1}_6^\trans .
\]
Its eigenvalues are $2$ and $4/5$, the latter fivefold. All six strains can be recovered. The tensors sum to $2I$ by summing components. On every traceless strain the four powers of direction cosines entering the total squared response combine to give
\[
               \sum_{i=1}^6(u_i^\trans Q u_i)^2=\tfrac45\tr(Q^2).
\]
To see this, the constant vector is the image of $I$, so the fivefold eigenspace transfers to the traceless forms by the adjoint. The corresponding experiment on the cube gives $\tfrac89\tr(Q_{\rm vis}^2)$ for traceless $Q$. It can miss a strain completely. A very good instrument for measuring all of a strain would be a poor starting point for the distinction we are about to make.

\section{Five quadrupoles}\label{s:five}
\index{quadrupole}\index{harmonic polynomial}

Write $x=(x_1,x_2,x_3)^\trans$. The Laplacian $\sum_i\partial^2/\partial x_i^2$ sends $x^\trans Qx$ to $2\tr Q$. Removing the mean strain thus gives harmonic quadratics, also called quadrupoles. In axes parallel to the edges of the cube, let
\begin{align}
  \calC_{\R}&=\Span_{\R}\{x_2x_3,x_3x_1,x_1x_2\},\nonumber\\
  \calW_{\R}&=\Span_{\R}\{x_1^2-x_2^2,\,2x_3^2-x_1^2-x_2^2\}.
                                                    \label{eq:CW}
\end{align}
We identify each polynomial with its symmetric matrix. Thus $x_1x_2$ has two entries equal to $1/2$. The spaces are orthogonal. They consist respectively of the visible and invisible quadrupoles. We reserve $\calC$ and $\calW$ for their complexifications, with inner product $\tr(Q^\dagger Q')$.

Let $R_g$ be the rotation of the cube corresponding to $g\in S_4$, and $\Pi_g$ its permutation matrix on the four lines. Since the sign of a representative disappears on squaring,
\begin{equation}\label{eq:covariant}
            L(R_g Q R_g^\trans)=\Pi_g L(Q).
\end{equation}
This property is called equivariance. A transformation of the object followed by measurement agrees with measurement followed by the corresponding transformation of the records. It makes $\sqrt2 L$ a unitary identification of $\calC$ with $V$. On $\calW$ the signs of the three coordinate axes disappear. We merely permute the three diagonal entries of zero sum. These axes correspond to the three pairings of \eqref{eq:pairs}. Denote their difference space by $W\subset\C^3$. We obtain
\[
       \calC\simeq V,\qquad \calW\simeq W,\qquad
       \calH_5=\calC\oplus\calW .
\]
Both summands are irreducible by the elementary argument in \sect{s:irreps}. It is useful to record the signs. The determinant on $V$ is the sign of $g$. A transposition of lines exchanges two pairings and thus has determinant $-1$ on $W$ as well. Since transpositions generate $S_4$, the full five-dimensional determinant is one. In contrast the spatial vector $x$ has determinant one all by itself. It transforms in the triplet obtained by multiplying the matrices on $V$ by the sign. This follows at once from the reversal of all four marked corners for an odd permutation.

\subsection{Two meanings of the algebra of a symmetry}
\index{commutant}\index{group algebra}

Let $\rho$ be this action on $\calH_5$. There are two natural algebras of matrices. One consists of operators commuting with every $\rho(g)$. The other consists of all complex linear combinations of the $\rho(g)$ themselves. Their difference in size deserves a proof.

\begin{proposition}\label{prop:algebra}
The commuting algebra consists of the two independent scalars $a I_{\calC}\oplus b I_{\calW}$. The linear span is
\begin{equation}\label{eq:alg}
         \calA=\End(\calC)\oplus\End(\calW)
                    \simeq M_3(\C)\oplus M_2(\C).
\end{equation}
\end{proposition}
\begin{proof}
Any block of a commuting operator intertwines the two actions on its domain and range. Its kernel and image are invariant. Between inequivalent irreducibles it must vanish. On one irreducible, subtract an eigenvalue times the identity. The resulting kernel is nonzero, so the operator was scalar. This proves the first assertion, often called Schur's lemma.

For the other direction take the average of $\rho(g)$ over the four permutations in $K_4$ of \eqref{eq:vier}. The average fixes $\calW$ and vanishes on $\calC$, since $K_4$ acts transitively on the lines. Both complementary block projections thus belong to $\calA$, which is closed under multiplication by the group law. Within either block we have the full permutation action on a space of differences. Half of $I-\rho((ij))$ there, with $(ij)$ a transposition of its own labels, projects onto $e_i-e_j$. Select the differences $u_i=e_i-e_r$, $i<r$, as a basis in the $r$-letter problem. Each pair has nonzero inner product. Products of the projections therefore give nonzero multiples of $u_i u_j^\dagger$ for every $i,j$. These span every endomorphism, since the matrix with columns $u_i$ in an orthonormal basis is invertible.
\end{proof}
\index{Schur's lemma}

The distinction is physical. A Hamiltonian on the five states that respects all cube rotations has at most two energies. An experiment that can coherently add rotated copies of a state has access to a thirteen-dimensional complex algebra. Whether such an experiment exists is another question. In particular no increase in the number of consecutive rigid turns will ever turn twenty-four orientations into a continuous symmetry.

\section{Four weights seen by three amplitudes}\label{s:compression}
\index{compression!diagonal matrix}

Return to the adjoint $C$ in \eqref{eq:LC}. Two lists of four complex amplitudes $\psi,\phi$ interact only at equal sites. The most general such sesquilinear pairing, conjugate linear in the first entry, is $\sum_i\overline{\psi_i}d_i\phi_i$. Restrict each list to have zero sum by writing $\psi=B\xi$, $\phi=B\eta$. The pairing becomes $\xi^\dagger C(d)\eta$. The matrix of this local law on the restricted variables is the very tensor that our four rulers produced.

Multiplication gives
\begin{equation}\label{eq:compression}
 C(d)=aI+S(q)=
 \begin{pmatrix}
 a&z&y\\ z&a&x\\ y&x&a
 \end{pmatrix},\qquad q=(x,y,z)^\trans ,
\end{equation}
where
\begin{equation}\label{eq:Hadamard}
 \begin{pmatrix}a\\x\\y\\z\end{pmatrix}
 =\frac14
 \begin{pmatrix}
  1& 1& 1& 1\\
  1& 1&-1&-1\\
  1&-1& 1&-1\\
  1&-1&-1& 1
 \end{pmatrix}
 \begin{pmatrix}d_1\\d_2\\d_3\\d_4\end{pmatrix}.
\end{equation}
The integer matrix squares to $4I$. Every symmetric matrix with constant diagonal arises uniquely, even for complex $d$. A nonnegative real $d$ gives a positive semidefinite matrix by the pairing. The converse fails. For $d=(-1,4,4,4)$ the matrix is $4I-5P_1$ and its eigenvalues are $1/4,4,4$. Observing a positive energy on the space of differences need not guarantee stability when the discarded degree of freedom is restored.

There is a useful symmetry statement behind the constant diagonal. A list of four weights is one scalar and one triplet. The space of symmetric matrices on $V$ is one scalar, one triplet and one doublet by \eqref{eq:CW}. It is immaterial here whether we rotate ordinary vectors or multiply each by the sign, because we take two factors. Schur's lemma leaves two independent linear coefficients, a scale for the mean and one for the triplet. Locality tied them together in \eqref{eq:Hadamard}. No linear equivariant map from such lists, even from several copies, can reach the doublet.

Once two weights are allowed to act in succession, the conclusion changes. Write $\mathcal D_0$ for extraction of the diagonal with its mean removed. Directly,
\begin{equation}\label{eq:doublet-return}
 \mathcal D_0(S(q)^2)=-\diag\left(q_i^2-\frac13\sum_j q_j^2\right)_{i=1}^3.
\end{equation}
For $q=(1,0,0)$ this is a nonzero invisible strain. A mode absent from every linear experiment may be produced at second order. This elementary fact will matter when we ask whether the relations among masses survive quantum corrections.

The three dimensions of $V$ occur here because of a restriction on the amplitudes. Nothing in the mechanics of an ordinary closed room compels its four inhabitants to sum to zero. We need an operation that imposes this restriction, and we need to know what it costs to realise it dynamically. The six edges of the marked tetrahedron provide just such a test.
\chapter{The Meaning of Three}\label{ch:three}

One electron, one muon and one tau lepton have the same electric charge. An electron and an up quark can belong to the same generation despite their different charges. These two statements use two sorts of sameness. The first compares different copies of one kind of particle. The second matches a copy of one kind with a copy of another. A theory of generations must account for the copies and say how the matching is made.

A family will mean a specified set of states and their transformation laws under the internal forces. Three families with identical laws have a space $\calF\otimes V$, where $\calF$ carries one family and $\dim V=3$. A transformation $g$ of the internal forces acts by $R_{\calF}(g)\otimes I_V$. The second factor is called the multiplicity space. It may have a symmetry of its own. Part~II constructs $\calF$. Here we ask why every kind of charged matter might come with precisely the same three-dimensional $V$.
\index{generation}\index{multiplicity space}

\section{Receipts and circulations}\label{s:receipts}
\index{incidence matrix}\index{circulation}

Attach a counter to each of the four marks on the cube. Allow transfers between any pair of counters. Even if we had allowed just one pair and all its images under the rotations of the cube, we would have obtained all six. They form the complete graph, the edges of a tetrahedron.

Orient an edge from $i$ to $j$, and denote it by $[ij]$, with $[ji]=-[ij]$. A list $f$ of six signed transfers is an element of an edge space $C_1$ with orthonormal basis $[ij]$ for $i<j$. Define its receipt vector by
\[
             \partial_1[ij]=e_j-e_i .
\]
Addition extends the rule to arbitrary transfers. With columns ordered as $12,13,14,23,24,34$ the matrix is
\begin{equation}\label{eq:receipt}
       \partial_1=
       \begin{pmatrix}
       -1&-1&-1& 0& 0& 0\\
        1& 0& 0&-1&-1& 0\\
        0& 1& 0& 1& 0&-1\\
        0& 0& 1& 0& 1& 1
       \end{pmatrix}.
\end{equation}
The four receipts always sum to zero. Conversely any such vector $x$ can be delivered by sending $x_j$ from vertex 1 to $j$ for $j=2,3,4$. This proves $\im\partial_1=V$. The complex extension describes coherent amplitudes, for which a negative real transfer corresponds to a relative phase of $\pi$.

\plate[.96]{flows}{The left circuit changes no counter. The other routes give identical receipts. Taking the two-step route and subtracting the direct one leaves a triangular circuit.}

The kernel also has dimension three. It consists of circulations like the one obtained by subtracting the two deliveries in \fig{flows}. The three triangles through vertex 1 give a basis, since each includes exactly one of the three edges opposite that vertex. There are then two ways to get three amplitudes out of the six. We could retain the circulations, or identify flows that differ by a circulation. These two choices lead to inequivalent representations of the group of the cube.

\begin{proposition}[The shortest flow]\label{prop:flow}
The receipts identify the quotient $C_1/\ker\partial_1$ with $V$. The map
\begin{equation}\label{eq:J}
 J:V\longrightarrow C_1,\qquad Jx=\tfrac12\partial_1^\trans x,
 \qquad (Jx)_{ij}=\tfrac12(x_j-x_i)
\end{equation}
is an isometry onto the space perpendicular to all circulations. For prescribed receipts $x$ the transfer of smallest norm is $Jx/2$.
\end{proposition}
\begin{proof}
The diagonal entries of $\partial_1\partial_1^\trans$ are the degrees, all three. Every other entry is $-1$. Hence $\partial_1\partial_1^\trans=4P$ with $P$ as in \eqref{eq:B}. This proves $J^\dagger J=I_V$ and $\partial_1Jx=2x$. The image of the transpose is orthogonal to the kernel and has the complementary dimension. Every other solution adds a perpendicular vector.
\end{proof}

A meter recording heat in equal resistors can distinguish the transfers that the counters identify. With fixed time and currents the heat is proportional to $\norm{f}^2$. Of the routes giving the same receipts, the one that dissipates least shares its current over several edges. For a transfer from 1 to 2, the shortest edge carries $1/2$. Each two-step detour through 3 or 4 carries $1/4$. The sum of squares is $1/2$, as compared with one on the direct route. Quotienting is justified only for observables insensitive to this distinction. In a physical model one must explain which apparatus can resolve it and at what energy.

\section{How to make a restriction dynamical}\label{s:pairing}
\index{mass!pairing}\index{chiral index}

A useful analogy comes from two coupled sets of vibrations. Suppose the only large potential for coordinates $u$ is $\norm{M u}^2/2$ with a positive unit inertia. A large singular value of $M$ gives a high frequency. At much lower frequencies one retains $\ker M$. For fermions a rectangular mass $M$ does more. The other set of amplitudes also describes particles. An unpaired state on that side belongs to $\ker M^\dagger$ and carries the conjugate charge. It cannot be omitted from the low energy count.

Here is the algebra independent of the spinor formalism. For a complex charge representation $R$ and its conjugate $\overline R$, suppose a mass may pair one of each and the two sets have canonical kinetic terms. Write $M:\C^n\to\C^m$ for the pairing matrix on multiplicities. A singular value decomposition is a unitary change of bases on the two sides. In these bases each positive singular value pairs a state on either side at that mass. Equivalently, on the sum of the two spaces,
\[
  \calD_M=\begin{pmatrix}0&M^\dagger\\ M&0\end{pmatrix},
  \qquad
  \calD_M^2=\begin{pmatrix}M^\dagger M&0\\0&MM^\dagger\end{pmatrix}.
\]
Each nonzero pair gives eigenvalues $\pm m_a$ of the Hermitian matrix, with one physical mass $m_a$. The imbalance of zero states is the index
\begin{equation}\label{eq:rectindex}
          I_R=\dim\ker M-\dim\ker M^\dagger=n-m .
\end{equation}
This elementary protection relies on the absence of additional allowed pairings, a condition we shall check for charged multiplets. A neutral state that can pair with itself needs separate treatment.

As a first model, put a state of type $R$ on each of the four vertices. Supply one conjugate state transforming trivially under permutations. The most general invariant row has all entries equal. In our normalisation it is $M=m s^\trans$. At $m\ne0$ the uniform combination has a partner and mass $|m|$. The three differences remain massless at this stage. In this account $4-1=3$ is an input about the two kinds of states. The symmetry selects the direction removed. It does not demand that a conjugate state be supplied.

Can the partners themselves be made out of the tetrahedron? A triangle detects a circulation. Four independent triangle fields could therefore penalise the unwanted edge combinations. There is a difficulty. The oriented sum of the four triangular boundaries vanishes, so one of those fields would itself remain unpaired. The tetrahedron has exactly one more cell with which that last field can interact.

\section{A mass built from boundaries}\label{s:mass-boundary}
\index{boundary operator}\index{relative homology}

Fill every triangle and the tetrahedral interior. The vector space $C_p$ has as orthonormal basis the oriented cells of dimension $p$, one chosen orientation per cell. Interchanging two labels reverses orientation and introduces a minus sign. A boundary is the alternating sum obtained by omitting one label at a time,
\begin{equation}\label{eq:boundary}
 \partial_p[i_0\ldots i_p]=
   \sum_{j=0}^p(-1)^j[i_0\ldots\widehat i_j\ldots i_p].
\end{equation}
The hat means deletion. Each double deletion occurs twice with opposite signs in $\partial_{p-1}\partial_p$, which is therefore zero. For example $\partial_2[123]=[23]-[13]+[12]$ has no endpoints.

\begin{hypothesis}[Marked vertices]\label{hyp:marked}
The vertices are marked ends for the transfers. They carry no independent field. Give every odd-dimensional cell one copy of $R$ and every positive even-dimensional cell one of $\overline R$. For each pair of adjacent dimensions allow a common nonzero mass, weighted by the incidence signs.
\end{hypothesis}

In this hypothesis seven states, on six edges and one volume, can pair with four face states. In the increasing orientations the matrix is
\begin{equation}\label{eq:cellmass}
 M=\begin{pmatrix}\mu\,\partial_2^\trans&\nu\,\partial_3\end{pmatrix}
                : C_1\oplus C_3\longrightarrow C_2 .
\end{equation}
For instance the volume has opposite incidence signs on $[234]$ and $[134]$. The scales $\mu,\nu$ may be complex. A state on an edge detects the orientation of a face containing it with a relative sign. Reversing the orientation convention of any one cell simply changes the sign of one row or column.

\begin{theorem}[Three light combinations]\label{thm:relmass}
Under Hypothesis~\ref{hyp:marked} there are three massive pairs at $2|\mu|$, one massive pair at $2|\nu|$ and just three unpaired states, all of type $R$. The latter are exactly
\[
                 (Jx,0),\qquad x\in V .
\]
They transform as the difference representation under all permutations of the marks.
\end{theorem}
\begin{proof}
Let $v=\partial_3[1234]$, with components $(\pm1,\pm1,\pm1,\pm1)$ in the four face positions. Each face has three edges, and each pair of distinct faces has a single common edge. Orient the faces temporarily as the boundary of the volume. The common edge is then traversed in opposite senses. Consequently the Gram matrix of their boundaries has diagonal three and off-diagonal $-1$. Changing back to the original orientations gives
\[
          \partial_2^\trans\partial_2=4I_4-vv^\trans,\qquad
          \partial_3\partial_3^\trans=vv^\trans,\quad v^\trans v=4.
\]
It follows that $MM^\dagger$ has eigenvalue $4|\nu|^2$ on $v$ and $4|\mu|^2$ on its complement. In particular it has full rank. Since $\partial_1\partial_2=0$, the vectors in the statement are annihilated by $M$. Their dimension is $7-4$ by Proposition~\ref{prop:flow}, so they exhaust the kernel. Relabelling commutes with the boundary operation, including the orientation signs. The isometry $J$ therefore carries the permutation action on $V$ onto the light states.
\end{proof}

With only the surface of the tetrahedron we would have three unpaired states of one kind and one of the opposite kind. Filling the tetrahedron and allowing the last mass in \eqref{eq:cellmass} matters. An argument that counts only the null vectors on the six edges would miss the difference.

\subsection{Locality from permutation symmetry}
\index{locality!on a simplex}

Could an invariant but more distant pairing spoil this answer? A face and an edge outside it share one vertex. Swapping the other two vertices of the face reverses it and leaves the edge fixed. The corresponding matrix element must be its own negative, so it vanishes. For incident pairs, the permutation group acts transitively on an ordered face with a distinguished edge. Equivariance fixes the coefficient up to the single orientation convention in \eqref{eq:boundary}. The four face--volume incidences form one orbit as well. Hence \eqref{eq:cellmass} includes \emph{every} equivariant map for this field content. Locality of this bilinear follows from the symmetry.

There is also a quick way to identify the discarded triplet. The four oriented faces can be labelled by the missing vertex, with the orientations induced by the volume. A permutation acts by its sign times the permutation of these four labels. The line $\Span(v)$ carries the sign. Its complement, which maps isomorphically to the circulations by $\partial_2$, carries $V$ multiplied by the sign. A transposition has trace $1$ on the receipts and $-1$ on the circulations. These two triplets can be told apart by a single operation.

\subsection{What changes under a perturbation?}

Let $g=2\min(|\mu|,|\nu|)$. If a matrix $E$ of the same size has operator norm $\normop E<g$, then
\[
       \norm{(M+E)^\dagger y}\ \geq\ (g-\normop E)\norm y .
\]
The rank remains four even if $E$ breaks permutation symmetry. If $P_0$ projects onto the original kernel and $z$ is a unit vector in the new kernel, the gap on its orthogonal complement gives
\begin{equation}\label{eq:rotate}
           g\norm{(I-P_0)z}\leq\norm{Mz}
                           =\norm{Ez}\leq\normop E.
\end{equation}
The dimension is protected more strongly than the location of the light space. Since couplings are obtained by restricting operators to that space, their numerical values can move while the count stays at three.

\section{What the boundary condition contributes}\label{s:relative}

There is a useful way of varying the experiment while retaining the same large-scale object. Divide the tetrahedron into smaller tetrahedra and leave the original four vertices marked. Put independent fields on every new vertex in the even sector. Is the answer still three?

For precision let $K$ be a finite complex of simplices, with all faces of each simplex included, and let $A$ be a set of $k$ marked vertices. Drop their coordinates from $C_0$. This gives the relative chain spaces $C_p(K,A)$. Dropping marked coordinates after taking a boundary makes a path between marked vertices into a relative cycle. Its two ends have become invisible. The identity that the boundary of a boundary vanishes is preserved.

For each degree use the orthogonal decomposition
\begin{equation}\label{eq:hodge}
 C_p(K,A)=\im\partial_{p+1}
 \oplus\big(\ker\partial_p\cap\ker\partial_{p+1}^\dagger\big)
 \oplus\im\partial_p^\dagger .
\end{equation}
To verify it, the two outside spaces are orthogonal by the boundary identity. The vectors perpendicular to both form just the middle space. The middle term gives one representative of each cycle modulo boundaries, the relative homology in degree $p$ \cite{hatcher}. A boundary and its adjoint pair the outside spaces in adjacent degrees. Positive singular values may be rescaled by a nonzero mass for each degree pair. Only the middle terms remain unpaired.

\begin{proposition}[A count that survives subdivision]\label{prop:marked}
Suppose $K$ is connected with no positive-degree homology, as for a triangulated solid ball. For $k\geq1$ marked vertices the unpaired space is in degree one and is naturally the space of $k$ receipts with sum zero.
\end{proposition}
\begin{proof}
A relative one-cycle has an ordinary boundary supported on $A$. Its entries sum to zero. Every such list can be supplied by paths in a connected graph. Two choices with the same boundary differ by an ordinary one-cycle, which bounds by assumption. In degree zero a path from any unmarked vertex to a mark makes the corresponding vertex a relative boundary up to sign. In degree two and higher the test for a cycle and the incoming boundaries are unchanged. This proves the assertion in every degree.
\end{proof}

Join a new point at the centre to all boundary faces. The four smaller tetrahedra have, in all, five vertices, ten edges and ten faces. With just the original vertices marked, the imbalance is $10+4-10-1=3$. Mark the new point as well and the answer becomes four. The distinction between an endpoint where a transfer may stop and an ordinary point crossed on the way is doing physical work.

One can also change the underlying solid. If \emph{every} original vertex is an endpoint, a filled octahedron gives five differences and a filled cube gives seven. Our previous choice of opposite corners as one line reduced eight to four. It has measurable consequences in the proposed account of family number.

\subsection{What subdivision does to a gap}
\index{spectral gap!under subdivision}

The number of unpaired states survives subdivision. Their isolation in energy is a separate matter. Let $n$ be the number of unmarked vertices and $b$ the number of edges from a mark to an unmarked vertex. Use a common incidence mass $m_0$ between degrees zero and one and unit inertias. Put a trial vector on the even side, equal to one on the unmarked vertices and zero elsewhere. Its squared norm is $n$. Under the adjoint mass it has a nonzero component only on the $b$ edges just counted. Since the even side has no kernel, the least positive mass $g$ satisfies
\[
                            g\leq |m_0|\sqrt{b/n}.
\]
For example, subdivide until there is a small tetrahedron wholly inside the solid. Inserting a centre in that tetrahedron and joining it to its vertices increases $n$ by one and leaves $b$ unchanged. The operation can be repeated inside any daughter cell. At fixed $m_0$ the gap tends to zero although the exact count stays three. A physical refinement prescription must say how the masses and inertias scale.

\section{Copies, charges and masses}\label{s:edge-weights}

The compression of \sect{s:compression} has an edge version. Write the three independent light amplitudes as $\xi$. Their values on edges are $JB\xi$. Let a weak additional interaction pair two such sets on the same edge with coefficients $w_{ij}$. Its leading light matrix is
\begin{align}
 A&=(JB)^\trans\diag(w_{ij})(JB)
        =\tfrac12\sum_{i<j} w_{ij}\,p_{ij}p_{ij}^\trans,
       \label{eq:edge-compress}\\
 p_{ij}&=\frac{B^\trans(e_j-e_i)}{\sqrt2}.\nonumber
\end{align}
Each $p_{ij}$ is a unit vector by \eqref{eq:B}. These are the six lines represented by $(1,\pm1,0)/\sqrt2$ and their coordinate permutations. Two distinct lines meet at $60^\circ$ for adjacent edges and at $90^\circ$ for opposite edges.

There is an exact inverse. In the four-vertex coordinates $BAB^\trans$ is one quarter of a weighted graph Laplacian, since $P(e_j-e_i)=e_j-e_i$. Thus
\begin{equation}\label{eq:edge-inverse}
                  w_{ij}=-4(BAB^\trans)_{ij}\quad(i\ne j).
\end{equation}
Every symmetric matrix $A$ occurs. The off-diagonal entries just found fix all diagonal entries of the Laplacian by the zero row sums. Multiplying back by $B^\trans$ and $B$ recovers $A$. There is a revealing contrast with four site weights. Six freely adjustable edge weights buy complete freedom in a symmetric matrix. For example any desired nonnegative masses $m_i$ and unitary left frame $U$ can be realised with the symmetric matrix $U\diag(m_i)U^\trans$, since $U^\trans\overline U=I$. Squaring it against its Hermitian adjoint verifies the assertion.

The location of a coupling has as much effect as the identity of the modes. A rigid prediction about relative masses will require a choice of where the symmetry is broken and how. Even the elementary statement that the three masses are unequal requires breaking something. With exact $S_4$ and an invariant mass pairing between identical real triplets, Schur's lemma leaves only a scalar.

\subsection{Which edges can a light mode feel?}

On a subdivision as in Proposition~\ref{prop:marked} take positive resistances $r_e$ and minimise $\sum_e r_e|f_e|^2$ at fixed receipts $x$ on the four marks and zero elsewhere. The minimiser is unique and linear in $x$ by orthogonal projection. It represents the light state with this weighted inner product. Differentiating the minimum with respect to $r_e$ gives exactly $|f_e|^2$. Indeed the derivative of the flow has zero boundary, hence is perpendicular to the minimiser.

Insert a single centre, with all ten resistances one. The graph is now complete on five vertices. Extend $x$ by $x_5=0$. As in Proposition~\ref{prop:flow}, its Laplacian is five times the projection off constants. The minimum flow on $ij$ is therefore $(x_j-x_i)/5$. Varying just the four spokes changes the minimum to first order by $\sum_i\delta r_{i5}|x_i|^2/25$. This gives precisely the four site weights of \sect{s:compression}. Varying the six old edges spans all real symmetric forms by \eqref{eq:edge-inverse}. Both patterns are available on the same refined solid.

\subsection{Counting once}

One final distinction will prevent a serious overcount. The spaces $\calC$ of visible quadrupoles and $V$ of receipts are equivalent as finite group representations. If $\calC$ is used to carry a local force, a force transformation must leave the family label alone. On a single irreducible colour triplet any commuting mass is scalar. Three distinct masses for three copies of a coloured particle require two indices. A coloured member then has states in $\calC\otimes V$, and a colourless member can still have states in $V$. This independence is an assumption about the physical actions.
\index{colour!and family}

By contrast there is just one index in $x$ and $Jx$. These are two descriptions of the same three amplitudes. We shall find a crystal with three distinguished waves whose values on a cell are precisely $B\xi$. One may draw these values as currents $JB\xi$ without introducing a second family label. If the waves and the cellular fields were independent replication mechanisms, one would have nine families. Their heavy spectra need not agree either. The four massive pairs in Theorem~\ref{thm:relmass} belong to the cellular model alone.

We have obtained a conditional answer to the question of three. Four equivalent ends and the conservation of a transfer imply three differences. A particular choice of partners leaves just these differences light. What is still missing is the moving particle. Its state must carry a law for rotations, and we must decide what becomes of the sign lost when the two ends of a ruler were identified.
\chapter{A Spinor and a Clock}\label{ch:spinor}

Take two identical paths for a beam. Turn a small apparatus in one path through a full revolution and recombine the beams. A pointer on the apparatus has come back to its original position. Can the beam tell that it has been turned?

In classical geometry the endpoint of a rotation suffices to describe its effect on a vector. In complex amplitude mechanics the path to the endpoint can leave a phase. A sign has no effect on a single intensity, yet two equal amplitudes with opposite signs cancel. The decision to admit this possibility will lead us to a second use of the tetrahedron. This time its four vertices describe a complete measurement of a spinor.

\section{A conditional choice of dimension}\label{s:spin-test}
\index{interference}\index{spatial dimension}

Until now we have worked in ordinary three-dimensional space. It is instructive to put that choice on trial. Imagine an observer with a rule for composing infinitesimal rotations in $n$ real dimensions and a measurement of interference. Which extra information would suffice to recover three dimensions and the smallest nontrivial spin?

The assumptions are substantial. A pure input is a unit vector in a finite-dimensional complex inner product space. An intensity is a squared norm. Continuous rotations act unitarily on amplitudes, allowing a double cover so that a full turn may act by a sign. At least two rotations fail to commute. No infinitesimal rotation is lost, meaning that the real linear map from infinitesimal rotations to anti-Hermitian generators is injective. It preserves commutators because the group law does. This last assertion can be seen by expanding the four operations $\ee^{tA}\ee^{tB}\ee^{-tA}\ee^{-tB}=I+t^2[A,B]+O(t^3)$ on both sides of the action.

Let $X_{ab}$ be the amplitude generator for a unit angular rate in the $ab$ plane. For a test generator $Y$ set
\begin{equation}\label{eq:beam}
 X=Y/\normop Y,\qquad M(t)=\tfrac12(I+\ee^{tX}),\qquad
 I_z(t)=\norm{M(t)z}^2 .
\end{equation}
Calibration by $\normop Y$ is calibration by the largest eigenphase rate. The parameter $t$ is an angle in amplitude space. It need not be the angle through which an instrument is turned. Write $d_Y(t)$ for the difference between the greatest and least $I_z(t)$ over all unit inputs $z$.

\begin{theorem}[Two interference tests]\label{thm:spin-select}
Fix $0<t\leq\pi$. Require the inequality
\[
           d_Y(t)<\cos^2(t/6)-\cos^2(t/2)
\]
for a single plane $Y=X_{12}$ and, whenever four axes exist, for $Y=X_{12}+X_{34}$. With the preceding assumptions, the number of spatial dimensions is three and the action is a sum of spin-$1/2$ doublets. Conversely these actions have zero spread. The strict boundary is attained by spin $3/2$ in three dimensions.
\end{theorem}

\begin{proof}
For eigenvalue $\ii a$ of $X$ the intensity of the corresponding eigenvector is $\cos^2(at/2)$. All other intensities are convex combinations of these values in an orthonormal eigenbasis. The largest absolute $a$ is one. On the interval in question the intensity decreases with $|a|$. The test therefore demands that the smallest absolute eigenvalue of $Y$ be more than a third of the largest.

Noncommutation requires at least three axes. For rotations of the first three choose cyclic generators $X_1,X_2,X_3=X_{12}$ in the usual right-handed order. Acting on the axes verifies $ [X_1,X_2]=X_3$ and its cyclic companions for the corresponding infinitesimal turns. Put $J_i=\ii X_i$, which are Hermitian. Then
\[
 J_\pm=J_1\pm\ii J_2,\qquad
 [J_3,J_\pm]=\pm J_\pm,\quad [J_+,J_-]=2J_3,\quad J_-^\dagger=J_+.
\]
Let $v$ have the highest eigenvalue $j$ of $J_3$. Since $J_+v=0$, commuting $J_+$ through $\ell$ lowering operators gives
\[
 J_+J_-^\ell v=\ell(2j-\ell+1)J_-^{\ell-1}v .
\]
Indeed each commutator contributes twice the weight on its right, and the sum is $2\sum_{b=0}^{\ell-1}(j-b)$. The displayed multiplier is the squared norm ratio for the next step down. The ladder must terminate. Hence $2j$ is a nonnegative integer and the weights are $j,j-1,\ldots,-j$. Their span is invariant, as is its orthogonal complement. Iterating exhausts the space.
\index{spin!weight ladder}

An integer ladder contains zero. A half-integer ladder with $j\geq3/2$ contains $1/2$ as well as $j$. Both possibilities fail the strict test and $j=3/2$ saturates it for a single ladder. Only doublets with weights $\pm1/2$ remain.

If $n\geq4$, then $X_{34}$ is conjugate to $X_{12}$ and commutes with it. Diagonalise them together. In each row the eigenvalues are two signs times $\ii/2$. If their signs always agreed or always disagreed we would have $X_{34}=\pm X_{12}$, in conflict with injectivity. Both kinds of row occur. The sum has a zero eigenvalue and one of absolute value one. It fails the second test. Conversely in three dimensions a sum of doublets has the same absolute eigenvalue throughout for any one plane.
\end{proof}

At $t=\pi$ the threshold is $3/4$. This result specifies an operational postulate one could use in place of a dimension postulate within the class described. Its second measurement asks how an apparatus would behave if two orthogonal planes could be turned independently. An experiment in the room of the preface gives no access to that counterfactual. There is also no restriction here on the number of doublets. In particular the spin test supplies no additional family count.

\section{The rotation that changes a sign}\label{s:double-cover}
\index{spinor}\index{Pauli matrices}\index{quaternion}

Choose one doublet and the basis ordered by the eigenvalues of $J_3$. The preceding norm ratio fixes the off-diagonal entries of $J_\pm$ up to phases. Choosing those phases gives $J_a=\sigma_a/2$, where
\begin{equation}\label{eq:Pauli}
 \sigma_1=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 \sigma_2=\begin{pmatrix}0&-\ii\\ \ii&0\end{pmatrix},\qquad
 \sigma_3=\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\end{equation}
A two-component complex amplitude transforming this way is a spinor. Multiplying the three matrices gives, for real vectors $a,b$,
\begin{equation}\label{eq:sigmadot}
 (a\cdot\vect\sigma)(b\cdot\vect\sigma)
     =(a\cdot b)I+\ii(a\times b)\cdot\vect\sigma .
\end{equation}
This identity brings ordinary Euclidean length into the amplitude algebra.

Set $\mathbf i=-\ii\sigma_1$, $\mathbf j=-\ii\sigma_2$, $\mathbf k=-\ii\sigma_3$. These square to $-I$ and satisfy $\mathbf i\mathbf j=\mathbf k=-\mathbf j\mathbf i$ and cyclic permutations. Their real span together with $I$ is the algebra of quaternions $\HH$. We write $1$ for its identity. Quaternionic conjugation, denoted by a bar, negates the three imaginary components. It agrees with the Hermitian adjoint in the matrix realisation. Consequently
\[
          q\bar q=|q|^2,\quad |q q'|=|q|\,|q'|,
          \qquad |q|^2=q_0^2+q_1^2+q_2^2+q_3^2 .
\]
Unit quaternions give all of $\SU(2)$. To see the converse, a normalised first column of two complex numbers fixes the second by orthogonality and the unit determinant. The resulting four real numbers are exactly the four coefficients of a unit quaternion.

For unit imaginary $u$ the exponential giving a rotation is
\begin{equation}\label{eq:rotor}
                 q(\theta)=\cos(\theta/2)+u\sin(\theta/2).
\end{equation}
Conjugating an imaginary vector $v$ by $q$ fixes its component parallel to $u$. For a perpendicular vector $uv=-vu$, multiplication gives $v\cos\theta+(u\times v)\sin\theta$. Every proper spatial rotation has a fixed axis and acts in the perpendicular plane, so all are obtained. A quaternion commuting with every imaginary vector must be real. The kernel on unit quaternions is therefore $\{1,-1\}$. We have explicitly constructed the double cover.

At $\theta=2\pi$ the vector is back and the spinor has acquired a minus sign. In \eqref{eq:beam} the two paths now cancel for every input. An additional full turn restores the original output. The three imaginary components transform like a spatial vector under conjugation. The real component is a scalar. Its presence in the algebra has so far given us no physical clock.

\section{A cone in a counter record}\label{s:spincone}
\index{tetrahedral measurement}\index{positive cone}

A beam may be an incoherent mixture. If its parts have spinors $z_\alpha$ with intensities included in their norms, a source matrix
\[
           X=\sum_\alpha z_\alpha z_\alpha^\dagger
             =tI+\vect x\cdot\vect\sigma
\]
encodes all readings of quadratic observables. It is positive semidefinite. Conversely every such matrix has this form by spectral decomposition. Hermitian matrices of size $d$ have $d$ real diagonal entries and two real numbers per unordered pair, a total of $d^2$. Four linear readings are the minimum to determine a general source of size two when total intensity can vary.

Use the unit vectors $n_i$ of \eqref{eq:tetra-frame} as directions of spin analysis. Choose positive detector matrices of rank one with equal trace and sum $I$. Their eigenline is the positive spin along the marked direction. The trace condition and \eqref{eq:sigmadot} give
\begin{equation}\label{eq:SIC}
 E_i=\tfrac14(I+n_i\cdot\vect\sigma),\qquad
 p_i=\tr(E_i X)=\tfrac12(t+n_i\cdot\vect x).
\end{equation}
For $\tr X=1$ the readings are probabilities, as in \fig{four-readings}. The equal overlaps $\tr(E_iE_j)=1/12$ for $i\ne j$ make this an example of a symmetric informationally complete measurement \cite{sic}. Here we need the freedom to change the total intensity.

\plate[.96]{four-readings}{A normalised mixture with $2\vect x=(0.41,0.84,0.03)$. Its four probabilities are obtained by projecting onto the marked directions and adding a common offset. All four recover the position of the point in the ball.}

\begin{theorem}[The record cone]\label{thm:record}
Set $S=\sum_i p_i$. The possible records are exactly the real lists satisfying
\begin{equation}\label{eq:Qcone}
         S\geq0,\qquad \calQ(p)=S^2-3\sum_i p_i^2\geq0.
\end{equation}
The nonzero boundary records are those of a single spinor, determined up to a common phase. The quadratic form has signature $(+---)$.
\end{theorem}
\begin{proof}
The identities $\sum_i n_i=0$ and $\sum_i n_i n_i^\trans=4I/3$ give the inverse in closed form,
\[
         t=S/2,\qquad \vect x=\tfrac32\sum_i p_i n_i .
\]
Using $n_i\cdot n_j=(4\delta_{ij}-1)/3$ gives
\[
               \det X=t^2-|\vect x|^2=\calQ(p) .
\]
The eigenvalues are $t\pm|\vect x|$ by \eqref{eq:sigmadot}. Positivity is precisely \eqref{eq:Qcone}, and a nonzero matrix of determinant zero has one nonzero eigenvalue. Its eigenvector and eigenvalue fix the spinor up to phase. The change of coordinates is invertible, proving the signature.
\end{proof}

All the entries are necessarily nonnegative, but four nonnegative entries alone are insufficient. A record $(1,0,0,0)$ has $\calQ=-2$. With $S=1$ the admissible ball touches each face of the probability tetrahedron at its centre. For example setting $p_1=0$ gives $\sum_{j=2}^4p_j^2\geq1/3$, so equality and three equal entries are compulsory. The record closest to the opposite corner is $(1/2,1/6,1/6,1/6)$, obtained by analysing a spinor aligned with $n_1$.
\index{light cone}

\subsection{Which changes of frame are allowed?}\label{s:boost}
\index{Lorentz transformation}\index{rapidity}

For a complex $2\times2$ matrix $A$ of determinant one the rule $X\mapsto AXA^\dagger$ preserves positivity and determinant. It acts linearly on $t,\vect x$. The unitary subgroup gives rotations as before. If $u$ is a unit spatial vector, the positive matrix
\[
         A=\exp(\eta\,u\cdot\vect\sigma/2)
          =I\cosh(\eta/2)+(u\cdot\vect\sigma)\sinh(\eta/2)
\]
has determinant one and gives
\[
 \begin{pmatrix}t'\\x_\parallel'\end{pmatrix}
 =
 \begin{pmatrix}\cosh\eta&\sinh\eta\\ \sinh\eta&\cosh\eta\end{pmatrix}
 \begin{pmatrix}t\\x_\parallel\end{pmatrix},\qquad
 \vect x_\perp'=\vect x_\perp .
\]
Here $x_\parallel=u\cdot\vect x$. This is a boost of rapidity $\eta$. A proper, future-preserving Lorentz transformation sends the unit time vector to $(\cosh\eta,u\sinh\eta)$. Undo the displayed boost. The remaining transformation fixes the time vector and is a proper rotation on its orthogonal complement. Thus $\mathrm{SL}(2,\C)$ realises the whole connected Lorentz group. Fixing every $X$ requires $AA^\dagger=I$ and commutation with all the $\sigma_i$, leaving only $A=\pm I$.

A permutation of counters conserves $S$. It can never realise a nonzero boost on the rest record. The larger group arose from allowing all connected, linear, determinant-preserving changes of record. Positivity on its own would even allow an arbitrary common dilation.

\insight{The determinant gives a candidate geometry of events. To identify a reading with a time interval we still have to exhibit a motion and a clock which measure that geometry.}

\section{A reversible step on four directions}\label{s:tetrawalk}
\index{quantum walk}\index{Weyl equation}

Place four amplitudes at each point of the lattice generated by $3\tau n_i$. The time step $\tau$ and spatial interpretation are new assumptions. The factor of three sets the long-wave speed to one.

Stack rows $v_i$ satisfying $v_i^\dagger v_i=E_i$ into a matrix $F$. Then $F^\dagger F=\sum_i E_i=I$. At each site apply the unitary reflection $R=2FF^\dagger-I_4$, then shift output $i$ by $3\tau n_i$. On a plane wave $\ee^{\ii k\cdot x}$ this gives
\begin{equation}\label{eq:tetraunitary}
 U(k)=D(k)R,\qquad
 D(k)_{ii}=\exp(-3\ii\tau n_i\cdot k)
\end{equation}
with $D$ diagonal. Each operation separately preserves norm. The compressed step $F^\dagger U F=\sum_i E_i D_{ii}$ is the tetrahedral propagation rule associated with the spinor paths of Foster and Jacobson \cite{fj}. Compression after every step would generally lose norm. The reflection model keeps both planes of amplitudes between steps.

At $k=0$ the image of $F$ has eigenvalue $+1$ and its complement $-1$. To first order in $k$ the perturbation of the positive plane is given by the compression, since a visit to the other plane and back costs two powers of $k$. By the frame moments,
\[
       3\sum_i E_i(n_i\cdot k)=\vect\sigma\cdot k .
\]
Writing an eigenphase as $\ee^{-\ii\omega\tau}$ therefore gives the leading time evolution
\begin{equation}\label{eq:weyl}
         \ii\partial_t\psi=-\ii\vect\sigma\cdot\nabla\psi .
\end{equation}
This is a Weyl equation. Multiplying by the operator with the opposite spatial sign gives the wave equation by \eqref{eq:sigmadot}. The same signs give $\partial_t(\psi^\dagger\psi)+\nabla\cdot(\psi^\dagger\vect\sigma\psi)=0$. Every unit component of the current is bounded by the density because $u\cdot\vect\sigma$ has eigenvalues $\pm1$. Here we have a motion whose limiting cone agrees with the determinant cone.

\subsection{The cost of keeping the other plane}
\index{dispersion relation!tetrahedral step}\index{chirality!opposite cone}

An exact calculation reveals what a small-momentum expansion has missed. Each diagonal entry of $R$ is zero, since $\tr E_i=1/2$. Each off-diagonal entry satisfies $|R_{ij}|^2=4\tr(E_i E_j)=1/3$. The two negative eigenvalues of $R$ and the vanishing sum of the step vectors give $\det U=1$. Both $\tr U$ and $\tr U^{-1}$ vanish. The characteristic polynomial is consequently
\[
  \lambda^4-\tfrac12\tr(U^2)\lambda^2+1,\qquad
  \tfrac12\tr(U^2)=\tfrac13\sum_{i<j}\ee^{-3\ii\tau(n_i+n_j)\cdot k}.
\]
The six pair sums point to the six face centres of the cube. Dividing by $\lambda^2$ yields
\begin{equation}\label{eq:tetracos}
           \cos(2\omega\tau)=\tfrac13\sum_{a=1}^3
                               \cos(2\sqrt3\,\tau k_a).
\end{equation}
Let $c_a$ be the three cosines on the right, with bar denoting their mean. Differentiating on a smooth branch where $|\bar c|<1$ gives
\[
         |\nabla_k\omega|^2
             =\frac{1-\overline{c^2}}{1-\bar c^2}\leq1 .
\]
The speed deficit is controlled by a variance. This is a group velocity for a narrow packet. The support of an initial disturbance can reach a site three clock units away in one step.

Zero frequency requires all cosines to be one, hence $k_a=\pi m_a/(\sqrt3\,\tau)$ for integers $m_a$. The four shift phases all equal $(-1)^{\sum m_a}$. Since the shifts generate the lattice, these signs distinguish exactly two characters. At the second point $U=-R$, so the positive plane is the previous complement.

The planes have opposite handedness. Put $P_F=FF^\dagger$. Replacing $P_F$ by $I-P_F$ preserves the diagonal and absolute overlaps. An orthonormal basis for the complement therefore gives another regular tetrahedron of spin directions. For distinct $i,j,l$,
\[
   \imag\tr(E_iE_jE_l)=\imag\big[(P_F)_{ij}(P_F)_{jl}(P_F)_{li}\big]
             =\frac{(n_i\times n_j)\cdot n_l}{32}.
\]
The last equality follows by multiplying \eqref{eq:SIC}. In the complement the three off-diagonal entries change sign. The new tetrahedron has the opposite orientation, so a proper rotation takes its four labelled vectors to $-n_i$. The generator at its cone is $-\vect\sigma\cdot k$ in local momentum coordinates. Both hands have survived the reversible update.

\subsection{How far can a disturbance travel?}

Release a pulse at the origin. Let $A_N(x)$ be its matrix amplitude at $x$ after $2N$ massless steps. For $h>0$ define $b>0$ by $\cosh b=(2+\cosh h)/3$. Then
\[
    \normop{A_N(x)}\le C_h(N+1)
             \exp\left(Nb-\frac{h|x|}{2\sqrt3\,\tau}\right).
\]
Since $b=h/\sqrt3+O(h^3)$, any fixed speed $|x|/(2N\tau)>1$ incurs exponential suppression by taking $h$ small enough.

To prove this, shift the Fourier contour by $\ii h u/(2\sqrt3\,\tau)$ with $u=x/|x|$ for $x\ne0$. Finite sums of phases allow this shift by periodicity. The mean $c$ of the three shifted cosines obeys
\[
      |c-1|+|c+1|\le\tfrac23\sum_a\cosh(hu_a)\le2\cosh b .
\]
Indeed $|\cos(t+\ii s)\pm1|=\cosh s\pm\cos t$, and $\sum_a u_a^{2j}\le1$ for $j\ge1$. Thus writing $c=\cos z$ gives $|\imag z|\le b$. The characteristic identity $U^4-2cU^2+I=0$ expresses $U^{2N}$ as $U^2\sin(Nz)/\sin z-I\sin((N-1)z)/\sin z$. The first quotient is a sum of $N$ exponentials bounded separately by $\ee^{Nb}$, even in the limiting case. The shifted $U^2$ is uniformly bounded in real momentum. Fourier inversion gives the estimate.

To see a nonzero tail, start with $R e_i$ for a direction of positive first coordinate. Maximal advance forces alternation of the two such directions since $R_{ii}=0$. Each pair of steps goes at most $2\sqrt3\,\tau$, and this path goes exactly that far along the first axis. The two possible initial directions give orthogonal outputs. The operator norm at this site is therefore exactly $3^{-(2N-1)/2}$. The exponential rate in the bound is sharp there. At speed $\sqrt3$, first let $N$ grow with $h$ fixed. The upper rate per pair is $b-h$, which tends to $-\log3$ as $h\to\infty$.

\subsection{Building a clock from two waves}\label{s:waveclock}
\index{clock!moving wave}\index{dispersion relation!massive step}

A clock must change even at rest. Pair the walk with a copy whose shifts are reversed. Write
\[
  B_k=\diag(U(k),U(-k)),\qquad
  A=\begin{pmatrix}0&R\\R&0\end{pmatrix},\qquad
  W_m=\ee^{-\ii m\tau A}B_k .
\]
This local mixing costs one real parameter $m$. Since $R^2=I$, we have $AB_k A=B_k^\dagger$. A mode of phase $\exp(-\ii\omega\tau)$ in the first copy and its image under $A$ in the other form an invariant pair. On it $W_m$ has determinant one and trace $2\cos(m\tau)\cos(\omega\tau)$. Thus the frequency $\Omega$ satisfies the exact law
\begin{equation}\label{eq:massclock}
                 \cos(\Omega\tau)=\cos(m\tau)\cos(\omega\tau).
\end{equation}
At rest on the low branch $\Omega=m$ for $0<m\tau<\pi/2$. Differentiation gives $|\nabla\Omega|\leq|\nabla\omega|$ wherever both are smooth. At fixed $m,k$, expanding this law and \eqref{eq:tetracos} gives
\[
 \Omega^2=m^2+|k|^2-\tau^2\left(
       \frac{m^2|k|^2}{3}+\sum_a k_a^4-\frac{|k|^4}{3}\right)+O(\tau^4).
\]
The directional term vanishes along diagonals and peaks on axes.

Let a detector compare two positive-frequency waves with $m_2>m_1>0$. In the long-wave limit the packets move together if $k_i=\gamma m_i v$, with $\gamma=(1-|v|^2)^{-1/2}$. At their centre $x=vt$ the phase difference has magnitude
\[
    \big[(\Omega_2-\Omega_1)-(k_2-k_1)\cdot v\big]t
             =(m_2-m_1)\sqrt{t^2-|x|^2}.
\]
A clock made from their interference ticks once in $2\pi/(m_2-m_1)$ units of proper time, for as long as the packets overlap. The mass difference was supplied. At finite step, even identical clocks can disagree when rotated.

The extra cone survives. To study chirality we turn to a crystal built from the quaternions of \sect{s:double-cover}. Which sums of rotations admit a shortest step?
\chapter{A Crystal of Rotations}\label{ch:crystal}

Rotations can be multiplied. Once represented as quaternions they can also be added. Multiplication describes what happens to a spinor after successive turns. Addition can describe what happens when alternative paths meet. The second operation has an unexpected rigidity if we ask the sums to be discrete.

Here is a simple warning. The quaternion for a quarter turn about an axis and its inverse add to the real number $\sqrt2$. With the identity and their negatives available one can make $m+n\sqrt2$ for integers $m,n$. These combinations come arbitrarily close to zero. Indeed two of the $N+1$ fractional parts of $j\sqrt2$ for $0\leq j\leq N$ lie in the same one of $N$ equal intervals. Their difference gives a nonzero combination of magnitude less than $1/N$. Thus even a finite rotation group can have an additive span with no shortest step.

\section{Which body admits discrete rotor sums?}\label{s:discrete}
\index{quaternion!discrete sums}\index{binary tetrahedral group}

Let $G$ be a group of proper rotations of three-space preserving no line, even as an unoriented line. Use both spin lifts of every rotation and form the set
\begin{equation}\label{eq:rotorsum}
       H=\left\{\sum_{q\in\widetilde G}m_q q:
                 m_q\in\Z,\ \text{only finitely many }m_q\ne0\right\}
                 \subset\HH .
\end{equation}
We ask that distinct points of $H$ be separated by a positive minimum distance. For an additive subgroup this is the same as discreteness at the origin. This requirement concerns the special turns of a body. The continuously variable frame rotations used for the interference test would violate it immediately.

\begin{theorem}[Tetrahedral selection]\label{thm:rotordiscrete}
Under these conditions $G$ is the proper rotation group of a regular tetrahedron, up to a change of axes. Conversely that group has a discrete additive span of spin lifts.
\end{theorem}
\begin{proof}
A compact unit sphere contains only finitely many points with a fixed positive lower bound on their pairwise distances. Thus $\widetilde G$ is finite. Distributivity makes $H$ closed under multiplication, since products of lifts are lifts. Its real part in the sense $H\cap\R$ is a discrete subgroup containing 1. Its least positive element cannot be less than 1, for its square would be smaller and positive. Division with remainder now gives $H\cap\R=\Z$. For a lift of a turn through $\theta$,
\[
                 q+q^{-1}=2\cos(\theta/2)\in\Z
\]
up to the sign of the lift. The only possible nonidentity orders are two and three.

For completeness we need not appeal to a classification of rotation groups. Mark on the unit sphere both ends of each axis of a nonidentity rotation. The stabiliser of a marked point consists of plane rotations about that axis. A finite subgroup of plane rotations is cyclic, generated by its smallest positive angle. Let $a,b$ be the numbers of orbits of points with stabiliser of order two and three respectively. With $g=|G|$ each such orbit contains $g/2$ or $g/3$ points. Count pairs of a point and a nonidentity group element fixing it, starting first with the elements and then with the points. This gives
\[
             2(g-1)=ag/2+2bg/3 .
\]
There are at least two orbits and fewer than four. For two orbits the sum of their sizes would be two, by subtracting the count from $2g$. Both points would be fixed. For three orbits the possible triples $(a,b,g)$ are
\[
              (3,0,4),\qquad (2,1,6),\qquad (1,2,12).
\]
In each of the first two cases a two-point orbit gives an invariant line along the difference of the two points. The last case has an orbit of four. A stabiliser of order three fixes its own point and must cycle the other three, since a nonidentity turn fixes only two points of the whole sphere. All mutual distances in the orbit are equal by transitivity. The four points form a regular tetrahedron, and twelve proper rotations exhaust its group.

In the imaginary coordinates choose the marked sign triples of \eqref{eq:tetra-frame}. The identity and the three half turns lift to the eight signed quaternionic coordinate vectors. The eight remaining rotations lift to the sixteen vectors
\[
               \tfrac12(\pm1\pm\mathbf i\pm\mathbf j\pm\mathbf k)
\]
with independent signs, by \eqref{eq:rotor}. Their additive span is
\begin{equation}\label{eq:Hurwitz}
              H=\Z^4\ \cup\ (\Z+\tfrac12)^4 .
\end{equation}
This set is discrete and closed under addition. It contains the four coordinate units and one all-positive half sum, which generate it.
\end{proof}
\index{Hurwitz integers}

The elements of \eqref{eq:Hurwitz} are the Hurwitz integers. The twenty-four lifts form the binary tetrahedral group and are exactly the elements of norm one. The connection between three-dimensional spin lifts and four-dimensional root systems has a useful general treatment in \cite{dechant}. In our problem the extra question was whether the lattice condition selects a body. The condition rules out even the quarter turns of the cube. We used the cube to permute four lines, while here we ask which turns can be summed. The tetrahedron of marked ends survives both constructions in different roles.

\section{The cost of exchanging two operations}\label{s:ideal}
\index{commutator!quaternionic}\index{lattice!even}\index{D4 lattice@$D_4$ lattice}

Consider the two ordered paths $u v$ and $v u$ for $u,v\in H$. Their difference is the commutator $uv-vu$. If indistinguishability of two paths is to survive attaching any further paths at either end, the invisible differences must be closed under left and right multiplication. An additive subgroup with this property is a two-sided ideal. Find the smallest such ideal containing the commutators. Equivalently, seek the most informative quotient of the ring in which order has ceased to matter.

For this calculation order the four real coordinates as $1,\mathbf i,\mathbf j,\mathbf k$. Let
\begin{equation}\label{eq:Dfour}
 L=\left\{x\in\Z^4:\ \sum_{i=1}^{4}x_i\ {\rm even}\right\},
 \qquad \alpha=1+\mathbf i,\qquad
 w=\tfrac12(1+\mathbf i+\mathbf j+\mathbf k).
\end{equation}
In lattice terminology $L$ is $D_4$. Its shortest nonzero vectors are the twenty-four roots
\begin{equation}\label{eq:roots}
              \calR=\{\pm e_i\pm e_j:1\leq i<j\leq4\},
\end{equation}
of squared length two. They generate it. Indeed move the first three coordinates to the fourth with $e_i-e_4$, and use $(e_4+e_1)+(e_4-e_1)$ for the remaining even amount. The dual lattice in our Euclidean convention is $L^*=\{u:u\cdot x\in\Z\text{ for all }x\in L\}$. Pairing with the roots shows that all the coordinates of a dual vector have the same fractional part, either zero or $1/2$. Hence $L^*=H$.

\begin{proposition}[The two layers]\label{prop:layers}
The commutator ideal of $H$ equals $L$. Moreover
\begin{equation}\label{eq:two-layers}
             L=\alpha H=H\alpha,\qquad
             L^2=2H,\qquad H/L\simeq\F_4,\qquad |L/2H|=4 .
\end{equation}
Here $\F_4$ is the field of four elements and $L^2$ is the ideal generated by all products of two elements of $L$.
\end{proposition}
\begin{proof}
The squared norm of an all-half-integral point is odd, since four times that norm is a sum of four odd squares and is $4$ modulo eight. On integral points even squared norm is equivalent to even coordinate sum. Thus the points of even norm squared are exactly $L$. Multiplying by $\alpha$ on either side doubles the squared norm. The resulting sublattices lie in $L$ and have index four in $H$ because all four lengths scale by $\sqrt2$. Here index is the ratio of fundamental volumes. It is also clear that $[H:L]=[H:\Z^4][\Z^4:L]=4$. These inclusions are equalities. Consequently $L$ is a two-sided ideal and $L^2=\alpha^2 H=2\mathbf i H=2H$.

Modulo $L$ the representatives $0,1,w,1+w$ are distinct. We have $2=0$ and $w^2=w-1$, so $\omega=[w]$ solves $\omega^2+\omega+1=0$. This polynomial has no root in the two-element field. The quotient is the commutative field of order four. Every commutator belongs to $L$. For the reverse inclusion consider a single example,
\[
           \mathbf i w-w\mathbf i=\mathbf k-\mathbf j=\alpha\mathbf k .
\]
As $\mathbf k$ is invertible, its right multiples already generate $L$. Finally $[H:2H]=16$ gives the last index.
\end{proof}

The commutator ideal also occurs in the study of quaternionic Weyl groups \cite{fkn}. Its additive generators cannot be replaced by bare commutators alone. Every bare commutator has vanishing scalar component. Attaching paths is essential.

\begin{hypothesis}[Sites]\label{hyp:sites}
Use the differences belonging to $L$ as possible displacements. Choose a spatial and temporal interpretation separately. At this stage the four coordinates have a positive Euclidean metric, and the conversion from lattice units to a physical length is free.
\end{hypothesis}

Taking a ring quotient to describe indistinguishable histories would give $H/L$. The possible translations in Hypothesis~\ref{hyp:sites} instead belong to $L$ itself. If we keep only their first layer modulo products, we obtain $L/L^2=L/2H$. These two sets of four invite a mistaken identification. To see the distinction it pays to put the multiplication aside and examine the geometry of the lattice directly.

\section{The smallest labelling of the crystal}\label{s:painting}
\index{translation!quotient}\index{lattice!point group}

A design on the lattice will be called symmetric if every translation and every orthogonal symmetry fixing the origin permutes its labels globally. A translation that preserves the label at zero then preserves the label at every point, since translations commute. The displacements preserving it form a sublattice $N$, and points have the same label if and only if they differ by an element of $N$. We consider designs with a finite number of labels. The point group $\calP$ of the lattice must preserve $N$.

\begin{theorem}[Four labels forced by movement]\label{thm:paint}
Any nonconstant symmetric design on $L$ uses at least four labels. At equality the kernel and quotient are uniquely
\begin{equation}\label{eq:N}
        N=2L^*=2\Z^4+\Z\one,\qquad A=L/N\simeq\F_2^2 .
\end{equation}
The action of translations and point symmetries on the four labels is the full permutation group $S_4$.
\end{theorem}
\begin{proof}
Let $q:L\to L/N$ be the quotient. Signed coordinate permutations are transitive on $\calR$. If a root were killed, all would be, making the design constant. The following labels are distinct since any two differ by a root image,
\[
           0,\qquad q(e_1-e_4),\qquad q(e_2-e_4),\qquad q(e_3-e_4).
\]
With exactly four labels all nonzero elements have the same order. The group is then the Klein four group, since a cyclic group of order four has elements of two distinct nontrivial orders.

Put $b=q(2e_4)$. Adding $b$ to any nonzero label cannot give zero, since the results are the three $q(e_i+e_4)$. Thus $b=0$, and every $2e_i$ vanishes by symmetry. Summing the three nonzero labels gives zero, so $q(\one)=0$ too. Hence $2H\subset N$ and the indices force equality. Conversely $2H=2L^*$ is invariant under every isometry fixing zero, since the defining pairing of the dual is preserved. Its quotient has the required order. Permuting coordinates $1,2,3$ gives all six permutations of the nonzero labels. The four translations act transitively and freely. The combined action has $4\cdot6=24$ elements.
\end{proof}

Reduce an even vector componentwise modulo two, and identify a pattern with its simultaneous complement. The four classes may be written $0000,1100,1010,1001$. The latter three specify the pairings of \eqref{eq:pairs}. Each contains eight roots, for example the four sign choices on positions $12$ and the four on $34$. From any site precisely eight nearest steps go to each of the other three classes. The quotient graph is the complete tetrahedral graph with this common multiplicity.
\plate{root-orbit}{A plane projection of the twenty-four roots of $L$, with symbols for the three nonzero displacement classes. At right, the same symbols label the six undirected edges of the quotient graph. Complementary pairs of coordinates represent the same displacement.}

We have recovered the marked ends in a second way. The argument for the minimal labelling used only distances, translations and symmetry. It retained no memory of which lattice coordinate had once been the scalar part of a quaternion.

\section{Two triples on which different turns act}\label{s:triality}
\index{triality}\index{Weyl group!type F4@type $F_4$}

Let $D=L^*/L=H/L$. Its four elements may be represented by
\[
           0,\quad e_1,\quad\tfrac12\one,\quad\tfrac12\one-e_1 .
\]
The three nonzero classes are called the vector and two spinor classes in the language of $D_4$. Their permutation symmetry includes the cyclic exchange known as triality. The three nonzero labels of $A$ are displacements between sites. Do the two triples admit a natural matching?

\begin{proposition}\label{prop:independent}
The point group $\calP$ has order $1152$ and acts on $A,D$ through a surjection
\[
                  \calP\longrightarrow S_3\times S_3
\]
with kernel of order $32$. No matching of their nonzero triples respects even all the proper point rotations.
\end{proposition}
\begin{proof}
The dual unit vectors are the eight signed axes and the sixteen half sums. A lattice isometry must send $e_1$ to one of them. A stabiliser of $e_1$ preserves the six perpendicular dual unit vectors, all signed axes, so has order at most $2^3\,3!=48$. The signed permutations achieve this stabiliser. In addition, the reflection
\begin{equation}\label{eq:half-reflection}
            R x=x-\tfrac12\big(\textstyle\sum_i x_i\big)\one
\end{equation}
preserves $L$. It sends $e_1$ to a half sum and signed permutations give every half sum. The order is therefore $24\cdot48$ and we have generators.

Coordinate permutations act as all of $S_3$ on $A$ and fix $D$ pointwise. One sign change fixes $A$ and exchanges the two spinor classes. The reflection $R$ fixes $A$ since it changes a lattice vector by an integer multiple of $\one$, and exchanges the vector class with one spinor class. This gives independent surjectivity and kernel order $1152/36$. A three-cycle of coordinates is already a proper rotation moving the first triple cyclically and fixing the second. An equivariant matching is impossible.
\end{proof}

In standard terminology $\calP=W(F_4)$, the group generated by reflections in the roots of type $F_4$. Indeed the long roots are \eqref{eq:roots}, and the short ones are the twenty-four dual units. Interchanges, sign changes and \eqref{eq:half-reflection} are reflections normal to $e_i-e_j$, $e_i$ and $\one/2$. Conjugating these produces the remaining root reflections. This gives the group explicitly without a group order formula.

\subsection{A link that needs no matching}

Although the triples cannot be identified, their arithmetic is related. For $x,y\in L$ define
\[
              \calB([x],[y])=[xy/2]\in D .
\]
Products lie in $2H$. Changing $x$ by $2h$ changes the answer before reduction by $hy\in L$, and likewise on the other side. The product uses the quaternion multiplication. Its binary trace has a particularly simple geometric meaning.

To calculate it, the chart $\kappa([x])=[\alpha^{-1}x]\in D$ is a bijection since $\alpha H=L$ and $\alpha L=2H$. Conjugating $w$ by $\alpha$ gives
\[
          \alpha^{-1}w\alpha=(1+\mathbf i+\mathbf j-\mathbf k)/2 ,
\]
which lies in the class $\omega+1=\omega^2$. Conjugation preserves $H$ and $L$, as follows also by its signed permutation of the imaginary axes. It induces squaring on the four-element field. Write $x=\alpha u,y=\alpha v$. Then $xy/2=\mathbf i(\alpha^{-1}u\alpha)v$ with $[\mathbf i]=1$, so
\begin{equation}\label{eq:binpair}
  \calB(a,b)=\kappa(a)^2\kappa(b),\qquad
  \calB(a,b)+\calB(a,b)^2=x\cdot y\pmod2 .
\end{equation}
Here $a=[x],b=[y]$. For the second identity, both sides are alternating bilinear forms on the binary plane. The field trace $z\mapsto z+z^2$ kills $0,1$ and sends the other two elements to 1. Thus the left side vanishes for equal arguments and equals 1 on independent arguments, since the three nonzero field elements have cube one. The dot product descends because $H=L^*$. It vanishes on the diagonal since $L$ is even, and equals 1 on $e_1+e_2,e_1+e_3$. This proves equality. The traced pairing survives the full point group, even though its derivation used a quaternionic chart.

\section{When a label becomes a wave}\label{s:waves}
\index{character!of a translation}\index{momentum!fine and reduced}

A translation by $x\in L$ multiplies a plane wave of momentum $p$ by $\exp(\ii p\cdot x)$. Two momenta agree on all sites if their difference belongs to $2\pi L^*$. A wave constant on cosets of $N$ has multiplier one for every translation in $N$. The four waves of this kind are
\begin{equation}\label{eq:K}
             \chi_a([x])=(-1)^{a\cdot x},\qquad
             K_a=\pi a\pmod{2\pi L^*},\qquad a\in A,
\end{equation}
where the exponent and momentum use any lattice lift of $a$. The binary pairing \eqref{eq:binpair} is nondegenerate, so the four are distinct. Distinct signs are orthogonal as functions on $A$. Indeed translating the sum of their product by a displacement on which they differ reverses its sign without changing its value.

In the order of \fig{root-orbit}, with columns in that same order, the normalised table of signs is $(\,s\ B\,)$ of \eqref{eq:tetra-frame}. Each nonzero class pairs to zero with itself and to one with the other two. Thus the unitary Fourier transform of a crystal with four labels contains the corner coordinates of a tetrahedron. The three nonconstant waves have different momenta on $L$ and the same reduced momentum, zero, on $N$. Their linear combinations have precisely the site profiles $B\xi$ already used to describe the families.

\subsection{Which waves have the lowest cost?}
\index{lattice!second shell}

Which local energy favours precisely these waves? Call any four mutually nearest sites a tetrahedron. Require its four amplitudes to sum to zero, as for the receipts of \chapterref{ch:three}.

\begin{theorem}[A local origin of the three waves]\label{thm:tetrawaves}
A function on $L$ sums to zero on every such tetrahedron if and only if it is a linear combination of the three nonconstant characters in \eqref{eq:K}.
\end{theorem}
\begin{proof}
Complete the triangle $0,e_1+e_2,e_1+e_3$ by any of
\[
                        e_1+e_4,\quad e_1-e_4,\quad e_2+e_3 .
\]
The three values there must agree. Translating and applying signed coordinate permutations gives periods $2e_i$ and all sign vectors. They generate $N$. The function therefore descends to four labels. Every tetrahedron uses each label once, so the sole remaining condition is zero sum. Conversely that condition suffices.
\end{proof}
\index{tetrahedron!local constraint}

Give every squared sum a positive cost. Even unequal costs leave this common null space intact. For unit costs, let $m$ count tetrahedra on an edge. For the edge from zero to $e_1+e_2$ the eight common neighbours are $e_i\pm e_j$ with $i\leq2<j$. Each has three nearest neighbours among the eight. Thus $m=8\cdot3/2=12$. At a vertex there are $24m/3=8m$ tetrahedra by counting their edges there. For a finitely supported field, expanding the sum of squares and dividing by $m$ therefore gives the operator $8I$ plus the nearest-neighbour sum. The latter has plane-wave eigenvalue
\begin{equation}\label{eq:shell1}
                F(p)=4\sum_{i<j}c_i c_j,\qquad c_i=\cos p_i .
\end{equation}
Thus $8+F$ has just the three required zeros, whereas $24-F$ is nonnegative with its sole zero at the constant wave. The latter symbol is the cost of squared differences on edges. Local sums and local differences give opposite answers at identical symmetry.

This selection is stable on an interval that can be computed without sampling momenta. The next shell consists of the eight signed double axes and the sixteen sign vectors. Add its difference energy with weight $\lambda$ to the tetrahedral sum cost,
\[
 U(p)=2\sum_i\cos(2p_i)+16\prod_i c_i,\qquad
 D_\lambda(p)=8+F(p)+\lambda[24-U(p)] .
\]
Expanding both sides gives the identity
\begin{equation}\label{eq:shellbound}
 \frac{6(8+F)-(24-U)}4=
 \left(\sum_i c_i\right)^2+2\prod_i(1+c_i)+2\prod_i(1-c_i).
\end{equation}
Every term on the right is nonnegative. Since $U\le24$, for $\lambda>-1/6$ a zero requires $U=24$ and $F=-8$. Those three momenta indeed work. Near any of them,
\[
 D_\lambda(K_a+k)=(2+12\lambda)|k|^2+O(|k|^4).
\]
The coefficient follows by expanding the four cosines around their signs. At $\lambda=-1/6$ the entire segment $c=(1,-1,t,-t)$ gives zero. Below it the three minima are unstable. A system with four labels alone would miss this failure, since all four exact waves see the same value of $U$.

In this scalar example the number three is a property of a low energy spectrum with a specified sign and range of interaction. It remains to construct spinor propagation with the same multiplicity and to test its quantum interpretation. First we need to know what is being propagated. The motions of a rigid cube permuted two sets of differences, of dimensions three and two. Allow a phase to accumulate during an exchange and something much larger can happen.
\partpage{Charges and Motions}{transport}{An arrow returns to its starting point. Does it return to its starting direction?}{Start at the north pole. Follow a meridian to the equator, travel a quarter of the way round it, and go back along a second meridian. Keep an arrow parallel along each leg, without turning it at the corners. Back at the pole it has turned through a right angle. In this part the arrow becomes a set of complex amplitudes. We shall ask which rotations of the amplitudes can be produced by bringing their environment home.}
\chapter{What an Exchange Can Generate}\label{ch:exchange}

Exchange the first two long diagonals of the cube. One difference of readings, $1-2$, changes sign. A second difference changes sign because the divisions $13|24$ and $14|23$ have traded places. Everything perpendicular to those two differences is fixed. A single transposition thus picks a line in each of the two spaces of quadrupoles, even though no measurement along the four diagonals detects the second space.

For real lines a change of sign is a discrete affair. On a complex line there is a circle of ways to travel from $+1$ and back. If two modes acquire opposite phases on every circuit, their combined volume in complex amplitude space is preserved. We shall construct such a circuit with a real oscillator, then ask what the six possible exchanges generate together. The answer includes both the continuous group and a particular direction in it with two different fractional charges.

\section{Making phases out of real coordinates}\label{s:bands}
\index{oscillator!complex amplitudes}

Return to the five real strain coordinates of \eqref{eq:CW}. For a traceless symmetric $X$ let $P_X$ be its canonical momentum and give the system energy
\begin{equation}\label{eq:osc}
 \calH_0=\tfrac12\norm{P_X}^2+\tfrac{\omega^2}2\norm X^2
                         +\tfrac{\eta}2\norm{LX}^2,\qquad \omega,\eta>0 .
\end{equation}
The inertia is one in an orthonormal basis for the trace inner product. The last term adds restoring force only where the rulers can see it. By Theorem~\ref{thm:4directions}, the two sets of equal frequencies, or bands, are
\[
           \omega_C=\sqrt{\omega^2+\eta/2},\qquad \omega_W=\omega,
           \qquad \Delta=\omega_C-\omega_W>0 .
\]
In each band $j$ introduce $q_j=\sqrt{\omega_j}X_j$ and $p_j=P_{X,j}/\sqrt{\omega_j}$. Hamilton's equations are $\dot q_j=\omega_j p_j$ and $\dot p_j=-\omega_j q_j$. Combining the two quadratures into $z_j=(q_j+\ii p_j)/\sqrt2$ gives
\[
       \ii\dot z=h_0 z,\qquad h_0=\omega_C I_{\calC}\oplus\omega_W I_{\calW},
       \qquad \calH_0=z^\dagger h_0z .
\]
This construction uses canonical evolution and a direction of time. Reversing the time convention conjugates all the phases. One complex amplitude describes one oscillator.

For a controlled excursion let the five-dimensional Hamiltonian matrix be
\begin{equation}\label{eq:bands}
 h(s)=\omega_W I+\Delta P(s),\quad P(s)^2=P(s)=P(s)^\dagger,\quad
 P(0)=P(1)=P_0 ,
\end{equation}
where $P_0$ projects onto $\calC$ and $s\in[0,1]$. The frequencies and the total oscillator action $z^\dagger z$ are preserved under this prescription. The rank of $P(s)$ stays three by continuity of its integer trace. Write $h=A+\ii B$ with $A$ real symmetric and $B$ real antisymmetric. In real canonical variables the Hamiltonian is
\[
         z^\dagger h z=\tfrac12(q^\trans A q+p^\trans A p)-q^\trans Bp .
\]
The cross term can couple position in one mode to momentum in another. It is odd under reversal of the momenta at fixed controls. To explore complex lines we must be able to supply a phase reference of this kind. Changing ordinary spring constants alone does not grant that control.

\section{An excursion and its return}\label{s:return}
\index{geometric phase}\index{parallel transport!of a projector}

For a pair $e=\{i,j\}$ let $s_e=(ij)$. On the two bands take the projectors
\[
        A_e=\tfrac12(I_{\calC}-\rho_C(s_e)),\qquad
        B_e=\tfrac12(I_{\calW}-\rho_W(s_e)).
\]
In the difference coordinates of \sect{s:five}, $A_e=c_e c_e^\dagger$ with $c_e=(e_i-e_j)/\sqrt2$. Similarly $B_e=w_e w_e^\dagger$, where $w_e$ is the normalised difference of the two exchanged pairings. Orientation of either unit vector is conventional. A change of sign will change the origin of the relative phase.

\begin{hypothesis}[Exchange control]\label{hyp:exchange}
For each available pair, the high line in $\Span_{\C}\{c_e,w_e\}$ can move through the complex lines of that plane with the remaining three modes fixed. We may concatenate excursions after returning to the original splitting.
\end{hypothesis}

In particular let
\begin{align}
  c(a,\phi)&=\cos a\,c_e+\ee^{\ii\phi}\sin a\,w_e,\nonumber\\
  P(a,\phi)&=P_0-A_e+c(a,\phi)c(a,\phi)^\dagger .
                                            \label{eq:meridian}
\end{align}
Start at $a=0$, increase $a$ to $\alpha$ with $\phi=0$, sweep $\phi$ from zero to $2\pi$ and retrace the meridian. On the sphere of lines of a two-component amplitude the polar angle is $2a$. This follows by computing the difference of the probabilities in the original basis, $\cos^2a-\sin^2a$. In this experiment we select a pair. It would be inconsistent to demand that every intermediate Hamiltonian also commute with every permutation. By Proposition~\ref{prop:algebra} that would freeze both eigenspaces.

\plate{odd-return}{Three available exchanges forming a path on four labels. A circuit with $\alpha=\pi/6$ in a selected plane produces quarter turns in opposite senses on the two odd lines. At $\alpha=\pi/4$ both lines would change sign.}

In \fig{odd-return} the line moves and time elapses. How much phase is due to waiting at a fixed frequency and how much to motion? To remove the former, use parallel transport of projectors in the sense of Kato \cite{kato},
\begin{equation}\label{eq:kato}
             K'=[P',P]K,\qquad K(0)=I,
\end{equation}
where a prime denotes the derivative in $s$. This formula has three useful properties that we can verify immediately. The commutator is anti-Hermitian and traceless. Thus $K^\dagger K=I$ and $\det K=1$. Next, differentiating $P^2=P$ shows $PP'P=0$ and $[[P',P],P]=P'$. Hence $K^\dagger P K=P_0$ by differentiation. Finally both diagonal blocks of the generator relative to $P$ and $I-P$ vanish. There is no instantaneous rotation within either moving band.

At return the two original spaces are therefore invariant and their two determinants have product one. A transported vector on the moving high line has the form $\ee^{\ii\beta}c$. Its derivative has zero projection onto that line, so $\ii\dd\beta=-c^\dagger\dd c$. In \eqref{eq:meridian} we find
\[
                  c^\dagger\dd c=\ii\sin^2 a\,\dd\phi .
\]
Only the circular part contributes. The spectator directions are fixed and the low line must receive the inverse phase. We obtain the exact return
\begin{equation}\label{eq:gate}
       L_e(\theta)=\exp(\ii\theta H_e),\qquad
       H_e=(-A_e)\oplus B_e,\qquad \theta=2\pi\sin^2\alpha .
\end{equation}
This is the geometric phase of a line \cite{berry} embedded in transport of degenerate spaces \cite{wz}. The angle ranges over the entire circle. At $\theta=\pi$,
\[
       L_e(\pi)=(I-2A_e)\oplus(I-2B_e)=\rho(s_e).
\]
We have found the original rigid exchange halfway round a family of operations which preserve the measured and unmeasured subspaces at return.

\subsection{How slowly must the lines move?}\label{s:adiabatic}

The return \eqref{eq:gate} is exact for \eqref{eq:kato}. An oscillator executing the path in physical time $T$ solves $\ii U'=Th(s)U$. For a twice continuously differentiable path write
\[
           U(s)=K(s)\ee^{-\ii Ts h_0}Z(s),\qquad Z(0)=I .
\]
Substitution yields $Z'=-\ee^{\ii Ts h_0}A(s)\ee^{-\ii Ts h_0}Z$ with $A=K^\dagger K'$ off-diagonal in the fixed splitting. Each off-diagonal block carries the phase $\exp(\pm\ii T\Delta s)$. In particular $\normop{Z'}\leq\normop A$. In each block row of $Z(1)-I$ integrate once by parts in that exponential. The derivative of the remaining factor is bounded by $\normop{A'}+\normop A^2$. Bounding the norm of the stack by the sum of its two row norms gives
\begin{equation}\label{eq:adiabatic}
 \normop{Z(1)-I}\leq\frac{2}{T\Delta}\left[
    \normop{A(0)}+\normop{A(1)}
       +\int_0^1\big(\normop{A'}+\normop A^2\big)\dd s\right].
\end{equation}
The three legs can be traversed with vanishing speed and acceleration at their joins. For example reparametrise each leg by $10s^3-15s^4+6s^5$ in its own unit interval. The bound then tends to zero as $T$ increases. A gap without time for adiabatic motion would be insufficient. Even in the slow limit one must compare against the freely accumulated band phases to isolate the return of interest.

\section{How far can such circuits take us?}\label{s:grouptheorem}
\index{holonomy}\index{gauge group!generation}

The transformations obtained by closed parallel transport form a group called the holonomy group. Products correspond to successive circuits and inverses to reversing paths. The principle of constructing transformations by composing geometric returns also underlies holonomic quantum computation \cite{zanardi}. In our case the available planes have a severe restriction. Each comes from a pair of the four marks.

Denote by $\U(d)$ the complex $d\times d$ unitary group and by $\SU(d)$ its determinant-one subgroup. The candidate group acting on $\calH_5$ is
\begin{equation}\label{eq:G}
 G=\GG=\{(U_C,U_W):U_j\text{ unitary},\
                              \det U_C\det U_W=1\}.
\end{equation}
Its real dimension is $9+4-1=12$. Indeed a tangent matrix at the identity of $\U(d)$ is anti-Hermitian by differentiation, hence has $d$ imaginary diagonal entries and one complex entry per unordered pair. Conversely the exponential of any such matrix is unitary. The determinant condition removes a single imaginary trace.

\begin{theorem}[Connected exchanges]\label{thm:group}
Let $\Gamma$ be a graph on the four marks. Allow all the circles \eqref{eq:gate} on its edges. The group of \emph{finite products} of these returns is $G$ exactly when $\Gamma$ is connected.
\end{theorem}

\begin{proof}
Every generator lies in $G$. If the graph is disconnected, choose a nonzero vector on the four marks constant on each component, with total sum zero. It is fixed by all the returns because its differences across available edges vanish. The full unitary action on $\calC$ has no such vector.

For a connected graph the edge swaps generate all permutations. Along a path, conjugate the last swap by successive preceding swaps to exchange the endpoints. Every swap is a return at angle $\pi$, so conjugation by the resulting permutations supplies all six circles.

We now calculate the infinitesimal directions. For clarity write $\lieu(d)$ for the anti-Hermitian matrices and $\liesu(d)$ for their traceless part. Let $\mathfrak l$ be the real linear space generated by the $\ii H_e$ and their repeated commutators. This is the generated Lie algebra. The six projectors $A_{ij}$ on $\calC$ span the real symmetric matrices of size three. Indeed extend each by zero on the constant vector in four coordinates. The $ij$ entry of $(e_i-e_j)(e_i-e_j)^\trans/2$ isolates its coefficient in a linear combination. The six independent matrices have the required dimension. On $\calW$ the analogous three projectors each occur twice and span the real symmetric matrices of size two.

The two projections of $\mathfrak l$ thus contain every imaginary symmetric matrix in their respective sizes. A commutator of an imaginary diagonal matrix and an imaginary symmetric off-diagonal matrix gives a real skew matrix. With individual matrix units $E_{ij}$ this follows from
\[
  [\ii E_{ii},\ii(E_{ij}+E_{ji})]=-(E_{ij}-E_{ji}),\qquad i\ne j.
\]
Together these give all anti-Hermitian matrices. The two projections are onto.

Surjective projections could still leave the actions locked together. Here the two disjoint swaps $12$ and $34$ give $B_{12}=B_{34}$ while $c_{12},c_{34}$ are orthogonal. The difference $\ii(H_{12}-H_{34})$ acts only on $\calC$. In a suitable basis its nonzero block is $\ii\diag(-1,1,0)$. Its three diagonal entries differ. Commuting it with lifts of arbitrary matrices in $\lieu(3)$ therefore gives all skew and imaginary symmetric off-diagonal pairs on $\calC$ alone. Commuting these pairs with each other gives all imaginary diagonal differences. We have isolated $\liesu(3)\oplus0$.

Commutators of lifts of $\lieu(2)$ span $\liesu(2)$ in the second block, by the same matrix-unit calculation. Their first blocks are traceless and can be subtracted using the isolated first algebra. Hence $0\oplus\liesu(2)$ is present too. Each $\ii H_e$ has block traces $(-\ii,\ii)$. This gives the last direction, so the generated algebra consists of every pair with total trace zero.

It remains to pass from tangents to finite words. Let $\calL$ be the group of finite products. The real span of all $g(\ii H_e)g^{-1}$ for $g\in\calL$ is closed under commutators with each generator. Indeed conjugate a member by $\exp(t\ii H_f)$ and differentiate at zero. The finite-dimensional span is closed as a vector space, so it contains the derivative. This span consequently contains all the directions just proved. Choose twelve independent conjugates $X_1,\ldots,X_{12}$. Each $\exp(tX_a)$ is a finite word. The map
\[
      (t_1,\ldots,t_{12})\ \longmapsto\
                  \ee^{t_1X_1}\cdots\ee^{t_{12}X_{12}}
\]
has invertible derivative at zero into the tangent space of $G$. The inverse function theorem puts a neighbourhood of the identity inside $\calL$.

Finally diagonalise the two unitary blocks of any element of $G$. Choose real eigenangles. Their total is an integer multiple of $2\pi$, so subtract that multiple from one angle to make the total zero. Scaling all angles continuously from zero to their chosen values gives a path in $G$. Thus $G$ is connected. An open subgroup has open cosets and therefore has open complement. Connectedness forces $\calL=G$.
\end{proof}

Three controls suffice, for a tree connects the four marks. There are four stars and twelve unoriented paths. The other four ways of choosing three of the six edges form triangles with an isolated vertex. Hence of the $2^6=64$ labelled graphs, $16+15+6+1=38$ give the full group. This count can be checked directly by forming commutators of small matrices, without performing any slowly varying experiment.

Two failures are informative. A real line confined to a real plane can come back with either sign, so a real version of the specified two-line experiments yields at most the permutation group. Also, allowing a separate overall phase for each band removes the determinant restriction and enlarges the attainable group to $\U(3)\times\U(2)$. The assumptions about the path and the subtraction of the free phases both affect the answer.

\subsection{One setting from a pentagon}
\index{golden ratio!exchange control}

For approximation we can even dispense with a continuously adjustable latitude. Take the polar angle $2\alpha=2\pi/5$ from a pentagon. With $\varphi$ as in \chapterref{ch:solids}, four circuits give
\[
        4\,\frac{\theta}{2\pi}=4\sin^2(\pi/5)=3-\varphi .
\]
Indeed $2\cos(2\pi/5)=\varphi-1$ by summing the fifth roots of unity. Write $F_1=F_2=1$ and $F_{n+2}=F_{n+1}+F_n$. The recurrence gives $|F_n\varphi-F_{n+1}|=\varphi^{-n}<1/F_n$. The first $F_n$ multiples starting at zero of $-F_{n+1}/F_n$ give a uniform grid modulo one, since consecutive Fibonacci numbers are coprime. Replacing the fraction by $-\varphi$ moves each grid point by less than $1/F_n$. Thus fewer than $4F_n$ circuits approximate any one return within $3\pi/F_n$ in operator norm. On a connected graph this gives a dense subgroup by Theorem~\ref{thm:group}. Finite words at a fixed setting are countable, so exact reachability has genuinely changed.

\section{The common phase that is left}\label{s:central}
\index{hypercharge!from exchanges}\index{centre!of gauge group}

The group $G$ contains a one-dimensional central motion. Its direction is fixed by the simultaneous determinant condition. Its natural unit in this construction can be read from a democratic average over exchanges. The sum of the six $A_e$ is half the complete graph Laplacian on four vertices, restricted to $\calC$, hence $2I_{\calC}$. For the other block every pair of three labels occurs twice, giving $3I_{\calW}$. Thus
\begin{equation}\label{eq:Y}
 Y=\frac16\sum_e H_e
      =\diag\left(-\tfrac13,-\tfrac13,-\tfrac13,
                         \tfrac12,\tfrac12\right).
\end{equation}
The traceless ratio is $-2:3$. This statement concerns infinitesimal operations. A product of six finite returns can depend on their order. For example $c_{12}^\dagger c_{13}=1/2$, so the two corresponding rank-one projectors neither coincide nor commute. Repeating a fixed ordering of all six returns, each with angle $t/(6n)$, for $n$ cycles does approach $\exp(\ii tY)$. The product in one cycle is $I+\ii tY/n+O(n^{-2})$, and the error after $n$ unitary cycles is $O(n^{-1})$.

The smallest integer generator in this direction with no common factor in its entries is $6Y$, up to sign. This has a consequence for the global form of the group. Consider
\begin{equation}\label{eq:coverG}
 \begin{split}
 \SU(3)\times\SU(2)\times\U(1)&\longrightarrow G ,\\
                        (U,V,z)&\longmapsto(z^{-2}U,z^3 V).
 \end{split}
\end{equation}
It is onto. For a prescribed second block choose $z$ with sixth power its determinant. Removing the displayed powers of $z$ from both blocks then makes both determinants one. An element in the kernel has $z^6=1$, $U=z^2I_3$ and $V=z^{-3}I_2$. Thus the group in this faithful five-dimensional action is
\begin{equation}\label{eq:Z6}
      G\simeq\frac{\SU(3)\times\SU(2)\times\U(1)}{\Z_6},
      \qquad
      \Z_6=\left\langle(\ee^{2\pi\ii/3}I_3,-I_2,\ee^{\ii\pi/3})\right\rangle .
\end{equation}
\index{global form of the gauge group}

The sign in \eqref{eq:Y} has been chosen so the doublet has the usual positive hypercharge of a Higgs field. Conjugating every representation reverses this choice. Rescaling the generator and inversely rescaling its coupling leaves a local interaction unchanged. The integer periods constrain the possible charges of a representation. A coupling strength requires a rule assigning energy to a change of phase between places.

The construction so far is an experiment on five oscillators at one place. It gives a group of possible comparisons. We have yet to say why any particle should transform under it, or why one comparison should be allowed to vary independently of another nearby. The former question will lead us to an exterior algebra. The latter is where a law of force begins.
\chapter{A Family of Charges}\label{ch:matter}

The group of the previous chapter acts on five modes. A particle carrying the same five modes would have one colour triplet and one weak doublet. None of its states would be both coloured and weakly charged. The observed left-handed up and down quarks are both. This is the first reason for asking what becomes of \emph{two} amplitudes drawn from the five.

Let $E=\calH_5=\calC\oplus\calW$. A pair with a sign under interchange of its slots is written $u\wedge v$. For a basis $e_1,\ldots,e_5$ the independent pairs $e_i\wedge e_j$ with $i<j$ form a ten-dimensional space $\Lambda^2 E$. A transformation acts on both slots. If the single amplitudes have phases $\ee^{\ii\theta_i}$, the pair has phase $\ee^{\ii(\theta_i+\theta_j)}$. Taking one amplitude from each band thus gives the striking charge
\[
                        -\frac13+\frac12=\frac16 .
\]
This is the hypercharge of a quark doublet. The equality is inexpensive. Why keep the other pairs? Why add any single amplitudes? Why take the conjugates of the singles? We shall reach the same family by two routes. One assumes complete multiplets before the bands are resolved. The other assumes that some chiral matter feels both forces. Both require cancellation of anomalies.

\section{What can be kept together?}\label{s:completeness}
\index{exterior power}\index{multiplet!complete}

If the response of a particle is linear in an amplitude $u$, it can live in $E$. If it is linear in a test functional $\ell$ which reads $u$, then to keep $\ell(u)$ invariant under $u\mapsto Uu$ the functional must transform by $\ell\mapsto\ell U^{-1}$. This is the dual $E^*$. In column coordinates for unitary $U$ the dual is acted on by $\overline U$. Its Hermitian generator is the negative transpose of that on $E$. All the phase charges change sign. For two inputs one can retain the symmetric combinations or the alternating combinations. These operations are on \emph{internal} indices. They do not assert that a quark is a bound state of two physical oscillators.

\begin{hypothesis}[Complete multiplets]\label{hyp:complete}
Before the $3+2$ splitting is used to distinguish forces, matter comes in complete finite-dimensional unitary multiplets of $\SU(E)$. After the splitting we retain every component, acting on them only by $G$ of \eqref{eq:G}. Count one complex component of a left-handed spinor as one internal state, with neither spin components nor antiparticles counted a second time.
\end{hypothesis}

We are imposing a rule on the representation space. The transformations mixing the bands are not additional gauge bosons. The representation theory coincides here with part of the familiar $\SU(5)$ construction of Georgi and Glashow \cite{gg,bh}. The exchange controls produced only the subgroup $G$. A complete multiplet is an extra hypothesis, suggested by using one five-dimensional quadrupole before a detector picks its axes.

The choice to count all fermions as left-handed is a convention. A right-handed particle can equally be described by a left-handed antiparticle, in the conjugate representation. We write a superscript $c$ for that change. A spectrum is vectorlike in a complex representation if each multiplet is accompanied by its conjugate, so that an invariant mass can pair them. We require an imbalance involving at least one of the two nonabelian forces. A collection of states neutral under both would cost less and say nothing about the two bands.
\index{chirality!and conjugation}\index{vectorlike pair}

\section{What can go wrong on quantisation?}\label{s:anomaly}
\index{anomaly!local}\index{anomaly!mixed gravitational}

A local change of internal frame in a classical equation must remain a redundancy of the quantum amplitudes. Integrating a chiral fermion can leave a phase under such a change. One sees the danger even for ordinary matrices. If the incoming and outgoing bases of a square map change independently, its determinant records their relative volume phase. For a chiral field there are infinitely many modes and the two bases have to be regulated together. A classical cancellation need not regularise to zero.

We take the standard four-dimensional tests for complex Weyl fermions on a spin spacetime as quantum consistency conditions \cite{dl}. In a left-handed convention and for each Hermitian gauge generator $X$ acting in the full matter space $\calF$ they are
\begin{equation}\label{eq:localtests}
                   \tr_{\calF} X^3=0,\qquad \tr_{\calF} X=0 .
\end{equation}
The first refers to gauge fields, the second to a gauge current in a gravitational background. A useful way to remember their form is to expand the traces of $\exp(X)$ in the formal curvature. A cubic term and a linear term multiplied by a gravitational four-form can each give a six-form, whose gauge variation is represented in four dimensions. In a diagram with three gauge vertices the internal factor is the trace of the three generators. Reversing the order and adding produces the symmetric trace. With one gauge vertex and two gravitational vertices the latter are identity matrices on the internal labels. This explains the two polynomials. Here the anomaly criterion is an input from quantum field theory. The algebraic selection below will be proved directly given that input.

It is important that $X$ ranges over \emph{all} real linear combinations of generators. The coefficient of $abc$ in $\tr(aX+bY+cZ)^3$ is the sum over all six orderings. Thus one cubic polynomial tests pure and mixed terms at once. A conjugate multiplet cancels every odd trace of the original. This is why the consistency test by itself admits many massive and uninteresting answers.

There is a further topological test. In a spectrum of weak singlets and doublets, an odd number of doublets gives the global sign problem known as the $\SU(2)$ anomaly \cite{witten}. In counting doublets a colour triplet supplies three copies. We shall verify the evenness directly. The full global form of a gauge group matters to the independence of this condition \cite{dl}. No lattice measure or real-time Hilbert space follows from passing the trace tests.

\section{A small representation theorem}\label{s:small-multiplet}

We shall minimise the number of internal states under Hypothesis~\ref{hyp:complete} and the preceding tests. A candidate of size fifteen will close the search. Here is an elementary dimension argument specific to this bound. It lets us avoid assuming in advance which tensor products are of interest.

\begin{lemma}\label{lem:small}
The nontrivial irreducible complex multiplets of $\SU(5)$ with dimension at most fifteen are $E,\Lambda^2E,\Sym^2 E$ and their duals. Their dimensions are $5,10,15$ respectively.
\end{lemma}
\begin{proof}
On the diagonal subgroup $\diag(z_1,\ldots,z_5)$ with $|z_i|=1$ and $\prod z_i=1$, simultaneously diagonalise the commuting actions. Each common eigenvector has a character $\prod_i z_i^{m_i}$. The exponents are integers because a continuous phase under a one-parameter turn has form $\ee^{\ii m t}$ and is periodic under $t\mapsto t+2\pi$. Only four turns are independent. Adding the same integer to all $m_i$ has no effect. Use the representative of smallest entry zero. Every permutation of a weight occurs with equal multiplicity, since a permutation matrix can be made special unitary by a diagonal factor without changing its conjugation on diagonal matrices.

Any pattern with at least three distinct entries has at least $5!/(3!1!1!)=20$ permutations. Apart from the zero weight, the only smaller patterns have two entries of different values, with multiplicities $1,4$ or $2,3$. On passing to the dual when necessary, take their forms to be
\begin{equation}\label{eq:smallweights}
                    (k,0,0,0,0),\qquad (k,k,0,0,0),
                     \quad k\geq1.
\end{equation}
We now use the consequences of mixing just two coordinates. A weight with $m_i-m_j=k>0$ can be lowered by transferring one unit from $i$ to $j$. To see it, extend the infinitesimal action complex linearly to the elementary matrices $E_{ij}$ and $E_{ji}$ of that two-coordinate block. The adjoints are interchanged and their commutator is $E_{ii}-E_{jj}$. On a vector $v$ of the stated weight this gives
\[
             \norm{E_{ji}v}^2-\norm{E_{ij}v}^2=k\norm v^2 .
\]
Thus $E_{ji}v\ne0$. Conjugation of $E_{ji}$ by a diagonal matrix multiplies it by $z_j/z_i$, which verifies the new weight.

For the first pattern $k\ge3$ would now produce three distinct entries, and for the second $k\ge2$ would do so. The first with $k=2$ produces the ten permutations of $(1,1,0,0,0)$ in addition to its own five. This fills the dimension bound.

To finish the count, the central element $\ee^{2\pi\ii/5}I$ acts as a scalar on any irreducible. Thus $\sum_i m_i$ is fixed modulo five within it. In particular a nontrivial pattern still allowed cannot mix with zero or with its dual. In the class of sum one only the five unit weights remain. In the class of sum two the ten pair weights can occur alone or with the five double weights. In each case the character is the character of one of the stated multiplets, possibly times an integer.

For clarity, equality of these diagonal characters suffices. Every special unitary matrix is unitarily diagonalised, and the diagonalising matrix can be adjusted to determinant one. The candidate spaces are irreducible. Each of their weight spaces is one-dimensional, permutations connect each orbit and two-coordinate mixing connects the two orbits in the symmetric square. An invariant subspace splits into weights by diagonalisation. Finally, averaging the map $T\mapsto R_2(g)T R_1(g)^\dagger$ over the compact group projects onto the intertwiners. Its trace is the average of $\chi_2\overline{\chi_1}$, where $\chi$ denotes the character. Such an invariant average can be obtained by orthonormalising the columns of a complex Gaussian matrix with isotropic density and adjusting its last column to unit determinant. Left multiplication by a special unitary preserves that distribution. Schur's lemma makes the resulting average of the squared absolute character of an irreducible equal to one, and that of inequivalent characters zero. Thus a repeated character cannot represent a single irreducible. This proves the list, including its dual forms.
\end{proof}
\index{weight!of a representation}\index{character!orthogonality}

\begin{theorem}[A least chiral family]\label{thm:family}
Under Hypothesis~\ref{hyp:complete}, the local tests \eqref{eq:localtests} and the requirement of unpaired complex matter under a nonabelian force, the minimum is fifteen. Up to conjugation the unique minimum is
\begin{equation}\label{eq:family}
                         \calF=\Lambda^2 E\oplus E^* .
\end{equation}
It contains four weak doublets.
\end{theorem}
\begin{proof}
Let $x_i$ be the five eigenvalues of $X$ and $p_j=\sum_i x_i^j$. On the pairs the eigenvalues are $x_i+x_j$. Summing cubes gives
\[
 \sum_{i<j}(x_i+x_j)^3
       =4p_3+3(p_1p_2-p_3)=p_3+3p_1p_2 .
\]
The symmetric square adds the five diagonal pairs, contributing $8p_3$. On $G$, $p_1=0$ by \eqref{eq:G}. In particular $X=\diag(1,1,-2,0,0)$ has $p_3=-6$. If $a,b,c$ denote the counts of fundamental, alternating and symmetric multiplets with their duals subtracted, the cubic test on this one generator requires
\[
                             a+b+9c=0 .
\]
A symmetric square fills the bound alone and fails. Without alternating pairs only a vectorlike balance of fundamentals works. With one alternating square, ten states are used and precisely one dual fundamental completes the cancellation. A second alternating square would exceed fifteen.

On all generators the remaining cubic trace is $3p_1p_2=0$. The linear trace is $4p_1-p_1=0$. The decomposition below exhibits unpaired matter and the four weak doublets, verifying existence.
\end{proof}

There is an independent consistency check on the total determinant. Had the excursions supplied the common extra phase in $\U(5)$, the linear trace for \eqref{eq:family} would be $3p_1$. Even multiplying the two multiplets by arbitrary integer powers $k,l$ of the determinant changes this to $(3+10k+5l)p_1$. Its coefficient is three modulo five. The linear anomaly therefore excludes gauging that phase with this content. Geometry and the gravitational test agree about a direction which must be absent.

\section{Reading the particles}\label{s:branching}
\index{quark}\index{lepton}\index{electric charge}

Expand an alternating pair according to whether its two entries lie in the same or in different bands,
\begin{equation}\label{eq:branch}
 \Lambda^2E=\Lambda^2\calC\ \oplus\ (\calC\otimes\calW)\
                         \oplus\ \Lambda^2\calW,\qquad
 E^*=\calC^*\oplus\calW^* .
\end{equation}
For $\SU(3)$ contraction with the invariant volume identifies a pair of triplets with an antitriplet in the alternating sector. Explicitly $u\wedge v$ gives the functional $w\mapsto\det(u,v,w)$. Under the full group the determinant of the colour block is a phase and must be retained. That explains why $\Lambda^2\calC$ and $\calC^*$ have different hypercharges. For $\SU(2)$ the alternating pair is a singlet and the invariant antisymmetric matrix $\ii\sigma_2$ identifies a dual doublet with a doublet. Again we retain the central charge separately.

Choose the eigenvalues of the weak generator $T_3=\sigma_3/2$ to be $+1/2,-1/2$ on a doublet and zero on a singlet. The generator that leaves the lower component of a $Y=1/2$ doublet invariant is, in units of the positron charge,
\begin{equation}\label{eq:em}
                              Q_{\rm em}=T_3+Y .
\end{equation}
We will derive its role in the broken phase in the equations of motion. The charges in Table~\ref{tab:charges} follow just by addition and sign reversal. An antiparticle has the opposite charge.

\begin{table}[htbp]\centering
\caption{One family in the left-handed convention. The column $d$ counts internal components. For the lepton doublet the dual weak basis has been put into the standard order by $\ii\sigma_2$.}
\label{tab:charges}
\begin{smalltable}
\begin{tabular}{@{}llccccr@{}}
\toprule
Field & Origin & $\SU(3)$ & $\SU(2)$ & $Y$ & $Q_{\rm em}$ & $d$\\
\midrule
$Q$ & $\calC\otimes\calW$ & $\mathbf3$ & $\mathbf2$ & $1/6$ & $2/3,-1/3$ & 6\\
$u^c$ & $\Lambda^2\calC$ & $\overline{\mathbf3}$ & $\mathbf1$ & $-2/3$ & $-2/3$ & 3\\
$d^c$ & $\calC^*$ & $\overline{\mathbf3}$ & $\mathbf1$ & $1/3$ & $1/3$ & 3\\
$L$ & $\calW^*$ & $\mathbf1$ & $\mathbf2$ & $-1/2$ & $0,-1$ & 2\\
$e^c$ & $\Lambda^2\calW$ & $\mathbf1$ & $\mathbf1$ & $1$ & $1$ & 1\\
\bottomrule
\end{tabular}
\end{smalltable}
\end{table}

The symbols $Q=(u,d)_L$ and $L=(\nu,e)_L$ describe the quark and lepton doublets of the first generation. There is no antitriplet doublet to give $Q$ an invariant mass. There are three weak doublets within $Q$ and one in $L$, as promised. Repeating the table three times gives twelve. Direct checks of the two mixed gauge anomalies are
\[
       2(1/6)-2/3+1/3=0,\qquad 3(1/6)-1/2=0 .
\]
A neutral singlet $N^c$ can be added without affecting any trace. It brings the count to sixteen. The least-dimension argument leaves its presence and its mass unsettled.

\subsection{One more state and a parity rule}\label{s:spin16}
\index{exterior power!even sector}

There is an economical reason to take the neutral state seriously. Imagine five fermionic modes whose creation operators anticommute. Algebraically a creation operator $a_i^\dagger$ places $e_i$ at the left of an exterior product. Inserting a repeated basis vector gives zero. Occupation of a mode is thus zero or one, and ordering the occupied modes increasingly fixes all signs. This gives $2^5=32$ states including the empty state. A transformation of the modes by $G$ preserves the number occupied.

If only the parity of that number is fixed to be even, the space is
\[
           \Lambda^{\rm even} E=
                      \Lambda^0 E\oplus\Lambda^2 E\oplus\Lambda^4 E .
\]
The invariant volume form of \eqref{eq:G} identifies $\Lambda^4 E$ with $E^*$. Four occupied modes act on a fifth by wedging it with them and evaluating the resulting volume. This pairing is nonsingular, so the map is an isomorphism. The empty state gives the singlet. We have precisely $1+10+5=16$. The odd sector is its dual by the same pairing of complementary degrees.

The parity prescription and the minimum prescription give identical charged matter. They disagree on whether a singlet belongs to the original set of states. More significantly, neither prescription fixes the number of singlets which remain accessible at the energy of an experiment. A singlet can receive a mass without a partner of different charge. This freedom will allow two heavy sources to give a quite different neutrino spectrum from three equivalent heavy sources.

\subsection{Which other charges are possible?}

The central element in the kernel of \eqref{eq:coverG} must act trivially on every representation of $G$. Write $r$ for colour triality, defined by the phase $\exp(2\pi\ii r/3)$ under the scalar centre of $\SU(3)$. It is $1,-1,0$ on triplet, antitriplet and singlet. For weak spin $j$, a full turn acts by $(-1)^{2j}$ by the weight ladder of \sect{s:spin-test}. If $q=6Y$ is the integer circle charge, the descent condition is
\begin{equation}\label{eq:descent}
                       2r+3(2j)+q=0\pmod6 .
\end{equation}
For instance a colourless weak singlet must have integral electric charge. An isolated half-charged singlet of this kind would contradict the choice of faithful gauge group. The known rows also define representations of the covering group. The global choice has observable content beyond those rows through the admissible line operators \cite{tong}.

\subsection{How a local test remembers a full turn}
\index{anomaly!weak parity}

For the group of returns the weak sign test has an unexpected relation to the mixed trace \cite{dl}. It is worth seeing where the global form of a group can enter a calculation with infinitesimal generators.

Write $n=2j$ for twice the weak spin of a multiplet and $d$ for its colour dimension. Sum the squares of the $n+1$ eigenvalues of $T_3$. In doublet units the result is
\[
           I_n=2\sum_{k=0}^n(k-n/2)^2
                  =\frac{n(n+1)(n+2)}6 .
\]
This integer is odd precisely at $n\equiv1\pmod4$. Among three successive integers starting at an even number there are at least two factors of two. Starting at an odd number, exactly one such factor occurs when the middle number is two modulo four.

The mixed weak and circle test is $\sum d\,q I_n=0$, summed over all multiplets. By \eqref{eq:descent} the charge $q$ has the parity of $n$. Reduction modulo two thus counts, with colour multiplicity, the multiplets of spin $2r+1/2$. These are precisely the contributions to the usual weak sign anomaly on a spin spacetime \cite{dl}. The quotient has already related the sign to a local test. On the direct product group a single colourless doublet of zero hypercharge would evade this argument.

\section{The assumptions left visible}\label{s:familycost}

Drop completeness and keep the same gauge group. For an odd multiple $q$ of three, take a colourless doublet of integer charge $q$ and singlets of charges $-q+3,-q-3$. All descend by \eqref{eq:descent}. Their linear sum including the doublet multiplicity is zero, and their cubic sum is
\[
                       2q^3+(-q+3)^3+(-q-3)^3=-54q .
\]
Take four such sets with $q=3,3,3,-9$. The cubic and mixed weak anomalies cancel and the number of doublets is even. Remove the neutral singlet from each of the first three sets. Thirteen states remain, chiral under the weak and abelian action. The colour group acts trivially. This is a smaller solution of the consistency tests when individual blocks can be chosen at will. It explains the importance of specifying what is to be minimised.

\subsection{A second route to fifteen}\label{s:second15}
\index{anomaly!minimum with two forces}
\index{hypercharge!primitive family}

Can we recover the same family using only the group of returns? The small anomaly-free spectra have been approached from several directions, including irreducible charge assignments \cite{framp} and restrictions on individual representations \cite{fn}. Here a bound on the \emph{whole} family will do. In place of completeness ask that some unpaired particle can compare both kinds of nonabelian transport.

\begin{theorem}[One matter sector seeing both bands]\label{thm:bothbands}
Let a finite sum of left-handed multiplets of $G$ obey \eqref{eq:localtests}. Suppose some irreducible with unequal multiplicities of itself and its conjugate transforms nontrivially under both $\SU(3)$ and $\SU(2)$. At least fifteen internal states are needed. At equality the representations are those in Table~\ref{tab:charges} up to conjugation and a common factor $q\equiv1\pmod6$ on the hypercharges. If $G$ acts faithfully on this family, $q=1$.
\end{theorem}
\begin{proof}
Lift to \eqref{eq:coverG}. An irreducible has one circle charge and is a tensor product for the two simple factors. Indeed the second factor preserves the sum of all copies of a given irreducible of the first, so only one such type occurs. By Schur's lemma the second acts on its multiplicity space, necessarily irreducibly.

We need the colour possibilities of dimension at most nine. Use the lowering argument of Lemma~\ref{lem:small} on three entries. A weight $(k,0,0)$ with $k\geq3$ forces the orbits of $(k-1,1,0)$ and $(k-2,1,1)$ as well, requiring at least $3+6+1$ states. For $(k,b,0)$ with $0<b<k$ and $k\geq3$, transfer a unit between the extreme entries. The spread falls by two. Transferring instead across an adjacent gap of at least two lowers the spread by one. The three orbits need at least $6+3+3$ states. Dualising covers the other orderings.

At spread at most two, $(2,1,0)$ gives six weights and forces the zero weight. These have central character one and zero cubic trace, since the nonzero weights occur in opposite pairs. In the other central classes only the defining triplet, the symmetric sextet and their duals occur, by the character argument of Lemma~\ref{lem:small}. The sextet has cubic coefficient $7$ in triplet units, since its alternating counterpart is the antitriplet and the three diagonal squares add $8$.

Allow at most fifteen states and take an unpaired product as in the statement. A colour factor of dimension at least seven leaves room only for a weak doublet and at most one colourless state. Its mixed colour trace forces its circle charge to vanish, impossible for a doublet by \eqref{eq:descent}. A sextet doublet has cubic coefficient of magnitude $14$ with only three places left. A triplet of weak dimension at least three has coefficient of magnitude at least three, and at most six places to cancel it. Neither two triplets nor a sextet can do so. Hence, after conjugation if necessary, we have a triplet doublet.

Its cubic coefficient $2$ requires exactly two antitriplets in the remaining nine places. If they form a doublet, the mixed colour trace forces opposite circle charges, making a conjugate pair. They must be two weak singlets. Denote the three circle charges so far by $q,x,y$. We have $2q+x+y=0$, so the coloured linear trace vanishes separately. The remaining three places must cancel a nonzero weak mixed anomaly since $q\equiv1\pmod6$. A lone weak triplet would have zero charge by the linear trace. We need a doublet, with charge $-3q$, and one singlet of charge $6q$. All fifteen places are used.

Writing $x,y=-q\pm r$, the cubic circle trace becomes $18q(9q^2-r^2)$. Thus the singlets of colour dimension three have charges $2q,-4q$. These assignments descend and satisfy all the tests by the earlier calculation. If $|q|>1$ a nontrivial $|q|$th root in the circle acts trivially on every field although its image in $G$ is nontrivial. At $q=1$ the subspace $E^*$ alone is faithful.
\end{proof}

Thus one chiral link between the two bands can replace the assumption of complete multiplets in the minimum problem.

\subsection{Separating the two kinds of triplet}

Let $T$ be the sum of the three nontrivial characters of $A$ in \eqref{eq:N}, and $1$ the trivial one. The double transpositions on the five modes give $E|_A=T+2\cdot1$. Multiplying distinct nontrivial characters gives the third, while squaring each gives the trivial character. Hence
\[
         \Lambda^2 T=T,\qquad T\otimes T=2T+3\cdot1,\qquad
         \calF|_A=4T+3\cdot1 .
\]
Simultaneous translation of wave and gauge labels gives $T\otimes\calF|_A=11T+12\cdot1$. There are twelve invariant components. Giving each internal state the same three wave momenta gives $15T$, with none. No basis change identifies the two.
\index{translation!compensated}

Here we use the latter action. If a spacetime symmetry $s$ also rotates the gauge frame by the constant element $g_s$, perform the inverse gauge change after it. On links this cancels the conjugation and leaves only the pullback of their endpoints. Composition is respected since $g_{st}=g_sg_t$ and the second compensator is conjugated by the first transformation. This prescription requires a local gauge redundancy permitting those constant changes. The momentum count is in a chosen free-field frame. An isolated coloured amplitude is not a gauge-invariant observable.

What energy does it cost to compare two such frames at different places?
\chapter{Forces as Comparisons}\label{ch:connections}

Put identical copies of the five oscillators in two rooms. Supply each room with its own colour and weak bases. A visitor carrying a state from one room to the other has to say how the bases correspond. The batteries of readings in the two rooms fix no such correspondence. One can carry a reference state over and calibrate it by comparison. What if two journeys between the rooms disagree?

For a point particle the most elementary evidence for a force is a change in momentum. For a field there is an earlier question. How should the amplitudes at neighbouring points be compared to tell whether the field has changed at all? A gauge field answers the second question. Its action on a particle will then give a precise answer to the first.

\section{Transport along a link}\label{s:link}
\index{gauge transformation}\index{link variable}

At each point $x$ use an independent copy of the space $E$. A link $U_{xy}\in G$ carries a column at $y$ to one at $x$, with $U_{yx}=U_{xy}^{-1}$. For another representation use its matrix for the same group element. Let $\Omega_x\in G$ denote a change of frame in the convention that $\psi_x'=\Omega_x\psi_x$. The two columns $\psi_x$ and $U_{xy}\psi_y$ can be subtracted consistently if
\begin{equation}\label{eq:gaugelink}
                U'_{xy}=\Omega_x U_{xy}\Omega_y^{-1}.
\end{equation}
A local change of frame is a redundancy of description. For example $\norm{\psi_x-U_{xy}\psi_y}^2$ is unchanged if all these operations are performed together.

A product along a path transforms only at its endpoints, since adjacent frame matrices cancel. For a closed path $f$ with base $x$ the product $U_f$ changes by conjugation. Its eigenvalues and trace are independent of frame. Moving the base along the path conjugates the product too. These simple facts are behind the use of closed products, called Wilson loops, in lattice gauge theory \cite{wilson}.
\index{Wilson loop}

Take the four corners $A,B,C,D$ of \fig{two-paths}. The two paths from $D$ to $A$ have products $U_{AB}U_{BD}$ and $U_{AC}U_{CD}$. Their ratio is $U_f=U_{AB}U_{BD}U_{DC}U_{CA}$. Suppose that each horizontal step to the left acts by $U=\exp(\ii a\sigma_1/2)$, and each downward step by $V=\exp(\ii b\sigma_2/2)$. Then
\begin{equation}\label{eq:loopdeficit}
   1-\tfrac12\tr(UVU^{-1}V^{-1})=2\sin^2(a/2)\sin^2(b/2).
\end{equation}
For a direct derivation, conjugating $V$ rotates its Pauli direction through $a$. Its new unit vector has inner product $\cos a$ with the old one. In the product with $V^{-1}$ the scalar coefficient is $\cos^2(b/2)+\cos a\sin^2(b/2)$ by \eqref{eq:sigmadot}. This gives the formula.

\plate{two-paths}{Parallel links carry equal matrices. The return still depends on the order of the horizontal and vertical steps. At equal half turns in space the spinor return is $-I_2$. The plotted quantity is one minus half the trace.}

Notice that the link values in this example are constant in each direction. The two routes disagree entirely because the operations fail to commute.

\section{The infinitesimal comparison}\label{s:connection}
\index{covariant derivative}\index{curvature!gauge field}

Use coordinates $x^\mu$ and spacing $a$ for this paragraph. Assume links vary smoothly near the identity and write
\[
           U_{x,x+a e_\mu}=I+a\calA_\mu(x)+O(a^2) .
\]
Unitarity makes $\calA_\mu$ anti-Hermitian. Taking the difference of the transported neighbour and the local column and dividing by $a$ yields a covariant derivative
\[
       D_\mu\psi=\partial_\mu\psi+\calA_\mu\psi,\qquad
       \calA'_\mu=\Omega\calA_\mu\Omega^{-1}
                               -(\partial_\mu\Omega)\Omega^{-1}.
\]
It follows either by expansion of \eqref{eq:gaugelink} or by requiring $D'_\mu\psi'=\Omega D_\mu\psi$. A rule for comparing nearby frames with this transformation is a connection.

On two successive comparisons the second derivatives and the first derivatives acting on $\psi$ cancel in the antisymmetric difference. What remains is the curvature
\begin{equation}\label{eq:Fconnection}
  [D_\mu,D_\nu]=\calF_{\mu\nu}
   =\partial_\mu\calA_\nu-\partial_\nu\calA_\mu+
                                  [\calA_\mu,\calA_\nu].
\end{equation}
The commutator is the infinitesimal remnant of \eqref{eq:loopdeficit}. For a smooth connection the elementary return of the indicated orientation is $I+a^2\calF_{\mu\nu}+O(a^3)$. One can verify the coefficient directly by writing the two open journeys in order. With forward link matrices $U_\mu(x),U_\nu(x)$ their difference is
\[
 U_\mu(x)U_\nu(x+a e_\mu)-U_\nu(x)U_\mu(x+a e_\nu)
                       =a^2\calF_{\mu\nu}(x)+O(a^3).
\]
The two unknown second-order link terms cancel because both paths contain the same directions.

The curvature transforms by conjugation, which permits an invariant energy formed from traces. The Jacobi identity for the three $D$'s gives
\begin{equation}\label{eq:bianchi}
 D_\lambda\calF_{\mu\nu}+D_\mu\calF_{\nu\lambda}
                             +D_\nu\calF_{\lambda\mu}=0,\qquad
 D_\lambda X=\partial_\lambda X+[\calA_\lambda,X] .
\end{equation}
The second definition is for a matrix transforming by conjugation. Equation \eqref{eq:bianchi} is the Bianchi identity. It follows before any choice of dynamics. The equation for the response to a current will require a choice of action.
\index{Bianchi identity}

\subsection{Can one moving projector supply every force?}\label{s:flat-split}

It is tempting to replace the oscillator path of \chapterref{ch:exchange} by a single field of projectors $P(x)$ in a fixed flat $\C^5$. All return values were accessible. Perhaps all smooth connections are accessible as well. A local calculation in four real coordinates settles the question.

Choose locally a unitary frame $S(x)$ adapted to the two subspaces and of total determinant one. Write its matrix of one-forms as
\[
  S^\dagger\dd S=
       \begin{pmatrix} A_C&B\\-B^\dagger&A_W\end{pmatrix}.
\]
Here $A_j=A_{j\mu}\dd x^\mu$, and the dagger on a form conjugates and transposes its coefficients. In a product of forms we multiply matrices in order and use $\dd x^\mu\wedge\dd x^\nu=-\dd x^\nu\wedge\dd x^\mu$. The derivative $\dd$ differentiates coefficients and adds their differentials on the left. With this notation the curvature is $F_j=\dd A_j+A_j\wedge A_j$, with coefficient $\calF_{j\mu\nu}$ for $\mu<\nu$.

Differentiating $S^\dagger S=I$ gives $\dd S^\dagger=-S^\dagger(\dd S)S^\dagger$. Hence $\dd(S^\dagger\dd S)+(S^\dagger\dd S)\wedge(S^\dagger\dd S)=0$. The two diagonal blocks yield $F_C=B\wedge B^\dagger$ and $F_W=B^\dagger\wedge B$. Moving the first one-form past the other three in the trace changes the sign, giving the pointwise restriction
\begin{equation}\label{eq:MCobstruction}
               \tr(F_C\wedge F_C)+\tr(F_W\wedge F_W)=0.
\end{equation}
On the other hand the allowed abelian connection $\ii Y(x^1\dd x^2+x^3\dd x^4)$ has curvature $\ii Y(\dd x^1\wedge\dd x^2+\dd x^3\wedge\dd x^4)$. Its total trace of the square is $-2\tr Y^2\,\dd^4x=-5\dd^4x/3$ in the indicated orientation. This field cannot arise from the proposed splitting even on a small patch.
\index{connection!restriction from one projector}

\begin{hypothesis}[Independent comparisons]\label{hyp:independent}
We allow an independent element of the return group on each unoriented link, with inversion on reversing it. Link amplitudes are weighted by local interactions which respect changes of frame at the endpoints.
\end{hypothesis}

In principle a separate exchange path on each link can supply its element. This choice adds information to a single field of local splittings. It separates the group of an instrument from the set of fields the instrument can realise.

\section{How to measure the strength of a force}\label{s:g2}
\index{gauge coupling}\index{normalisation!hypercharge}

A Lie algebra tells us how infinitesimal rotations compose. To give them an energy we need a positive quadratic form on their generators in Euclidean signature. Local symmetry requires this form to be invariant under conjugation. There are three free magnitudes for $G$. To see the freedom directly, the traceless colour and weak algebras and the central line are mutually commuting ideals. An invariant bilinear form pairs a commutator in one simple ideal with an element of another by zero, since
\[
                        ( [X,Y],Z )=(X,[Y,Z]).
\]
Each simple ideal is spanned by commutators as in \chapterref{ch:exchange}. Within it use the ordinary trace as a reference. A second invariant positive form is given by a positive self-adjoint operator commuting with conjugations. Each of its real eigenspaces is an ideal. There are no proper nonzero ideals of $\liesu(d)$ for $d=2,3$. Indeed diagonalise a nonzero traceless element by conjugation. A commutator across two unequal diagonal entries supplies an off-diagonal pair. Conjugations by determinant-adjusted permutations and phases give every pair, and brackets give the diagonal differences. Thus there is one scale per simple factor and one more on the centre.

Use Hermitian generators $T_a$ normalised by $\tr T_aT_b=\delta_{ab}/2$ on each defining simple block. For the central direction put
\[
                T_1=\sqrt{3/5}\,Y,\qquad
                g_1=\sqrt{5/3}\,g_Y .
\]
Then $\tr_E T_1^2=1/2$ and $g_1T_1=g_Y Y$. The label 1 on $T_1$ here names a group factor. Generators of the weak triplet will carry a weak index explicitly. Write $p_i=1/g_i^2$, in order central, weak, colour. A connection written with charges absorbed into the potentials has a Euclidean curvature cost per independent plane $\mu<\nu$ equal to $\tfrac12\sum_{i,a}p_i (f^a_{i\mu\nu})^2$ when $\calF_{\mu\nu}=\ii\sum_{i,a} f^a_{i\mu\nu}T^a_i$. Rescaling to canonical fields transfers $g_i$ into the covariant derivative. This is the Yang--Mills convention \cite{yang} used below.

One restricted way of assigning the cost to a Hermitian rotation $X$ is
\begin{equation}\label{eq:traceweights}
      K(X)=w_3\tr_{\calC}(X_C^2)+w_2\tr_{\calW}(X_W^2),
                          \qquad w_3,w_2>0 .
\end{equation}
Since the two contributions to $\tr T_1^2$ are $1/5$ and $3/10$, this gives
\begin{equation}\label{eq:tracecoupling}
            (p_1,p_2,p_3)=\left(\frac{2w_3+3w_2}{5},w_2,w_3\right).
\end{equation}
The defining trace counts each direction once. The complete family trace gives the same ratios. Summing squared pair eigenvalues gives $3\sum x_i^2+(\sum x_i)^2$ and the dual adds $\sum x_i^2$. Thus $\tr_{\calF} X^2=4\tr_E X^2$ for traceless $X$. Using the action by left multiplication on the matrix algebra \eqref{eq:alg} counts each column separately, giving the quite different weights $3,2$. A term proportional to $(\tr_{\calC}X_C)^2$ would change the central coupling without changing either simple factor. It is permitted by the same symmetry.

\subsection{An absolute calibration in a simple limit}

Take a static unit source for an abelian potential $a_0$, with its coupling absorbed, in infinite space. Choosing $a_0\to0$ at infinity, the stationary field equation is $-p\nabla^2a_0=\delta^3(x)$. Spherical symmetry and one integration of the flux give
\[
              -4\pi p r^2\frac{\dd a_0}{\dd r}=1,\qquad
              a_0(r)=\frac{g^2}{4\pi r}.
\]
Thus two test sources $q,q'$ have potential $qq'g^2/(4\pi r)$ at this order. The coupling can be determined from one energy at a known distance, given a convention for unit charge. Multiplying the entire microscopic cost by a positive constant changes this energy. No statement about which phase is a full turn fixes that constant.
\index{Coulomb potential}

\section{The memory of a quarter turn}\label{s:eightnine}

The oscillator construction suggests a more specific experiment. Prepare one independent real displacement $a_e$ in all five normalised coordinates for each of the six possible exchanges. Each component has mean zero and variance $\sigma^2$, and distinct components are uncorrelated. Start with zero imaginary quadrature. Apply $L_e(\pi/2)$ and replace the entire real quadrature by a fresh independent displacement $b_e$ with the same law. Since $H_e$ has eigenvalues $0,\pm1$, its sine at a quarter turn is just $H_e$. The result is
\[
 z_e=b_e+\ii H_e a_e,\qquad
 \mathbb E\,z_e z_e^\dagger=\sigma^2(I+H_e^2) .
\]
The two signs that distinguished the charges disappear on squaring. Recalling the sums of projectors in \sect{s:central}, we obtain
\begin{equation}\label{eq:89}
      \sum_e(I+H_e^2)=8I_{\calC}\oplus9I_{\calW}=:F .
\end{equation}
Every coordinate receives six fresh displacements. Each exchange saves one real signal in the imaginary quadrature of each band. The six saved signals are shared among three colour directions and two weak directions. This gives two extra units on one side and three on the other. The difference in strength has the same geometrical origin as the difference in charges, provided this particular preparation is realised.

Take the displacements Gaussian. Combine the six results with a second independent copy $\widetilde z_e$ as $Z=2^{-1/2}\sum_e(z_e+\ii\widetilde z_e)$. Then $\mathbb E ZZ^\dagger=\sigma^2 F$ and $\mathbb E ZZ^\trans=0$. The second identity cancels any preferred real plane. The circular complex Gaussian law of $Z$ is invariant under the entire block group. If $U$ is a closed return, its mean squared displacement is
\[
        \mathbb E\norm{Z-UZ}^2=2\sigma^2\re\tr\big(F(I-U)\big).
\]
For $U=\exp(\ii X)$ close to the identity this gives $\sigma^2\tr(FX^2)+O(\norm X^4)$. The resulting direction of the inverse squared couplings, normalised to the weak one, is by \eqref{eq:tracecoupling}
\begin{equation}\label{eq:43ray}
                \frac{p}{p_2}=\left(\frac{43}{45},1,\frac89\right).
\end{equation}
The variance, the cost of a squared error and the number of trials enter the common scale. This preparation constrains a ratio.

There is an exact finite-error version. Monitor $N$ independent copies and assign a weight $\exp[-\sum_{\alpha=1}^N\norm{(I-U)Z_\alpha}^2/(2N\tau^2)]$. The factor $1/N$ specifies that it is the average squared error that matters. Diagonalise the return separately in each band and use the complex Gaussian integral $\int_{\C}\exp(-a|z|^2)\dd^2z=\pi/a$. The averaged weight is
\begin{equation}\label{eq:probedet}
 W_N(U)=\det\!\left[I+\frac{\sigma^2}{2N\tau^2}
                      F(I-U)^\dagger(I-U)\right]^{-N}.
\end{equation}
It is positive and conjugation invariant. Related determinant actions arise on integrating auxiliary bosonic fields \cite{bz}.

There is a stronger positivity property, essential when a loop is cut into two paths as in \chapterref{ch:surface}. For any finite list of returns $U_i$ the matrix with entries $W_N(U_i^\dagger U_j)$ is positive semidefinite. Indeed, at fixed probes put $v_i=(U_i Z_\alpha)_{\alpha=1}^N$ and regard the complex coordinates as real pairs. The integrand for two paths is
\[
  \exp\!\left(-\frac{\|v_i\|^2+\|v_j\|^2}{2N\tau^2}\right)
                 \sum_{n\geq0}\frac{(v_i\cdot v_j)^n}{n!(N\tau^2)^n}.
\]
Every power is a Gram matrix of tensor powers. The prefactor scales corresponding rows and columns equally. Taking limits and then averaging preserves the inequality. A pointwise positive weight alone would give no such guarantee.

\section{Which phase is being measured?}\label{s:centralchange}
\index{character!weak rotation}\index{coupling ratio}

A weak doublet detects a phase common to its two entries. A direction defined by that doublet can lose the common phase. For $U=(U_3,U_2)\in G$ let $c_j=\re\tr(I-U_j)$ and let $\varphi$ be the difference of the two eigenangles of $U_2$. Conjugation by $U_2$ rotates traceless Hermitian two by two matrices through $\varphi$. A vector along the rotation axis is fixed, and the two transverse components have phases $\ee^{\pm\ii\varphi}$. On the five real quadrupoles the phases are $1,\ee^{\pm\ii\varphi},\ee^{\pm2\ii\varphi}$, by multiplying pairs and removing the trace. The two instruments normalised to the same leading response have costs
\[
 h_1=1-\cos\varphi,\qquad
 h_2=\frac{2-\cos\varphi-\cos2\varphi}{5},\qquad
 h_\zeta=(1-\zeta)h_1+\zeta h_2 .
\]
Both start at $\varphi^2/2$. They first differ at fourth order, with
$h_2-h_1=-\varphi^4/10+O(\varphi^6)$. For a pure weak turn through $\varphi$ the doublet cost $c_2=2-2\cos(\varphi/2)$ starts at $\varphi^2/4$. We can replace two units of charged response by one neutral instrument while keeping the infinitesimal weak response unchanged.
\begin{equation}\label{eq:Czeta}
          \calC_\zeta(U)=\tfrac19\left(8c_3+7c_2+h_\zeta\right),
                              \qquad 0\leq\zeta\leq1 .
\end{equation}
For a pure central turn, $\varphi=0$. The central reading now sees weights eight and seven, giving
\begin{equation}\label{eq:37ray}
                        x=\frac{p}{p_2}
                             =\left(\frac{37}{45},1,\frac89\right).
\end{equation}
The replacement is a physical choice of detector. We shall keep track of it because it makes a measurable change to the force comparison. The normalisation in \eqref{eq:Czeta} means
$\calC_\zeta(\exp(\ii\theta T_i^a))=x_i\theta^2/4+O(\theta^4)$. The vector and quadrupole versions agree at this order and can be told apart by larger angles.

One lesson of the four rulers has returned. An instrument measuring a rotation of an axis can be perfectly accurate while missing the rotation of a phase. A numerical account of force strengths needs a specification of precisely that kind of sensitivity. We next ask what the fields do once their kinetic costs have been assigned.
\chapter{The Equations of Matter}\label{ch:motion}

Suppose a clock, a set of rulers and a field of internal comparisons have been supplied. Which changes of the fields can occur by themselves, and which require a source? The answer will be given by a single variational principle. It must say, for example, both how the field of a charged particle bends a second trajectory and how the motion of the second particle changes the field.

We work first in flat spacetime with the metric $\eta=\diag(1,-1,-1,-1)$, using $\hbar=c=1$. Time, space and inverse mass have the same units. We postulate locality and Lorentz symmetry for the leading continuum action. The cone and walk of \chapterref{ch:spinor} motivate this step. They have not established the relativistic limit of an interacting crystal. Keeping this distinction explicit will allow a direct comparison between the continuum and microscopic problems.

\section{Putting the two hands together}\label{s:spinfields}
\index{Dirac equation}\index{gamma matrices}

The two opposite signs of the Weyl Hamiltonian act on right- and left-handed two-component fields. For both at once write $\psi=(\psi_L,\psi_R)^\trans$ in two blocks, and introduce
\begin{equation}\label{eq:gamma}
 \gamma^0=\begin{pmatrix}0&I\\I&0\end{pmatrix},\qquad
 \gamma^i=\begin{pmatrix}0&\sigma_i\\-\sigma_i&0\end{pmatrix},\qquad
 \gamma^5=\ii\gamma^0\gamma^1\gamma^2\gamma^3
                       =\begin{pmatrix}-I&0\\0&I\end{pmatrix}.
\end{equation}
By \eqref{eq:sigmadot}, $\gamma^\mu\gamma^\nu+\gamma^\nu\gamma^\mu=2\eta^{\mu\nu}I$. We sum repeated spacetime indices from zero to three. Multiplication by $\gamma^0$ turns $\ii\gamma^\mu\partial_\mu\psi=0$ into the two first-order evolution equations of opposite sign. The projectors $P_{L,R}=(I\mp\gamma^5)/2$ pick out the two blocks. Below we write a single chiral field as a four-component column with the other block zero.

The spin transformations on the two hands are related. For $A\in\mathrm{SL}(2,\C)$ acting on a right-handed column, $A^{-\dagger}=(A^\dagger)^{-1}$ acts on the left-handed one. The two actions agree on rotations and differ on boosts. In particular $\psi_L^\dagger\psi_R$ is invariant under them. This is the reason for the Dirac adjoint $\bar\psi=\psi^\dagger\gamma^0$. The vector current $\bar\psi\gamma^\mu\psi$ has time component $\psi^\dagger\psi$. Its two Weyl contributions transform as four-vectors by the determinant construction and the opposite signs on their spatial matrices.

In this notation a constant Dirac mass would couple $\bar f_L f_R$ and its conjugate. For charged matter in Table~\ref{tab:charges} these fields have different weak transformations. A nonzero scalar field with the missing quantum numbers can connect them. Introduce a colourless doublet $H$ of $Y=1/2$ and set
\[
        \widetilde H=\epsilon H^*,\qquad
        \epsilon=\ii\sigma_2=\begin{pmatrix}0&1\\-1&0\end{pmatrix}.
\]
It transforms as a weak doublet of hypercharge $-1/2$. Indeed $\epsilon U^*\epsilon^{-1}=U$ for $U\in\SU(2)$ by direct multiplication. For a down-type quark the three hypercharges of $\overline Q_L H d_R$ sum to $-1/6+1/2-1/3=0$. The up-type quark requires $\widetilde H$. This explains why one doublet can serve both members of a weak pair. Its existence as a light scalar is still a postulate.

\section{The continuum action}\label{s:SM}
\index{action!continuum}\index{Yukawa matrix}

Let the factor index $r$ run over colour, weak and hypercharge with couplings $g_3,g_2,g_Y$. The gauge potentials $A_{r\mu}=A^a_{r\mu}T^a_r$ use the Hermitian generators in each field's own representation, with $T_Y=Y$. The covariant derivative and field strengths are fixed by one sign convention \cite{romao},
\begin{align}
 D_\mu&=\partial_\mu+\ii\sum_r g_r A_{r\mu},\nonumber\\
 F_{r\mu\nu}&=\partial_\mu A_{r\nu}-\partial_\nu A_{r\mu}
                                 +\ii g_r[A_{r\mu},A_{r\nu}].
                                                    \label{eq:Fphys}
\end{align}
Thus $\calF_{\mu\nu}=\ii\sum_r g_rF_{r\mu\nu}$. A generator on a singlet of its factor is zero. In the abelian term there is a single real potential, here called $B_\mu^Y$ to distinguish it from the frame $B$.

Replace the conjugates of the right-handed fields in Table~\ref{tab:charges} by $u_R,d_R,e_R$ with the opposite charges. Allow also $n$ neutral right-handed fields $N_R$, with $n=0$ permitted. Let $f$ range over $u,d,e,\nu$, writing $f_R=N_R$ for $f=\nu$. Set $F_{fL}=Q_L$ for the two quark types and $L_L$ for the two lepton types. The scalar $\Phi_f$ equals $H$ for $d,e$ and $\widetilde H$ for $u,\nu$.

To describe spontaneous distinctions among the four sites, include real scalar fields $S_A(x)\in V_{\R}$, with $\one^\trans S_A=0$. Their number and potential are model choices. Let $Y_f(S)$ be a dimensionless matrix in family space, of size $3\times3$ for charged species and $3\times n$ for neutrinos. It is unrelated to the hypercharge symbol $Y$. One example built from local site weights is
\begin{equation}\label{eq:linearyuk}
        Y_f(S)=y_{0f}I+\sum_A\frac{y_{Af}}{\Lambda} C(S_A)
                    +O(S^2/\Lambda^2),
\end{equation}
where $C$ is \eqref{eq:LC}. This example assumes three right-handed copies and a common identification of the two family spaces. $\Lambda$ is the scale suppressing the higher operators.

Define $\mathcal Y$, the part of the potential energy involving fermions, by
\begin{equation}\label{eq:Yuk}
 \mathcal Y=\sum_f\overline F_{fL,a}\,\Phi_{f,a}Y_f(S) f_R
    +\tfrac12\overline{N_R^c} M_R N_R+\hc
\end{equation}
where the weak index $a=1,2$ is summed and $\hc$ adds the Hermitian conjugate. Charge conjugation is $\psi^c=\ii\gamma^2\psi^*$ in this basis. The neutral matrix $M_R=M_R^\trans$ is held constant here. Interchanging two anticommuting spinor fields gives a minus sign, cancelled by the antisymmetric two-spinor contraction in a Majorana bilinear. Only the symmetric family matrix contributes.

The action is $S_{\rm cont}=\int\dd^4x\,\calL$, with density
\begin{equation}\label{eq:Lagrangian}
 \begin{split}
 \calL={}&-\frac14\sum_{r,a}F^a_{r\mu\nu} F_r^{a\mu\nu}
              +\sum_\psi \bar\psi\,\ii\gamma^\mu D_\mu\psi\\
         &+(D_\mu H)^\dagger D^\mu H
              +\frac12\sum_A\partial_\mu S_A\cdot\partial^\mu S_A
              -\calV(H,S)-\mathcal Y .
 \end{split}
\end{equation}
The spinor sum counts each independent chiral multiplet once. For example take
\begin{equation}\label{eq:portal}
 q_H=H^\dagger H-\frac{v^2}{2},\qquad
 \calV=\lambda_H q_H^2+V_S(S)+q_H\,\Xi(S),
\end{equation}
with real $\Xi$ invariant under site permutations. We choose $\Xi(S_0)=0$ at the intended vacuum and take $S_0$ stationary for $V_S$. Those conditions ensure stationarity of the desired fields. Positivity of the coupled Hessian and global stability are separate questions.
\index{Higgs field!potential}\index{Majorana mass}

The real-time action is dimensionless. Since $\dd^4x$ has mass dimension $-4$, the kinetic terms give dimensions one for a scalar and a gauge potential and $3/2$ for a spinor. The couplings $g_r$ and $\lambda_H$ are dimensionless. The term linear in $S_A$ in \eqref{eq:linearyuk} already involves an operator of dimension five. Equation \eqref{eq:Lagrangian} with such terms is an effective description, valid at momenta and field excursions for which a truncation is justified. Symmetry permits further terms, including a strong topological angle. We shall return to its phase when discussing quarks.

\section{Varying all the fields}\label{s:Euler}
\index{equations of motion}\index{current conservation}

For a real component $u$ vary $u\mapsto u+\delta u$ with compact support. The derivative of the action is the integral of
$(\partial\calL/\partial u)\delta u+(\partial\calL/\partial(\partial_\mu u))\partial_\mu\delta u$. Integrating the second term by parts and requiring stationarity for every $\delta u$ gives the Euler--Lagrange equation. For a complex field varying it and its conjugate independently is equivalent to varying both real components. For the spinors keep the variation of a barred variable on the left. This order matters for anticommuting variables.

\subsection{Forces and sources}

On matrices in factor $r$ use $\mathcal D_{r\mu}X=\partial_\mu X+\ii g_r[A_{r\mu},X]$. The variation of $F_{\mu\nu}$ is $\mathcal D_\mu\delta A_\nu-\mathcal D_\nu\delta A_\mu$. The two parts contribute equally by antisymmetry. Cyclicity of the trace moves a commutator to the other factor with a minus sign, so covariant integration by parts gives $+\mathcal D_\mu F^{\mu\nu}$. The factor $\ii^2$ contributes the opposite sign in the variation of the fermion term. Including both derivatives of the scalar yields
\begin{align}
  (\mathcal D_{r\mu}F_r^{\mu\nu})^a&=g_r j_r^{a\nu},\label{eq:YM}\\
 j_r^{a\nu}
   &=\sum_\psi\bar\psi\gamma^\nu T^a_{r,\psi}\psi
     +\ii\big[H^\dagger T^a_{r,H}D^\nu H
                  -(D^\nu H)^\dagger T^a_{r,H}H\big].\nonumber
\end{align}
These are the Yang--Mills equations. Applying a second covariant derivative to the left gives $[\mathcal D_\nu,\mathcal D_\mu]F^{\mu\nu}/2=0$, since the contracted commutator of field strengths vanishes. The current is covariantly conserved. For a single abelian field this is ordinary conservation. The family fields are gauge neutral and can influence the current through their effect on the other fields.

\subsection{Fermions}

Varying $\bar F_L$ and $\bar f_R$ gives respectively
\begin{align}
 \ii\gamma^\mu D_\mu F_{L,a}
       &=\sum_{f:F_{fL}=F_L}\Phi_{f,a}Y_f f_R,\label{eq:chiralleft}\\
 \ii\gamma^\mu D_\mu f_R
       &=Y_f^\dagger\Phi_{f,a}^*F_{fL,a}
                        +\delta_{f\nu}M_R^\dagger N_R^c .\label{eq:chiralright}
\end{align}
In the neutral equation the two variations of the symmetric pairing give the factor cancelling $1/2$. In a charged channel with no background gauge field, let the two sides be coupled by $M(x)$ and $M(x)^\dagger$. Acting once more on the first-order equation and using \eqref{eq:gamma} gives
\begin{equation}\label{eq:variablemass}
   (\Box+M M^\dagger) f_L
                   =-\ii\gamma^\mu(\partial_\mu M) f_R,
   \qquad \Box=\partial_t^2-\nabla^2 .
\end{equation}
The gradient term couples the two hands even in this second-order equation. For a constant matrix each eigenvalue of $MM^\dagger$ gives a squared rest mass. This is the origin of the singular-value prescription.

\subsection{The scalar equations}

The derivative with respect to $H_b^*$ hits the conjugates of the down and charged-lepton operators and the original up and neutrino operators, because $\widetilde H_a=\epsilon_{ab}H_b^*$. Consequently
\begin{align}
 D_\mu D^\mu H_b+(2\lambda_H q_H+\Xi) H_b&=-J_{H,b},\label{eq:Hmotion}\\
 J_{H,b}&=\sum_{f=d,e}\bar f_R Y_f^\dagger F_{fL,b}
         +\sum_{f=u,\nu}\epsilon_{ab}\overline F_{fL,a}Y_f f_R .\nonumber
\end{align}
For the family fields a variation is allowed only if its four components sum to zero. With $P=I-ss^\trans$ this gives
\begin{equation}\label{eq:Smotion}
       \Box S_A=-P\left[\nabla_{S_A}V_S+q_H\nabla_{S_A}\Xi+J_A\right],
       \qquad
       h\cdot J_A=\dd_{S_A}\mathcal Y[h] .
\end{equation}
In the linear example, varying along $h$ replaces $Y_f$ in the corresponding term by $y_{Af}C(h)/\Lambda$. The projection preserves an initial zero sum and a zero sum of initial velocities. Four independent equations without this projection would impose an unintended condition on the source.

\section{Small oscillations and the photon}\label{s:vev}
\index{Higgs field!vacuum}\index{weak mixing angle}\index{photon}

With $S=S_0$ and $H^\dagger H=v^2/2$ a weak rotation can put the doublet in the form $H_0=(0,v/\sqrt2)^\trans$. Near the vacuum choose the same basis locally, writing $H=(0,(v+h)/\sqrt2)^\trans$ where the doublet is nonzero. This is a choice of gauge. Observables include the masses of small fluctuations and the remaining unbroken charge \cite{eb,higgs,weinberg}.

Denote the weak potentials by $W_\mu^a$. The piece of the scalar kinetic term quadratic in gauge fields is
\begin{equation}\label{eq:WZ}
 \frac{v^2}{8}\left\{g_2^2\big[(W^1)^2+(W^2)^2\big]
                              +(g_2 W^3-g_Y B^Y)^2\right\},
\end{equation}
with Lorentz contractions understood. Define $\tan\theta_W=g_Y/g_2$, $s_W=\sin\theta_W$ and $c_W=\cos\theta_W$. The orthonormal neutral combinations and the charged pair are
\[
  Z=c_W W^3-s_WB^Y,\quad A=s_W W^3+c_WB^Y,\quad
  W^\pm=(W^1\mp\ii W^2)/\sqrt2 .
\]
The absence of $A^2$ gives a massless photon. Comparing with a real vector mass term $m^2 Z_\mu Z^\mu/2$ yields the tree relations
\begin{equation}\label{eq:tree}
 m_W=\tfrac12g_2 v,\quad
 m_Z=\tfrac12 v\sqrt{g_2^2+g_Y^2},\quad
 e=g_2s_W=g_Y c_W .
\end{equation}
The coefficient of $A$ in the covariant derivative is $\ii e(T_3+Y)$. That of $Z$ is $\ii g_2(T_3-s_W^2 Q_{\rm em})/c_W$. This proves the charge rule used in \eqref{eq:em}. With no charged matter background, the colour vectors remain massless at this level. A massless gluon in a perturbative action does not imply a freely propagating colour charge at large distance.

Expanding $q_H=vh+h^2/2$ shows that the unmixed radial entry of the scalar mass matrix is $2\lambda_H v^2$. A nonzero $\nabla_{S_A}\Xi$ mixes $h$ with the site fields through $v h\,\delta\Xi$. One must diagonalise the full Hessian before comparing with the physical Higgs mass. For a charged fermion,
\begin{equation}\label{eq:masssvd}
     M_f=\frac{v}{\sqrt2}Y_f(S_0)=U_{fL}\diag(m_{f1},m_{f2},m_{f3})U_{fR}^\dagger.
\end{equation}
The two unitaries can be obtained by diagonalising $MM^\dagger$ and $M^\dagger M$ and matching their nonzero eigenvectors by $M$. The charged weak current connects the two left-handed fields before diagonalisation. In their mass bases its quark matrix is
\begin{equation}\label{eq:ckm}
                     V_{\rm CKM}=U_{uL}^\dagger U_{dL}.
\end{equation}
A neutral current with identical charge on all copies retains the identity by unitarity. A mismatch of bases is measurable precisely because a charged current compares two species.
\index{mixing!quark}\index{charged current}

\subsection{How a lifetime sets a mass scale}\label{s:fermi}
\index{Fermi constant}

Let $J^\mu$ be the sum of currents $\bar\nu_{\ell L}\gamma^\mu\ell_L$ and their quark analogues. The off-diagonal entries of $W^a\sigma_a/2$ give a term $-g_2 W^+_\mu J^\mu/\sqrt2$ and its conjugate. Far below the $W$ mass neglect derivatives of $W$. Completing the square with its mass term leaves
\begin{equation}\label{eq:fermi}
 -\frac{g_2^2}{2m_W^2}J^\dagger_\mu J^\mu
      =-\frac{4G_F}{\sqrt2}J^\dagger_\mu J^\mu,\qquad
                   G_F=\frac{1}{\sqrt2\,v^2}
\end{equation}
at tree level. One cross term lets a muon decay to an electron and two neutral particles. The lifetime gives $G_F=1.1663788(7)\,10^{-5}\GeV^{-2}$ in the MuLan determination \cite{mf}. The corresponding scale $(\sqrt2G_F)^{-1/2}$ is $246.22\GeV$. The weak coupling has cancelled. A low-energy clock can fix a scale while leaving the strength of the elementary vertex undetermined.

The running $v$ in \eqref{eq:fixed} has a different definition. Inserting that whole set of running parameters into the tree formulas gives $80.85,92.23,131.27\GeV$ for the $W,Z$ and unmixed radial entries expressed as masses. Physical pole masses also involve the energy dependence of the quantum propagators.

\section{From a field to a trajectory}\label{s:particlemotion}
\index{Lorentz force}

For a heavy wave packet in a slowly varying electromagnetic field take a local spinor solution $\psi=a(x)\exp(-\ii S(x)/\hbar)$. Temporarily restore $\hbar$ in the kinetic term. Neglecting $\hbar\partial a$ compared with the phase gradient gives
\[
     (\gamma^\mu\pi_\mu-m)a=0,\qquad
                 \pi_\mu=\partial_\mu S-eq A_\mu .
\]
Here $q$ is the particle's electric charge in units of $e$. Multiplication by $\gamma^\nu\pi_\nu+m$ gives the mass shell $\pi^\mu\pi_\mu=m^2$. Along a future-directed ray with proper time $\tau$ define $\dd x^\mu/\dd\tau=u^\mu=\pi^\mu/m$. For constant mass,
\[
 \pi^\nu\partial_\nu\pi_\mu
  =\tfrac12\partial_\mu(\pi^2)
      +\pi^\nu(\partial_\nu\pi_\mu-\partial_\mu\pi_\nu)
  =eqF_{\mu\nu}\pi^\nu .
\]
Dividing by $m$ gives the Lorentz force law
\begin{equation}\label{eq:Lorentz-force}
                   m\frac{\dd u^\mu}{\dd\tau}=eq F^\mu{}_\nu u^\nu .
\end{equation}
Antisymmetry preserves $u^2=1$. With a slowly varying real mass $m(x)>0$ the same derivation keeps the term $m\partial_\mu m$. Moving the derivative of $m$ from the left gives an extra transverse force $(\eta^{\mu\nu}-u^\mu u^\nu)\partial_\nu m$. Momentum can pass between the particle and a family field that sets its mass. The source in \eqref{eq:Smotion} is its counterpart in the field description.

\subsection{The spin that the ray leaves out}
\index{magnetic moment}

Take a time-independent magnetic field $\vect B=\nabla\times\vect A$, with $A_\mu=(0,-\vect A)$. In units $\hbar=1$ the Dirac Hamiltonian is $\calH=\gamma^0(m+\gamma^i\Pi_i)$ where $\vect\Pi=-\ii\nabla-eq\vect A$. Since $[\Pi_i,\Pi_j]=\ii eq\,\epsilon_{ijk}B_k$, the cross product in \eqref{eq:sigmadot} survives squaring,
\[
   \calH^2=m^2+\vect\Pi^2-eq\,\vect\Sigma\cdot\vect B,\qquad
                  \Sigma_i=\diag(\sigma_i,\sigma_i).
\]
On the positive branch at energies close to rest, expansion of the square root gives a spin energy $-(eq/m)\vect S\cdot\vect B$ for $\vect S=\vect\Sigma/2$. Thus the magnetic moment in units of $eq\vect S/(2m)$ is two before radiative corrections. The very matrices that changed the sign of a beam under a full turn have fixed the response of its spin, once minimal coupling is assumed.

\subsection{Where a ray ceases to be a good description}
\index{domain wall!localised mode}

Consider a real field $\phi$ on a line preserved by the scalar equations in family space with potential $\lambda(\phi^2-R^2)^2/4$, $\lambda>0$. A static plane wall depending on the perpendicular coordinate $z$ obeys $\phi''=\lambda(\phi^2-R^2)\phi$. Multiplication by $\phi'$ and use of the vacuum boundary conditions yield
\[
   \frac12\phi'^2=\frac{\lambda}{4}(\phi^2-R^2)^2,\quad
   \phi=R\tanh(kz),\quad k=R\sqrt{\lambda/2}.
\]
The energy per area is $\int\phi'^2\dd z=4kR^2/3$. This verifies the scalar equation in a decoupled sector. Stability against leaving the line depends on the transverse potential, a separate issue for discrete vacua \cite{fu}.

Let one Dirac channel couple to this profile so that its signed mass is $m_0+\Delta\tanh(kz)$, $\Delta>0$. Take $\psi=f(z)\chi(t,x,y)$, $\ii\gamma^3\chi=-\chi$ and $\ii\gamma^\alpha\partial_\alpha\chi=0$ along the wall. The Dirac equation gives $f'=-m(z)f$. Its solution is
\[
                f(z)=\mathcal N\,\ee^{-m_0z}\cosh(kz)^{-\Delta/k}.
\]
It is square integrable exactly when $|m_0|<\Delta$, by inspecting the two tails. At $m_0=0,\Delta=k$ one finds $\mathcal N=\sqrt{k/2}$. Precisely when the mass passes through zero, a new motion is possible along the interface \cite{callan}. A local rest-mass approximation would overlook it.

The mode on this wall lives in two space dimensions. The idea of using an interface to select a hand in three space dimensions will require an extra coordinate. Before introducing one, we have to construct a derivative on the crystal and learn which symmetries a choice of time can preserve.
\chapter{From Facets to Waves}\label{ch:facet}

A cube has three pairs of opposite faces. A centred finite difference can compare the fields on each pair to approximate a derivative. The first cell we shall use in four dimensions is a simplex. Its five faces have no opposite pairs at all. The correct question is whether the five outgoing normals can balance, and what quantity will replace the missing opposite face in a measurement of a wave.

We now work in Euclidean signature. The four coordinates have equal status and distinct points have positive squared separation. We will examine possible time directions by reflection. The use of Euclidean space here gives a precise finite problem about norms. A real time evolution will have to be justified separately.

\section{An arrangement of mirrors}\label{s:chambers}
\index{chamber}\index{lattice!short mirrors}

Recall the twenty-four short unit roots of \sect{s:triality},
\[
          \calS=\{\pm e_i\}_{i=1}^4\ \cup\
                 \{(\pm1,\pm1,\pm1,\pm1)/2\}.
\]
For each $n\in\calS$ draw all hyperplanes $n\cdot x=k$ with $k\in\Z$. There are twelve choices of unoriented normal. Translating by $\ell\in L$ preserves the arrangement since $\calS\subset L^*$. Reflecting across a mirror also preserves it. The linear part sends short roots to short roots and the shift is $2kn\in L$. A chamber is a connected component of the complement. One is
\begin{equation}\label{eq:chamber}
 x_1<1,\qquad x_2,x_3,x_4>0,\qquad x_1>x_2+x_3+x_4 .
\end{equation}
All four coordinates lie strictly between zero and one. Every signed sum with positive coefficient on $x_1$ lies strictly between zero and two. Thus no other mirror cuts its interior, and each of the five bounding faces lies on a mirror.

The vertices of the closed chamber are
\[
             0,\quad e_1+e_2,\quad e_1+e_3,\quad e_1+e_4,
                     \qquad e_1 .
\]
The first four lie in $L$, form a regular tetrahedron of edge $\sqrt2$ and carry the four different labels of $A$. The remaining apex, at distance one from them, is outside $L$. These facts explain the two natural kinds of face. The central face is the tetrahedron. Each outer face contains the apex and three vertices of the tetrahedron.

Across a face the reflected chamber is the immediate neighbour. An arbitrarily small perturbation of a segment joining two interiors avoids intersections of two mirrors. Crossing the successive faces shows that all chambers are congruent. The determinant of the four nonzero vertices has absolute value one, so a chamber has four-volume $1/4!=1/24$. The translation cell of $L$ has volume two. It contains forty-eight chambers with parts on opposite sides of its boundary identified.
\index{incentre}

The point equidistant from the five faces in \eqref{eq:chamber} and the outward unit normals are
\begin{equation}\label{eq:centre}
 \begin{split}
      c&=(5,1,1,1)/6,\\
      n_1&=e_1,\qquad n_j=-e_j\ (j=2,3,4),\qquad
      n_*=(-1,1,1,1)/2 .
 \end{split}
\end{equation}
The common distance is $1/6$. Putting a field at each incentre places it strictly on one side of every mirror. Among nonempty periodic arrangements avoiding all the mirrors and invariant under their reflections this uses the least possible number of points. Any occupied chamber forces all the others to be occupied. The incentres in \fig{ridges} give one minimal arrangement.

\plate{ridges}{A projection of one chamber and two perpendicular sections at triangular faces of codimension two. The open circle in the chamber is the incentre. Four interior points lie halfway to the tetrahedral vertices. On the right each black polygon joins incentres in succession. Coloured lines indicate the mirrors in that section.}

For neighbouring centres $c,d$ write $n_{cd}=3(d-c)$. It is the outward unit normal at $c$. The four outer normals are orthonormal, and $n_*=-\sum_i n_i/2$. Thus the unique positive weights up to scale giving balance are $w_{cd}=1$ on the outer faces and $2$ on the central one. The type agrees on both sides. We have
\begin{equation}\label{eq:balance}
  \sum_d w_{cd}=6,\qquad \sum_d w_{cd}n_{cd}=0,\qquad
  \sum_d w_{cd}n_{cd}n_{cd}^\trans=I+2n_*n_*^\trans .
\end{equation}
There is a preferred axis in one chamber. Averaging the last matrix over the forty-eight chambers gives $3I/2$ by signed permutations and trace. Isotropy appears one scale later than balance.

\section{Four paths across a face}\label{s:routes}
\index{route!four paths}\index{flux!polygon}

At each chamber use a common gauge frame and the four local corner labels. Under reflection with short normal $n$ the displacement of $x\in L$ is $2(k-n\cdot x)n\in2H$. Thus such reflections preserve each label. For the corner $v(c,a)$ of label $a$, a possible physical location of its amplitude is $x(c,a)=(c+v(c,a))/2$. Across the face the corresponding point is the reflected partner. The path joining the two points meets just that face. A route may be completed by short segments from and to the two centres, using their frames for its endpoints.

Assign independent matrices $V_{cd,a}\in G$ to these four routes, with inverse on reversal and transformation law \eqref{eq:gaugelink}. This is a new local choice. If all four paths coincide as transports, the familiar common link is recovered. Relative transports $V_{cd,a}V_{cd,b}^{-1}$ transform by conjugation at $c$ and can have their own cost. For the matter variables the normalised currents of \chapterref{ch:three} give
\begin{equation}\label{eq:routecurrent}
             j_c=JB\psi_c,\qquad
             q_c=\tfrac12\partial_1 j_c=B\psi_c,\qquad
             \bar q_c=\bar\psi_c B^\trans .
\end{equation}
Spin and charge indices are spectators to $B$. Only three independent columns are integrated even though four paths are available. The relation $\sum_a q_{ca}=0$ makes sense because the four fields use a common endpoint frame.

\subsection{How much area does one return test?}

A ridge is the triangular intersection of two facets. The angle in the plane normal to a ridge with two outer faces is $\pi/2$. For a central and an outer face their outward normals have dot product $-1/2$, so the interior angle is $\pi/3$. Successive reflections around a ridge therefore produce squares and regular hexagons of side $1/3$. The first ridge is a right triangle of legs one and the second is equilateral of side $\sqrt2$. The areas and multiplicities are collected in Table~\ref{tab:ridges}. With six pairs of outer facets per chamber there are $48\cdot6/4=72$ squares. With four central--outer pairs there are $48\cdot4/6=32$ hexagons.

\begin{table}[htbp]\centering
\caption{A polygon $f$ of the dual graph and its perpendicular ridge. The dimensionless weight $r_f$ is ridge area divided by polygon area.}\label{tab:ridges}
\begin{smalltable}
\begin{tabular}{@{}lcccc@{}}
\toprule
Polygon & Per cell & Ridge area & Polygon area & $r_f$\\
\midrule
Square & 72 & $1/2$ & $1/9$ & $9/2$\\
Hexagon & 32 & $\sqrt3/2$ & $\sqrt3/6$ & $3$\\
\bottomrule
\end{tabular}
\end{smalltable}
\end{table}

The weight ratio in the table has a dynamical justification. Let $d_1$ take oriented edge values to their sum around each oriented polygon. Write $J_f$ for its area bivector. An oriented rectangle spanned by $u,v$ has bivector $u\wedge v$ with components $u_\mu v_\nu-u_\nu v_\mu$, $\mu<\nu$. An arbitrary polygon can be triangulated and the half parallelogram bivectors added. The flux of a constant curvature $F$ is $J_f\cdot F$ by area integration. Let $J$ be the matrix of those rows and $r$ the diagonal matrix of weights.
\index{bivector}\index{flux!stationarity}

\begin{proposition}[A constant field across a cell]\label{prop:patch}
A constant infinitesimal curvature is stationary against every periodic edge correction for positive polygon weights constant on each of the two shapes if and only if $r_6/r_4=2/3$. For the weights of Table~\ref{tab:ridges},
\begin{equation}\label{eq:patch}
                       d_1^\trans rJ=0,\qquad J^\trans rJ=2I_6 .
\end{equation}
\end{proposition}
\begin{proof}
The first variation in an edge correction $u$ of $\norm{r^{1/2}(JF+d_1u)}^2$ vanishes at zero for every $F$ precisely when $d_1^\trans rJ=0$. Orient each polygon at an outer link to begin along that link. The three square contributions there are $n_i\wedge n_j/9$ for the other three outer normals. The hexagonal contribution is $n_i\wedge n_*/3$ by its area. Using balance, the weighted sum is
\[
               \left(-2r_4/9+r_6/3\right)n_i\wedge n_* .
\]
It vanishes exactly at the stated ratio. At the central link the four hexagons already sum to zero. Since the quadratic correction is nonnegative, stationarity is a minimum.

Independent coordinate sign flips make $J^\trans rJ$ diagonal in the six coordinate planes and permutations equate the six entries. The trace is
\[
            72\frac{9}{2}\frac1{81}
                    +32\cdot3\frac{3}{36}=12 .
\]
Division by six proves the second identity.
\end{proof}

The comparison uses identical common transport on all four routes, after reference to their endpoint frames. Sampling an already curved continuum field separately along four bent paths can give different fluxes. The choice of what counts as a common field belongs to the model.

\section{How many gauge fields propagate?}\label{s:gaugemodes}

For small rotations about the identity examine one normalised generator at a time. Let $X_{e,a}$ denote its real angle on edge $e$ and route $a$. Use positive coefficients $\beta,\kappa$ for polygon and comparison costs, with the same quadratic normalisation $x_i$ on each as in \eqref{eq:37ray}. The quadratic action for factor $i$ is
\begin{equation}\label{eq:g2lattice}
 S_i^{(2)}=\frac{x_i}{4}
 \left[\beta\sum_{f,a}r_f(d_1X_a)_f^2+
                \kappa\sum_{e,a<b}(X_{e,a}-X_{e,b})^2\right].
\end{equation}
At each edge the last sum equals $4\sum_a(X_{e,a}-\bar X_e)^2$, where $\bar X_e$ is the mean. Three relative differences have a strictly positive quadratic cost. This is a bound in edge coordinates. To infer a physical mass one would need a kinetic normalisation and a measured clock.

The common field is softer. A zero of \eqref{eq:g2lattice} must be the same on all four routes and have zero circulation on every polygon. In the infinite tiling any such field is a gradient. To verify path independence, deform one path between chamber interiors into another in $\R^4$. Each ordinary tangency to a mirror inserts or deletes a backtrack. A crossing of a ridge exchanges the two ways around its polygon. The two-dimensional deformation can be perturbed away from intersections of higher codimension. Hence the sum between fixed endpoints is unchanged. Choose a starting value and integrate the edge field to get $u(c)$.

For a wave with translation character $\xi(\ell)=\exp(\ii p\cdot\ell)$, the quantity $b_\ell=u(c+\ell)-\xi(\ell)u(c)$ is independent of $c$. Commuting two translations gives
\[
             (1-\xi(k)) b_\ell=(1-\xi(\ell)) b_k .
\]
If one phase differs from one, a constant shift of $u$ removes every $b_\ell$. Thus the wave is a gauge gradient. If all phases equal one, $b_\ell$ is additive. Subtracting a linear function leaves a periodic potential. Four slopes remain after quotienting by periodic gradients. Indeed the cell has forty-eight centres, $48\cdot5/2=120$ links and $104$ polygons. The ranks of the gradient $d_0$ and circulation $d_1$ at zero momentum are respectively $47$ and $120-47-4=69$.

To leading order in a slowly varying common field, \eqref{eq:patch} gives per translation volume two the density $\beta x_i\sum_{\mu<\nu}F_{\mu\nu}^2$. The factors are four routes, $1/4$ in the action, the factor two from $J^\trans rJ$ and division by volume two. No periodic correction can lower that order by Proposition~\ref{prop:patch}. Comparison with \sect{s:g2} gives
\begin{equation}\label{eq:kineticray}
                           p_i=2\beta x_i
\end{equation}
at tree level in lattice units. The four slopes therefore have the Maxwell kinetic form. They are the components of a potential. For a null plane wave in the limiting real-time equation the condition $p\cdot A=0$ and the identification $A\sim A+\lambda p$ leave two polarisations. The four routes have not produced four photons.
\index{photon!polarisations}

\section{One free spinor, then three}\label{s:Dchamber}
\index{Dirac operator!chambers}\index{Bloch wave}

Use Hermitian Euclidean spin matrices $\Gamma_j=\ii\gamma^j$ for $j=1,2,3$ and $\Gamma_4=\gamma^0$. Write $\Gamma(v)=\sum_\mu v_\mu\Gamma_\mu$ and $\Gamma_5=\Gamma_1\Gamma_2\Gamma_3\Gamma_4$. Then $\Gamma(v)^2=|v|^2 I$ and $\Gamma_5$ anticommutes with every $\Gamma_\mu$. Let a spinor on each centre hop by
\begin{equation}\label{eq:freeD}
               (Dq)_c=6q_c-\sum_{d\sim c}
                       w_{cd}\big(I-\Gamma(n_{cd})\big)q_d .
\end{equation}
The scalar difference and spin term have been given equal coefficients, making each spin hopping matrix twice a projection. The scalar term lifts large-momentum modes, the role of a Wilson term. For the free calculation all comparisons are identity matrices. A Wilson fermion with one spinor in each chamber of a mirror group was introduced by Cox \cite{cox}, who studies the $1152$ chambers of the group $F_4$ and remarks that the forty-eight chambers used here, with the same weights, also have a single light wave.

A Bloch wave has $q_c=\ee^{\ii p\cdot c}u_c$ with $u_{c+\ell}=u_c$ for $\ell\in L$. Use the actual displacement $d-c$ even when a neighbour is represented in another translation cell. In this basis \eqref{eq:freeD} becomes a matrix $D(p)$ of size $48\cdot4$.

\begin{theorem}[A single cone]\label{thm:freeD}
On the real momentum torus $\R^4/(2\pi L^*)$ the only zero of $D(p)$ is at $p=0$. The kernel consists of constant spinors. On eliminating the other cell modes, the small-momentum inverse propagator is
\begin{equation}\label{eq:slope}
                         S(p)=\tfrac{\ii}{2}\Gamma(p)+O(|p|^2).
\end{equation}
\end{theorem}
\begin{proof}
Reversing a link negates its spin term. The Hermitian part of the quadratic form is
\[
 \re\langle u,D(p)u\rangle=
 \tfrac12\sum_{c\bmod L}\sum_{d\sim c} w_{cd}
                       \norm{u_c-\ee^{\ii p\cdot(d-c)}u_d}^2 .
\]
A zero makes the full wave constant by connectivity. A nonzero constant requires all translation phases to be one. Conversely balance \eqref{eq:balance} makes every constant spinor a right and left zero vector at $p=0$.

Decompose into the normalised constant subspace and its orthogonal complement. Denote the four blocks by $D_{00},D_{01},D_{10},D_{11}$. At zero $D_{11}$ is invertible, since the kernel is known and the left kernel agrees. It stays invertible nearby. Solving the second block equation gives the effective first block, the Schur complement
\[
                       S=D_{00}-D_{01}D_{11}^{-1}D_{10} .
\]
Both off-diagonal blocks vanish at zero, so the subtracted term starts at quadratic order. Expand the phases to first order. The scalar term vanishes by balance. The spin term is $\ii/3$ times $\Gamma$ applied to the average of $\sum_d w_{cd}n_{cd}n_{cd}^\trans p$. This average is $3p/2$ as found after \eqref{eq:balance}, giving \eqref{eq:slope}.
\end{proof}
\index{Schur complement}

For the three-component field of \eqref{eq:routecurrent} primitive translation by $\ell$ shifts the label by $[\ell]$. The wave with nontrivial character $\chi_b$ can be written
\[
   q_{c,a}=\tfrac12\chi_b(a)\,\ee^{\ii(p-K_b)\cdot c}u_c ,
                      \qquad b\in A\setminus\{0\} .
\]
Upon simultaneous translation of $c$ and $a$ the multiplier is $\ee^{\ii p\cdot\ell}$, by \eqref{eq:K}. The three label vectors are orthonormal, obey the zero-sum rule and span it. In this basis the blocks are precisely $D(p-K_b)$. There are exactly three real zeros, with equal first derivatives in their local coordinates. Each zero so far describes a Dirac spinor. A chiral particle still needs a mechanism for retaining the appropriate half.

\section{How well is rotation symmetry protected?}\label{s:protection}
\index{rotational symmetry!after family breaking}

Imagine that a mass matrix now distinguishes every mark. A field that depends on the four labels but carries no further directional information cannot break a point rotation fixing every label. Let $K^+$ be the proper part of this kernel on $A$. From Proposition~\ref{prop:independent} it has $1152/(6\cdot2)=96$ elements, since a single sign reversal fixes $A$. This group already enforces isotropy of several leading kinetic terms.

Every even sign change and every double transposition of coordinates belongs to $K^+$. A rank-two coefficient on four-vectors invariant under all even sign changes is diagonal. For distinct indices change just one of their signs and a third sign. The double transpositions then equate the four diagonal entries. It follows that a scalar kinetic term uses the Euclidean metric, and that a spinor term linear in momentum and of vector type uses the same contraction. The coefficients in family space may be matrices.

For a gauge field we need the corresponding result on two-forms. The even sign changes allow mixing between a coordinate plane and only itself or its complementary plane. A double transposition exchanges the two planes. Orient each complementary pair using the Hodge star $*$, which takes an oriented plane to its orthogonal complement with the total orientation fixed. In the paired basis $(u,*u)$ the real symmetric invariant form on each pair has equal diagonal entries. It is diagonal on $u\pm *u$. There remain three coefficients for each sign.

To compare them use \eqref{eq:half-reflection} followed by a sign reversal on coordinate one. This is a proper element of $K^+$. Its image of $e_1\wedge e_2$ has no $12$ or $34$ component, and has four entries of absolute value $1/2$ on the other planes. With the complementary orientations, one must also test whether the same transformation mixes each of the two star sectors. The following calculation does so directly. Denote the transformation by $T$. In four dimensions the matrix $T$ fixes the two-plane perpendicular to $e_1,\one$ and rotates their span through $2\pi/3$ up to orientation. On either star sector its matrix permutes the three paired axes up to signs, as can be checked by applying it to
\[
             e_1\wedge e_i\ \pm\ *(e_1\wedge e_i),
                           \qquad i=2,3,4 .
\]
For example $T(e_1\wedge e_2)=(e_{13}+e_{14}+e_{23}+e_{24})/2$ with $e_{ij}=e_i\wedge e_j$. Its sum with its star is $e_{14}+e_{23}$, its difference $e_{13}+e_{24}$. Cyclically permuting $2,3,4$ commutes with $T$ and gives the other images. Hence in either sector the three coefficients agree. Only $|F|^2$ and $F\cdot *F$ survive, the second a topological density at this order. A background which transforms also under $K^+$ can invalidate this protection.
\index{Hodge star}

\subsection{A correction that depends on direction}

There are already direction-sensitive scalar terms with four derivatives. To see one without a character table, weight the roots by a nonzero character $a$ and form
\[
 C_a(p)=\sum_{r\in\calR}\chi_a([r])(r\cdot p)^4,\quad
 T_a=\sum_{ij\ {\rm paired\ in}\ a}p_i^2p_j^2,\quad T=\sum_{i<j}p_i^2p_j^2 .
\]
For a fixed $ij$ the four sign choices sum to $4(p_i^4+p_j^4+6p_i^2p_j^2)$. The two pairs of the selected matching have positive sign, the other four negative. Thus
\begin{equation}\label{eq:angular}
 C_a=-4|p|^4+Q_a,\qquad Q_a=16(3T_a-T),\qquad \sum_{a\ne0}Q_a=0 .
\end{equation}
On the unit circle in the $12$ plane these angular terms are $8\sin^2(2\theta)$ for the first matching and $-4\sin^2(2\theta)$ for each of the others. The axial zeros in \fig{anisotropy} conceal the whole effect.

\plate[.9]{anisotropy}{Two ways of plotting the angular terms $Q_a$ in \eqref{eq:angular}. The radial plot at left displays absolute values. The last two matchings coincide in this section and have the opposite sign to the first.}

These are \emph{all} the possibilities at degree four. Even sign changes force the exponents in each monomial to have the same parity. Double transpositions then leave just the span of $\sum p_i^4$, the three $T_a$ and $p_1p_2p_3p_4$. Invariance equates the values at $e_1$ and its two images under the rotation just used. The images have absolute components $1/2$ and opposite products. This kills the product coefficient and imposes one further independent condition. The three surviving dimensions are exhausted by $|p|^4,Q_1,Q_2$, invariant by their root construction and independent by evaluation on the axes and two pair bisectors. Dynamics must still set their coefficients.

\subsection{A comparison at fixed spatial momentum}

There is a concrete scale for this effect in the scalar nearest-neighbour model of \eqref{eq:shell1}. Restore a length $\ell$ per lattice unit. Expanding each cosine as a sum over signed roots gives
\[
  \frac{8+F(K_a+\ell p)}{2\ell^2}
       =p^2+\frac{\ell^2}{48}C_a(p)+O(\ell^4 |p|^6),
\]
where $p^2=\sum_\mu p_\mu^2$. The quartic is a polynomial and can also be evaluated at complex momentum. Continue $p_4$ to $\ii E$ and choose the spatial vector $k(1,1,0)/\sqrt2$. At the leading zero $E^2=k^2$, the three values of $T_a/k^4$ are $1/4,-1/2,-1/2$. The term $-4(p^2)^2$ vanishes and the three $Q_a/k^4$ are $24,-12,-12$. Therefore the locations of the continued zeros satisfy
\begin{equation}\label{eq:tilt}
    E_a^2=k^2+\ell^2 k^4\,\delta_a+O(\ell^4 k^6),\qquad
            (\delta_1,\delta_2,\delta_3)=(1/2,-1/4,-1/4).
\end{equation}
Substitution of the leading energy into the quartic is legitimate since the correction to it enters only two orders later. Averaging the three squared frequencies at this order removes the effect entirely. The expansion compares zeros of a specified analytic function. To turn the zeros into particle energies one would need a positive time evolution with the corresponding poles and their residues. The distinction will become essential for the spinors.

The balanced chamber has answered a kinematic question. There is one common low gauge field per generator and, in the free spin problem, one Dirac cone for each nonzero character. Whether the corresponding amplitudes can be given positive probabilities, and whether the unwanted hand can depart without taking its partner with it, are questions about quantum states.
\partpage{The Quantum Surface}{mirror-grid}{Which side of the mirror owns an amplitude that lives on the mirror itself?}{The two-dimensional diagram illustrates a choice we can also make in four dimensions. Put amplitudes at the vertices of a triangular tiling and some lie on the mirror. Put them at the centres of the triangles and the mirror cuts bonds instead. A test of positivity will distinguish these choices. We shall then ask whether the same mirror can detect a change of frame at the edge of an extra dimension.}
\chapter{The Price of Chirality}\label{ch:reflection}

A classical normal mode can be tested by displacing the system and watching it return. For a quantum particle, finding a zero of a wave operator is only part of the task. The associated state must have a nonnegative squared norm. Moreover the operation which turns a prepared state into a bra, against which a second preparation can be tested, must be compatible with time evolution. An algebraic projection that keeps one handedness need not preserve these requirements.

This chapter develops a test in Euclidean coordinates where the calculations can be made on a finite set of points. It will tell us why putting spinors on the sites of $D_4$ is delicate and why moving to the open chambers was worth the expense of forty-eight points in a cell.

\section{How a Euclidean measurement becomes a norm}\label{s:reflection}
\index{reflection positivity}\index{transfer operator}

Take a unit normal $n$ as a candidate time direction and let $\theta$ reflect in $n\cdot x=0$. Write $\Theta$ for reflection of a field expression followed by complex conjugation and reversal of product order. For an ordinary scalar this means $(\Theta F)(\phi)=\overline{F(\phi\circ\theta)}$. Given a Euclidean expectation $\langle\cdot\rangle$ define
\begin{equation}\label{eq:OS}
                  (F,G)_+=\langle(\Theta F)G\rangle ,
                  \qquad (F,F)_+\geq0
\end{equation}
on preparations supported in the positive half. The inequality for every allowed $F$ is reflection positivity \cite{os,ose}. The choice of observables at the interface is part of the test.

Ordinary positivity of a probability density alone is insufficient. Let two real Gaussian coordinates on the two sides have variances one and covariance $-1/2$. The two covariance eigenvalues are $1/2,3/2$, so the probability density exists and is symmetric under exchange. The reflected norm of the positive coordinate is $-1/2$. A theorem about a positive integral and a theorem about \eqref{eq:OS} answer different questions.

If \eqref{eq:OS} holds, polarising the form gives a Hermitian inner product up to null vectors. The Cauchy--Schwarz inequality follows by applying positivity to $F+\lambda G$ and minimising over $\lambda$. In particular a null vector is orthogonal to everything. Quotient by these vectors and complete to get a Hilbert space.

Let a translation $\tau$ advance by $2n$ in lattice units and preserve the expectation. Suppose reflection also holds at the parallel plane of height one, and that positive translations preserve the chosen half algebra. Then $(\tau F,G)_+=(F,\tau G)_+$ by translation invariance and $\theta\tau=\tau^{-1}\theta$. Also $ (F,\tau F)_+\geq0$ by reflection about the intervening plane applied to $\tau F$. Here we write the same symbols for operations on points and on their fields.

\begin{lemma}[From two mirrors to a contraction]\label{lem:contraction}
Suppose additionally that $a_j=(F,\tau^j F)_+$ is bounded in $j$ for each local preparation. The translation induces a positive self-adjoint contraction $T$ on the completed space.
\end{lemma}
\begin{proof}
We have $a_{2j}=\norm{\tau^jF}_+^2$ and $a_{2j}^2\leq a_0a_{4j}$. If $a_0=0$ this proves that $\tau F$ is null. Otherwise iteration gives
\[
                a_2\leq a_0^{1-2^{-k}}a_{2^{k+1}}^{2^{-k}}.
\]
The right side has upper limit at most $a_0$ by boundedness. Thus the induced translation has norm at most one. A bounded symmetric operator on the full completion is self-adjoint. The intervening mirror gives positivity.
\end{proof}

If a two-unit step lasts $\delta t$, the operator $-\log T/\delta t$ is a nonnegative Hamiltonian by spectral calculus on the orthogonal complement of $\ker T$. Its exponential $\exp(-\ii tH)$ is unitary there. The kernel requires care. A vector completely erased by one Euclidean step cannot be assigned a finite energy this way. Nor has one reconstructed continuous spacetime rotations, locality in real time or a continuum limit by constructing this one operator.

For a preparation $F$ its moments consequently have the form
\begin{equation}\label{eq:moments}
       a_j=\int_0^1 t^j\,\dd\mu_F(t), \qquad
       a_j^2\leq a_{j-1}a_{j+1}\quad (j\geq1),
\end{equation}
with $\mu_F$ a finite positive measure, the squared spectral components of $F$. The inequality is Cauchy--Schwarz applied to $t^{(j-1)/2},t^{(j+1)/2}$. This representation has a useful consequence. Strict positivity of \emph{any} positive-order moment implies that every positive-order moment is strictly positive.
\index{spectral measure}\index{logarithmic convexity}

\section{An alternating scalar wave}\label{s:scalarpos}

For the simplest check take the inverse covariance $m^2+8+F(p)$ of \eqref{eq:shell1}, $m>0$, and select $n=e_4$. At fixed spatial momentum $q$ put $c_i=\cos q_i$. The remaining dependence on $t=p_4$ is $A+B\cos t$ with
\[
        A=m^2+8+4\sum_{1\leq i<j\leq3} c_i c_j,\qquad
        B=4\sum_{i=1}^3 c_i .
\]
The lower bound $m^2$ gives $A>|B|$. Write $d=\sqrt{A^2-B^2}$ and $r=-B/(A+d)$. Then $|r|<1$ and
\begin{equation}\label{eq:scalarcov}
   C_k(q)=\int_{-\pi}^{\pi}\frac{\ee^{\ii kt}}{A+B\cos t}
                         \frac{\dd t}{2\pi}=\frac{r^{|k|}}{d}.
\end{equation}
Multiplying the proposed Fourier series by $A+B\cos t$ verifies it directly. At $k\ne0$ the neighbouring coefficients cancel by $B(1+r^2)+2Ar=0$, and at zero $A+Br=d$. The formula includes $B=0$ with $r^0=1$.

For sources on positive integer layers, reflection gives the sum of indices. Hence
\[
       \sum_{j,k>0}\overline f_j\, C_{j+k}(q)f_k
                 =\frac1d\left|\sum_{j>0} r^j f_j\right|^2 .
\]
The one-particle norm is nonnegative even when $r<0$. For centred Gaussian fields, subtract contractions on each side by expanding the generating function $\exp(f\phi-\langle(f\phi)^2\rangle/2)$. The expectation of two such exponentials contains only cross contractions. Expanding it shows that degree $k$ pairs with degree $k$ by the symmetric $k$-fold tensor power of the displayed positive form, with a positive factorial. This proves positivity on polynomials after integrating spatial momenta.

On $L$ the representatives $q$ and $q+\pi(1,1,1)$ differ on layer $j$ by $(-1)^j$ because of even parity. This is exactly the change made by $r\mapsto-r$. The pure normal displacement belonging to $L$ is $2e_4$, and its multiplier is $r^2$. Insisting on a one-layer translation at fixed spatial position would introduce an operation unavailable on this lattice.

\section{Fermions as a finite algebra}\label{s:Grassmann}
\index{Grassmann variable}\index{Berezin integral}

To describe a finite number of fermionic variables use an algebra generated by symbols $f_i$ with $f_i f_j=-f_j f_i$. In particular $f_i^2=0$. Monomials in increasing order form a basis, including the empty product one. The integral is the linear functional which extracts the coefficient of the ordered product of all generators. Choosing another order can change its sign. The definition of reflection must therefore include an orientation for the integral.

In a number-conserving Gaussian problem the columns $q$ and rows $\bar q$ are independent generators. The bar is a name for the second set until an adjoint is specified. The integral of $\exp(-\bar qDq)$, with orientation giving one for $D=I$, is $\det D$. To see the sign, the only nonzero top contributions choose every row and column once. The permutation of column indices gives its parity by anticommutation, and the factorial of the exponential cancels the orderings of the even pairs. An insertion $q_i\bar q_j$ has normalised expectation $(D^{-1})_{ij}$ when $D$ is invertible, by differentiating the determinant and reordering the two variables.

Split the independent generators into a list $f$ and its reflected partners $\Theta f$, where $\Theta$ is antilinear, reverses products and squares to one. Let $F_{\rm top}$ be the ordered top product in the first list. Assign integral one to $(\Theta F_{\rm top})F_{\rm top}$. In particular
\begin{equation}\label{eq:cones}
      [(\Theta f)f][(\Theta g)g]=(\Theta(fg))fg
\end{equation}
for individual odd generators, since two interchanges are required. The same identity holds for homogeneous polynomials and follows by linear expansion for sums of these reflected products. A sum of terms $(\Theta F_i)F_i$ with nonnegative coefficients therefore remains a sum of the same kind under multiplication. We shall use homogeneous factors whenever there are Grassmann signs.

Suppose that an even quadratic action separates into $S_++\Theta S_++S_\times$ and that its cross term has the form
\begin{equation}\label{eq:cross}
                   -S_\times=\sum_{a,b}(\Theta f_a) C_{ab} f_b,
                          \qquad C=C^\dagger .
\end{equation}
The sign refers to the weight $\exp(-S)$. Such coupling matrices provide a particularly transparent test \cite{jj}.

\begin{lemma}[The crossing test]\label{lem:cross}
For all-polynomial reflection positivity of the unnormalised integral, $C\geq0$ is necessary and sufficient. If the test is only on even polynomials and the length of $f$ is even, all nonzero eigenvalues of $C$ must still have one sign.
\end{lemma}
\begin{proof}
A unitary change of the list and the conjugate change on its partners preserve the top orientation. Diagonalise $C$, with eigenvalues $\lambda_i$ and new variables $f_i$. The crossing exponential is
\[
                        \prod_i[1+\lambda_i(\Theta f_i)f_i].
\]
If all $\lambda_i$ are nonnegative then \eqref{eq:cones} makes the integral with a preparation $F$ a sum of squares of absolute values of top coefficients of $F\exp(-S_+)$ times selected monomials. This is sufficient.

Conversely choose $F=\exp(S_+)$ times a top monomial with generator $i$ omitted. The two half weights cancel and the only missing pair must be supplied by the crossing exponential. The integral is $\lambda_i$. Omitting two different generators instead gives $\lambda_i\lambda_j$ and uses an even preparation when the half has even size. Opposite signs of two nonzero eigenvalues would give a negative norm even in that restricted test.
\end{proof}

\section{An obstruction at the sites}\label{s:stop}
\index{reflection positivity!split sites}

Place the same finite spin and internal fibre at every site of an additive lattice invariant under reflection $\theta$ in a plane through zero. Suppose the possible normal coordinates are $\delta\Z$. Take a translation-invariant Gaussian action of finite range, restricted to arbitrarily large symmetric open regions,
\[
                 S=\sum_{x,r}\bar q_x D_r q_{x+r}.
\]
For a Hermitian involution $R$ define
\begin{equation}\label{eq:OSspin}
 \Theta q_x=(\bar q_{\theta x}R)^\trans,\qquad
 \Theta\bar q_x=(R q_{\theta x})^\trans,\qquad
 D_{-\theta r}=R D_r^\dagger R .
\end{equation}
The last identity is reflection invariance by reordering the reflected bilinear. Set $P_\pm=(I\pm R)/2$ for this section. The positive half contains all generators strictly above the plane. On each plane site it contains the independent components of $P_-q$ and $\bar qP_+$. The others are their reflected partners. This is the \emph{split-site prescription}. We require the test on even polynomials in a half with an even number of generators. The plane convention will be crucial.

Ordering the crossing terms as in \eqref{eq:cross} gives two diagonal sectors on future positions $x,y$,
\begin{equation}\label{eq:blocks}
              C^q_{xy}=-R D_{y-\theta x},\qquad
              C^{\bar q}_{xy}=(D_{\theta x-y}R)^\trans .
\end{equation}
For the second, moving the reflected $q$ to the left of the barred field gives the extra minus sign cancelling that of $-S$. On the plane restrict the first sector by $P_-$ and the second by $P_+^\trans$.

\begin{lemma}[The last two layers]\label{lem:layer}
Put $h(r)=n\cdot r/\delta$. Under the split-site test a nonzero hop satisfies $|h|\leq2$. For $\sigma=\pm1$,
\begin{align}
 h=2\sigma &\ \Longrightarrow\ D_r=P_\sigma D_rP_\sigma,\nonumber\\
 h=\sigma  &\ \Longrightarrow\ P_{-\sigma}D_rP_{-\sigma}=0 .
                                                     \label{eq:weaklayer}
\end{align}
The straight coefficient $D_{2\sigma\delta n}$ is Hermitian semidefinite. If it vanishes then every hop of height $2\sigma$ vanishes and at height $\sigma$ one has $D_r=P_\sigma D_rP_\sigma$.
\end{lemma}
\begin{proof}
A semidefinite matrix whose quadratic form vanishes on a vector kills the vector, by diagonalisation. Thus a zero diagonal block kills its whole row and column. By Lemma~\ref{lem:cross} we can apply this to \eqref{eq:blocks}, whatever the common sign.

Take the first sector. If the largest positive hop height $h$ were at least three, layer $h-1$ would have zero diagonal since $2(h-1)>h$. Against layer one this would kill every height-$h$ coefficient. Indeed choose $x$ at height $h-1$ and put $y=r+\theta x$. The required sites occur in a large enough region. This contradiction proves the height bound.

Layer two now has zero diagonal. Its rows and columns against the plane annihilate $D_rP_-$ and $P_-D_r$ at height two. The straight displacement $2\delta n$ belongs to the lattice by subtracting a layer-one point's reflection. The layer-one diagonal is $-D_{2\delta n}$ by the support just proved. It is semidefinite and zero on $P_-$. The row against the plane gives $P_-D_rP_-=0$ at height one. If the full diagonal vanishes, both the row and column against the plane vanish, giving support only on $P_+$, and every layer-one to layer-one entry disappears. These entries cover all height-two coefficients. In the barred sector the transposed formula reverses height and interchanges the two projections, proving the remaining cases.
\end{proof}

\begin{theorem}[Two inclined clocks]\label{thm:stop}
Suppose two split-site tests hold with the same layer spacing $\delta$, for normals $m,n$ with $m\cdot n=1/2$. Every nonzero hop is tangent to both mirrors. The two spin involutions may be chosen independently.
\end{theorem}
\begin{proof}
Indicate the normal on each projector. The straight step $r=2\sigma\delta m$ has coefficient $B=D_r$ supported on $P_{m,\sigma}$. It is Hermitian semidefinite. Its height for $n$ is $\sigma$, so $P_{n,-\sigma}B P_{n,-\sigma}=0$. Semidefiniteness makes $B$ supported also on $P_{n,\sigma}$. Reflect and reverse in $n$. Equation \eqref{eq:OSspin} gives
\[
    D_{-\theta_n r}=R_n B^\dagger R_n=B,\qquad
                     -\theta_n r=2\sigma\delta(n-m).
\]
The new step has height $-\sigma$ for $m$, as in \fig{inclined} for $\sigma=1$. Its compression to $P_{m,\sigma}$ must vanish by \eqref{eq:weaklayer}. Thus $B=0$. Interchanging the normals removes the other straight steps. The stronger last conclusion of Lemma~\ref{lem:layer} now applies in both directions.

\plate[.93]{inclined}{Normal coordinates of a straight step in the two layer systems. Reflecting and reversing preserves the matrix of the step in the proof, yet takes the heights from $(2,1)$ to $(-1,1)$.}

For a remaining step of heights $(h,k)$ with $h,k=\pm1$, reflection and reversal in $m$ gives $w=-\theta_m r$ of heights $(h,h-k)$. Its coefficient is $D_r^\dagger$ by the strong support condition. If $k=-h$, height two is forbidden. If $k=h$, then $w$ is tangent to the second mirror and the coefficient still has support on $P_{n,k}$. Reflecting and reversing in $n$ gives $D_{-w}=D_r$, now at first height $-h$, incompatible with support on $P_{m,h}$. A step of heights $(h,0)$ with $h=\pm1$ goes to $(h,h)$ by the first operation. Interchanging the roles covers $(0,k)$. Only $(0,0)$ remains.
\end{proof}

Every coordinate axis has the partner $\one/2$ among the short normals of $L$, with common spacing one. Imposing all twelve tests on the sites leaves just an onsite term. This is a restriction on a specific finite-range Gaussian, observable algebra and division of boundary components. It would be unjustified to apply it to a test performed only after the plane fields had been integrated out, or to an action coupling several inequivalent types of sites.

\begin{corollary}[How short can a tail be?]%
Allow\label{cor:tail} arbitrarily long hops and retain the tests on all symmetric finite restrictions. The two-clock obstruction still holds if, on both normals $n$ and for each sign $\sigma$,
\[
                 \liminf_{j\to\infty}
                   \normop{D_{2\sigma j\delta n}}^{1/j}=0 .
\]
\end{corollary}
\begin{proof}
For $j\geq1$ let $a_j$ be the absolute diagonal quadratic form of the first block in \eqref{eq:blocks} at layer $j$ on a fixed unit vector. Its entry depends only on the straight step $2j\delta n$. For $j\geq2$ take two sites in layers $j-1,j+1$ with identical tangential position. They exist since $2\delta n$ is a lattice vector. The off-diagonal coupling between these sites is exactly the diagonal coupling at layer $j$. Semidefiniteness in a sufficiently large box yields $a_j^2\leq a_{j-1}a_{j+1}$.

Any positive $a_j$ with $j\geq2$ would force positive subsequent terms with nondecreasing ratios, giving an exponential lower bound. Thus every diagonal block from layer two onwards vanishes, by polarisation. Its entire row vanishes as well. Pairing those rows with layer one removes all positive heights above two. The barred block removes negative heights below $-2$. The two preceding proofs now apply unchanged, even for long tangential hops.
\end{proof}

\subsection{How large can a first step be?}

Ordinary exponential decay leaves a quantitative restriction. Use $R_u=-\Gamma(u)$ for $u=m,n$ as above. Write $d=\normop{D_0}$ and assume $\limsup_j\normop{D_{2j\delta u}}^{1/(2j)}\le\rho<1$ on both normals. For a hop $r$ of height one in both directions,
\[
       (1-\sqrt3/2)\normop{D_r}^2\le8d^2(\rho+\rho^2).
\]
Every nearest hop on $L$ admits such a pair, one signed axis and one half-sign normal.

Indeed put $P_u=(I-R_u)/2$. For unit $v=P_uv$ the convexity proof starts at $j=1$ since layer zero is available. If $a_1>0$, then $a_j\ge a_0(a_1/a_0)^j$, so $a_1\le d\rho^2$. Pairing layers zero and one gives $\normop{P_u D_r P_u}\le d\rho$ for any hop of $u$-height one.

Set $B=D_{2\delta m}$, $C=\pm R_mB\ge0$ by the layer-one diagonal and $Q=I-P_m$. Thus $\normop{P_m C P_m}\le d\rho^2$. For unit $v=P_nv$ we have $|v^\dagger Bv|\le d\rho$ since $B$ has second height one. Taking the real part cancels the mixed terms of $R_m C$, giving
\[
        (Qv)^\dagger C(Qv)\le d\rho+d\rho^2\norm{P_m v}^2.
\]
The Clifford identity $R_mR_n+R_nR_m=I$ gives $QP_nQ=Q/4$ and $P_n Q P_n=P_n/4$. Thus $Qv$ ranges over the sphere of radius $1/2$ in $\im Q$ and $\normop{QCQ}\le4d\rho+3d\rho^2$. The bounds add for $\normop C$, since $C=C^{1/2}(Q+P_m)C^{1/2}$.

Pairing the plane with unrestricted layer one now gives $\normop{P_mD_r}^2\le d\normop B$. Use the same estimate for $n$ and add. Since $(R_m+R_n)^2=3I$, $P_m+P_n\ge(1-\sqrt3/2)I$, proving the claim.

\section{A mirror that cuts a bond}\label{s:mirrorbond}
\index{reflection positivity!open chambers}

The obstruction used a row of the interaction matrix that began on a mirror. For the open chambers of \chapterref{ch:facet} no independent spinor lies there. The only centre bonds cut by it are normal and join reflected partners. Put $R=-\Gamma(n)$ for the normal pointing into the chosen half. The Clifford identity
\[
             \Gamma(n)\Gamma(v)\Gamma(n)=-\Gamma(\theta v)
\]
verifies reflection invariance including tangential directions. A crossing of weight $w$ in \eqref{eq:freeD} contributes the two matrices
\[
                 w(I-\Gamma(n)),\qquad w(I+\Gamma(n))^\trans
\]
to \eqref{eq:blocks}. Both are positive semidefinite because the eigenvalues of $\Gamma(n)$ are $\pm1$. The crossing lemma applies to all polynomials and every short mirror. In the zero-sum subspace of the four marks this calculation simply occurs three times.

For a finite symmetric open region keep the full diagonal six and set fields outside to zero. The Hermitian part of the free operator is strictly positive by the sum of bond squares in Theorem~\ref{thm:freeD}. A vector constant across every bond including those leading to the exterior must vanish. With an additional mass $m\geq0$ we have $D_m^\dagger=\Gamma_5D_m\Gamma_5$, where $D_m=D+mI$. Its determinant is real and cannot cross zero as $m$ is reduced from a large positive value. The reflected orientation agrees with the determinant orientation here. This can be seen with only positive diagonal terms present, when the two halves factor into conjugate integrals. Normalisation is strictly positive.

For the free infinite lattice first take $m>0$. Inverse norms in every open box are bounded by $1/m$. Restrict the infinite solution of a compact source to the box. Its residual near the boundary is bounded by the norm of the omitted tail times a uniform hopping bound. It tends to zero, proving local convergence. As $m\downarrow0$ the cone estimate \eqref{eq:slope} bounds the inverse near zero by a constant times $1/(m+|p|)$. Indeed the leading block has smallest singular value $\sqrt{m^2+|p|^2/4}$, and the quadratic remainder is uniformly smaller near zero. Away from the cone compactness suffices. The resulting integrable bound in four dimensions passes the reflected inequalities to the massless limit for every fixed polynomial.

The price of this repair can be read from the free operator. The scalar term that controlled the zero set commutes with $\Gamma_5$, while the spin derivative anticommutes. Projecting each propagating spinor to one eigenspace of $\Gamma_5$ would discard the term that did the work of lifting other modes in a chiral kinetic pairing. Our construction has so far given a positive Dirac system. The next step moves the selection of a hand from a single site to one end of a chain.
\chapter{One Edge of an Extra Dimension}\label{ch:edge}

Set the momentum to zero and take a spinor constant across the forty-eight chambers. The layer operator $D$ annihilates it. Now write down $N$ copies of this problem in a row. At each copy let the equation for the negative hand ask for the value one place to its right. Let the equation for the positive hand ask for the value one place to its left. End the row without identifying the two ends.

Every negative component except the first is required to vanish. Every positive component except the last is required to vanish. A measurement confined to the first place sees precisely one hand of a zero mode. Can this argument survive a small momentum, and does it accidentally describe several particles elsewhere in momentum space?

The row is an internal coordinate. No distance in the laboratory has been assigned to it. Its use to separate chiralities is the domain-wall construction \cite{shamir,neu,kn}. We need to examine it for the particular five-neighbour geometry of this book.
\index{domain-wall fermion}\index{chirality!separation at ends}

\section{An open recurrence}\label{s:recurrence}

In this chapter let $J=\Gamma_5$, $P_\pm=(I\pm J)/2$ and use $D$ of \eqref{eq:freeD}, with the spinor label on each copy suppressed. The letter $J$ here refers solely to spin. Put
\begin{align}
  (\calK_{N,0}\psi)_s&=D\psi_s-P_-\psi_{s+1}-P_+\psi_{s-1},
                                   \qquad 1\leq s\leq N,\label{eq:wall}\\
  q&=P_-\psi_1+P_+\psi_N,\qquad
  \bar q=\bar\psi_1P_++\bar\psi_NP_- .\label{eq:wallq}
\end{align}
Set the exterior values to zero. For one species $q$ collects the two coloured ends of \fig{wall}. Its two components will be separated again before coupling one surface to matter. Adding $m\bar q q$ defines $\calK_{N,m}$ for $0\leq m\leq1$. Here $m$ controls the bond joining the ends and is dimensionless.

\plate[.9]{wall}{Action of the shifts in \eqref{eq:wall} on a column with six layers. Arrows run from a variable to the equation in which it occurs. The two coloured variables are missing from the shifts. The vertical strokes recall the common operator $D$ at each layer.}

All the added terms act at the same spacetime point. Reflection interchanges $P_+$ and $P_-$ by conjugation with $\Gamma(n)$. Reversed order then interchanges the terms going up and down the row. The reflected adjoint of $P_-\psi_1$ uses only $\bar\psi_1P_+$. The proof at the end of \chapterref{ch:reflection} therefore gives positive reflected \emph{unnormalised} integrals in open symmetric regions for every $N$. To divide by a partition function and take a limit we need more.

\section{Elimination of the interior}\label{s:eliminate}
\index{Cayley transform}\index{endpoint covariance}

The layer operator is accretive, meaning $\re D=(D+D^\dagger)/2\geq0$, and $D^\dagger=JDJ$. Define
\begin{equation}\label{eq:H}
                  Z=(D-I)(D+I)^{-1},\qquad H=JZ .
\end{equation}
The two properties imply that $H$ is Hermitian and $\normop H\leq1$. Indeed $\norm{(D+I)x}^2-\norm{(D-I)x}^2=4\re(x^\dagger Dx)$. The plus sign in the denominator thus guarantees invertibility even on the constant spinor.

In the order $(+,-)$ write $\psi_s=(u_s,v_s)$ and
\[
        D=\begin{pmatrix}B_0&C\\-C^\dagger&B_0\end{pmatrix},
                        \qquad B_0\geq0 .
\]
This follows because the spin-independent part is the scalar Laplacian and the other part anticommutes with $J$. Initially take $B_0>0$. Solving first for $u_s$ and then for $v_{s+1}$ gives
\[
 \binom{u_s}{v_{s+1}}=T\binom{u_{s-1}}{v_s},\qquad
 T=\begin{pmatrix}
 B_0^{-1}&-B_0^{-1}C\\
 -C^\dagger B_0^{-1}&B_0+C^\dagger B_0^{-1}C
 \end{pmatrix}.
\]
The lower Schur complement equals $B_0$, so $T$ is positive definite. Multiplying $I\pm H$ on the right by $D+I$ gives triangular matrices and shows that $T=(I-H)(I+H)^{-1}$. This transfer runs along the internal coordinate. A physical time translation will be constructed separately.

The scalar function describing $N$ steps is
\begin{equation}\label{eq:eN}
 e_N(x)=\frac{(1+x)^N-(1-x)^N}{(1+x)^N+(1-x)^N},\qquad
 d_N=\tfrac12(I+J e_N(H)).
\end{equation}
For $|x|<1$ the fraction is $\tanh(N\,\mathrm{arctanh}\,x)$. It has well-defined values $\pm1$ at $\pm1$. Define $d_{N,m}=mI+(1-m)d_N$.

\begin{proposition}[The two factors]\label{prop:wallratio}
At fixed layer operator the endpoint covariance and determinant satisfy
\begin{align}
 S_{N,m}=\langle q\bar q\rangle
       &=d_{N,m}^{-1}(I-d_N),\label{eq:wallS}\\
 \det\calK_{N,m}&=\det\calK_{N,1}\,\det d_{N,m}.\label{eq:ratio}
\end{align}
The first identity holds when the inverse exists. For $m>0$ the determinant in position space is strictly positive and $\normop{m S_{N,m}}\leq1$.
\end{proposition}
\begin{proof}
A source $\bar q\eta$ in the exponential shifts the boundary values to $u_0=\eta_+-m u_N$ and $v_{N+1}=\eta_- -m v_1$. Put $Y=T^N$ and solve for $q=(u_N,v_1)$. The recurrence reads
\[
    [(I+mY)P_+-(Y+mI)P_-]q=(Y P_+-P_-)\eta .
\]
Use $e_N(H)=(I-Y)(I+Y)^{-1}$. The bracket on the left equals $(I+Y)Jd_{N,m}$ and the factor on the right equals $(I+Y)J(I-d_N)$. This gives \eqref{eq:wallS}.

At $m=1$ the strip is antiperiodic in its internal coordinate. Fourier transformation gives the blocks
\begin{equation}\label{eq:closed}
           D-\cos\omega+\ii J\sin\omega,\qquad
                         \omega=(2j+1)\pi/N .
\end{equation}
Left multiplication by $J$ gives a Hermitian matrix shifted by $\ii\sin\omega$. The only possible zero of the sine here is at $\pi$, with invertible block $D+I$. Opposite angles yield conjugate determinants and $\det(D+I)>0$ by accretivity and $J$-Hermiticity. Changing $m$ from one gives the determinant multiplier $\det[I+(m-1)S_{N,1}]$ by $\det(I+AB)=\det(I+BA)$. It is $\det d_{N,m}$.

Since $\normop{e_N(H)}\leq1$, we have $\re d_{N,m}\geq mI$ and $\normop{I-d_N}\leq1$. The covariance bound follows. The determinant of $d_{N,m}$ is real by $J$-Hermiticity and positive by continuity from $m=1$. Adding a scalar to $B_0$ and sending it to zero extends the identities to the semidefinite case.
\end{proof}

A fixed-background propagator loses the first determinant in \eqref{eq:ratio}. Making that background dynamical gives the determinant a physical role. Dividing by a field-dependent function would call for a fresh proof of positivity.

\section{The twelve clocks of the free theory}\label{s:freeOS}
\index{reflection positivity!free endpoint}\index{matrix sign function}

We take three limits in sequence. Hold $m>0$ and $N$ fixed and exhaust the lattice by open regions symmetric about a chosen mirror. For any compact source the operators $D$ converge strongly to the full operator under zero extension. Their norms are uniformly bounded by a row and column estimate. The inverse identity for $I+D$, whose inverse norm is at most one, gives strong convergence for $Z$. Polynomial approximation of $e_N$ on $[-1,1]$ and the bound on $d_{N,m}^{-1}$ transfer the convergence to \eqref{eq:wallS}. The same reasoning applies to a parallel mirror one unit away by using a different exhaustion. All fixed polynomials in the endpoints have limits because the Gaussian rule expresses them as finite sums of products of covariance entries.

Next send $N$ to infinity. Theorem~\ref{thm:gap} in \apx{app:free} proves a uniform lower bound $3/8$ on the least singular value of $D-I$. In particular
\[
  \begin{gathered}
  |H|\geq hI,\qquad h=3/19,\\
  \normop{e_N(H)-\sgn H}\leq2\left(\frac{1-h}{1+h}\right)^N.
  \end{gathered}
\]
Indeed $H^{-1}=[I+2(D-I)^{-1}]J$ has norm at most $1+16/3$. Dividing both parts of \eqref{eq:eN} by the larger power gives the second bound. Put
\begin{equation}\label{eq:Db}
 V=J\sgn H,\quad D_{\rm b}=I+V,\quad d=D_{\rm b}/2,\quad
 d_m=mI+(1-m)d .
\end{equation}
The covariance $S_m=d_m^{-1}(I-d)$ retains the reflected inequalities. Compare the free overlap construction on another lattice \cite{ku}.

The symbol $\sgn H$ is real analytic in momentum. Write it as the difference of the two spectral projections, using a contour integral of the resolvent around each separated component. The contours remain valid under a small complex change at each real momentum. By compactness, Fourier coefficients decay exponentially, as is seen by a small shift of the integration contour. The same applies to $S_m$ at fixed $m>0$. This argument for locality uses the gap in the layer problem \cite{hjl}. It is compatible with a diverging correlation length when $m$ goes to zero.
\index{locality!spectral gap}

For any of the twelve short directions, translation through $2n$ now has the properties of Lemma~\ref{lem:contraction}. Boundedness follows from a finite Wick sum and the norm bound on the covariance. Thus the translation gives a positive contraction. We have secured twelve possible choices of clock before assuming anything about how many particles there are. In \sect{s:linelemma} those clocks enter the proof of Proposition~\ref{prop:onepole}. If $d$ were singular at a momentum with $\exp(2\ii n\cdot p)\ne1$, its singularity would have to spread along the line in direction $n$. The possible directions force an open set of singularities, impossible by analyticity and an invertible example. The four remaining momentum classes are checked algebraically. Only the constant spinors at zero survive. With one further matrix check even the four axial clocks suffice.

\subsection{Taking away the end mass}

Let $U$ insert a constant spinor, with entries $1/\sqrt{48}$ in the chamber index. At zero its range reduces $D$, $Z$ and $V$. On this space $D=0$, $Z=V=-I$. Differentiating $Z=I-2(D+I)^{-1}$ gives a compressed derivative twice that in \eqref{eq:slope}, hence $\ii\Gamma(p)$ in direction $p$. This derivative is anti-Hermitian. Consequently the derivative of $Z^\dagger Z$ between constants is zero. In the polar decomposition $Z=V|Z|$ the factor $|Z|$ has vanishing derivative on that block, since differentiating its square there doubles the derivative. The Schur complement $S(p)$ of $D_{\rm b}(p)$ on the constant spinors therefore has the expansion
\begin{equation}\label{eq:wallpole}
                  S(p)=\ii\Gamma(p)+O(|p|^2) .
\end{equation}
Both couplings to the eliminated space vanish at zero and enter only quadratically.

Since $V$ is unitary, $d$ is normal with $\re d=d^\dagger d$, and
\[
              d_m^\dagger d_m=m^2I+(1-m^2)d^\dagger d .
\]
Block inversion of \eqref{eq:wallpole} bounds $\normop{d^{-1}}$ by a constant times $1/|p|$ near zero. We thus have an integrable majorant for $S_m$ independent of $0<m\leq1/2$. The last limit $m\downarrow0$ exists on every compact test and preserves reflection positivity. The fields $q/\sqrt2,\bar q/\sqrt2$ have covariance
\begin{equation}\label{eq:Gwall}
                     G=D_{\rm b}^{-1}-\tfrac12 I .
\end{equation}
The subtracted term is a contact. Its coefficient is fixed by the recurrence.

\section{A hand with a positive residue}\label{s:residue}
\index{Ginsparg--Wilson relation}\index{residue!Weyl pole}

The identities $V^\dagger=JVJ$ and $V^\dagger V=I$ give
\begin{equation}\label{eq:GW}
          JD_{\rm b}+D_{\rm b}J=D_{\rm b}JD_{\rm b},\qquad
                            JG+GJ=0 .
\end{equation}
The first is the Ginsparg--Wilson relation \cite{gw}. Multiplication on both sides by the inverse gives the second, including exactly the contact in \eqref{eq:Gwall}. Restricting to $P_-q$ and $\bar qP_+$ preserves the reflected algebra and selects $P_- G P_+$. Only the first layer occurs in these fields.

To see the particle carried by this pairing, work in the centre phase convention of \chapterref{ch:facet}. Close to zero
\[
       A(p)=(U^\dagger G(p)U)^{-1}
            =S(p)(I-S(p)/2)^{-1}=\ii\Gamma(v(p)) .
\]
Here is a justification of the final vector form. The analytic $A$ anticommutes with $J$, so in the basis of ordered products of distinct $\Gamma_\mu$ it contains only degrees one and three. Inversion of the chamber centres gives $A(-p)=JA(p)J$. Also $C_{\rm s}A(p)^\trans C_{\rm s}^{-1}=A(-p)$, where $C_{\rm s}=\Gamma_2\Gamma_4$ in our representation. Indeed $C_{\rm s}\Gamma_\mu^\trans C_{\rm s}^{-1}=-\Gamma_\mu$. Reversing each bond in the transpose gives the asserted identity on $D$, hence on its rational transform and unitary polar factor by uniqueness. The constants are invariant under the centre permutation. A degree $r$ acquires the transpose sign $(-1)^{r(r+1)/2}$, excluding degree three. Finally $J$-Hermiticity makes $v$ real for real momentum. We obtain $v(p)=p+O(|p|^3)$ by oddness.

Let $p=(\vect k,p_4)$ with $\vect k$ small and nonzero. Reflection of the fourth coordinate makes $v_4$ odd in $p_4$ and the three other components even. Put $F=v\cdot v$ with no complex conjugation. This is analytic in $p_4^2$, with derivative one at the origin. Its nearby zero is $p_4^2=-E^2$ with $E=|\vect k|+O(|\vect k|^3)$ by the implicit function theorem. At $p_4=\ii E$ write $v_4=\ii\lambda$ and $Z_0=\partial_{p_4^2}F$. Then $\lambda=|\vect v|>0$ and $Z_0=1+O(|\vect k|^2)$. Place the adjoint matrix on the left. The residue of $-\ii\Gamma_4\Gamma(v)/F$ in the positive-time Fourier integral contributes
\begin{equation}\label{eq:weylres}
        \frac{\lambda}{E Z_0}\,\ee^{-Et}
            \frac{I-\ii\Gamma_4\Gamma(\widehat{\vect v},0)}2 .
\end{equation}
We used $\partial_{p_4}F=2\ii E Z_0$ at the pole. The matrix multiplying the positive scalar is a projector. It commutes with $J$ and has rank one on each chiral block. For the reflected column ordering the matrix is transposed after conjugation by $\Gamma_4$, since moving $\bar q$ past $q$ cancels the sign in $R=-\Gamma_4$. Both operations preserve positivity and rank on the corresponding hand. The scalar prefactor tends to one. Thus one hand carries a single helicity at this positive energy. The physical units of the limiting cone agree with those of \chapterref{ch:spinor} after the choice of a common conversion between space and time.

\subsection{Which adjoint survives the projection?}

An alternative left variable obeys $\widehat P\Psi=\Psi$ and $\bar\Psi P_+=\bar\Psi$ with
\[
        \widehat P=\tfrac12(I+\sgn H)=P_-+\tfrac12 JD_{\rm b},
                         \qquad D_{\rm b}\widehat P=P_+D_{\rm b}.
\]
It has free mixed covariance $D_{\rm b}^{-1}P_+$. Its negative component gives exactly the first-end pairing above. Its positive component gives only $P_+/2$ times a same-point delta. A preparation in the strict positive half can be reduced to the measured algebra as follows. In each monomial contract every positive component of $\Psi$ with a distinct $\bar\Psi$ in the monomial, sum with the fermionic signs and discard terms with leftover positive components. Keep all other variables. The delta cannot join opposite sides. Wick expansion against a reflected measured test therefore gives precisely the pairing of the reduced polynomial. Pulling back the measured inner product by this reduction defines a positive pairing on such preparations. A positive component alone creates a null state but can contribute within a product. This is a statement about the free labelled correlations. A momentum-dependent projector in a fluctuating background brings an additional measure problem.

\section{An integer and its limitations}\label{s:winding}
\index{Chern character}\index{chirality!winding number}

We can recover the family count by another calculation. Let
\[
    H_M=J(D-MI)(2I+D-MI)^{-1}
\]
and let $P_M$ project on its positive spectrum. At $M=1$ this is $\widehat P$. Use a periodic cell basis, with phases only on translations between cells, to define an ordinary matrix function on the momentum torus. Orient the torus by physical momentum. For one internal label consider the integral
\begin{equation}\label{eq:chern}
   \nu(P_M)=\frac{1}{2(2\pi\ii)^2}
       \int_{\mathbb T^4}\tr P_M(\dd P_M)^4 .
\end{equation}
The differentials multiply as exterior forms, so exchanging two momentum differentials changes their sign. The integrand is closed wherever the projector is smooth. Differentiating $P_M^2=P_M$ shows that $\dd P_M$ exchanges image and kernel, and an odd number of exchanges has zero trace. Stokes' theorem thus gives invariance under any deformation preserving the gap. This is the integral of the second Chern character. We can compute its value here without a general integrality theorem.

For $M<0$ shrink $D$ continuously to zero. Accretivity keeps the gap open and the constant projection has integral zero. Up to $M=1$ the only crossing is at $p=0,M=0$ by Theorem~\ref{thm:gap}. In an orthonormal basis transported smoothly from the spin kernel, the leading block of $H_M$ there is
\[
                 \tfrac14 J(\ii\Gamma(p)-2MI) .
\]
Indeed the derivative of $D$ on the kernel is \eqref{eq:slope} and the denominator equals two. Derivatives of the basis drop out against the kernel. A frame on a small ball can be obtained by projecting the four kernel vectors onto the low spectral space and orthonormalising. The remaining positive subspace extends across the ball and adds no flux. More explicitly, on the small sphere the change of frame for the block decomposition can be contracted by evaluating the frame along radii towards the origin. The quadratic error can be scaled to zero by the linear gap.

Write $X_j=\ii J\Gamma_j$ and $X_5=-J$. On the unit sphere of $(p,2M)$ the model projector is $(I+\sum x_j X_j)/2$. The five matrices anticommute, have square one and ordered product $-I$. Their alternating trace gives
\[
    \tr P(\dd P)^4=-\frac{4\cdot4!}{2^5}\,\dd\Omega_4
                  =-3\,\dd\Omega_4 .
\]
Here $\dd\Omega_4$ is the outward oriented unit volume form on the sphere. Its integral is $8\pi^2/3$, obtained by evaluating the five-dimensional Gaussian integral in polar coordinates. Stokes' theorem on the momentum cylinder with this small ball removed gives $\nu(P_1)=1$.

The three nonconstant characters of the four marks translate the location of the crossing without reversing its orientation. Traces add over the three blocks, giving $\nu=3$ for one charge line. This signed count would have missed any extra pair of opposite signs. It complements the exclusion of extra free poles and gives no count of light states in an interacting vacuum.

\section{What a complete first layer feels}\label{s:fullsurface}
\index{endpoint covariance!full surface}

An interaction on layer one may use all its components. A final elimination identifies the covariance it sees. Denote by $e_s$ the insertion into layer $s$. With $e_N$ now an insertion when written without an argument, define
\[
 B_N=e_1P_++e_NP_-,\quad C_N=P_-e_1^\dagger+P_+e_N^\dagger,\quad
 G_N=(\calK_{N,0}+B_N C_N)^{-1}.
\]
This is the closed inverse at mass one. By \eqref{eq:wallS}, $I-C_NG_N B_N=d_N$. Reopening the link gives the full first-layer inverse
\begin{align}
 E_N=e_1^\dagger\calK_{N,0}^{-1}e_1
    &=A_N+B_N'd_N^{-1} C_N',\label{eq:EN}\\
 A_N=e_1^\dagger G_N e_1,\qquad
 B_N'&=e_1^\dagger G_N B_N,\qquad C_N'=C_NG_N e_1 .\notag
\end{align}
Multiplication by $\calK_{N,0}$ verifies the rank update on the full inverse before restriction. The formula applies away from zero modes.

In the free infinite spatial system the closed blocks \eqref{eq:closed} are uniformly invertible even if the internal angle is allowed to be continuous. The only new case is $\omega=0$, settled by the bound on $D-I$. Their inverses are analytic in a uniform strip in $\omega$ and in a neighbourhood of real momenta. It follows that $A_N,B_N',C_N'$ tend exponentially to analytic limits $A,B',C'$. Indeed a discrete average at antiperiodic angles adds to a Fourier coefficient its images at separations differing by $jN$ with signs $(-1)^j$. At the seam the nearest image of $N-1$ is $-1$, with a minus sign. All more distant images are exponentially small.

On the constants at zero the closed operator consists simply of two signed shifts. Inverting them gives $B'(0)U=UP_-$ and $U^\dagger C'(0)=P_+U^\dagger$. Combining these identities with \eqref{eq:wallpole} yields the entire singular part
\begin{equation}\label{eq:fullpole}
      E(p)=A+B'd^{-1} C'
           =2UP_-(\ii\Gamma(p))^{-1}P_+U^\dagger+O(1) .
\end{equation}
The entire pole has rank two per internal label. Measuring the negative hand and dividing each field by $\sqrt2$ gives the earlier residue. No second singular hand is hidden on this layer.

Eliminate layers two through $N$ directly in \eqref{eq:wall}. The remaining inverse is
\[
  E_N^{-1}=D-P_- E_{N-1}P_+=D-P_- d_{N-1}^{-1}P_+ \qquad(N>1).
\]
The second equality uses \eqref{eq:wallS} on the shorter strip, since both selected components are at its first end. At a nonzero momentum the scalar Laplacian is strictly positive, so $\normop H<1$ and every finite $d_N$ is invertible. Passing to the limit at this momentum gives the useful identity
\begin{equation}\label{eq:Eseam}
                         E^{-1}=D-P_- d^{-1}P_+ .
\end{equation}
The pole of the returning term will matter as much as the pole of $E$.

\subsection{How much curvature can the gap tolerate?}\label{s:gaugemargin}
\index{locality!weak curvature}

Use the same unitary links at all depths, reversed by adjunction and commuting with spin. Small curvature need not give small links in a global frame.

\begin{proposition}[A uniform neighbourhood]\label{prop:smallcurv}
On the infinite crystal let every square and hexagon holonomy differ from identity in operator norm by at most $10^{-6}$. Then $\|(D_U-I)\psi\|\ge\|\psi\|/6$, $|H_U|\ge I/13$ and $\sgn H_U$ is exponentially local.
\end{proposition}
\begin{proof}
For all hops touching a cube of half-width $R=64$ transport a frame from its centre along straight segments, following the chambers crossed. Perturb all endpoints generically within their chambers so each short hop still crosses only its own face and has length below $1/2$. Sweep each resulting triangle from the two long sides to the short one. Each interior crossing of mirrors changes the transport by one conjugated square or hexagon. Backtracking cancels.

For each of the $\binom{12}2$ pairs of mirror families plot the two normal coordinates of the triangle. Crossings are integer points. Take the larger coordinate change along one long side as horizontal. This side has slope of magnitude at most one. The third vertex lies less than one unit vertically from its line since each short displacement component is below $1/2$. Thus every vertical slice contains at most one integer point. The horizontal span is below $2R+2$ by the half-diagonal of the cube. Hence each link in this local frame differs from identity by at most $b=66(2R+3)10^{-6}$. The free gap on fields supported in the cube loses at most $12b$ by the off-diagonal row and column norm sums.

Translate the product of four copies of $R^{-1/2}\cos(\pi t/(2R))$ on $[-R,R]$, zero outside, to each centre $z\in\R^4$. Call it $f_z$. Its squared integral in $z$ at any site is one. Across a hop its difference has norm at most $\pi/(6R)$ in $z$ by integration along length $1/3$, since the four partial derivatives are orthogonal with norm $\pi/(2R)$. Apply the local estimate to $f_z\psi$, commute $f_z$ past $D_U$ and take the joint norm in sites and $z$. The same row and column sums give
\[
  \|(D_U-I)\psi\|\ge(3/8-12b-2\pi/R)\|\psi\|>\|\psi\|/6 .
\]
The adjoint obeys the same bound by $J$-Hermiticity. Thus the inverse exists and the earlier inverse identity gives the gap for $H_U$.

On fixed contours enclosing its two spectral intervals separately, $A=(z-H_U)(D_U+I)=z(D_U+I)-J(D_U-I)$ has uniformly bounded norm and inverse. Expand $(A^\dagger A)^{-1}$ geometrically after scaling by a common upper bound. Each power extends the range by at most two and the tail decreases geometrically. Multiplication by $A^\dagger$ and $D_U+I$ gives the resolvent and hence the stated decay.
\end{proof}
The estimate says nothing about the frequency of such fields under an interacting law. At finite depth the other hand still exists. Can we let a gauge field fluctuate at one end and retain the positive inner product?
\chapter{The Interacting Surface}\label{ch:surface}

There is a choice to be made at the first link of the chain. If the gauge field acts all the way down the chain, adding another layer changes the weight assigned to the gauge field, even when the experiment never leaves the first layer. If the gauge field acts only at the surface, then a particle returning from the interior can compare the surface transport with an independent, flat one. The second prescription allows us to sum the entire interior exactly. It also introduces a new physical comparison.

We shall develop the second prescription. It gives a finite integral with fluctuating colour, weak and central transports, a scalar doublet, the chiral couplings and a test of reflected norms. In the next two chapters we shall ask whether the comparison it has introduced can disappear from the physics.

\section{The volume of a tetrahedron}\label{s:radii}
\index{tetrahedron!radial deformation}\index{attachment to the free layers}

Put a real radius $r_x$ on each original vertex $x\in L$. Give the radii independent uniform reference laws on an interval $[a,b]$ with $0<a<b<\infty$. Neighbouring chambers sharing a vertex use the same radius. In a chamber $c$ read the four radii in label order and move the vertices $2b_i$ of the reference tetrahedron to $2r_i b_i$. The linear part of this affine map and its volume ratio are
\begin{equation}\label{eq:Fr}
   F_c=B^\trans\diag(r_i)B,\qquad
   \ell_c=\det F_c=\tfrac14\sum_{j=1}^4\prod_{i\ne j} r_i .
\end{equation}
To verify the first identity centre both lists of vertices. By \eqref{eq:B} the centring operator is $BB^\trans$. Left multiplication of the new list by this operator gives $2BF_c$, as required. For the determinant, expand in triples of rows. The square of every maximal minor of $B$ is $1/4$, since the complementary column of the orthogonal completion is $\one/2$. This proves the second identity. In particular $aI\leq F_c\leq bI$ and $a^3\leq\ell_c\leq b^3$.

\plate[.94]{radii}{A tetrahedron before and after the four displacements of \eqref{eq:Fr}. The origin of the rays stays fixed. The centre of mass generally moves, and the change of oriented volume is independent of that translation.}

For the deformation in \fig{radii} a linear coupling at each end of a local mass pairing can sample $F_c$ twice. A coupling measuring the volume available to the entire triplet can sample $\ell_c$ once. We adopt these two laws. They relate two sectors to the same four variables, while allowing them to respond differently. For equal radii $r$ the respective factors are $r^2$ and $r^3$. Geometry gives this difference after the choice of what each coupling measures.

\section{A finite action}\label{s:oneaction}
\index{action!microscopic}\index{Haar measure}

Work on a torus of side $M=2^m\geq4$ with $24 M^4$ chambers. Bosons are periodic and the spinors change sign on winding around \emph{each} of the four axes. A seam denotes the chosen location of this sign. It can be moved by changing the signs of fields in a slab. The open chain has depth $N\geq2$. Use the group and charged space
\[
 G=\GG,\qquad
 \rho=\Lambda^2\C^5\oplus(\C^5)^*\oplus\C .
\]
This is the choice with a sterile component in \sect{s:spin16}. There are $3\cdot16$ internal entries for each four-component spinor, with the three supplied by the tetrahedral differences.

\subsection{Transport and an external frame}
\index{frame!independent flat transport}

Write $f$ for a face shared by chambers $c,d$. Give each end of each of the four routes a group element $V_{cfi}$. Use the normalised Haar measure, the probability measure invariant under left and right multiplication on the compact group. It can here be obtained from the volume of the bi-invariant trace metric, normalised by total volume. All half links are initially independent. In moving coordinates set
\begin{equation}\label{eq:routes}
   W_{cd,i}=V_{cfi}V_{dfi}^\dagger,\qquad
   R_{cd}=\sum_i P_i\otimes \rho(W_{cd,i}),\qquad P_i=b_i b_i^\trans .
\end{equation}
The $P_i$ are rank-one positive matrices with eigenvalue $3/4$ on their respective lines. They sum to $I_3$. None separately is an orthogonal projector. The stack of four maps $b_i^\trans\otimes\rho(V_{cfi})^\dagger$ is an isometry at $c$, and $R_{cd}$ is its adjoint times the analogous stack at $d$. In particular $\normop{R_{cd}}\leq1$.

If physical components are wanted, introduce an independent frame $h_c\in G$ at each centre. Physical transport is $h_c W_{cd,i} h_d^\dagger$ at the surface and $h_ch_d^\dagger$ elsewhere. A local change of basis acts on the left of $h_c$. In the moving coordinates of \eqref{eq:routes} the frame integrals then give one. This statement exhibits a local redundancy and also a possible observable. The trace of $W_{cd,i}$ compares a surface route with the return through the flat frame. It is invariant under that redundancy. A theory with only an ordinary link field would require a closed path to form such a trace. We will examine this distinction quantitatively.

\subsection{Quadratic terms and the five pairings}

Let $D_0$ be the free chamber operator. At layer one use
\begin{equation}\label{eq:DW}
    (D_W)_{cc}=6I,\qquad
    (D_W)_{cd}=-w_{cd}\big(I-\Gamma(n_{cd})\big)\otimes R_{cd}
\end{equation}
on neighbours, with seam signs understood. At later layers keep $D_0$. Write $L_r=\diag_c(\ell_c)$ acting trivially on the other indices. With $L_1=L_r$ and $L_s=I$ for $s>1$ the complete quadratic hopping is
\begin{align}
 S_{\rm hop}={}&\bar\psi_1 D_W\psi_1+
          \sum_{s=2}^N\bar\psi_sD_0\psi_s\notag\\
    &-\sum_{s=1}^{N-1}\big(
     \bar\psi_s L_s P_-\psi_{s+1}
     +\bar\psi_{s+1}L_s P_+\psi_s\big).\label{eq:shop}
\end{align}
Every adjoint in $R_{cd}$ is reversed on reversing the route. The two chiral projectors $P_\pm$ in \eqref{eq:shop} act on spin.

Take a scalar doublet $H_c$ with reference probability proportional to
\[
       \exp\big(-m_H^2|H_c|^2-\lambda|H_c|^4\big)\,\dd^4 H_c,
                       \qquad \lambda>0,\quad m_H^2\in\R .
\]
The weak block of $W$ acts on this doublet by $\rho_H(W)$. In the left convention of Table~\ref{tab:charges} use the fields
$\chi=P_-\psi_1/\sqrt2$ and $\bar\chi=\bar\psi_1P_+/\sqrt2$. The interaction $S_Y$ consists of the five local pairings
\begin{equation}\label{eq:SY}
  Q u^c H,\quad Q d^c H^*,\quad L e^c H^*,\quad L N^c H,
                         \quad \tfrac12 N^c N^c
\end{equation}
and their conjugates. Each pair of spin columns is contracted by $\epsilon=\ii\sigma_2$. Contract colour against its dual and contract a pair of weak doublets by $\epsilon$, or a doublet against a dual by the identity. Hypercharges sum to zero. The family matrix between spinors is $F_c^\trans Y_f F_c$ for $f=u,d,e,\nu$, and $F_c^\trans M_N F_c$ with $M_N=M_N^\trans$ for the last term. The coefficient matrices are finite inputs.

For precision the conjugate of $\chi_a^\alpha\epsilon_{\alpha\beta}\chi_b^\beta$ uses $\bar\chi_b^\beta\epsilon_{\alpha\beta}^*\bar\chi_a^\alpha$ with reversed order and complex conjugation of the remaining factors. In our spin basis each off-diagonal block of $\Gamma(n)$ has the form $n_4I\pm\ii\sum_j n_j\sigma_j$ with determinant one. Hence it preserves $\epsilon$. The conjugate prescription makes this interaction the same for every reflected adjoint. The two minus signs in the field reflection cancel.

\subsection{The cost of a return}

Denote by $W_{p,i}$ the ordered product around an elementary polygon $p$ using label $i$. Let $\calC_{\square},\calC_{\rm hex},\calC_{\rm rel}$ be costs of the form
\begin{equation}\label{eq:charcost}
   \calC(W)=\sum_\lambda a_\lambda
        \left(\dim\lambda-\re\tr_\lambda W\right),
                              \qquad a_\lambda\geq0 ,
\end{equation}
for a finite list of unitary representations. The vector and quadrupole costs of \eqref{eq:Czeta} have this form, since $h_1=(3-\chi_1)/2$ and $h_2=(5-\chi_2)/10$ with the corresponding characters. We will use the respective $\zeta$ values $1,5/8,0$ as one definite prescription. They agree at quadratic order with $x$ in \eqref{eq:37ray}. The choice $5-\re\tr_{\mathbf5}W$ throughout gives a useful comparison with $x=(1,1,1)$. The finite-angle prescription is an added part of the hypothesis.

For $t,\kappa\geq0$ and $\beta>0$ the bosonic cost beyond the product reference laws is
\begin{align}
 S_b={}&t\sum_{\langle cd\rangle,i} w_{cd}
             |H_c-\rho_H(W_{cd,i})H_d|^2\notag\\
       &+\kappa\sum_{\langle cd\rangle,\,i<j}
               \calC_{\rm rel}(W_{cd,i}W_{cd,j}^{-1})\notag\\
       &+\beta\sum_{p,i} r_p \calC_p(W_{p,i}) .\label{eq:boscost}
\end{align}
Take each link and polygon once. The geometric factors $r_p=9/2,3$ are those of Table~\ref{tab:ridges}. They have no dependence on the fluctuating vertex radii.

\section{Putting spin around a square}\label{s:spinloop}
\index{magnetic moment!square insertion}\index{reflection positivity!spin interaction}

The four ordinary normals through a chamber are orthonormal. Their six pairs therefore give a complete set of area directions. There is a way to include a spin coupling to each of these areas while retaining the two cuts of a square as tests of positivity.

For an oriented square in the $n,u$ plane define $S_p=-\ii\Gamma(n)\Gamma(u)$. Exchanging the order of the normals reverses its sign. It is Hermitian since the two spin matrices anticommute. Use Hermitian generators $T_A$ with $\tr_{\mathbf5}T_AT_B=\delta_{AB}/2$. Write $x_A$ for the entry of $x$ in their gauge sector and $T_A^\rho$ for the matter generator. With $\psi=\psi_1$ set
\begin{align}
  \calJ_c^A(p)&=\bar\psi_c(S_p\otimes I_3\otimes T_A^\rho)\psi_c ,
                                                        \label{eq:magcur}\\
  \calE_c(p)&=\exp\left(\frac{\ii c_{\rm s}}\beta
                       \sum_A T_A\,\calJ_c^A(p)/x_A\right) .
                                                        \label{eq:spinrot}
\end{align}
Use the same current for all four routes, with the generators in \eqref{eq:spinrot} taken in the representation of the character being evaluated. The exponential terminates because each term in its argument has positive Grassmann degree. The inverse metric $1/x_A$ is invariant under the adjoint group, so the rotation transforms at the chamber at which it is inserted.

For each square replace the circuit in \eqref{eq:boscost} by
\begin{equation}\label{eq:spinword}
       \calE_1 W_{12,i}\calE_2 W_{23,i}
                     \calE_3 W_{34,i}\calE_4 W_{41,i}.
\end{equation}
Use half the trace of this word plus half the trace of its inverse for the real trace. Reversing the orientation inverts every insertion. The entries are even and commute, so cyclicity still holds. Denote by $S_{\rm s}$ the resulting \emph{change} of the square cost. In this way the bosonic square has been counted exactly once.

\plate[.94]{spin-square}{The two cuts of a square. The open discs on the cut are the ends of the two half paths. Each shaded half contains precisely two insertions, and the reflected path has the reversed matrix order.}

\subsection{The coefficient of a small flux}

To first order in a weak, constant commuting field $F^A(n,u)$ a square holonomy is $\exp(\ii\sum_A F^A(n,u)T_A/9)$, since the area is $1/9$. Differentiating its character cost at a corner in the direction $T_A$ gives $x_A F^A(n,u)/18$ to first order. This also follows by cyclicity from the trace expansion, without requiring the testing generator to commute with the field. Thus the four routes supply the following coefficient of a single $\calJ_c^A F^A$ in the action,
\begin{equation}\label{eq:cspin}
             4\cdot\frac{9\beta}2\cdot
                 \frac{x_A}{18}\cdot\frac{c_{\rm s}}{\beta x_A}
                        =c_{\rm s}.
\end{equation}
The value $c_{\rm s}=1/10$ will be of interest in a one-layer calculation. The construction of norms allows any fixed real $c_{\rm s}$. Even at flat links the action with $c_{\rm s}\ne0$ has terms containing four or more spinor variables. Its quadratic spinor operator at that background is unchanged.

There is a simple reason for keeping the whole rotation. For one angular component let the crossed weight be $W(\phi)=\exp(b\cos\phi)$ with $b>0$. If a pair of nilpotent insertions of opposite reflected sign translates the angle, the mixed coefficient, up to a positive square, is
\[
           -W''(\phi)=W(\phi)(b\cos\phi-b^2\sin^2\phi).
\]
Using only the linear variation of the action would leave the negative sine-square term. Its mean is negative. The complete expression has Fourier coefficients $k^2 I_{|k|}(b)\geq0$, as follows by expanding the two exponentials of $b\ee^{\pm\ii\phi}/2$. Here $I_{|k|}$ denotes their convolution coefficient at integer $k$. Each Fourier exponential of an angle difference is a product of a function and its conjugate on the two halves. Pointwise the mixed coefficient can still change sign.

\section{Cutting the full integral}\label{s:fullRP}

Let $\dd\mu$ be the product bosonic reference law above. The integral with an insertion $P$ is
\begin{equation}\label{eq:I}
 \calI_{M,N}(P)=\frac{1}{\det\calK^0_{N,0}}
  \int\dd\mu\,\dd\bar\psi\,\dd\psi\,
             P\,\ee^{-S_b-S_{\rm hop}-S_Y-S_{\rm s}} .
\end{equation}
The superscript $0$ denotes the fully free strip with unit first attachment in the same box and all internal copies present. Its determinant is strictly positive. In fact the antiperiodic twists make the scalar Laplacian positive definite, since a parallel constant would have to equal its negative on going round the box. In \eqref{eq:H} this implies $\normop H<1$ in finite volume. Thus $\normop{e_N(H)}<1$ and Proposition~\ref{prop:wallratio} extends to $m=0$ for this reference. The denominator is independent of every integration variable.

\begin{theorem}[Four directions]\label{thm:RPfull}
For each integral coordinate mirror, with the opposite cut on the torus, $\calI_{M,N}((\Theta P)P)\geq0$. A preparation may use the open half, the half links assigned to that side and bounded functions of the radii on the two cut planes. It may have polynomial growth in the scalar doublets.
\end{theorem}
\begin{proof}
A bond joining two centres crosses just its own face. An integral mirror cutting it is its perpendicular bisector. A polygon cut by this mirror lies in the normal plane of a ridge in the mirror. It has reflection as a symmetry with two opposite edges bisected. This follows by generating the polygon by the two face reflections through that ridge. There are no centres on the cut. For a coordinate mirror every corner label is preserved. Vertices of a chamber in one open half lie in its closure, which justifies treating the radii on the mirror as shared.

On Grassmann fields use \eqref{eq:OSspin} with $R=-\Gamma(\nu)$ for the normal into the positive side. With the half links absorbed into the isometry after \eqref{eq:routes}, the two hopping blocks in the reflected product are $w(I-\Gamma(\nu))$ and $w(I+\Gamma(\nu))^\trans$ on each route. They are nonnegative. At the opposite cut the inward direction changes sign. Put the antiperiodic seam there. Its minus sign cancels the reversal in the reflected blocks and interchanges the two spin projectors. All tangential seam signs occur in reflected pairs. Interior layer terms and \eqref{eq:SY} pair with their conjugates as described above.

For even matrices set $\calR X=(\Theta X)^\trans$. This reverses multiplication. For an ordinary link it gives the link on the reflected and reversed edge. Denote the linear reflection by $R_\nu$. The coefficient $A$ of a spinor bilinear becomes $\Gamma(\nu) A^\dagger \Gamma(\nu)$. The Clifford reflection identity applied twice gives
\[
 \Theta\calJ_c^A(p)=\calJ_{\theta c}^A(R_\nu p),\qquad
 \calR\calE_c(p)=\calE_{\theta c}(-R_\nu p).
\]
The minus comes from antilinearity acting on $\ii$. For either cut in \fig{spin-square}, $R_\nu p=-p$ as an orientation in its plane. Hence the positive half path $A$ of the word including both corner insertions has partner $\calR A$. In each representation
\[
               \tr(\calR A\, A)=\sum_{ij}\Theta(A_{ij}) A_{ij}.
\]
The inverse trace gives such a sum as well. This works also for an undecorated hexagon. For the route comparisons use the half products $V_{cfi}^\dagger V_{cfj}$ and their partners under the trace. The scalar cross coupling is a positive multiple of the real inner product of the real and imaginary parts of $\rho_H(V_{cfi})^\dagger H_c$ and their partners.

Apart from positive constant factors all the crossed exponentials can therefore be expanded into sums of reflected products with nonnegative coefficients. Identity \eqref{eq:cones} permits multiplication, including the uncrossed weight on either side. The Grassmann expansion is finite in degree. The scalar series is dominated by the quartic reference law times a quadratic exponential at finite volume. Integrate first at fixed shared radii. Top integration gives a sum of absolute squares with the orientation of \sect{s:Grassmann}. The determinant orientation agrees, as one verifies on the positive diagonal alone. Integration of the shared radii preserves the inequality.
\end{proof}

\section{An exact surface law}\label{s:limit}
\index{surface action}\index{reflection positivity!thermodynamic limit}

At fixed $M$ integrate over every free layer starting with layer two. The determinant from the shorter free chain cancels the same factor in the denominator of \eqref{eq:I}. The Schur complement leaves a factor $\det E_N$ and the kernel $K_N=P_-E_{N-1}P_+$ between the two $L_r$ factors. We suppress the box in the notation. All allowed momenta miss the zero class. Equations \eqref{eq:EN} and \eqref{eq:Eseam} then give the limits
\[
  K=P_- E P_+=P_- d^{-1}P_+,\qquad E=(D_0-K)^{-1}
\]
for the free matrices. Dominated convergence at fixed $M$ follows by taking finitely many Grassmann coefficients and using the finite scalar moments. No inverse at a fluctuating background is needed.

Write $\Psi=L_r\psi$ and $\bar\Psi=\bar\psi L_r$ on layer one. Let $S_\partial=\bar\psi D_W\psi+S_Y+S_{\rm s}$ contain the local surface fermion terms. The infinite-depth answer for a surface test is
\begin{align}
  S_{\rm surf}&=S_b+S_\partial-\bar\Psi K\Psi,\label{eq:fullaction}\\
  \calI_M(P)&=\det E\int\dd\mu\,\dd\bar\psi\,\dd\psi\,
                       P\,\ee^{-S_{\rm surf}} .\label{eq:surfaceI}
\end{align}
The free prefactor is positive by \eqref{eq:Eseam} and the finite strip determinant ratios, since the finite-dimensional limit is invertible. The nonlocal term knows about a preferred flat transport. The local formulation \eqref{eq:I} explains how it came to be present.

\begin{theorem}[A state at fixed spacing]\label{thm:surface}
Fix the parameters above, including the nondegenerate interval of radii. There are constants independent of $M$ such that
\[
          \ee^{-C M^4}\leq Z_M=\calI_M(1)\leq\ee^{C'M^4}.
\]
Along a common subsequence of dyadic boxes, normalised local correlations have a limit $\omega$ with the four axial reflected inequalities. Translation by two along each axis is a positive self-adjoint contraction on the corresponding reflected Hilbert space.
\end{theorem}

The proof is in \apx{app:measure}. Its most unusual step returns to the tetrahedral volume in \eqref{eq:Fr}. That volume is affine in any one radius when the others are held fixed. Since only finitely many spinor generators are present at a vertex, the partition integral before radius integration is a polynomial of bounded degree in each individual radius. We can evaluate that polynomial at zero by a weighted integral over the strictly positive interval. Reflection bounds the price of this extrapolation by a constant per vertex. At zero the free continuation detaches and all five pairings disappear. The spin insertions are still there. A second sequence of reflections, now on the sixteen chambers meeting the centre of a unit cube, proves a lower bound for what remains.

\subsection{How many layers are needed?}
\index{surface action!finite depth}

The integral that admits the cuts is local in five coordinates. The limiting surface rule is long ranged in four. Is an arbitrarily long chain needed even to take a large box limit? The number of layers can in fact grow much more slowly than the side of the box.

\begin{proposition}[Logarithmic depth]\label{prop:depth}
Let $\omega_{M,N}$ denote normalised surface expectations from \eqref{eq:I}, and $\omega_M$ those from \eqref{eq:surfaceI}. Put
\[
        \delta_{M,N}=M^6\sqrt{1+\log M}\,(8/11)^{N-1}.
\]
If $\delta_{M,N}\to0$, the finite normalisation is positive for all sufficiently large $M$ and $|\omega_{M,N}(P)-\omega_M(P)|=O_P(\delta_{M,N})$ for every fixed local polynomial $P$ on the surface.
\end{proposition}

In particular $N=\lceil 19\log M\rceil$ suffices since $19\log(11/8)>6$. Section~\ref{s:depth} proves the estimate by counting only the cubes touched by a perturbation. The result gives the same subsequential states. It says nothing about shrinking the physical spacing.

\subsection{The equations tested by the measure}
\index{Schwinger--Dyson identity}

With left Grassmann differentiation the stationary fermion equation is
\[
      (D_W-L_r K L_r)\psi+
                \partial_{\bar\psi}(S_Y+S_{\rm s})=0 .
\]
For the doublet the equation includes $ (m_H^2+2\lambda |H_c|^2)H_c$ from the reference density, the sum of the four covariant differences across each incident face with weights $t w_{cd}$, and $\partial_{H_c^*}S_Y$. In varying a half link put $V(s)=\exp(\ii sT)V$ and write $\nabla_T$ for the derivative at zero. Haar invariance gives, for smooth tests,
\begin{equation}\label{eq:linkSD}
 \langle\nabla_T P\rangle
   =\left\langle P\left(\nabla_T S_b+\bar\psi(\nabla_TD_W)\psi+
                                     \nabla_T S_{\rm s}\right)\right\rangle .
\end{equation}
This follows by differentiating an integral independent of $s$. It also holds locally in the limiting state. The derivative of the observable is essential. For a variation of a bounded radius the boundary term must also be retained unless the variation vanishes at both endpoints. With Grassmann variables the integral of a derivative vanishes because no derivative can produce the top monomial. The corresponding identities will give a sensitive test of the spectrum.

\section{The scope of the construction}\label{s:scope}

A sign-changing fixed-background determinant need cause no contradiction here. The norm is an inequality \emph{after} integration over the fields and comparison with the reflected preparation. Conversely that inequality does not tell us whether the states include a massless photon or whether the charged sector is chiral.

For a genuine chiral gauge measure a background-dependent choice of basis for a chiral subspace introduces a phase to be transported consistently as the gauge field varies \cite{luscher,luscher2}. Our integration variables are full spinors on a layer, with an independent frame and a free continuation. This is a different microscopic problem. Earlier analyses of a gauge field confined to a region of an auxiliary coordinate illustrate how mirror states can appear \cite{waveguide}. Neither the existence theorem nor cancellation of the anomaly traces in \sect{s:anomaly} decides that issue.

The presence of the same four rays in the mass vertex and in the attachment has made a large-volume theorem possible. Which particles live in the space of states so obtained is a more discriminating question. For this purpose even the absence of a singularity in a measured two-point function can convey information.
\chapter{A Pole or a Zero?}\label{ch:propagation}

A closed room contains a string tuned to a known frequency. Listening through the wall, we hear no vibration at that frequency. The string may have been removed. There is also the possibility that the point at which the wall is coupled to the string has become a node. In that case the failed measurement says something quite precise about the motion.

For the surface theory the known vibration is the free pole in $K$. It can disappear from particular correlations after integration over the fields. We will find that complete screening by a gap would require a particular zero, including its slope, in a different correlation. Before looking for the zero we must check that any signal at all survives over distances larger than the support of a local test.

\section{Four correlations}\label{s:four}
\index{Schwinger--Dyson identity!four surface correlations}

Use $\Psi=L_r\psi$ and $\bar\Psi=\bar\psi L_r$ of \eqref{eq:fullaction}. At fixed bosonic variables let
\[
  B_i^\circ=\partial_{\bar\Psi_i}S_\partial,\quad
  \bar B_j^\circ=-\partial_{\Psi_j}S_\partial,\quad
  \calH_{ij}=\partial_{\Psi_j}B_i^\circ .
\]
The superscript distinguishes the equations of the local action from the tetrahedral matrix $B$. Since $L_r^{-1}$ is bounded and local, the first two fields are local odd polynomials. For example $B^\circ$ has kinetic part $L_r^{-1}D_W\psi$. The higher terms in the decorated squares mean that $\calH$ can itself contain fermions. It has finite range in the chamber indices.

Denote the surface two-point function by $G$ in this chapter. Initially use the finite-volume expectation at infinite depth. The four matrices
\[
 G=\langle\Psi\bar\Psi\rangle,\quad R=\langle B^\circ\bar\Psi\rangle,\quad
 S=\langle\Psi\bar B^\circ\rangle,\quad U_B=\langle B^\circ\bar B^\circ\rangle
\]
obey
\begin{align}
      R&=I+KG,\qquad S=I+GK,\notag\\
      U_B&=\langle\calH\rangle+K+KGK .\label{eq:fourcorr}
\end{align}
For the signs, left differentiation of $S_{\rm surf}$ gives $B^\circ-K\Psi$ with respect to the bar and $-\bar B^\circ+\bar\Psi K$ with respect to the column. The integral of a derivative vanishes. Using a single generator as the test gives the two identities on the first line. Using $\bar B_j^\circ$ as test in the barred equation gives $U_B=\langle\calH\rangle+KS$ by anticommutation of the two left derivatives. No Gaussian approximation has been made.

The continuation acts as the identity on the internal indices times its spin and chamber kernel. We can therefore compress every measured matrix to any common $q$-dimensional internal subspace, even if the interaction mixes it with the other components. Equations \eqref{eq:fourcorr} still hold on that subspace with the same free kernel tensored with $I_q$. In particular we may take $q=1$.

\begin{lemma}[Recovering a hidden kernel]\label{lem:recover}
At any regular momentum the four correlations and $\langle\calH\rangle$ determine $K$, even when $G$ is singular.
\end{lemma}
\begin{proof}
Set $A=R-I$, $D=S-I$ and $C=U_B-\langle\calH\rangle$. Then $X=K$ solves
\begin{equation}\label{eq:recover}
                    XG=A,\qquad GX=D,\qquad X+AX=C .
\end{equation}
For a difference $Y$ of solutions, $GY=0$, hence $AY=KGY=0$. The third equation gives $Y=0$.
\end{proof}

The lemma uses the matrix order. Treating the first equation by a scalar division would lose exactly the cases in which there might be a zero. The same proof works with only the four chiral entries
\begin{equation}\label{eq:smalldir}
      P_+\Psi,\quad\bar\Psi P_-,\quad
      P_-B^\circ,\quad\bar B^\circ P_+ ,
\end{equation}
since $K=P_-KP_+$. In that case $G$ is taken in its $+,-$ block, and the two identities on the first line of \eqref{eq:fourcorr} act on different spaces.

\subsection{Which momentum is regular?}

For arbitrary family matrices use the period-two coordinate cell of $2\Z^4$. It has $384$ centres. Translation by two preserves every label. Set $z_\mu=\exp(\ii k_\mu)$ for the four cell phases. The free modes are obtained by folding the original torus. They have physical momenta
\[
      p_s=k/2+\pi s,\qquad s\in\F_2^4/\langle(1,1,1,1)\rangle .
\]
Indeed the eight even residues $r$ modulo two give the unitary change with entries $8^{-1/2}\exp(\ii p_s\cdot r)$ by character orthogonality. Only $s=0$ reaches the free kernel at $k=0$. Globally, advancing a component of $k$ by $2\pi$ permutes the folded modes. The periodic basis uses translating cells without phases at the individual centres. In this basis finite-range matrices have Laurent polynomial entries. Locally near zero we can also use the centre phase convention and $p=k/2$.

At arbitrary volume, all entries of the four correlations as functions of cell separation are bounded by a common constant. Place nearby tests in a fixed large cube in \eqref{eq:chess}. For separated tests choose a fixed dyadic side larger than twice the sum of their diameters plus a margin. In each coordinate choose an offset missing their two short projected intervals. At sufficiently large separations the cubes are distinct and the same bound applies up to a constant. Seam signs have modulus one.

A bounded array defines a Fourier distribution by pairing it with the absolutely summable Fourier coefficients of a smooth test. Along the chosen subsequence all these pairings converge by dominated convergence. The finite arrays are extended with their seam signs, so their transforms are sums on the allowed momentum grids. On the punctured torus $K$ is analytic by \chapterref{ch:edge}. Multiplication of a smooth test supported there by $K$ gives another such test. Thus \eqref{eq:fourcorr} passes to the limit off zero. We have made no prescription for multiplying an arbitrary distribution by a pole at its singularity.

There is already a restriction on where the interacting theory can be singular. A distribution is regular here if it is given locally by a smooth function. Its singular support is the closed set of remaining points.
\index{singular support!coordinate subtori}

\begin{theorem}[Location of a singularity]\label{thm:subtori}
For any two fixed local fields of definite parity in the state of Theorem~\ref{thm:surface}, the singular support of their correlation in cell momentum is a union of proper coordinate subtori. Each is obtained by setting one or more $k_\mu$ equal to zero modulo $2\pi$. In particular an isolated singularity can occur only at the origin.
\end{theorem}

The proof in \sect{s:subtori} uses all four positive translations. Two distinct frames of positive translations for the same state would exclude even the extended sets. Several species can still occupy the same momentum.

\section{A signal at every distance}\label{s:infinite}
\index{spectral measure!infinite support}\index{Hankel matrix}

Use any one internal direction and all the spin and chamber entries in \eqref{eq:smalldir} within a period-two cell. Displace the list a fixed number of cells into the positive half so all supports lie there. For each member $F$ write
\[
                C_j(F)=\omega\big((\Theta F)\tau_{2j}F\big)
                       =\int_0^1 s^j\,\dd\mu_F(s),
\]
using Theorem~\ref{thm:surface}. The displacement $\tau_{2j}$ is along the selected time axis.

\begin{theorem}\label{thm:prop}
For each internal direction and each coordinate time there is at least one member of this list with infinite spectral support. For this member and every $j\geq0$,
\[
               C_j>0,\qquad C_j C_{j+2}>C_{j+1}^2 .
\]
\end{theorem}
\begin{proof}
Suppose every member has finite support and let $\Lambda$ be the finite union of these spectra. Transverse translations by a cell are unitary and commute with time translation in the reflected space, since they preserve the mirror and the state. At a fixed transverse separation each correlation in \eqref{eq:fourcorr}, restricted as in \eqref{eq:smalldir}, is therefore a sum of the form
\[
                   \sum_{\lambda\in\Lambda}
                       a_\lambda(\vect m)\lambda^{j-j_0}
\]
for $j\geq j_0$, with a common finite margin $j_0$. Indeed move the earlier field to the negative half, write it as a reflected preparation and apply the spectral theorem to the later one. Only the later vector needs the finite-support property. The negative tail follows by interchanging the odd entries with the corresponding sign. A zero value of $\lambda$ contributes only at the first step.

The double transpositions of four axes act transitively on them. They are proper rotations fixing each corner label by \sect{s:protection}. Their spin lifts preserve the alternating tensors in \eqref{eq:SY}, and the squares with both orientations are permuted. The tori with four antiperiodic twists and their limits have these symmetries. The list is carried into linear combinations of its entries, up to cell translations. We may choose equal positive offsets in all four axes. Thus the finite-tail assertion holds in each coordinate.

The Laurent polynomial
\[
          q_*(z)=\prod_{\lambda\in\Lambda,\,\lambda>0}
                               (z-\lambda)(z^{-1}-\lambda)
\]
applied to unit cell shifts annihilates both tails beyond a finite margin. In one direction the result is supported in a slab of fixed width. The four operations commute, so their product leaves finite support. Consequently the Fourier distributions multiplied by $\prod_\mu q_*(z_\mu)$ are Laurent polynomials. They are ordinary rational functions on a nonempty open set away from the pole and the zeros of that product. The same is true of $\langle\calH\rangle$ by finite range. Uniqueness in \eqref{eq:recover} gives a full-column-rank minor at any such point. Solving with that minor gives $K$ rational on a smaller open set.

But $d^{-1}-I$ is off diagonal and anti-Hermitian by \eqref{eq:Gwall} and \eqref{eq:GW}. Hence
\begin{equation}\label{eq:Kexact}
                              d^{-1}=I+K-K^\dagger .
\end{equation}
On the real torus taking the adjoint of a rational function conjugates its coefficients and inverts the phases. Therefore $d$ and $\widehat P=P_-+Jd$ would also be rational on an open set. The analytic projection $\widehat P$ has $\nu=1$ for one internal direction by \sect{s:winding}. Folding leaves the calculation unchanged. In the crossing proof only the zero class in the folded cell contributes, with the same orientation since $p=k/2$. This contradicts Proposition~\ref{prop:rational} in \apx{app:matrix}.

Some $\mu_F$ therefore has infinite support. For any nonzero polynomial $u(s)$ and any integer $j\geq0$ one has
\[
                     \int s^j |u(s)|^2\,\dd\mu_F(s)>0 ,
\]
since a nonzero polynomial has only finitely many roots. The associated Hankel matrices $(C_{j+a+b})_{a,b=0}^{r-1}$ are positive definite for all $r$. Sizes one and two give the stated inequalities.
\end{proof}

Each field in the list is odd, so its one-point function vanishes. The signal is connected even beyond the diameter of the support. A measurement can sum the diagonal correlations of the list without knowing which entry has the strict inequality. Indeed the moment matrices of the other entries are positive semidefinite. At fixed size and shift the smallest eigenvalue of the sum has a positive minimum over the compact sphere of internal directions by continuity.

The effective energy $-\tfrac12\log(C_{j+1}/C_j)$ decreases strictly to $-\tfrac12\log s_*$, where $s_*$ is the top of the support. To see the limit, the ratios increase by the size-two inequalities and are bounded by $s_*$. Moreover $C_j^{1/j}\to s_*$ by using the positive weight in every left neighbourhood of that endpoint. Taking the geometric mean of the ratios identifies their limit. Nothing yet forces $s_*=1$. A single massive particle with a continuum of spatial momenta already supplies infinitely many energies.

\section{The slope of a missing pole}\label{s:gapped}
\index{Green function!zero}\index{spectral gap!interacting probes}

Return to the full spinors in the $q$ chosen internal directions. In the centre convention let $U_\pm$ insert the constant spinors of the respective hand with normalisation $1/\sqrt{384}$. Use the two by two map $C(p)=P_+\ii\Gamma(p)P_-$ between the two spin spaces, suppressing the factor $I_q$. In particular $C^\dagger C=|p|^2 I$. Equation \eqref{eq:fullpole} reads for the attachment
\begin{equation}\label{eq:Klead}
                  K=2 U_- C^{-1} U_+^\dagger+K_b,\qquad K_b=O(1).
\end{equation}
The remainder need only be bounded here.

Suppose that every entry of $\Psi,\bar\Psi,B^\circ,\bar B^\circ$ for the chosen directions and the full cell has spectral support below a common $\rho<1$ in the two-step translation. This is a gap hypothesis on specified probes. It is stronger than an exponential estimate for one projected propagator. By the same rotations as above it holds in every axial direction. For a displacement $n$ use a coordinate attaining $\norm n_\infty$ to put the two insertions on opposite sides. The spectral theorem and the fixed support margin bound the correlation by $C_0\rho^{\norm n_\infty-n_0}$ at large separation. Absolute convergence makes the transforms analytic near real momenta.

\begin{theorem}[A necessary zero]\label{thm:gapzero}
Under this gap hypothesis
\begin{align}
  U_+^\dagger G(0)&=0,\qquad G(0)U_-=0,\notag\\
  U_+^\dagger G(p)U_-&=-\tfrac12 C(p)+O(|p|^3),\qquad
                        \dim\ker G(0)\geq4q .\label{eq:gapzero}
\end{align}
Along any sequence of nonzero momenta approaching zero where $G$ is invertible, at least $2q$ singular values of $G^{-1}+K$ grow at least as fast as a positive constant times $1/|p|$.
\end{theorem}
\begin{proof}
Boundedness of $KG$ and $GK$ from \eqref{eq:fourcorr} gives $U_+^\dagger G=O(|p|)$ and $G U_-=O(|p|)$ by multiplication with $C$ after removing the bounded part. Continuity gives the first line. In $KGK$ every term containing $K_b$ is now bounded. Take the $U_-,U_+$ block of the last equation of \eqref{eq:fourcorr}. Its singular terms must satisfy
\[
           2C^{-1}+4 C^{-1}(U_+^\dagger G U_-) C^{-1}=O(1).
\]
Multiplication by $C$ on both sides proves the stated slope with a quadratic remainder.

Inversion of all four axes is a proper rotation fixing the labels. Its spin lift times the centre permutation gives an involution $\calJ$ with $\calJ U_\pm=\pm U_\pm$. In the centre convention $G(-p)=\calJ G(p)\calJ^{-1}$. The compressed block is odd, so analyticity improves the error to cubic order. At zero $G$ splits into two square matrices of opposite inversion parity. The negative block has $2q$ null columns from $U_-$. The positive block has $2q$ null rows from $U_+^\dagger$ and thus at least that many null directions in its domain. This gives the full rank defect. The second set need not consist of constant spinors.

At least $4q$ singular values of $G(p)$ are at most $c|p|$ by continuity with bounded derivative and the singular value bound in \apx{app:matrix}. Its inverse therefore expands a subspace of dimension $4q$ by at least $1/(c|p|)$. Intersect with the kernel of the rank-$2q$ leading term of \eqref{eq:Klead}. The intersection has dimension at least $2q$. On it the addition of $K$ costs at most $\normop{K_b}$ in the lower bound. The variational description of singular values proves the assertion.
\end{proof}

This test is sensitive to the order in which the observations are made. For a single internal direction it concerns the inverse of the compressed correlation. Compressing the inverse of the entire matrix would in general give a different answer. In neither interpretation does a count of zero vectors of $G$ count particles.

\section{When a pole must remain}\label{s:poletest}
\index{Green function!inverse correction}

The preceding theorem suggests studying $\calA=G^{-1}+K$. If this matrix is smooth the stated gap is impossible. A stronger condition identifies a pole in a particular block. We first need to isolate the singularity in $K$ more accurately. A bounded error could depend on the direction of approach.

Use the analytic frame \eqref{eq:localframe} for $\widehat P$ near zero. Begin its columns at zero with $U_-$. Then
\[
    d=P_-\big(I-\widehat P\big)+P_+\widehat P,\qquad
    K=(P_- X)(P_+X)^{-1} P_+ .
\]
For the second identity solve $d\eta=P_+v$. At nonzero momentum $d$ maps the two orthogonal subspaces onto their indicated spin spaces, by invertibility. Thus $\eta$ lies in the column space of $X$ and its coordinates solve the positive-hand equation. Split the rows of $P_+X$ at $U_+$ and the columns at the first $2q$ vectors, writing
\[
               P_+X=\begin{pmatrix}a&b\\e&f\end{pmatrix},
                                   \qquad h=a-bf^{-1}e .
\]
At zero $a,b,e$ vanish and $f$ is invertible by the free kernel calculation. Differentiating $dX=P_+X$ between the low rows and columns gives $h=C(p)/2+O(|p|^2)$. Inversion covariance of the frame makes $h$ odd. Inverting the block matrix gives
\begin{align}
    K&=V_-h^{-1}W_+ +K_{\rm r},\label{eq:Kfact}\\
    V_-&=(P_-X)\binom{I}{-f^{-1}e},\qquad
                   W_+=(I,-bf^{-1})P_+ .\notag
\end{align}
The term $K_{\rm r}$ uses only the regular lower-right inverse $f^{-1}$ between the corresponding outer factors. All three of $K_{\rm r},V_-,W_+$ are analytic at zero and $V_-(0)=U_-$, $W_+(0)=U_+^\dagger$.

Set
\[
 M=[I+(V_--U_-)U_-^\dagger]^{-1},\qquad
 N=[I+U_+(W_+-U_+^\dagger)]^{-1}.
\]
These two local changes of basis, unrelated here to volume and depth, act respectively on negative and positive chirality. They equal the identity at zero. Put $A=M(\calA-K_{\rm r})N$ and $G'=N^{-1}GM^{-1}$. Direct multiplication gives
\begin{equation}\label{eq:slopebasis}
 (G')^{-1}=A-U_-h^{-1}U_+^\dagger,\qquad
                U_-^\dagger G'U_+=U_-^\dagger G U_+ .
\end{equation}
The second equality keeps the externally measured block fixed.

\begin{proposition}[A sufficient pole test]\label{prop:test}
Assume ordinary invertible values of $G$ on a punctured ball and a twice continuously differentiable extension of $\calA$. Assume also that the block of $A(0)$ on the orthogonal complement of the constant spinors is invertible. Eliminate that block of $A$ to form $D$ on the constant spinors. In the order $+,-$ write
\[
    D_{++}(0)=I_2\otimes m_+,\quad D_{--}(0)=I_2\otimes m_-,\quad
    D_{+-}=C(p)\otimes Z+O(|p|^2).
\]
If $Z_{\rm eff}=Z+m_+m_-/2$ is invertible, then
\begin{equation}\label{eq:Weyltest}
             U_-^\dagger G(p)U_+
                   =C(p)^{-1}\otimes Z_{\rm eff}^{-1}+O(1).
\end{equation}
\end{proposition}
\begin{proof}
All eliminations can be made covariant. The initial frame at zero carries the representation of the stabilising rotations, and projection and the positive Gram inverse square root transport it as in \eqref{eq:localframe}. The lifts $\Gamma_i\Gamma_j$ of even sign changes generate the full two by two matrix algebra on each hand. Their commutants are scalar on spin. Inversion forces the mixed blocks to vanish at zero. The four matrices $C(e_\mu)$ are a basis of maps between the two spin spaces, transforming as a vector. Even sign changes distinguish the four coordinate characters, and double transpositions equate the four coefficients. This proves the asserted forms and $D_{-+}=O(|p|)$, with arbitrary internal matrices.

In \eqref{eq:slopebasis} the lower left block after elimination is $D_{-+}-h^{-1}$. Its inverse is $-h+O(|p|^3)$ by factoring out $-h^{-1}$. Using it as pivot leaves the following inverse for the measured correlation,
\[
   D_{+-}-D_{++}(D_{-+}-h^{-1})^{-1}D_{--}
                 =C(p)\otimes (Z+m_+m_-/2)+O(|p|^2).
\]
The order of the internal matrices matters. Its inverse gives \eqref{eq:Weyltest}. Every other low inverse block has a factor of the pivot inverse next to the possible singularity. Mixing with the eliminated complement can transmit this same pole, while its own inverse is bounded.
\end{proof}

\section{Two small matrices}\label{s:twoexamples}

A constant in an inverse matrix is often read as a mass. The singular attachment changes this rule. Take a single internal direction, no complement, $K_{-+}=2 C^{-1}$ as the only nonzero block of $K$ and $r=|p|$. First choose
\[
             \calA_1=\begin{pmatrix}I&C/2\\-C^\dagger/2&I\end{pmatrix},
                         \qquad G_1=(\calA_1-K)^{-1}.
\]
An off-diagonal pivot gives
\[
                 (G_1)_{-+}=C^{-1}
                      \left(\tfrac12+\frac{1}{2+r^2/2}\right)^{-1}.
\]
Both diagonal blocks of $\calA_1$ are one. They change the leading residue from two to one and leave the pole in place.

Now choose a regular two-point matrix instead,
\[
 G_2=\frac{1}{1+r^2}
       \begin{pmatrix}0&-C/2\\ C^\dagger&0\end{pmatrix},\qquad
 G_2^{-1}+K=\begin{pmatrix}0&(1+r^2)C/r^2\\ -2 C^\dagger&0\end{pmatrix}.
\]
Both $KG_2$ and $G_2K$ are smooth. The lower left block of $K+KG_2K$ is $2 C^\dagger/(1+r^2)$. All the singular terms in \eqref{eq:fourcorr} can therefore cancel. Yet two singular values of the corrected inverse diverge as $1/r$. They occur in the block opposite to that of $K$.

\plate[.98]{pole-zero}{Operator norms in the two local examples, with logarithmic axes. Left, the $-,+$ block of $G$. Right, $G^{-1}+K$. The singularity has changed places. The examples describe local matrix behaviour and do not assume a global positive lattice realisation.}

The two slopes in \fig{pole-zero} suggest what to ask of a simulation. Estimate the four correlations in a common basis, check \eqref{eq:fourcorr} away from the zero momentum and follow the smallest singular values in sequences of increasing boxes. For example $p=\pi(1,1,1,1)/M$ is allowed by all four antiperiodic twists and approaches the origin. A fixed direction alone could miss a singular angular dependence. Include inequivalent small momenta, test inversion and inspect the complementary block before inferring a particle pole.

\subsection{How slowly must a local signal die?}

If \eqref{eq:Weyltest} holds, some local spinor entry $F$, allowing bars, cell offsets and a choice of time axis, satisfies
\[
           \limsup_{j\to\infty} j^3 C_j(F)>0,\qquad
           \limsup_{u\downarrow0}\frac{\mu_F([1-u,1])}{u^3}>0 .
\]
Indeed if every $C_j=o(j^{-3})$, then each position coefficient $a_n$ of $G$ is $o(|n|^{-3})$. Use a largest coordinate as time. As in \sect{s:gapped} the two insertions give a matrix element of $T^{\norm n_\infty-O(1)}$ with a commuting transverse translation. Splitting this power between the two sides and applying Cauchy--Schwarz gives the bound. Only finitely many endpoint preparations occur.

Test $\epsilon G(\epsilon p)$ against a smooth function supported on $1<|p|<2$. Integrating the Fourier phases by parts bounds the pairing by
\[
             C\epsilon\sum_n |a_n|(1+\epsilon|n|)^{-6}=o(1),
\]
since the shell $k\le|n|<k+1$ contains $O(k^3)$ sites. Smooth centre phases do not change the estimate. Yet the measured block tends there to the nonzero leading term in \eqref{eq:Weyltest}. This proves the first assertion. The second follows since $C_j=\int_0^1 j s^{j-1}\mu_F([s,1])\,\dd s$, and replacing the tail by $o((1-s)^3)$ would give $o(j^{-3})$ by three integrations by parts on the cubic bound.

This chapter has established propagation for a finite set of probes and two different criteria for its low-energy interpretation. It has left open the hardest possibility, that in the physical vacuum the free hand is screened or accompanied by a composite partner. A conclusion about chirality must also confront the independent frame in which the return took place.
\chapter{The Frame That Remains}\label{ch:frame}

Turn the apparatus at one chamber through an angle and turn every incident link with it. An observer making a circuit wholly on the surface obtains exactly the same return as before. Let the observer now take the last step one layer deeper. The apparatus there has stayed still. The two circuits in \fig{return} can disagree, even at zero surface curvature.

A local difference of this kind might be removed by assigning a compensating energy at the changed chamber. There is a sharper experiment. Make a second change a long way away, measure the joint response and subtract everything that can be attributed to either change alone. A term of bounded range makes no contribution once the changes are sufficiently far apart. We shall find a strictly positive joint response in every one of forty-eight independent directions of change, at arbitrarily large separation.

\plate[.94]{return}{A rotation at one surface chamber (ring). In the left circuit the factors $g$ and $g^{-1}$ cancel. On the right the lower return is in a fixed frame. The two rows represent different internal depths.}

\section{Four rotations on a triplet}\label{s:rotatefour}
\index{route transport!reconstruction}

The first issue arises before a choice of vacuum. A particle at a chamber has three internal differences. Can it distinguish four rotations? In the moving coordinates of \eqref{eq:routes} define the four matrix readings
\[
            Z_i=\tr_{\rm fam}\left[(P_i\otimes I)R_{cd}\right]
                      =\sum_j \calG_{ij}\rho(W_{cd,j}).
\]
The Gram matrix is exactly the one of the four rulers in Theorem~\ref{thm:4directions},
\begin{equation}\label{eq:frameGram}
          \calG_{ij}=\tr(P_iP_j)=(\delta_{ij}-1/4)^2,\qquad
                   \calG=\tfrac12 I_4+\tfrac1{16}\one\one^\trans .
\end{equation}
It follows at once that
\[
                  \rho(W_{cd,i})=2Z_i-\tfrac16\sum_j Z_j .
\]
The conjugate fundamental summand of $\rho$ is faithful, so this even recovers the group elements in the given frames. A map from four scalar amplitudes to three components loses one number. The corresponding diagonal operators act on \emph{pairs} of amplitudes. Their four independent coefficients all survive compression. For arbitrary perturbation matrices $\Delta_i$ the two eigenvalues in \eqref{eq:frameGram} give the sharp bounds
\begin{equation}\label{eq:framebounds}
 \tfrac12\sum_i\norm{\Delta_i}_{\rm F}^2\leq
    \Big\|\sum_i P_i\otimes\Delta_i\Big\|_{\rm F}^2
               \leq\tfrac34\sum_i\norm{\Delta_i}_{\rm F}^2 .
\end{equation}
The two limits are attained by changes of zero sum and by four equal changes.

\subsection{Access through local correlations}

Knowing $R_{cd}$ may appear to require knowing the action before the experiment. There is also a mathematical recovery procedure from moments in the full model. It has demanding data requirements. Select the coordinates of $P_-\psi$ and $\bar\psi P_+$ on the first layer of the two chambers. For each such coordinate $\xi$ the first attachment drops out of differentiation. With $D_\xi=\partial_\xi S_\partial$,
\[
                    \omega(\partial_\xi Q)=\omega(D_\xi Q).
\]
This follows already at finite depth and passes to the limit because all entries are local. It holds with an arbitrary bounded bosonic multiplier.

Take the exterior algebra on a finite neighbourhood large enough to contain all these equations, and let $y$ list the bosons needed in their coefficients. For each monomial $Q$ the linear functional $g\mapsto\omega(g(y)Q)$ is bounded on $L^1$ of the tilted local reference law by \eqref{eq:chess}, using a cube containing the whole list strictly inside. It has an essentially bounded density $r_Q(y)$ by $L^1$ duality. These densities need not be positive. On the set where $r_1(y)\ne0$ define $\calL_y(Q)=r_Q(y)/r_1(y)$. That set has positive reference measure since $\omega(1)=1$. There are finitely many basis monomials, so outside one common null set we have
\begin{equation}\label{eq:localIBP}
             \calL_y(\partial_\xi Q)=\calL_y(D_\xi(y)Q)
\end{equation}
for every one of them. One can first restrict the doublets to bounded sets and then exhaust their range.

\begin{lemma}
For an even normalised functional $\calL$ on a finite exterior algebra satisfying \eqref{eq:localIBP} on a selected set, its moments determine the coefficient of every monomial of $D_\xi$ made solely from selected generators.
\end{lemma}
\begin{proof}
Let $\calN$ consist of all $P$ with $\calL(PQ)=0$ for every $Q$. It is a graded ideal by evenness and graded commutativity. For homogeneous $P\in\calN$,
\[
    \calL((\partial_\eta P)Q)=\calL(D_\eta PQ)
                              -(-1)^{|P|}\calL(P\partial_\eta Q)=0
\]
for each selected $\eta$. Thus the ideal is stable under these derivatives. No member has a nonzero constant coefficient, since such an element has a finite geometric inverse and the ideal would contain the unit. Apply any list of selected derivatives and take the constant coefficient. This proves that every selected-only coefficient of an element of $\calN$ vanishes. Two solutions for $D_\xi$ in the linear moment equations differ by such an element.
\end{proof}

Read the linear coefficient for a selected bar at $c$ and selected column at $d$. The five local mass pairings and the degree-two part of the decorated squares are onsite. Higher terms leave positive degree after two derivatives. The result on this pair of neighbours is exactly
\[
              w_{cd}P_+\Gamma(n_{cd})P_-\otimes R_{cd} .
\]
The spin block is an isometry between hands. Removing it by its adjoint and dividing by the face weight gives the desired matrix. This construction uses the full set of conditional moments and resolved spin, chamber, family and representation indices. Scalar Wilson traces alone would contain far less information. The conditioning bound \eqref{eq:framebounds} concerns the last four readings and gives no error bound on the large moment inversion.

\section{A jointly flat change}\label{s:twostars}
\index{frame!flat relative change}

For a quantitative response take the ordered Gaussian background with all radii one, all mass pairings absent, the decorated spin terms switched off and the free continuation unchanged. This means we shall evaluate the fermion integral at specified surface links. No average over the bosonic fields of \chapterref{ch:surface} is involved. Start at identity links. For route $i$ independently let
\[
                       W_{cd,i}=g_{c,i}g_{d,i}^\dagger .
\]
Every closed circuit on a fixed route telescopes to the identity. Relative comparisons between different routes can still change. For identical rotations on every route even these comparisons are unchanged.

Choose two chambers in the geometry of \eqref{eq:centre} and their translates,
\[
              x=(5,1,1,1)/6,\qquad y=(5,1,1,-1)/6,\qquad
                        x_j=x+2j e_4 .
\]
Reflection about $x_4=j$ interchanges $y,x_j$. Put $g_{x_j,i}=\exp(\ii sT_i)$ and $g_{y,i}=\exp(\ii tU_i)$, and keep identity elsewhere. Here $T_i,U_i$ are Hermitian, block diagonal of sizes three and two and of total trace zero. Write $t_\rho(T_i)$ for the Hermitian generator in $\rho$. Compress the infinitesimal rotations,
\[
     \calT=\sum_iP_i\otimes t_\rho(T_i),\qquad
     \calU=\sum_iP_i\otimes t_\rho(U_i).
\]
Let $R_j(s,t)$ denote the first-layer fermion weight relative to its value at zero angles. Take its derivatives first in a finite box at finite depth, then send depth and volume to infinity in that order. Our observable is
\begin{equation}\label{eq:response}
         \calB_j(T,U)=\left.\partial_s\partial_t
                         \log R_j(s,t)\right|_{s=t=0},\qquad j\geq1 .
\end{equation}

\begin{theorem}[Four visible routes]\label{thm:frame}
For the stated background and every $j\geq1$,
\begin{equation}\label{eq:rank48}
          \calB_j(T,U)=4\lambda_j\sum_{i,k}\calG_{ik}\tr_{\mathbf5}(T_iU_k),
                                    \qquad \lambda_j>0 .
\end{equation}
In the inner product $\sum_i\tr_{\mathbf5}(T_iU_i)$ the eigenvalues are $3\lambda_j$ twelve times and $2\lambda_j$ thirty-six times. The numbers $\lambda_j$ decrease strictly to zero and satisfy $\lambda_j^2\leq\lambda_{j-1}\lambda_{j+1}$ for $j\geq2$.
\end{theorem}

\subsection{Moving a turn to the first bond}

At first order the four route rotations have the same effect on each incident hop as the fictitious single rotation $\exp(\ii s\calT)$ in the whole internal space. This follows by differentiation of \eqref{eq:routes}. The corresponding statement holds at the other chamber. For $j\geq1$ the two sets of modified hops have no edge in common, so the direct mixed derivative of the action vanishes in both descriptions. Hence the mixed derivative of the logarithm agrees. This argument uses neither equality at finite angle nor equality of second derivatives at one chamber. It also explains why the adjacent case $j=0$ was left out.

Change variables on layer one by the fictitious rotations. The barred and unbarred Jacobians cancel, and all its hops become free. The first bond in depth now carries the rotation in one direction and its adjoint in the other. In chiral order $-,+$ write
\[
       \chi=\binom{P_-\psi_2}{P_+\psi_1},\qquad
       \bar\chi=(\bar\psi_1P_-,\bar\psi_2P_+).
\]
Here $\chi$ denotes the bond variables, distinct from the measured hand of \eqref{eq:SY}. Differentiating the weight gives the even insertion
\begin{equation}\label{eq:Ibond}
                  I_c(\calT)=\ii\bar\chi_c(J\otimes\calT)\chi_c .
\end{equation}
The relative minus in $J$ follows from the two directions of the bond. Reflection reverses their order and conjugates $\ii$, taking the insertion to the same one at the image chamber. This can also be checked from $\Theta\chi=-(\bar\chi_\theta\Gamma_4)^\trans$. The logarithm selects the connected correlation of the two insertions.

\section{A bond covariance}\label{s:bond}
\index{bond covariance}

For one internal component let $E$ be the complete first-layer covariance in \eqref{eq:Eseam}. Define $K=P_-EP_+$ and $S=P_+EP_-$. In this section expectation refers to the unperturbed Gaussian strip. The covariance of the bond variables is
\begin{equation}\label{eq:bondcov}
   A_{\rm b}=\langle\chi\bar\chi\rangle
       =\begin{pmatrix} KS&K+KSK\\ S&SK\end{pmatrix}
       =K+(I+K)S(I+K) .
\end{equation}
For a proof eliminate the variables of the free continuation after shifting them by the source from layer one. The conditional mean of $P_-\psi_2$ is $K\psi_1$ and that of $\bar\psi_2P_+$ is $\bar\psi_1K$. The covariance of the two fluctuations about these means is $K$. At finite depth the $K$ in these three assertions is obtained from the chain shorter by one. Both chains have the same limit at fixed volume. Substitution gives the four blocks displayed.

We explain why these covariances also exist in the volume limit. By \eqref{eq:fullpole}, $K$ has a simple free pole and $S$ is bounded near it since the two selected hands annihilate its leading part. Hence $\normop{A_{\rm b}(p)}=O(1+|p|^{-2})$. Summing over shells as in \sect{s:traceM} gives a uniform $O(r^2)$ bound on the normalised sum inside a ball of radius $r$ at the pole. Outside such a ball the ordinary Riemann sums converge. It follows that all fixed products have limiting Wick evaluations and retain the free reflected inequalities. Integrability of the Fourier symbol implies that its position coefficients tend to zero at large separation. For instance approximate it in $L^1$ by a trigonometric polynomial with only finitely many nonzero coefficients.

Set $X_j=[A_{\rm b}]_{x_j y}$ and $Y_j=[A_{\rm b}]_{y x_j}$. The connected Wick contraction in \eqref{eq:response} gives
\begin{equation}\label{eq:lam}
       \calB_j(T,U)=\lambda_j\tr(\calT\calU),\qquad
               \lambda_j=\tr_4(X_j J Y_j J).
\end{equation}
There is a minus sign from closing the fermion pair and a second one from the two factors of $\ii$. The internal trace separates because the unperturbed covariance is identical on all copies.

For a single copy $\lambda_j$ is the reflected correlation of $\ii\bar\chi J\chi$ with its expectation subtracted. This formula defines a number also at $j=0$, even though its interpretation by the two fictitious rotations need not hold there. About the plane of height $j$ it is a squared norm and is nonnegative. Apply Cauchy--Schwarz about height $j-1$ to the translates at $x_{j-1},x_j$ for $j\geq1$. The mixed entry is $\lambda_j$, and the diagonal pairings are $\lambda_{j-1},\lambda_{j+1}$ by translation through two. Consequently
\begin{equation}\label{eq:logconvex}
                  \lambda_j^2\leq\lambda_{j-1}\lambda_{j+1}.
\end{equation}
Since the crossed blocks decay, $\lambda_j\to0$. If $\lambda_1>0$, \eqref{eq:logconvex} forces strict positivity at all separations. Moreover the ratios of successive terms are nondecreasing. If any reached one the sequence could never tend to zero. This proves strict decrease once strictness at a single separation is secured.

\section{A bond that feels the massless state}\label{s:strict}
\index{reflection positivity!strictness from the bond}

The distinction between nonnegative and strictly positive matters here. A field in the null space can have a nonzero polynomial expression and still give no signal after reflection. We first prove the following sufficient test.

\begin{lemma}\label{lem:rank}
If $X_1$ and $Y_1$ both have rank four, then $\lambda_1>0$.
\end{lemma}
\begin{proof}
Reflect at height one. The Gram matrix on the four entries of $\chi$ and the four entries of $\bar\chi$ at $x_1$ is block diagonal, since the free measure conserves fermion number. Up to signs, transposes and multiplication by the unitary $\Gamma_4$, the two blocks are $X_1,Y_1$. They are positive semidefinite by reflection and therefore positive definite by the rank assumption.

Subtract from each quadratic monomial its expectation. Wick expansion in the inner product of two such monomials now leaves only pairings across the mirror. They give a two by two determinant of the linear pairings, since the reflected order is reversed. This is the induced inner product on the second exterior power of the eight-dimensional space, which is positive definite in an orthonormal basis. The quadratic part of $\ii\bar\chi J\chi$ is a nonzero vector in this exterior power. Its centred norm is strictly positive.
\end{proof}

Why should the eight elementary states have nonzero norm? At zero momentum the massless right column lies on the first layer in its negative hand. Both entries of $\chi$ miss it. The field at the next layer is zero, and so is the wrong hand at the first. The barred field has the complementary difficulty. This is one reason the extra comparison might have seemed undetectable at low energy.

However, give the particle a small momentum. Each chamber has a distinguished normal, that of the tetrahedral face. Its local spin derivative differs from the mean by a term proportional to
\[
            (n\cdot p)\Gamma(n)-\Gamma(p)/4 .
\]
This variation over the cell forces a correction to the column. Part of it appears on the first bond. It is linear in momentum, with a profile decreasing into the chain at the geometric ratio
\[
                            t=\frac{41-\sqrt{1585}}8 .
\]
The two numbers in this expression come from the action of the five hops on just two patterns of spinors on the chambers. The profile is calculated in \sect{s:firstbond}.

The first derivative detects two out of four spin components. The second derivative supplies the other two. In \sect{s:dinverse} we prove this by pairing a putative null component of the bond with the whole first layer across the reflection plane. Its correlations would have to vanish in an open half-space of large displacements. In Fourier variables this gives a divisibility condition on two low-degree polynomials. Two directions on the complex cone $p\cdot p=0$ then give four independent columns. No nonzero component can annihilate all four. This calculation proves both ranks in Lemma~\ref{lem:rank}, so \eqref{eq:logconvex} proves strictness at every separation.

It is illuminating to count powers before calculating the coefficient. In four dimensions the ordinary massless spinor propagator falls as inverse distance cubed. Both ends of the measured bond covariance supply one more derivative. Thus a single propagation can fall as the fifth power of inverse distance. A connected correlation of two quadratic insertions requires two such propagations. A spin trace could still cancel the leading result. In \sect{s:longtail} we shall see precisely why the geometry of the two reflected tetrahedral faces prevents this cancellation.

\subsection{Finishing the trace}

For any Hermitian traceless five by five matrix $T$ with eigenvalues $t_a$, the exterior-square generator has squared trace norm
\[
             \sum_{a<b}(t_a+t_b)^2=3\sum_a t_a^2.
\]
The dual five adds one more copy of the sum and the singlet adds zero. Polarisation therefore gives
\[
             \tr_\rho(t_\rho(T)t_\rho(U))=4\tr_{\mathbf5}(TU)
\]
also for noncommuting generators. Tracing the family factors in \eqref{eq:lam} gives \eqref{eq:rank48}. The eigenvalue $3/4$ in \eqref{eq:frameGram} acts on the common direction $\one/2$. Its other eigenvalue $1/2$ acts on the three columns of $B$. The fourfold factor and twelve generators give Table~\ref{tab:rank48}, completing the proof of Theorem~\ref{thm:frame}.

\begin{table}[htbp]\centering
\caption{Responses to normalised changes. Each generator has unit norm in $\tr_{\mathbf5} T^2$.}\label{tab:rank48}
\begin{smalltable}
\begin{tabular}{@{}llrr@{}}
\toprule
Route coefficients& Type of turn & Dimension & Response\\
\midrule
$\one/2$ & Common &12&$3\lambda_j$\\
Columns of $B$ & Difference &36&$2\lambda_j$\\
\bottomrule
\end{tabular}
\end{smalltable}
\end{table}

The factor $3/2$ compares two ways of varying the four routes with equal total generator norm. It is independent of the choice of a particular generator. A ratio between the measured strengths of two forces would be a different quantity.

\section{A finite rotation and the range of a repair}\label{s:longrange}
\index{frame!finite rotation}\index{counterterm!finite range}

For a common turn on all routes the change of variables to the first bond also works at finite angle. Consider
\[
             g=\diag(-1,-1,1,1,1).
\]
On $\Lambda^2\C^5$ six pairs contain precisely one negative factor. The dual five supplies two negative lines and the sterile line none. With the three differences there are twenty-four active copies. On them the insertion at $z$ reverses the sign of the first bond in the weight,
\[
               F_z=\exp\left(-2\sum_{\alpha=1}^{24}
                       \bar\chi_{\alpha,z}\chi_{\alpha,z}\right).
\]
For a finite set $I$ of distinct chambers the relative weight is exactly
\begin{equation}\label{eq:finiteframe}
         R(I)=\left\langle\prod_{z\in I}F_z\right\rangle
                =\det\big(I_{\rm sites,spin}+2[A_{\rm b}]_I\big)^{24}.
\end{equation}
The determinant follows by expanding the exponential and taking the Gaussian minors. It uses no inverse of a restriction of the covariance.

Let $R_1=\langle F_x\rangle$. For the pair the connected quantity is
$C_j=\langle F_y F_{x_j}\rangle-|R_1|^2$ since reflection conjugates the first factor. The argument for \eqref{eq:logconvex} applies unchanged to these even polynomials. To get strictness at $j=1$, Wick order the polynomial on the positive side by subtracting contractions within that side. The operation changes only lower degrees. Between Wick ordered monomials only crossing contractions remain. Different degrees are orthogonal and equal degrees give the corresponding exterior powers of the positive definite one-variable Gram matrix, by the alternating expansion. Each copy of the insertion has nonzero top term obtained by multiplying all four terms $-2\bar\chi_l\chi_l$. Thus the product over copies has a nonzero highest exterior component after subtracting the mean. This gives
\[
                        C_j>0\quad(j\geq0),\qquad C_j\longrightarrow0 .
\]
The limit follows from decay of the crossed blocks in \eqref{eq:finiteframe}.

For a numerical check take side four with the four antiperiodic twists and infinite depth. Average the bond symbol over $p_\mu\in\pi\{-3,-1,1,3\}/4$, including the displacement phases. The $256$ tuples cover the dual grid twice. The direct calculation in \texttt{frames.py} gives $\lambda_1\simeq2.04701\cdot10^{-6}$. Differencing the logarithm of the two-angle determinant on one line gives the same value to the displayed precision. For the finite turn, the excess of the two-site weight over the product of the single weights, divided by that product, is approximately $0.484643$ at $j=0$ and $0.000108061$ at $j=1$. On this torus the forward displacement $7/3$ wraps past the half-period. These numbers serve as a sign and multiplicity check only. The proof in \apx{app:slice} concerns infinite volume directly.

Now add to the background action a sum of twice differentiable terms of range at most $R$, fixed independently of the size of the box. Once the two modified neighbourhoods are farther apart than $R$, no added term sees both. Its mixed derivative is zero. It cannot change any of the forty-eight responses of Theorem~\ref{thm:frame} at these separations. For the common finite rotation a nonvanishing multiplicative correction of this kind factorises into the single-site corrections. If either single weight vanishes it already cannot be restored to one. Otherwise, after restoring both singles, the excess of the pair remains strictly positive.

\insight{The flat connection used to bring a particle back from the interior has become a second measuring instrument. The particle can compare two flat transports.}

This conclusion concerns a fixed free continuation. A simultaneous change of physical basis and frame, leaving $W$ unchanged, is still a redundancy. A different law in which the return transport itself fluctuates would require a new calculation. The theorem also gives no value for the interacting response in \eqref{eq:surfaceI}. In that state, twice the common response minus three times the difference response at equal norm is a useful diagnostic. A departure from zero would measure a change from the Gaussian result.

\subsection{How slowly can a response disappear?}

Put $r_j=2j+1/3$, the actual distance between the centres. The computation in \eqref{eq:tenth} gives a definite answer,
\[
   \lim_{j\to\infty} r_j^{10}\lambda_j
         =\frac{8t^2}{81\pi^4}\left(\frac{4t^2}{6-t}\right)^2
         \simeq 5.0795\cdot10^{-9} .
\]
In particular $\lambda_{j+1}/\lambda_j\to1$. The connected spectral measure reaches the endpoint one, since a smaller endpoint would bound every ratio away from one. Decay to zero excludes an atom there. Even a very heavy particle with a small but fixed positive gap would give a different conclusion. The long-distance comparison in this background has weight at arbitrarily low energies.

\subsection{How much weight lies near zero energy?}
\index{spectral measure!low energies}

One can recover more than the absence of a gap. Write $C_*$ for the limit just calculated. Apply Lemma~\ref{lem:contraction} to the centred insertion \eqref{eq:Ibond} for one copy, with unit generator. The positive translation through two has eigenvalue parameter $\exp(-2E)$. Allow a possible kernel at $E=\infty$. Its spectral measure $\nu$ in this state obeys
\[
  \lambda_j=\int\ee^{-2jE}\,\dd\nu(E),\qquad
          \nu([0,\epsilon])\sim \frac{C_*}{10!}\epsilon^{10}
                                      \quad(\epsilon\downarrow0).
\]
Here is a short proof of the second assertion. Weight the measure by $\exp(-2jE)/\lambda_j$ to make a probability law. Under this law set $Y=\exp(-2jE)$. Its moments of order $m=0,1,\ldots$ are
\[
         \frac{\lambda_{(m+1)j}}{\lambda_j}\longrightarrow
               \frac1{(m+1)^{10}}=
            \int_0^\infty \ee^{-ms}\frac{s^9\ee^{-s}}{9!}\,\dd s .
\]
Polynomials approximate continuous functions uniformly on $[0,1]$. Thus $Y$ tends in distribution to $\exp(-s)$ with the displayed density for $s$. Test against $1/Y$ on $Y\ge\exp(-1)$ and zero elsewhere. The jump is harmless by continuous approximation from either side since the limit has no atom there. Undoing the weight gives
\[
       \frac{\nu([0,1/(2j)])}{\lambda_j}
                      \longrightarrow\int_0^1\frac{s^9}{9!}\,\dd s
                      =\frac1{10!}.
\]
Squeezing between successive $j$ proves the claim without any assumption of a density for the original spectrum.

This also predicts what a measurement at finite separation would report. The mean of $s=2jE$ under the weighted laws tends to ten. Indeed its exponential moment at $1/2$ is bounded by $\lambda_{\lfloor j/2\rfloor}/\lambda_j$, uniformly bounded at large $j$. Thus the mean of $j(1-\exp(-s/j))$ has the same limit by truncation. The effective energy $-\tfrac12\log(\lambda_{j+1}/\lambda_j)$ is asymptotic to $5/j$. A reader who saw a small positive energy at one separation could mistake the tail for a particle mass.

There is a physical distinction here between an exact principle and a low-energy description. The former would set the common relative response identically to zero if changing the surface alone were a gauge redundancy. The latter might tolerate the response if it tends to zero sufficiently fast in physical units. For example, restore the cell length $\ell$ and keep the physical distance $r_j\ell$ fixed. The two-point response of two \emph{individual} changes then scales as $\ell^{10}$. Even counting $O(\ell^{-8})$ pairs in two disjoint fixed volumes would leave two powers of length for a uniform tail of this order. A bound for the full interacting measure, including the normalisation of extended sources, would be needed to draw that conclusion for physical fields.

We can now distinguish two tasks that are easily conflated. The regular tetrahedron can make three amplitudes carry four separately recoverable rotations. To account for the difference between an electron and a muon we need a reason for those three amplitudes to acquire very different energies. We turn to that question with the quantum qualifications still in force.
\partpage{A Geometry of Mass}{orders}{How can three particles carry the same charges and yet have such different masses?}{Around the cube are the twenty-four orders of the vertices of a tetrahedron. Each gives a path with a first edge, a middle edge and a last edge. Nothing in a regular tetrahedron favours one path. We shall let the six edges interact and ask whether a physical distinction can emerge that every sector of matter can use.}
\chapter{Breaking the Symmetry}\label{ch:breaking}

A muon and an electron of the same velocity follow quite different paths through a magnetic field. Give them the same momentum instead, and their magnetic radii agree. The force has lost track of which particle it is acting on. The relation between momentum and velocity remembers.

We have a simple way to put that distinction into the mathematics. Gauge generators act identically on the three copies in the difference space. The mass operators act \emph{between} those copies. For the rest of this part we assume a continuum regime with canonical kinetic terms, a single light Higgs doublet and the charged currents of \chapterref{ch:motion}. The existence of such a regime for the surface integral remains open. We will use the tetrahedral geometry to propose and test boundary values for the matrices in \eqref{eq:masssvd}. The difference between proposing a matrix and explaining its eigenvalues is our first concern.

\section{Masses as turning points}\label{s:turning}
\index{mass matrix!diagonal compression}

A particle takes a value at each of four vertices, with sum zero. Let the Higgs couple the left and right amplitudes at each vertex separately. With the same embedding $B$ on both sides and real nonnegative local masses $d_i$, the matrix is
\begin{equation}\label{eq:siteM}
             M=B^\trans D B=\sum_i d_i P_i,\qquad
                   D=\diag(d_1,d_2,d_3,d_4).
\end{equation}
This is precisely the instrument of \sect{s:compression}. We have allowed four unequal weights without explaining them. Since $M$ is positive semidefinite its singular values are its ordinary eigenvalues. We shall later admit phases. The assumption of positive weights is consequential since a separate rephasing of a right-handed vertex also moves its removed constant direction.

Define the quartic $Q(t)=\prod_i(t-d_i)$. Its turning points have a physical meaning here. Complete $B$ by the column $s=\one/2$ to an orthogonal matrix. The last diagonal cofactor of $tI-D$ in that basis is $\det(tI-M)$. Away from the $d_i$, taking the inverse in the original basis gives
\begin{equation}\label{eq:turnpoints}
        \det(tI-M)=Q(t)s^\trans(tI-D)^{-1}s
                   =\tfrac14 Q(t)\sum_i\frac1{t-d_i}
                   =\tfrac14 Q'(t).
\end{equation}
Polynomial equality extends across all repeated roots. This compression is an example of a differentiator \cite{diff}. The uniform magnitude of the removed direction is essential to the derivative formula.

\plate[.96]{quartic}{Local masses $1,2,4,5$ in arbitrary units (solid dots) give the three stationary abscissae $3-\sqrt{5/2},3,3+\sqrt{5/2}$. Moving the horizontal level to the dashed line changes every local mass (open dots). The measured three masses stay fixed.}

Order the weights increasingly and write $0\leq a\leq b\leq c$ for the observed masses. They interlace the weights by Rolle's theorem, as in \fig{quartic},
\[
                 0\leq d_1\leq a\leq d_2\leq b\leq d_3\leq c\leq d_4 .
\]
In the opposite direction define
\[
             F(t)=4\int_0^t(s-a)(s-b)(s-c)\,\dd s .
\]
Every quartic giving the observed masses is $F(t)+K$. The vertical displacement $K$ is itself physically meaningful, being the product of the four local masses.

\begin{proposition}[The whole inverse family]\label{prop:quartic}
Nonnegative vertex masses giving $(a,b,c)$ exist exactly when
\begin{equation}\label{eq:masscone}
                       c^2-2c(a+b)+6ab\geq0 .
\end{equation}
Up to a permutation they are precisely the four roots of $F+K$ for
\[
              \max(0,-F(b))\leq K\leq\min(-F(a),-F(c)).
\]
\end{proposition}
\begin{proof}
A monic quartic of this form has four nonnegative roots if it has alternating weak signs $+,-,+,-$ at $0,a,b,c$. Between those abscissae and after $c$ the polynomial is monotone. These conditions are also necessary by interlacing. If consecutive stationary abscissae coincide, the opposite sign conditions force a zero with multiplicity at least three. When $a=0$, $K=0$ and the origin is a zero of multiplicity at least two. This includes the boundary cases.

The four signs give the stated interval. The local maximum $F(b)$ is at least both minima and $F(a)\leq0$. Thus the only possible obstruction is $F(c)>0$. Direct integration yields
\[
                   F(c)=-\frac{c^2}{3}
                             \big[c^2-2c(a+b)+6ab\big].
\]
The case $c=0$ requires all weights zero. The result follows.
\end{proof}

For $a=0$ the condition simplifies. The other masses must have $c\geq2b$. Two equal nonzero weights together with two zeros give $(0,b,2b)$ on the boundary. A spectrum $(0,b,b)$ with $b>0$ is impossible.

\subsection{How small can a mass be?}

Write $\lambda_j$ for the three ordered eigenvalues. Dropping the smallest $j$ weights and lowering the remaining ones to $d_{j+1}$ can only decrease each eigenvalue. The $4-j$ remaining vectors have Gram matrix $I-\one\one^\trans/4$ in their list space, with smallest eigenvalue $j/4$. Their sum of outer products on the three-dimensional space therefore has $j-1$ zeros and next eigenvalue $j/4$. Together with interlacing this gives
\begin{equation}\label{eq:masslower}
                    \frac j4\,d_{j+1}\leq\lambda_j\leq d_{j+1}.
\end{equation}
For an electron mass $a$, at least two original weights must be small, $d_1\leq a$ and $d_2\leq4a$. As an illustration use the full Standard Model running lepton masses at $M_Z$ in \cite{hz}, which give $a=0.48307\MeV$ and $c=1728.56\MeV$ in that convention. Then $d_4/d_2\geq c/(4a)>894$. A projection by itself has hardly begun to explain this hierarchy.

\section{Two heavy quarks test four vertices}\label{s:heavylines}
\index{quark mixing!exclusion of a vertex law}

Allow the four $d_i$ to be complex. The matrix in \eqref{eq:siteM} remains symmetric with equal diagonal entries. The restriction turns out to be too strong for measured quark mixing even with these phases. We will use only a gap between the heaviest quark and the other two in each charge sector.

For two unit vectors set
\[
     \theta(v,w)=\arccos|v^\dagger w|,\qquad
     d(v,w)=\sin\theta(v,w)=\normop{vv^\dagger-ww^\dagger}.
\]
The last equality follows by diagonalising on their span. This distance between lines satisfies the triangle inequality. So does the angle. Choose phases giving nonnegative inner products with the intermediate vector, then resolve the two vectors along it and perpendicular to it. The real part of their mutual product is at least the cosine of the sum of those two angles.

\begin{lemma}[Near a body diagonal]%
Let\label{lem:near} a complex symmetric matrix with constant diagonal have singular values $m_1\leq m_2<m_3$. Write
\[
 r=\frac{m_1+m_2}{m_3},\quad A=\frac{1-r}3,\qquad
             b(r)=\frac{r}{\sqrt A+\sqrt{A-r}}.
\]
If $r<1/4$, the heaviest left singular vector $h$ has $d(h,n)\leq b(r)$ for one of the four body diagonal lines $n$.
\end{lemma}
\begin{proof}
Use a Takagi factorisation \cite{haber} to write $M/m_3=hh^\trans+R$, where $R$ is a sum of the two remaining unit column products weighted by $m_i/m_3$. To see the factorisation, consider the antilinear map $x\mapsto M\overline x$. Its square is $MM^\dagger$ by symmetry. On an eigenspace of eigenvalue $m^2>0$ division of the map by $m$ gives an antiunitary involution. Indeed $M^\dagger M$ is the complex conjugate of $MM^\dagger$, which verifies preservation of norms there. Any vector splits into a fixed vector and $\ii$ times a fixed vector by taking its two real parts under this involution. The fixed space has real inner products and admits a real orthonormal basis. Together with the zero space this gives the stated columns.

An overall phase can be chosen to make the common diagonal of $M/m_3$ real and nonnegative, say $c_0$. With $w_i=R_{ii}$ one has
\[
         \sum_i|w_i|\leq r,\qquad h_i^2=c_0-w_i,\qquad
                   1=\sum_i|h_i^2|\leq3c_0+r .
\]
Thus $c_0\geq A>r$. For each $i$ pick a sign $\eta_i$ making $z_i=\eta_i h_i$ have nonnegative real part. Since $(\re z_i)^2\geq\re(z_i^2)\geq c_0-r$,
\[
             |z_i-\sqrt{c_0}|=\frac{|w_i|}{|z_i+\sqrt{c_0}|}
                      \leq\frac{|w_i|}{\sqrt A+\sqrt{A-r}} .
\]
The Euclidean norm of the error is bounded by the sum of the right sides. The distance from $h$ to the complex line through $\eta$ is no greater than its distance to $\sqrt{c_0}\eta$. The line is a body diagonal.
\end{proof}

Apply the lemma in a common weak basis for up and down quarks. Denote the two bounds by $b_u,b_d$. The separation of the two heavy lines is
\[
      s_{tb}=\sqrt{1-|V_{tb}|^2}=\sqrt{|V_{ub}|^2+|V_{cb}|^2}
\]
by \eqref{eq:ckm}. If both heavy vectors are close to the same body diagonal, $s_{tb}\leq b_u+b_d$. If the lines selected by the lemma are different, their angle is $\arccos(1/3)$. For the small radii here,
\[
           |V_{tb}|\leq\cos\big[\arccos(1/3)-\arcsin b_u-\arcsin b_d\big] .
\]
It would be circular to decide which diagonal was selected using the very angle we seek to explain. Both alternatives can be tested.

\begin{table}[htbp]\centering
\caption{A common-scale test. Running masses in MeV derived from the full Standard Model Yukawa couplings at $M_Z$ with reference scale $246\GeV$ \cite{hz}. The final column is calculated from the central values.}\label{tab:linetest}
\begin{smalltable}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Charge & $m_1$ & $m_2$ & $m_3$ & $b(r)$\\
\midrule
Up & $1.23\pm0.21$ & $620\pm17$ & $168260\pm750$ &0.003212\\
Down & $2.67\pm0.19$ & $53.16\pm4.61$ & $2839\pm26$ &0.017468\\
\bottomrule
\end{tabular}
\end{smalltable}
\end{table}

At the reference point of Table~\ref{tab:linetest} the alternatives are $s_{tb}\leq0.02068$ or $|V_{tb}|<0.353$. The direct semileptonic averages $|V_{cb}|=0.0411\pm0.0012$ and $|V_{ub}|=0.00382\pm0.00020$ give a central $s_{tb}\simeq0.04128$ \cite{pdgckm}. The direct single-top determination also favours a top--bottom overlap near one. To make the test less favourable, raise each light mass and lower each heavy mass by three quoted errors simultaneously. Both $r$ and $b(r)$ increase. The alternatives become $s_{tb}<0.02630$ or $|V_{tb}|<0.359$. Even the direct $|V_{cb}|$ lowered by three errors is $0.0375$. These corners of an error box constitute a sensitivity test without a joint confidence interpretation.

Even approximate compression is testable. Suppose each physical matrix is within operator distance $\delta m_3$ of a matrix of the proposed form. Scale $m_3$ to one in each sector. By \apx{app:matrix} each singular value changes by at most $\delta$. The distances $u,v$ between the respective heavy left and right lines obey $u\leq(m_2+\delta)v+\delta$ and the reverse inequality with $u,v$ exchanged. Indeed project the equation for the physical right vector onto the complement of the proposed heavy left line, then use the adjoint. Thus replace each radius in the distance test by
\[
             b\left(\frac{r+2\delta}{1-\delta}\right)
                         +\frac{\delta}{1-m_2-\delta}.
\]
Even at the unfavourable corners, $\delta=0.0018$ gives a sum below $0.03654$. The other alternative requires $s_{tb}>\sqrt{8/9}-0.03654$ by the triangle inequality. Hence at least one sector needs a larger correction.

The test assumes a common embedding and canonical currents at the comparison scale. Evolution from a higher scale or a heavy partner can change the matching. Equation \eqref{eq:edge-inverse} offers a way forward within the solid. An edge can carry information absent from any vertex.

\section{An order from six arrows}\label{s:order}
\index{tetrahedron!ordered path}\index{spontaneous symmetry breaking}

Place a real number $X_{ij}=-X_{ji}$ on every edge and regard $X_{ij}>0$ as preferring $i$ before $j$. There is no prescribed first vertex. Choose units so the preferred magnitude is one. On an oriented triangular face look at the signed sum
\[
                        (Cx)_{ijk}=X_{ij}+X_{jk}+X_{ki}
\]
where $x$ is the list of the six $X_{ij}$ with $i<j$. The sum of three signs can have magnitude one or three. It is three precisely when the arrows chase one another around the triangle, as in \fig{order-cycle}.

\plate[.79]{order-cycle}{Two orientations of the same three edges. The number inside the triangle is the absolute circulation. Reversing any one edge of a directed cycle gives a consistent ordering of these three vertices.}

Consider the Lorentzian action density
\begin{align}
  \calL_X&=\tfrac12 f^2\partial_\mu x^\trans\partial^\mu x-f^4 U(x),\notag\\
  U(x)&=\lambda\sum_e(x_e^2-1)^2+
         \kappa\sum_\triangle\big[(Cx)_\triangle^2-1\big]^2 ,
                                                   \label{eq:pathpot}
\end{align}
with $\lambda,\kappa>0$ and mass scale $f>0$. These are new scalar parameters. The magnitudes in both targets have been chosen equal. The potential is invariant under every permutation of the vertices and under simultaneous reversal of the arrows. It makes a local choice about each face.

\begin{theorem}[Order from faces]\label{thm:order}
The global minima of \eqref{eq:pathpot} correspond to the twenty-four orders of the vertices. Each has a unique directed path visiting all four vertices once and has trivial stabiliser in $S_4$.
\end{theorem}
\begin{proof}
Every linear order gives zero energy by taking $X_{ij}=+1$ precisely when $i$ precedes $j$. Conversely a minimum must attain zero since the energy is a sum of squares. Hence all magnitudes are one and no triangular cycle is allowed. If $i$ precedes $j$ and $j$ precedes $k$ then $i$ must precede $k$, or there would be such a cycle. Every pair is comparable. In this total order a directed path must go forward at every step. To visit everyone it must take consecutive vertices, and any permutation preserving all comparisons fixes all four in turn.
\end{proof}

There are $64$ unit sign patterns. A face is cyclic in $2$ of its $8$ assignments, giving $4\cdot16=64$ cyclic face occurrences. At most two faces in a pattern are cyclic. Indeed a vertex with all arrows out or all arrows in leaves only one possible cycle. Otherwise the out-degrees are $1,1,2,2$. Each pair of arrows leaving a vertex gives one transitive face with that unique first vertex, so there are exactly two transitive faces in that case. Subtract the twenty-four orders from the sixty-four patterns and count cyclic occurrences to obtain sixteen patterns with one cycle and twenty-four with two. A cyclic face costs $64\kappa$ at unit magnitude. These discrete costs do not measure a barrier along a continuous path of scalar fields.

Let $D=-\partial_1$ with the orientation of \eqref{eq:receipt}, so $d=Dx=X\one$ is the score of each vertex, the number it precedes minus the number preceding it for a pure order. From \eqref{eq:hodge}, or by testing each pair of edges,
\begin{equation}\label{eq:orderinc}
     DC^\trans=0,\qquad D^\trans D+C^\trans C=4I_6 .
\end{equation}
At any minimum the Hessian is $8\lambda I_6+8\kappa C^\trans C$. There are three canonical modes of squared mass $8\lambda f^2$ and three of squared mass $8(\lambda+4\kappa)f^2$. The receipt and circulation subspaces reappear as distinct kinds of fluctuation. The order variable here is a physical scalar on edges. It need not obey the shift redundancy imposed on the matter current of \chapterref{ch:three}.

\section{A frame that survives displacements}\label{s:body}
\index{order parameter!stability}

The order $1234$ has scores $(3,1,-1,-3)$. Suppose the magnitudes change to give
\[
                     d=(a,b,-b,-a),\qquad a>b>0 .
\]
Can these scores specify the very same frame? Centre the list of squares,
$u_i=d_i^2-\norm d^2/4$, and define
\begin{align*}
 j_4&=u/\norm u,\qquad E=\diag(\one/2+j_4),\\
 a_4&=Ed/\norm{Ed},\qquad b_4=(I-E)d/\norm{(I-E)d},\\
 h_4&=(a_4+b_4)/\sqrt2,\qquad k_4=(a_4-b_4)/\sqrt2 .
\end{align*}
The subscript indicates four vertex coordinates. The squared contrast is proportional to $(1,-1,-1,1)$, so $E$ selects the endpoints. Hence $a_4=(e_1-e_4)/\sqrt2$ and $b_4=(e_2-e_3)/\sqrt2$. The three columns $h_4,k_4,j_4$ are exactly those of $B$. In the triplet the frame
\begin{equation}\label{eq:orderedframe}
                    O=(h,k,j)=B^\trans(h_4,k_4,j_4)
\end{equation}
is therefore the identity, independently of $a,b$. Permuting the vertices by $S$ multiplies the frame on the left by $R_S=B^\trans S B$. Every step commutes with relabelling.

\begin{proposition}[A stability interval]\label{prop:orderstable}
Let $W$ be a twice continuously differentiable potential bounded below and invariant under permutations and overall reversal. At one undeformed minimum $x_*$ suppose
\[
        W(x_*)-\inf W<\tfrac14\min(\lambda,\kappa),
                        \qquad \operatorname{Hess}W\geq-2\lambda I .
\]
Then $U+W$ has one minimum per order. Its ordered scores have the form above and its extracted frame is unchanged.
\end{proposition}
\begin{proof}
Coercivity gives a global minimiser $x$. Comparison with $x_*$ implies $U(x)<\min(\lambda,\kappa)/4$. Every edge magnitude and absolute face circulation therefore lies strictly between $1/\sqrt2$ and $\sqrt{3/2}$. A directed triangle would have circulation greater in magnitude than $3/\sqrt2$. Hence the signs give an order. In each face the two equal signs determine the sign of the sum because $2/\sqrt2>\sqrt{3/2}$.

For a fixed order the signed interval constraints define a convex region. There each edge potential has second derivative $4\lambda(3x_e^2-1)>2\lambda$ and the face Hessians are nonnegative. The curvature bound on $W$ makes the sum strictly convex along every segment joining two candidates. This proves uniqueness in that order. Relabelling supplies one in each.

At $1234$ apply $(14)(23)$ and reverse all arrows. The order is preserved and uniqueness makes the minimum fixed by that operation. Hence $d_4=-d_1$ and $d_3=-d_2$. Also $d_1>3/\sqrt2$, while
\[
          0<2/\sqrt2-\sqrt{3/2}<d_2
                    <2\sqrt{3/2}-1/\sqrt2<d_1 .
\]
Equation \eqref{eq:orderedframe} applies.
\end{proof}

In particular the first, last and middle oriented differences, taking the earlier vertex minus the later one, and the final marked vertex give
\begin{equation}\label{eq:pathdirections}
 s=\frac{k+j}{\sqrt2},\quad t=\frac{k-j}{\sqrt2},\quad
 \beta_0=\frac{h-k}{\sqrt2},\quad n_4=\frac{-h-k+j}{\sqrt3}.
\end{equation}
For example $B^\trans(e_2-e_3)/\sqrt2=\beta_0$. Hereafter $s$ denotes the first edge direction in three coordinates. The cyclic successor $1\to2\to3\to4\to1$, acting on vertex columns, induces
\begin{equation}\label{eq:successor}
                      Qh=-j,\qquad Qk=-k,\qquad Qj=h .
\end{equation}
The three orthogonal axes and the distinguished edges are consequences of a single order. Independent orders assigned to the lepton and quark sectors would entail additional relative choices.

\section{How much has the order explained?}\label{s:interpolate}
\index{order parameter!cubic interpolation}\index{radiative stability}

There is an unexpected price for picking a frame so well. Suppose a mass operator may be any polynomial in the field of arrows that transforms correctly under permutations. How high must its degree be before we can prescribe an arbitrary matrix at the chosen vacuum?

\begin{theorem}[Three comparisons]\label{thm:arbitrary}
At any of the twenty-four minima of $U$, an equivariant polynomial of degree at most three can give any prescribed value in any finite-dimensional real representation of $S_4$. For a general real family matrix this degree is necessary.
\end{theorem}
\begin{proof}
Take the order $1234$ and call its field $x_*$. For each permutation $S$ write $abcd$ for the image of the word $1234$. Form
\[
           I_S(x)=\frac{(1+X_{ab})(1+X_{bc})(1+X_{cd})}{8}.
\]
On the orbit this is the indicator of $Sx_*$. The three comparisons, if true, imply the other three. For a representation $\rho$ and any value $w$ the polynomial
\[
                         \sum_S I_S(x)\rho(S)w
\]
gives $w$ at $x_*$ and transforms as required since $I_S(Tx)=I_{T^{-1}S}(x)$.

Now take a vector in the sum-zero space. A polynomial of degree at most two has an even part and a linear part. At $x_*$ its even part must be fixed by $(14)(23)$, which sends $x_*$ to $-x_*$. This leaves one direction, $j_4$. In a linear equivariant map the coefficient of $X_{12}$ must reverse under $(12)$ and so lies along $e_1-e_2$. Permutations determine every other coefficient. The resulting map is a multiple of $D$ and supplies only one further direction.

The symmetric matrices contain a copy of this vector representation via $u\mapsto B^\trans\diag(u)B$. Vanishing would give $u_i+u_j=0$ for every pair by testing on $e_i-e_j$, whence $u=0$. Orthogonal projection onto this copy commutes with the group since $Y\mapsto R_S Y R_S^\trans$ preserves the trace inner product. Arbitrary matrices would therefore give arbitrary vectors, which we have just ruled out.
\end{proof}

The entire count survives every displacement in Proposition~\ref{prop:orderstable}. The first numerical column below counts independent scalar functions on the orbit, without requiring invariance. The rest count possible values at the reference vacuum of equivariant polynomials with the indicated targets.
\begin{smalltable}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
Degree up to & Functions & Vectors & Symmetric & Skew & Matrices\\
\midrule
0 & 1 & 0 & 1 & 0 & 1\\
1 & 7 & 1 & 2 & 1 & 3\\
2 &18 & 2 & 5 & 2 & 7\\
3 &24 & 3 & 6 & 3 & 9\\
\bottomrule
\end{tabular}
\end{smalltable}
Here is a way of seeing why the small numbers persist. Use the score $d$ and let $c_i$ be the circulation round the face opposite $i$ with its boundary orientation from the volume. Thus $c_1=X_{23}+X_{34}+X_{42}$. By \eqref{eq:orderinc} the pair $d,c$ gives independent coordinates on the six arrows. They transform in $V$ and $V'=V\otimes\mathrm{sgn}$, respectively, as in \chapterref{ch:three}.

At the displaced order $1234$ write $X_{12}=X_{34}=u$, $X_{13}=X_{24}=v$, $X_{14}=w$ and $X_{23}=z$. The equalities follow from the reversal symmetry. For $d=(a,b,-b,-a)$ we obtain $c=(p,-q,q,-p)$, where
\[
 p=u+z-v>0,\qquad q=u+v-w>0 .
\]
The two triplets satisfy $d^\trans c=4(u^2-v^2+wz)>0$. Indeed $wz>1/2$ and $2(u^2-1)^2+2(v^2-1)^2<1/4$, giving $|u^2-v^2|<1/2$. Thus even the sign representation has a nonzero quadratic value.

In each triplet the linear term supplies one vector. Even terms lie on the $j_4$ line fixed by $(14)(23)$. Writing $[\ ]_0$ for removal of a mean, the componentwise products $[d^2]_0$ and $[dc]_0$ reach that line in $V$ and $V'$ respectively. A third vector in $V$ is $[d^3]_0$ since $a>b>0$. In $V'$ use $d\times[d^2]_0$, the cross product in the oriented three-space $V$. It transforms with the extra sign and is independent of $c,j_4$ since it is perpendicular to $d,j_4$ and $d^\trans c\ne0$.

For the doublet on the three pairings, take $(d_i+d_j)^2$ and $(c_i+c_j)^2$ on $ij|kl$ and remove each mean. In order $12,13,14$ the original lists are
\[
   ((a+b)^2,(a-b)^2,0),\qquad ((p-q)^2,(p+q)^2,0).
\]
The two by two determinant on the first two positions is positive, so their centred lists span. Symmetric matrices contain the scalar, $V$ and this doublet by \eqref{eq:CW}. Skew matrices carry $V'$ by the cross product.

Finally each independent value in a representation of dimension $m$ supplies $m$ independent scalar functions on the orbit, its rotated components. For an irreducible orthogonal action $R$ here the average of $R(S)xy^\trans R(S)^\trans$ is $(x^\trans y)I/m$ by Schur's lemma and the trace. Between inequivalent actions the average is zero. Choose orthonormal values in each attainable space. This proves independence. At degree three we have $1+1+9+9+4=24$ functions, exhausting the orbit. At lower degrees these components span as well. For any polynomial $f$ of the lower degree the average of $f(Sx)R(S)^{-1}e_i$ is equivariant. If $f$ is orthogonal on the orbit to all attainable components then this average is itself orthogonal to the attainable space at the vacuum, so it vanishes there. Thus $f$ is orthogonal to every matrix entry and vanishes on the orbit. Thus the loss of restrictions at degree three is exact throughout the stability interval.

In four spacetime dimensions the canonical field is $fx$. Three insertions into an ordinary Yukawa vertex give an operator of dimension seven. A high scale $M$ could suppress its contribution by $(f/M)^3$. Whether this is small must be judged against the \emph{lightest} mass affected. Even requiring exact reversal invariance everywhere has a cost. With inert fermions, all the matrices at $x_*$ would commute with $\diag(-1,-1,1)$, singling out one common left-handed line for nondegenerate singular values. General three-family mixing would be lost.

It is easy to look at a picture of a broken tetrahedron and feel that its asymmetry explains asymmetry in the spectrum. In fact perfect knowledge of this picture would still permit every spectrum. The interesting question is what can propagate between one edge of the path and the next. A definite rule for propagation will make the theory vulnerable again.
\chapter{A Hierarchy on a Path}\label{ch:charged}

A striking fact about the electron is how little mass it carries compared with the tau. It would be an even more striking fact if one could infer from their masses how strongly a disturbance passes along an edge of a tetrahedron. This chapter works out what such an inference would mean. It is an inverse problem. Its value lies in whether the same number can be used again, in a different experiment.

Consider the ordered tetrahedron in \fig{charged-rays}. Two opposite edges define orthogonal directions, $s$ and $t$. The third direction $h$ joins their midpoints. Indeed the four amplitudes of $h$ are $(+,+,-,-)/2$. A wave along one of the opposite edges has zero mean at each pair. A wave along $h$ has zero difference at each pair. This distinction between a mean and a difference will recur on the cube.

\plate[.95]{charged-rays}{The arrows indicate precedence. We take each difference as earlier minus later. On the right, the vectors $V=t+\alpha h$ and $G=h+\ell t$ at the numerical solution. Neither is a mass eigenvector. The missing axis $s$ is perpendicular to the page.}

\section{A difference that can cross}\label{s:chargedresponse}
\index{stiffness}\index{edge!transmission}

Let $y$ be a prescribed vector of three real amplitudes and $x$ the response. In vertex language these are $By$ and $Bx$. The simplest cost for following the source is $\norm{x-y}^2$. Add a cost for variation across edges, using the differences
\[
            b_{ab}=B^\trans(e_a-e_b),\quad b=b_{23}=h-k,
            \qquad \sum_{a<b} b_{ab}b_{ab}^\trans=4I .
\]
This last identity is the tetrahedral Laplacian restricted to differences. A cost $\tau\sum_{a<b}(b_{ab}^\trans x)^2$ alone would give a direction-independent attenuation. We allow a single edge to transmit a difference from the source. Of the three path edges only the middle one avoids both endpoints of the path.

\begin{hypothesis}[Transmission]\label{hyp:transmission}
All six edges have a common positive stiffness $\tau$ relative to the cost for following $y$. On the middle edge the preferred difference equals the source difference. On the other five it is zero.
\end{hypothesis}

In formulas we minimise
\begin{equation}\label{eq:onesided}
      F(x\mid y)=\norm{x-y}^2+
       \tau\sum_{a<b}\big(b_{ab}^\trans x-
                             \mathbf1_{ab=23}\,b_{ab}^\trans y\big)^2 .
\end{equation}
The derivative with respect to $x$ gives a scalar on the left side of the response equation. Thus
\begin{equation}\label{eq:transmission}
      x=\calR y,\qquad
      \calR=\frac{I+\tau bb^\trans}{L},\qquad L=1+4\tau .
\end{equation}
On $b^\perp$ the attenuation factor is $1/L$. Along $b$ it is $(1+2\tau)/L$. With very stiff edges, half of the source survives in one direction while the other two components disappear. The fraction one half is the squared length of a single difference divided by the nonzero eigenvalue of the Laplacian.

\subsection{Two returns}

A path distinguishes an end as well as a middle. Write $\Pi_a=aa^\trans/(a^\trans a)$. Launch $t$ at the final vertex by projecting it onto $n_4$. Collect the component along $h$ both directly and after transmission. Give the two contributions equal signs and magnitudes before projection. The resulting direction, with the original amplitude retained, is
\begin{align}
 V&=t+\Pi_h(I+\calR)\Pi_{n_4}t=t+\alpha h,\notag\\
                   \alpha&=\frac{\sqrt2}{3}\left(1+\frac1L\right).
                                                        \label{eq:alpha}
\end{align}
Vertex four belongs to neither end of edge $23$, so $b^\trans n_4=0$. Equation \eqref{eq:pathdirections} gives $(h^\trans n_4)(n_4^\trans t)=\sqrt2/3$. Choosing vertex one here would erase the return, since the amplitudes of $t$ at one and two vanish.

Now send a unit signal along $h$. Keep its $h$ component fixed, but let the vector $G$ relax under two equal quadratic costs. One keeps it near $h$ and the other near the line through $V$,
\[
           \min_{h^\trans G=1}\big(\norm{G-h}^2+\norm{(I-\Pi_V)G}^2\big).
\]
The $s$ component would cost its square twice, so it vanishes. Writing $G=h+\ell t$ gives $\ell^2+(1-\alpha\ell)^2/(1+\alpha^2)$. Completing the square yields
\begin{equation}\label{eq:ell}
                        G=h+\ell t,\qquad
                        \ell=\frac{\alpha}{1+2\alpha^2}.
\end{equation}
The area of the parallelogram of $V,G$ is $1-\alpha\ell=(1+\alpha^2)/(1+2\alpha^2)>0$. In particular these vectors span a plane for the entire range of stiffnesses.

The distinctions between the hypotheses are important. Common incidence gives the number four. The position of a marked vertex gives $\sqrt2/3$. Equal strengths for two routes and equal costs for the second displacement are restrictions on dynamics. Make the second cost $\sigma$ times the first and $\ell$ becomes $\sigma\alpha/[1+(1+\sigma)\alpha^2]$. An observed angle can then be reproduced with more than one stiffness.

\section{An inverse problem for charged leptons}\label{s:chargedfit}
\index{charged leptons!inverse problem}\index{Yukawa coupling!charged leptons}

The quark test in \sect{s:heavylines} allowed two different compressed matrices. The conflict arose in their relative orientation. There is still a use for one such matrix. Assume the charged leptons preserve the exchange of the first pair and have a positive real matrix of the form \eqref{eq:siteM}. The exchange acts by $s\mapsto-s$ while fixing $h,t$. Its odd line is a natural candidate for one mass eigenstate. We assign it to the electron. The order and the residual exchange can coexist since only one term in the effective action is required to respect that exchange in the chosen vacuum.

Use the tau coupling as unit. In this chapter $x_e=u_e/u_\tau$, $y_e=u_\mu/u_\tau$, with $u_i$ the positive running Yukawa singular values at a specified common scale. Suppose $0<x_e<y_e<1$. In the $s,h,t$ basis the dimensionless matrix must be of the form
\begin{equation}\label{eq:Xleptons}
 X_e=\begin{pmatrix}
 x_e&0&0\\0&b_e&A_e\\0&A_e&d_e
 \end{pmatrix},\qquad
 \begin{aligned}
 b_e&=(1+x_e+y_e)/3,\\
 d_e&=2b_e-x_e,\\
 A_e&=\sqrt{(b_e-y_e)(1-b_e)}.
 \end{aligned}
\end{equation}
Indeed, in $h,k,j$ the three diagonal entries are $b_e,(x_e+d_e)/2,(x_e+d_e)/2$. Equality and the trace fix $b_e,d_e$. The plane determinant must be $y_e$. We choose the positive orientation of $A_e$. This requires $y_e\leq(1+x_e)/2$.

One can see the vertex masses themselves. They are
\[
              x_e,\quad x_e,\quad d_e-\sqrt2 A_e,\quad d_e+\sqrt2 A_e .
\]
The last two have product $2y_e-x_ed_e>0$ since $d_e\leq1$. Thus the local weights here are positive. Their first two members carry the small electron mass exactly. The mirror has explained a direction and has left its weight to be measured.

\begin{proposition}[A charged calibration]\label{prop:charged}
Require the plane block $X$ of \eqref{eq:Xleptons} to be a positive linear combination of $VV^\trans$ and $GG^\trans$ restricted to that plane. Its slope $\alpha$ must satisfy
\begin{equation}\label{eq:cubic}
       2d_e\alpha^3-3A_e\alpha^2+(b_e+d_e)\alpha-A_e=0 .
\end{equation}
There is at most one finite positive stiffness giving the observed masses. It exists precisely when the real root belongs to $(\sqrt2/3,2\sqrt2/3)$.
\end{proposition}
\begin{proof}
A vector perpendicular to $V$ on the left and one perpendicular to $G$ on the right annihilate the proposed sum. In $h,t$ coordinates this gives
\[
       (1,-\alpha)X(-\ell,1)^\trans
                = (1+\alpha\ell)A_e-\alpha d_e-\ell b_e=0.
\]
Conversely, write $C$ for the invertible matrix with columns $V,G$ on the plane. The contraction is zero precisely when $C^{-1}XC^{-\trans}$ is diagonal. Positive definiteness then makes its two entries positive.

Substitution of \eqref{eq:ell} gives the cubic. Its derivative has minimum
\[
           b_e+d_e-\frac{3A_e^2}{2d_e}
                 > d_e-\tfrac12 b_e>0 .
\]
Here $A_e^2=b_ed_e-y_e$ and $d_e>b_e$. The slope in \eqref{eq:alpha} decreases continuously between the two specified limits.
\end{proof}

The inverse and the plane eigenvectors are particularly useful later,
\begin{align}
 \tau&=\frac14\left[\left(\frac{3\alpha}{\sqrt2}-1\right)^{-1}-1\right],
                                                      \label{eq:tau}\\
 e_\mu&=\frac{(1-b_e)h-A_e t}{\sqrt{(1-b_e)^2+A_e^2}},\qquad
 e_\tau=\frac{A_e h+(1-b_e)t}{\sqrt{(1-b_e)^2+A_e^2}} .
                                                      \label{eq:eaxes}
\end{align}
The ordered orthogonal matrix $U_e=(s,e_\mu,e_\tau)$ tells us how to read a neutral mass matrix with charged currents. The assignment of $s$ is testable even if one allows the two plane weights to float.

\subsection{How close to one?}

A running parameter records which short-distance contributions have been included in its definition. A mass obtained from a pole in a propagator and a mass parameter renormalised at $M_Z$ need not obey the same numerical relations. For the calculations to follow use the modified minimal subtraction prescription, denoted $\msbar$. We start with the following weak-scale values \cite{ahs},
\begin{equation}\label{eq:leptoninput}
      (u_e,u_\mu,u_\tau)=
      (2.77713\,10^{-6},\,5.85042\,10^{-4},\,0.0099378).
\end{equation}
These are extracted parameters, using electroweak and strong radiative corrections. The illustrative mass table in \sect{s:heavylines} came from a different extraction. No datum from that table is combined with \eqref{eq:leptoninput}.

For a reproducible calculation first pretend that the geometric boundary is right here at $M_Z=91.1876\GeV$. Division gives
\[
   x_e=0.0002794512,\qquad y_e=0.05887037 .
\]
Equations \eqref{eq:cubic} and \eqref{eq:tau} then give $\alpha=0.566264$, $\ell=0.345007$ and $\tau=0.992376$. The two positive plane coefficients in the order $V,G$ are $0.69014,0.13175$. The much smaller coefficient $x_e$ stands by itself. In the high-scale comparison of \apx{app:running} the stiffness changes to about $0.99234$. The difference is small because the largest contributions to the evolution multiply all three lepton couplings in the same way.

The temptation is to set $\tau=1$. This would give $\alpha=2\sqrt2/5$ exactly. At fixed $x_e$ the mass that it requires can be found from
\begin{equation}\label{eq:rigidlepton}
       (b_e-y_e)(1-b_e)=
                \left(\frac{\alpha d_e+\ell b_e}{1+\alpha\ell}\right)^2 .
\end{equation}
For $x_e<y_e<(1+x_e)/2$ the two factors on the left are decreasing and positive. The numerator on the right increases. At the weak-scale $x_e$ the solution is $y_e=0.05914106$, about $0.46\%$ too high. For comparison the relative widths quoted for $u_\mu$ and $u_\tau$ in \cite{ahs} sum to about $0.027\%$. This sum is a conservative linear estimate for the input errors. It says nothing about errors in the return mechanism. At $\tau=1$ it would take a factor of only $1.0062$ on the transmitted term in \eqref{eq:alpha} to reproduce the fitted slope.

This is a useful scale of precision for any attempt to explain the charged masses. An equality of two spring constants sounds modest as a postulate. It is being asked to survive the quantum matching of different physical processes at considerably better than one per cent.

\section{Letting both ends move}\label{s:reciprocal}
\index{reciprocity}\index{cube!scalar response}

So far the source has been fixed. A mass interaction can also act back on the object transmitting it. In this case even a term in the energy that depended only on the source can change the result. There is a simple way to say what is being held fixed when this change is made.

\begin{lemma}[Reciprocal energy]\label{lem:reciprocal}
Require the cost in either variable, with the other held fixed, to agree with \eqref{eq:onesided} up to a constant in the moving variable. The joint energy is then unique up to an overall constant,
\begin{equation}\label{eq:reciprocal}
          \calE(x,y)=L\big(\norm x^2+\norm y^2-2x^\trans\calR y\big).
\end{equation}
It is positive definite with the constant set to zero.
\end{lemma}
\begin{proof}
Expand $F$ in $x$. The quadratic term is $L\norm x^2$ and the cross term is $-2x^\trans(I+\tau bb^\trans)y$. Symmetry of $\calR$ gives the required expansion in $y$ too. Any difference between two such energies is independent of each argument separately. Positivity follows by adding $\norm{x-\calR y}^2$ to $y^\trans(I-\calR^2)y$ and using $\normop\calR<1$.
\end{proof}
Equality of the full conditional costs includes their curvatures. Equality of their minimisers would leave more freedom. For example along each eigendirection of $\calR$ one could rescale the cost separately while keeping both conditional response maps fixed.

\subsection{Why eight vertices?}

The original tetrahedron and its negative form a cube. Write $W$ for the matrix of the eight unit vertices as rows. From the signs of their coordinates,
\begin{equation}\label{eq:rigidcube}
                 W^\trans W=\kappa^2 I,\qquad \kappa^2=\frac83 .
\end{equation}
Any eight nonnegative weights of total eight give exactly the same axial response,
\[
       h^\trans W^\trans\diag(w_i)Wh=\frac13\sum_i w_i=\frac83,
\]
because the vertices lie on two parallel faces perpendicular to $h$. Even allowing signed weights does not change this argument. There is no adjustment available by moving weight from one vertex to another.

A different observable becomes available if the mean itself moves. Let $\Phi$ consist of eight canonically normalised real scalar fields, singlets under the gauge group. Use the orthogonal coordinates
\begin{align*}
 C&=W/\kappa,\qquad d_0=\one/\sqrt8,\\
 A&=C^\trans\Phi,\quad D=d_0^\trans\Phi,\quad
                       Z=\Phi-CA-d_0D .
\end{align*}
There are three vector amplitudes, one mean and four remaining amplitudes. Keep the last four as free spectators. The proposed exchange between the first edge and the midpoint direction has tensor $E=sh^\trans+hs^\trans$, with $Eh=s$. We couple the mean to the output line $s$, and feed the vector to the cyclic successor $Q$ of \eqref{eq:successor}. Thus
\begin{equation}\label{eq:identify}
            x=sD,\qquad y=QA,\qquad K=s^\trans\calR Q .
\end{equation}
These are physical assignments. The successor contains a reflection. The cubic action used here is that of vertex permutations of the inscribed tetrahedron, including improper orthogonal transformations.

Choose a positive scalar mass scale $M$ and source along $h$. The potential is
\begin{equation}\label{eq:axial}
 U_\Phi=\frac{M^2}{2}\left[
              \frac{\calE(sD,QA)}L+\norm Z^2-2M(Wh)^\trans\Phi\right].
\end{equation}
The coefficient of the linear term has been chosen so that clamping $D=0$ would give $\langle\Phi\rangle=MWh$. With the clamp released, the axial response in the same units will be denoted by $\eta=(Wh)^\trans\langle\Phi\rangle/M$. We ask how far this can move from $8/3$. The motivation for examining this particular response was a discrepancy of the rigid value in the quark data. This history matters when interpreting the numerical comparison.

\section{A mass ratio for the mediators}\label{s:mediators}
\index{scalar mediator}\index{spectral representation!scalar exchange}

In the order $A,D$ the Hessian divided by $M^2$ and the two stationarity equations are
\[
   \calH=\begin{pmatrix} I_3&-K^\trans\\-K&1\end{pmatrix},
      \qquad A=M\kappa h+K^\trans D,\qquad D=KA.
\]
Let $\lambda_K=\norm K$. The two-dimensional plane orthogonal to $K^\trans$ in vector space has unit eigenvalue. On the remaining two-dimensional space the eigenvalues are $1-\lambda_K,1+\lambda_K$. This predicts two shifted scalar squared masses $m_\pm^2=M^2(1\pm\lambda_K)$ at tree level.

\begin{theorem}[Static response and mass splitting]\label{thm:gain}
The model \eqref{eq:axial} fixes
\begin{align}
  \frac{m_+^2-m_-^2}{m_+^2+m_-^2}
       &=\lambda_K=\frac{\sqrt{1+\tau+\tau^2}}{1+4\tau},\notag\\
  \frac{\eta}{8/3}
       &=1+\frac{1}{2\tau(7+15\tau)}
         =1+\frac{1}{2(1+\tau+\tau^2)}
                       \frac{\lambda_K^2}{1-\lambda_K^2}.
                                                      \label{eq:gain}
\end{align}
\end{theorem}
\begin{proof}
Since $Qh=-j$, $b^\trans j=0$ and $b^\trans s=-1/\sqrt2$,
\[
             Kh=-\frac1{\sqrt2 L},\qquad
             KK^\trans=s^\trans\calR^2s=\frac{1+\tau+\tau^2}{L^2}.
\]
It follows that $1-\lambda_K^2=\tau(7+15\tau)/L^2>0$. Eliminating the mean gives
\[
    \frac{\langle A\rangle}{M\kappa}
      =(I-K^\trans K)^{-1}h
      =h+\frac{K^\trans Kh}{1-\lambda_K^2}.
\]
Take the component along $h$ and multiply by $\kappa^2$.
\end{proof}

\plate[.94]{reciprocal}{On the left the sign of the source on the two opposite faces of the cube. On the right the spectral weights of the axial response. Releasing one scalar produces two displaced poles of equal residue.}

The two displaced peaks in \fig{reciprocal} suggest probing the heavy modes before integrating them out. With Euclidean momentum squared $zM^2$ the dimensionless response of a unit axial source is
\begin{align}
 \chi_A(z)&=(h^\trans,0)(\calH+zI)^{-1}(h,0)^\trans\notag\\
 &=\frac{1-w}{1+z}
  +\frac w2\left(\frac1{1+z-\lambda_K}+\frac1{1+z+\lambda_K}\right),
          \qquad w=\frac{(Kh)^2}{\lambda_K^2}.       \label{eq:spectrum}
\end{align}
Projection of $h$ onto the $K^\trans$ line gives the fraction $w$ of the strength. The symmetric and antisymmetric combinations with the mean share it equally. All residues are positive and sum to one. The first moment in squared mass is also unchanged. Moving a pair of equal residues apart at fixed centre increases the inverse moment, which explains the sign of the static effect.

At $\tau=0.99234$ one obtains
\[
             m_-/M=0.80795,\qquad m_+/M=1.16069,\qquad
                               \eta\simeq2.72806 .
\]
The enhancement is about $2.30\%$. Retaining only a single round trip would give $2.02\%$. The difference will be visible at the precision of the comparison. Adding the allowed term $M^2(KA)^2/2$ would instead complete a square in $D$ and remove the entire enhancement.

\subsection{Eliminating the stiffness}

We can remove even the name of the adjustable spring constant from the test. Let $r_0=3\alpha/\sqrt2-1$ be determined by the charged spectrum using \eqref{eq:cubic}. Substituting $\tau=(1-r_0)/(4r_0)$ gives
\begin{equation}\label{eq:eliminated}
  16\lambda_K^2=1+2r_0+13r_0^2,\qquad
  \frac{3\eta}{8}-1=\frac{8r_0^2}{(1-r_0)(15+13r_0)} .
\end{equation}
Both right sides increase strictly on $0<r_0<1$. For the second, the numerator increases and its positive denominator $15-2r_0-13r_0^2$ decreases. The separated heavy poles cannot be arbitrarily close even if the axial response is almost rigid. At the stiff end $\lambda_K\to1/4$ while the displaced residues tend to zero. At the soft end $\lambda_K\to1$, the lower mass tends to zero and the susceptibility diverges. Integrating out both shifted poles would then require external momenta much smaller than the lighter mass.

\subsection{Recognising the three poles}

Suppose the axial response is measured as a positive sum or integral of poles, normalised to total strength one. Use the mean squared mass as $M^2$, and let $\mu_j$ be the moments of $Y=m^2/M^2-1$. With $\mu_2>0$ and finite sixth moment there is an exact converse to \eqref{eq:spectrum}. Put $r=\sqrt{2\mu_2}$. This is the response of the proposed cube for some finite positive stiffness if and only if
\[
  0<r<1,\quad \mu_2\mu_6=\mu_4^2,\qquad
                   16\mu_4/\mu_2=1+2r+13r^2 .
\]
Indeed \eqref{eq:spectrum} gives $\mu_{2k}=w\lambda_K^{2k}$ for $k\geq1$ and $\mu_2=(Kh)^2=r_0^2/2$. Conversely the middle equality is saturation of Cauchy--Schwarz for $Y,Y^3$. Thus $Y^3=(\mu_4/\mu_2)Y$ almost everywhere. Only zero and two opposite displacements can occur. The vanishing mean gives equal strengths on the displaced pair, whose total strength is fixed by the variance. The last equality gives exactly \eqref{eq:eliminated} with $r_0=r$. This also fixes the stiffness. A continuous spread of squared masses of positive weight makes the middle equality strict.

\subsection{How far can a weak extra pole move the force?}

For an imperfect spectrum set $c=\mu_4/\mu_2<1$ and $q(Y)=Y^3-cY$. The defect $D=\mathbb E q(Y)^2=\mu_6-\mu_4^2/\mu_2$ measures the failure of saturation. Suppose every squared mass in units of $M^2$ is at least $g>0$. Put $a=1+z$ for $z\ge0$ and form
\[
  H_a(Y)=\frac{q(-a)^2-q(Y)^2}{(a+Y)q(-a)^2},\qquad
  0\le\mathbb E\frac1{a+Y}-\mathbb E H_a(Y)
       \le\frac{D}{(z+g)a^2(a^2-c)^2}.
\]
The numerator vanishes at $-a$. Thus $H_a$ is a polynomial of degree five and its mean is known from the moments. Subtraction leaves the nonnegative remainder $q(Y)^2/[(a+Y)q(-a)^2]$, giving the bound. If $\mu_3=\mu_5=0$, the masses at displacements $0,\pm\sqrt c$ with total displaced weight $\mu_2/c$ reproduce all five moments. Their response is exactly the lower bound.

A lower mass limit matters even when every measured moment is accurate. In the cube spectrum move weight $2\epsilon$ from the centre to equal shares at $Y=\pm(1-\epsilon^2)$. Each fixed moment converges to its original value. At zero momentum the lighter pole alone contributes $1/\epsilon$. At any positive $z$ the bound remains useful even with $g=0$.

The same six edges have entered twice. In a charged lepton they measure a direction. In a cube of scalar amplitudes they decide how an axial displacement excites a mean. To turn this into a relation between masses across the two sectors we have one more obligation. We must exhibit a fermion exchange for which precisely this static response, with the stated units, is observable.
\chapter{The Quark Triangle}\label{ch:quarks}

Suppose there were only two families. In each charge sector a real matrix could choose a light line and a heavy line. The angle between the two heavy lines would already affect decay rates. A phase could be placed on a component of one of the lines, but all phases in the two by two mixing matrix could be removed by rephasing the quarks. With three families the same freedom leaves a residue. Three complex numbers must now close a triangle, and the triangle can have an area.

In the tetrahedron the third direction can be introduced with a very small coefficient. This makes its mass small in a particularly interesting way. Its first-order shift is exactly zero. Its leading shift at second order is enhanced by the small mass of its neighbour. The resulting hierarchy and the angle by which the new direction moves are two aspects of the same calculation.

\section{An exchange with two small ends}\label{s:qexchange}
\index{quark masses!exchange mechanism}\index{vectorlike quarks}

Use the common $s,h,t$ frame of \chapterref{ch:charged} for both chiralities and both charges. Interchanging vertices one and two reverses $s$. Interchanging three and four reverses $t$. Among symmetric matrices, being odd under the first operation and even under the second leaves just the line
\[
                               E=sh^\trans+hs^\trans .
\]
Indeed an odd entry must have exactly one index $s$, and that other index cannot be $t$. The parity requirement is a choice of channel. We allow this channel alongside a leading interaction which is even under reversal of $s$.

Let $r$ be a signed real coupling. Use the same two directions as for charged leptons, in precisely the normalisations \eqref{eq:alpha} and \eqref{eq:ell}. Propose
\begin{equation}\label{eq:qtexture}
   X(r)=VV^\trans+rGG^\trans,\qquad
   N(r)=X(r)+\eta r^2 E .
\end{equation}
Here $V$ denotes the charged direction. We shall use $V_{\rm CKM}$ or its indexed entries for the mixing matrix. Why a square on $r$? We can obtain it from two vertices of a single exchange if they have the same small coupling. The equality between them has to be specified.

\subsection{The fields and the normalisation}

For $f=u,d$ add three heavy Dirac colour triplets, assembled as a family vector $F_f$. Both their chiralities transform like $f_R$, so a gauge-invariant mass is allowed. Their vector and mean sources on the cube are as in \eqref{eq:axial}. Denote by $S_f=h^\trans A_f$ the component that couples to charge $f$. For the present calculation it is enough that each has
\[
                    \frac{\langle S_f\rangle}M=X_0
                       =\frac{\eta}{\kappa},\qquad \kappa=\sqrt{8/3}.
\]
We will distinguish a shared scalar and two separated scalars below. The reference fermion coupling to a single light doublet is
\begin{align}
 -\calL_{\rm ex}=\sum_{f=u,d}\big\{&
  a_f \overline Q_L\Phi_f P_f
       [X(r_f)f_R+\kappa r_f E F_{fR}]\notag\\
       &+\overline F_{fL}[M F_{fR}-r_f S_f f_R]\big\}+\hc .
                                                         \label{eq:qUV}
\end{align}
Here $a_f>0$ and $\Phi_u=\widetilde H,\Phi_d=H$. For the two signs of the plane term and the relative phases choose
\begin{align}
         r_u&=q>0,\quad r_d=-p<0,\notag\\
         P_d&=P_u^*=\diag(\ee^{\ii\pi/4},1,\ee^{\ii\psi/2}).
                                                        \label{eq:phaseq}
\end{align}
The quarter turn in the relative first entry is a discrete hypothesis. The phase $\psi$ is adjustable. The factor $\kappa$ in \eqref{eq:qUV} has the following geometric convention. Embed a unit vector on the cube as $CF$, with $C=W/\kappa$. Reading the result with $W^\trans$ gives $\kappa F$. We have used this unnormalised readout at the first vertex. The second vertex reads the vacuum displacement in units of $M$. Changing either convention relative to the leading interaction changes the mass law.

In the right-handed space order the columns as light, heavy. Set $d_f=r_fX_0$ and $x_f=1+d_f^2$. The orthogonal change of variables
\[
         \binom{f_R}{F_{fR}}_{\!\rm old}=
          \frac1{\sqrt{x_f}}
                  \begin{pmatrix}I&-d_f I\\d_f I&I\end{pmatrix}
                         \binom{f_R}{F_{fR}}_{\!\rm new}
\]
turns the lower row into $(0,M\sqrt{x_f}I)$. It preserves both kinetic and gauge terms. The two upper columns now couple to the Higgs with
\begin{align}
     Y_f&=C_fP_f N(r_f),\qquad C_f=\frac{a_f}{\sqrt{x_f}},\notag\\
     Z_f&=C_fP_f[\kappa r_f E-d_f X(r_f)] .                 \label{eq:qYZ}
\end{align}
The coefficient of $E$ in $N$ is $\kappa r_f d_f=\eta r_f^2$. This gives the promised mass interaction together with the heavy column it implies. At external momenta and electroweak masses small compared with $M$, the leading light Yukawa matrix is $Y_f$. Mixing with the heavy left-handed singlets after symmetry breaking changes the light charged current at order $v^2/M^2$ for fixed dimensionless couplings.

\section{Why the first mass is cubic}\label{s:qsmall}
\index{quark masses!cubic hierarchy}

Omit the charge subscript for a moment. Along $s,h,t$ the matrix is
\begin{equation}\label{eq:qarray}
 N(r)=
 \begin{pmatrix}
 0&\eta r^2&0\\
 \eta r^2&\alpha^2+r&\alpha+r\ell\\
 0&\alpha+r\ell&1+r\ell^2
 \end{pmatrix}.
\end{equation}
Define $A=1+\alpha^2$, $B_0=1+\ell^2$ and $\Delta=1-\alpha\ell$. Its trace, sum of principal minors of order two and determinant are
\begin{equation}\label{eq:qthree}
        A+rB_0,\qquad r\Delta^2-\eta^2r^4,\qquad
                   -\eta^2 r^4(1+r\ell^2).
\end{equation}
The plane determinant is the signed weight $r$ times the squared area of the two generating vectors. The full determinant uses only the first row and the surviving $tt$ entry.

\begin{proposition}[Hierarchy and rotation]\label{prop:hierarchy}
For fixed positive $\eta$ and the slopes in \eqref{eq:alpha}--\eqref{eq:ell}, as $r$ tends to zero the three signed eigenvalues in order of increasing magnitude obey
\begin{align}
   \lambda_3&=A+O(r),\qquad
   \lambda_2=\frac{\Delta^2}{A}r+O(r^2),\notag\\
   \lambda_1&=-\frac{\eta^2}{\Delta^2}r^3+O(r^4).
                                                       \label{eq:qsmall}
\end{align}
Set $n=(h-\alpha t)/\sqrt A$. The light eigenvector with positive $s$ component is
\[
                 s-\frac{\eta\sqrt A}{\Delta^2}r\,n+O(r^2).
\]
Its leading angle away from $s$ has square $|\lambda_1/\lambda_2|+O(|r|^3)$.
\end{proposition}
\begin{proof}
At zero the vector $V/\sqrt A$ has eigenvalue $A$. Its orthogonal plane is spanned by $s,n$. The term linear in $r$ restricts to $\diag(0,\Delta^2/A)$ in that plane. To see the perturbation directly, eliminate the heavy row in $N-\lambda I$ for $|\lambda|<A/2$. The heavy denominator stays away from zero. The two off-diagonal entries connecting the plane to the heavy line are of orders $r^2,r$ respectively. Their product changes the $sn$ entry only at order $r^3$. The resulting plane matrix before subtracting $\lambda I$ has entries of orders
\[
          \begin{pmatrix}
          O(r^4)&\eta r^2/\sqrt A+O(r^3)\\
          \eta r^2/\sqrt A+O(r^3)&r\Delta^2/A+O(r^2)
          \end{pmatrix}.
\]
Dividing by $r$ separates the two roots at zero. The larger of them in magnitude gives $\lambda_2$. The determinant in \eqref{eq:qthree} then gives $\lambda_1$. The second plane row gives the displayed eigenvector and the eliminated component is of order $r^2$.
\end{proof}

A matrix entry of order $r^2$ has therefore produced a mass of order $r^3$. In each sector masses are positive singular values. A negative real eigenvalue can be made positive by changing the corresponding right column. That change must be tracked separately for a strong interaction phase.

For the first two families the two small real rotations are compared with a relative factor of $\ii$ on $s$. If $|\psi|=O(\epsilon)$ and $\epsilon=\max(p,q)$, the leading terms give
\begin{equation}\label{eq:GST}
       |V_{us}|^2=\frac{u_d}{u_s}+\frac{u_u}{u_c}+O(\epsilon^3)
                   \quad\text{at the matching scale}.
\end{equation}
Indeed, the down middle vector is $n$ plus its small $s$ component and a tilt towards $V$ of first order. Its overlap with the up light vector is the sum of an imaginary first-order term from $s$ and a real one from $n$. The heavy tilt contributes at higher order. This relation clarifies the role of the quarter turn. In the numerical comparison we retain the entire matrix since an error of order $p$ relative to the leading result would be substantial.

\section{Two determinations of one strength}\label{s:qinverse}
\index{quark masses!inverse test}

A direct way to test \eqref{eq:qtexture} uses masses before the mixing fit. Suppose a charge sector at the matching scale has singular values in the ratios $x:y:1$. Choose the signs suggested by \eqref{eq:qsmall}, so the real eigenvalues of $N$ are $H(-\sigma x,\sigma y,1)$, with $\sigma=+1$ for up and $-1$ for down. The trace gives
\[
                     H(r)=\frac{A+rB_0}{1+\sigma(y-x)} .
\]
Eliminate $\eta^2r^4$ between the determinant and the second invariant. Solve for $r$ and then for the strength,
\begin{align}
 0&=r\Delta^2-H(r)^2[\sigma(y-x)-xy]
                  -\frac{H(r)^3xy}{1+r\ell^2},\notag\\
 \widehat\eta&=\frac1{r^2}
                 \sqrt{\frac{H(r)^3xy}{1+r\ell^2}} .
                                                      \label{eq:inverseq}
\end{align}
The two positive normalisations and both row phases have disappeared.

\begin{lemma}
For $0.55\leq\alpha\leq0.59$, $0<y\leq0.025$ and $0<x/y\leq0.06$, the first equation in \eqref{eq:inverseq} has exactly one solution in $|r|\leq0.1$. Its sign is $\sigma$.
\end{lemma}
\begin{proof}
In this box $\ell<0.36$, $\Delta^2>0.62$, $1+r\ell^2>0.987$, $0<H<1.50$ and $0<H'<1.17$. Also $xy<0.000038$. The sum of the absolute values of the last two terms is bounded by
\[
             1.50^2(0.025+0.000038)+
                        1.50^3(0.000038)/0.987<0.057.
\]
Differentiating gives a bound of $0.09$ on the sum of the derivative magnitudes, using $2HH'$ for the first factor and $3H^2H'/0.987+H^3\ell^2/0.987^2$ for the second. Hence the function increases and crosses zero. At zero its sign is $-\sigma$ because $y-x\geq0.94y$ while $x\leq0.0015$.
\end{proof}

\subsection{Running upwards without the proposed matrices}

Start with the four measured lattice coordinates and the running top coupling in Table~\ref{tab:edata}. Fix the bottom coupling as in \eqref{eq:fixed}. Invert \eqref{eq:lattice} and evolve the resulting two spectra upwards to $M=3.4\,10^{11}\GeV$ using \sect{s:ebetas}. No mass law is imposed on this evolution. For the small dependence of the running on quark mixing take external sines $0.2251,0.04193,0.00370$ for the $12,23,13$ angles, and phase $1.139$ radians \cite{ahs}. Use $Y_u$ diagonal and $Y_d=V_{\rm CKM}\diag(u_d,u_s,u_b)$ with $V_{\rm CKM}=R_{23}R_{13}R_{12}$. Each plane rotation has positive upper off-diagonal sine and negative lower one. Multiply the upper $13$ sine by $\exp(-\ii\delta)$ and the lower by its conjugate phase.

The singlet correction in \eqref{eq:matchsinglet} leaves quark mass ratios unchanged. Now apply \eqref{eq:inverseq} with the lepton stiffness $0.992344$. The two results are
\begin{align*}
           (r_u,\widehat\eta_u)&=(0.009034,\ 2.75535),\\
           (r_d,\widehat\eta_d)&=(-0.049762,\ 2.72218).
\end{align*}
Propagate the five input errors with the lattice covariance of \sect{s:cov}. In detail, perturb each input vector by plus and minus $0.01$ times each column of its covariance square root, difference the two outputs and divide by $0.02$. The resulting two by five matrix times its transpose gives, to the precision shown,
\begin{equation}\label{eq:covinv}
 C_\eta=10^{-4}
       \begin{pmatrix}9.900&-2.469\\-2.469&1.846\end{pmatrix}.
\end{equation}
The negative correlation matters. With $z=(\widehat\eta_u,\widehat\eta_d)^\trans$ the closest common value is
\[
           \frac{\one^\trans C_\eta^{-1} z}{\one^\trans C_\eta^{-1}\one}
                         =2.73076\ \pm\ 0.00855 .
\]
The width is $(\one^\trans C_\eta^{-1}\one)^{-1/2}$, conditional on all fixed inputs. In \fig{inversions} the squared distance of the centre from the line of equality is $0.66$ in this metric. At the reciprocal value it is $0.76$ and at the rigid value about $57$. Linear propagation so far from the centre is a diagnostic only. Below we refit the original observables.

\plate[.92]{inversions}{Inferring two independent coefficients by upward evolution. The ellipses have radii one and two in the metric of \eqref{eq:covinv}. The dashed line requires common strength. Each point on it specifies a different physical proposal.}

A useful check is to raise the fixed bottom coupling to $0.01639$, one quoted width higher. The common value becomes $2.72682$. Keeping the original bottom coupling but moving the boundary to $10^{10}\GeV$ gives $2.74130$. It would be misleading to quote the last digits of the reciprocal strength as the precision with which the masses have confirmed it.

\section{The triangle and its handedness}\label{s:triangle}
\index{unitarity triangle}\index{CP violation!weak}\index{Jarlskog invariant}

Let $O_u,O_d$ be real orthogonal left singular frames of $N(q),N(-p)$. At tree level \eqref{eq:ckm} gives
\begin{equation}\label{eq:treeckm}
          V_{\rm CKM}=O_u^\trans\diag(\ii,1,\ee^{\ii\psi}) O_d .
\end{equation}
Changing the phases of mass eigenfields multiplies rows and columns by phases. To see the obstruction to making everything real, use the three numbers
\[
            z_i=V_{id}V_{ib}^*,\qquad i=u,c,t .
\]
Row phases cancel. A column change rotates the three numbers by one common angle. Column orthogonality says $z_u+z_c+z_t=0$. Provided $z_c\ne0$ we may draw the vertices at $0,1,-z_u/z_c$ and define
\[
              \gamma=\arg(-z_u/z_c),\qquad
              \beta_{\rm CKM}=\arg(-z_c/z_t) .
\]
The twice signed area before normalising has magnitude $|J|$, where
\begin{equation}\label{eq:Jq}
      J=\imag(V_{us}V_{cb}V_{ub}^*V_{cs}^*) .
\end{equation}
For instance $\imag(z_u z_c^*)=-J$ by orthogonality of the $u,c$ rows. The area after normalisation, as in \fig{qtriangle}, is $|J|/(2|z_c|^2)$. Complex conjugation preserves every side length and reverses the orientation. With two families a pair of numbers adding to zero spans no area.

\plate[.83]{qtriangle}{The low-energy triangle at the reference solution. The apex is the rephasing-invariant ratio $-z_u/z_c$. The angles at zero and one are respectively $\gamma$ and $\beta_{\rm CKM}$.}

For nondegenerate masses a nonzero area is intrinsic to the two mass matrices. In the up eigenbasis put $U=\diag(a_i)$ and $D=V_{\rm CKM}\diag(b_j)V_{\rm CKM}^\dagger$, where $a_i,b_j$ are squared singular values. The commutator has entries $(a_i-a_j)D_{ij}$ and zero diagonal. Expanding its determinant gives
\begin{equation}\label{eq:Jdet}
 |\det[U,D]|=2|J|\prod_{i<j}|a_i-a_j|\prod_{i<j}|b_i-b_j| .
\end{equation}
To verify the second product, $\imag(D_{12}D_{23}D_{31})$ is cubic in the $b_j$. When two coincide, $D$ is a scalar plus a single column projector and the product is real. The cubic is therefore a multiple of the three differences. The coefficient of $b_1^2b_2$ is a sum of the three imaginary quartets formed from the first two columns, each weighted by the squared modulus of a different entry of column one. Row and column orthogonality give these quartets a common signed area, up to the orientation chosen for the product. The weights sum to one. This proves \eqref{eq:Jdet}, the commutator criterion of \cite{jarl}. Degeneracy requires care since a rotation within a degenerate space changes the putative triangle.

\subsection{Why one modulus gives two branches}

Even with known masses the phase can remain ambiguous. For example take the componentwise products of the charm and bottom singular vectors in \eqref{eq:treeckm} to be $a,b,c$. Then $V_{cb}=\ii a+b+c\exp(\ii\psi)$. For $d=\sqrt{a^2+b^2}$ and $cd\ne0$,
\begin{equation}\label{eq:twobranches}
       \cos(\psi-\psi_*)=\frac{|V_{cb}|^2-a^2-b^2-c^2}{2cd},
                  \qquad \psi_*=\operatorname{atan2}(a,b).
\end{equation}
There are two solutions modulo $2\pi$ in the interior of the allowed interval. They are reflections about $\psi_*$ with the first quarter turn held fixed. Complex conjugation would reverse the quarter turn as well. A second modulus involves a different triple of products, so it can resolve the ambiguity. Evolution changes the equation for the measured modulus. Both branches must be followed when withholding phase information.

\section{A comparison at the weak scale}\label{s:fullq}
\index{quark masses!joint comparison}

Reverse the direction of calculation. At $M$ impose the two matrices \eqref{eq:qYZ} and the lepton prescription of \apx{app:running}. Evolve downwards, computing the top contribution to the flow from the evolving matrix. Use the twelve coordinates of Table~\ref{tab:edata} and the full covariance specified there. The score $Q_q$ is the sum of squares in units where that covariance becomes the identity, after the two common hadronic coordinates are fitted. No solar splitting or neutrino mixing angle is fitted. The normal neutrino splitting \eqref{eq:atm} fixes a strength which affects the charged match slightly.

At one local solution,
\begin{align*}
       (q,p,\psi)&=(0.00905884,0.04967188,0.08891596),\\
        (\tau,\eta)&=(0.99234414,2.72806077).
\end{align*}
The phase is in radians. The resulting couplings are shown in Table~\ref{tab:qfit}. To read them as running mass parameters at $M_Z$ multiply by $v/\sqrt2$ in the same convention. For example the up and charm entries correspond to approximately $1.21\MeV$ and $0.625\GeV$. These values cannot be compared directly with light-quark masses quoted at $2\GeV$.

\begin{table}[htbp]\centering
\caption{Singular values in the reference solution. The upper pair of rows is just below the common match. Both overall scales are adjusted, one through the bottom condition.}\label{tab:qfit}
\begin{smalltable}
\begin{tabular}{@{}llrrr@{}}
\toprule
Scale & Charge & Light & Middle & Heavy\\
\midrule
$M_-$ & Up & $3.19473\,10^{-6}$ & 0.00165773 & 0.496295\\
      & Down & $7.23573\,10^{-6}$ & 0.000142992 & 0.00702263\\
$M_Z$ & Up & $6.86226\,10^{-6}$ & 0.00356079 & 0.965011\\
      & Down & $1.52288\,10^{-5}$ & 0.000301002 & 0.016300\\
\bottomrule
\end{tabular}
\end{smalltable}
\end{table}

At the low scale one obtains
\begin{align}
  |V_{\rm CKM}|&=
  \begin{pmatrix}
  .974382&.224864&.003870\\
  .224755&.973562&.040775\\
  .007993&.040171&.999161
  \end{pmatrix},\notag\\
   J&=2.997\,10^{-5},\quad
     \gamma=60.13^\circ,\quad\sin(2\beta_{\rm CKM})=0.7471 .
                                                       \label{eq:weakV}
\end{align}
The largest deviation in a single quoted marginal error is $|V_{us}|$, about $1.69$ widths above its centre. The four mass coordinates are $4.57764$, $0.084749$, $0.0042878$ and $0.0019272$. These, the mixing data and the top coupling enter one cost. The previous upward comparison used several of the same data and cannot be added to it.

\begin{table}[htbp]\centering
\caption{Refitting the continuous coordinates under different conditions. The last two columns use identical inputs in each row. The fractional bottom conversion is defined in \eqref{eq:lattice}.}\label{tab:refitq}
\begin{smalltable}
\begin{tabular}{@{}lrrr@{}}
\toprule
Choice & Free $\eta$ & $Q_q$ free & $Q_q$ reciprocal\\
\midrule
Reference &2.72402&5.547&5.830\\
Only marginal errors &2.71765&5.085&5.751\\
Bottom released &2.71302&3.926&5.636\\
One-loop evolution &2.72088&5.858&6.755\\
$M=10^{10}\GeV$ &2.73622&3.913&5.044\\
$M=10^{12}\GeV$ &2.72061&6.564&7.530\\
$f_b=0.995$ &2.72091&4.759&5.647\\
$f_b=1.005$ &2.72710&6.584&6.600\\
\bottomrule
\end{tabular}
\end{smalltable}
\end{table}

In the reference comparison the rigid cube gives $Q_q=62.06$ after refitting. Letting both ends respond reduces it to $5.83$. A free strength gives $5.55$. The modest cost of fixing the strength by \eqref{eq:gain} is interesting. The law was chosen with knowledge of the problem it had to solve, and several modelling choices affect a difference of this size. Table~\ref{tab:refitq} makes this dependence explicit. These are values reached by local constrained fits. How often might another experiment give a cost as high as $5.83$ if this model were true? In \sect{s:resample}, $941$ of $2048$ simulated experiments do so. This checks the fit conditional on the chosen model. It gives no probability for the model itself.

There is a sharper difficulty away from the fitted inputs. The predicted ratio $|V_{ub}/V_{cb}|=0.09492$ has a conditional linearised width $0.00096$. A baryonic extraction gives $0.079\pm0.003\pm0.004$ \cite{bary}, a difference of about three combined widths if treated as independent. The high momentum transfer $B_s$ extraction $0.0946$ with combined width about $0.008$ \cite{bs} is close. Each comparison involves its own form factors. The tension with the first survives the improvement of the mass law.

\subsection{How well is the quarter turn known?}
\index{quark mixing!quarter turn}

Replace the first phase in \eqref{eq:phaseq} by $\exp(\ii\vartheta/2)$ in $P_d$, with its conjugate in $P_u$. Neither singular spectrum at the boundary changes. In \eqref{eq:GST} the contributions to the amplitude have the same relative sign before the phase is inserted, because $r_d$ and $r_u$ have opposite signs. Squaring now adds
\[
                    2\sqrt{\frac{u_d u_u}{u_s u_c}}\cos\vartheta
\]
to the displayed leading result. A small increase of $\vartheta$ from $90^\circ$ can relieve precisely the excess in $|V_{us}|$.

With the reciprocal strength retained and the entire evolution repeated, the local fit gives
\[
       \vartheta=92.89^\circ\pm1.56^\circ,\qquad
       |V_{us}|=0.222930,\qquad Q_q=2.414 .
\]
The width is from local curvature as detailed in \sect{s:esolve}. Allowing both $\eta$ and $\vartheta$ to vary gives $2.73109$ and $93.18^\circ$ with $Q_q=2.288$. Thus the apparent closeness to the simple angle comes with a visible cost. For comparison, imposing $72^\circ$ or $120^\circ$, elementary turns of a pentagonal or triangular face, gives costs of $166.4$ and $300.9$ respectively on the same local branch. We keep the original quarter turn for the tests that follow. Substituting its fitted value would use up a prediction.

\section{A phase in the determinant}\label{s:strong}
\index{CP violation!strong}\index{cube!orthogonal scalar sectors}

A phase can be harmless in a weak current and still enter the strong interactions. In the convention of \cite{thqcd} the invariant strong angle is $\bar\theta=\theta-\arg(\det M_u\det M_d)$, where the determinants include all coloured quarks of each type. Chiral changes of variables move a phase between the two terms. A real positive product at tree level is therefore of interest if the input gluonic angle vanishes.

In the block triangular basis of \eqref{eq:qYZ} the heavy determinants are positive and the phases of $\det P_u,\det P_d$ cancel. Each light determinant after removing its phase is negative by \eqref{eq:qthree}. Their product is positive. Within the light evolution used here the determinant phase also stays constant. Indeed
\[
            \frac{\dd}{\dd\log\mu}\arg\det Y
                =\imag\tr(\dot Y Y^{-1}).
\]
In \eqref{eq:qbeta} each trace on the right is real, including $\tr(UD)$ since its conjugate is $\tr(DU)$. Finite matching with new interactions is a separate matter.

Consider just one potential correction, $N\mapsto N+\ii\epsilon ss^\trans$. The rank-one determinant formula gives its phase shift exactly on the continuous branch,
\begin{equation}
 \delta\arg\det N=\arctan\left[
             -\frac{\epsilon\Delta^2}
                      {\eta^2 r^3(1+r\ell^2)}\right].
                                                       \label{eq:fragileq}
\end{equation}
The cofactor of the first diagonal entry is $r\Delta^2$. In the up sector the linear coefficient has magnitude $1.17\,10^5$. An imaginary displacement of order $10^{-15}$ in this normalisation would matter at the $10^{-10}$ level relevant to neutron electric dipole searches \cite{thqcd}. Equation \eqref{eq:fragileq} is a sensitivity, with no assertion that this displacement has been generated. It illustrates the extraordinary burden on a theory that explains a light mass by a small determinant.

\subsection{Which corrections are harmless?}
\index{CP violation!polynomial corrections}

Now suppose the only family matrices entering a matching factor on the left are $U=Y_uY_u^\dagger$ and $D=Y_dY_d^\dagger$. For one species take $Y\mapsto H Y$ with real coefficients in
\[
          H=jI+rU+sD+aU^2+bD^2+cUD+dDU .
\]
Even for $H$ far from identity we have
\begin{equation}\label{eq:finitephase}
 \imag\det H=(c-d)(ab-cd)\,\imag\tr(U^2D^2UD).
\end{equation}
In particular the imaginary part vanishes when the two by two array of quadratic coefficients has rank one, even for $c\ne d$.

To prove this, complex conjugation reverses a word inside a trace. Every word with at most two of either letter can be rotated into its reverse. With two copies the rotation merely interchanges the lengths of the two intervening runs. Thus all words through length five give real traces. At length six only words with three of each letter remain to be tested. Count the copies of $D$ between successive copies of $U$. Only gaps $0,1,2$ in some order give distinct cyclic words on reversal. Take $T=\imag\tr(U^2D^2UD)$ as the positive orientation. In $\imag\tr H^3$ the terms containing both squares contribute $3ab(c-d)T$ and those formed only of mixed pairs give $3cd(d-c)T$. In the determinant expansion only $\tr H^3/3$ can be complex since $\tr H$ and $\tr H^2$ are real. This proves \eqref{eq:finitephase}.

Expanding $\tr[U,D]^3$ the same way gives $6\ii T=3\det[U,D]$. Thus \eqref{eq:Jdet} measures the entire suppression. Table~\ref{tab:qfit} and \eqref{eq:weakV} give $|T|\simeq2.10\,10^{-24}$ at $M_Z$. If $|a|,|b|,|c|,|d|\le1$ and $\re\det H\ge1/2$, the corresponding change of angle is below $1.7\,10^{-23}$ radians. New independent family matrices can escape this argument, as in \eqref{eq:fragileq}.

The cube can prevent a particular exchange. On its vertices with signs $s_i$ take the four functions $1,s_1,s_2,s_3$ and a second set obtained by multiplying them by $s_1s_2s_3$. All eight are orthonormal since each nonconstant product of distinct signs sums to zero. The four spectators $Z$ of \sect{s:reciprocal} can therefore supply a second copy of the active response. Assign $A_u,D_u$ and $A_d,D_d$ to the two sets respectively, each with the costs of \eqref{eq:axial} and no mixed term. Both yield the same $\eta$. Graphs requiring a scalar propagator from $S_u$ directly to $S_d$ vanish. The common Higgs and weak fields still couple the sectors and a mixed potential would require independent control.

A small mass was possible because certain entries vanished. We have seen how much depends on the survival of those zeros. In the neutral sector a single absence has a sharp geometrical meaning, a vector orthogonal to two sources.
\chapter{Two Sources and a Pentagon}\label{ch:neutral}

The five regular solids entered our story in pairs, with the tetrahedron alone in being its own dual. Most of the work since then has been done by the tetrahedron and its embedding in a cube. What could a pentagonal face contribute that neither of them can supply?

Consider five neighbours on a ring. Let each want its neighbour to have the opposite phase. Four links can be satisfied exactly. The fifth will then be as unfavourable as possible. A better solution distributes the discrepancy around the ring. The phase at each step almost reverses, missing a half turn by a fifth of a half turn. We will see the effect of this small failure of opposition on two ways of weighing a neutrino.

\section{A mass without a right-handed light partner}\label{s:seesaw}
\index{neutrino!seesaw}\index{Majorana mass}\index{Weinberg operator}

Use only left-handed spinors, writing $N=N_R^c$. In this notation let $F=Y_\nu^*$ and $\calM=M_R^*$ in \eqref{eq:Yuk}. The weak contraction $(L_L H)=\nu_L H^0-e_L H^+$ is a gauge singlet. Two such fields can form a Lorentz scalar by the antisymmetric two-spinor contraction. The operator has mass dimension five. With the convention $-\nu_L^\trans\calC m_\nu\nu_L/2+\hc$ for a Majorana term, its coefficient sets a symmetric matrix after symmetry breaking \cite{d5}. Here $\calC$ contracts the spin indices.

A simple source for this interaction is a massive neutral field with an invertible symmetric matrix $\calM$ \cite{broncano}. In the order $\nu_L,N$ the mass block is
\[
               \begin{pmatrix}0&D\\D^\trans&\calM\end{pmatrix},
                         \qquad D=v_{\rm EW} F/\sqrt2 .
\]
At zero momentum the stationary equation of the heavy field is $N=-\calM^{-1}D^\trans\nu_L$. Substitution gives
\begin{equation}\label{eq:seesaw}
       m_\nu=-\frac{v_{\rm EW}^2}{2}\,F\calM^{-1}F^\trans .
\end{equation}
This is the leading term for $\normop D\ll \sigma_{\min}(\calM)$. Keeping the heavy kinetic term gives momentum corrections and a relative correction to light kinetic terms of order $\normop{D\calM^{-1}}^2$. We will drop the common minus sign, which can be absorbed in all light fields together. The transpose in \eqref{eq:seesaw} matters. A factor of $\ii$ on one source reverses its contribution to the mass.

\subsection{The same path used sideways}

Return the images under $Q$ of two axes to their starting points by means of \eqref{eq:transmission}. Normalise the sums. Use $v,w$ for the resulting unit vectors and $v_{\rm EW}$ for the Higgs expectation scale,
\begin{align}
  v&=\mathrm{unit}(h+\calR Qh)
                  =\frac{Lh-j}{\sqrt{L^2+1}},\notag\\
  w&=\mathrm{unit}(j+\calR Qj)
                  =\frac{(1+\tau)h-\tau k+Lj}{\sqrt{L^2+1+2\tau+2\tau^2}} .
                                                    \label{eq:nrays}
\end{align}
The first return is transverse to the middle edge. The second sees its extra stiffness. Their overlap is
\[
          g=v^\trans w=\frac{L\tau}
           {\sqrt{(L^2+1)(L^2+1+2\tau+2\tau^2)}} .
\]
The two vectors are independent. If the light mass is a sum of their two outer products then the normal to the plane is massless, independently of both coefficients.

In the sterile triplet consider the half turn $J_h=2hh^\trans-I$, induced by $(12)(34)$. It fixes $h$ and reverses $k,j$. Write $P=I-jj^\trans$ and take the bisector of $h$ and the unit middle edge,
\[
            d=\mathrm{unit}(h+\beta_0)=h\cos(\pi/8)-k\sin(\pi/8).
\]
Its image under $J_h$ is separated from it by $\pi/4$. If a heavy source in the $h,k$ plane has opposite signs on these axes, its inverse sampled by $d$ is reduced by the factor $d^\trans J_h d=1/\sqrt2$.

\begin{hypothesis}[Two neutral sources]\label{hyp:neutral}
Use one mass $M$ along $j$, and magnitude $4\tau M$ in the plane with the half-turn sign and a common phase. Take
\[
     \calM=M(jj^\trans+4\tau\ee^{-\ii\phi}P J_h),\qquad
                   F=y_N(vj^\trans+wd^\trans).
\]
\end{hypothesis}
Here the plane multiplier uses the nonzero tetrahedral Laplacian eigenvalue times the stiffness. Its use as a heavy mass ratio is a dynamical choice. So are the axes and equal source lengths. Inversion is elementary because $P$ commutes with $J_h$. In units of $v_{\rm EW}^2y_N^2/(2M)$ the light matrix becomes
\begin{equation}\label{eq:neutraltree}
            C=vv^\trans+\frac{\ee^{\ii\phi}}{4\sqrt2\,\tau}ww^\trans .
\end{equation}
A unitary change to positive heavy masses places $\exp(\ii\phi/2)$ on the second source and a further factor $\ii$ on its $k$ component. This gives exactly the three columns of \eqref{eq:ecolumns}. The suppression can now be read either as a projection by a half turn or as interference between two heavy propagators.

\section{Why two couplings could be equal}\label{s:equal}
\index{alignment!matrix potential}

Assume for a moment that a real matrix field $X$ maps sterile differences into active differences. A common coupling to this matrix is possible. For example, take two additional neutral Weyl triplets $T,T'$ in the active representation with terms
\[
       y_0(L_L H)^\trans T+\Lambda T^\trans T'
                    +y_1{T'}^\trans XN+\hc .
\]
Eliminating the two triplets gives $F=-y_0y_1X/\Lambda$ at zero momentum. If the active and sterile permutations act independently before ordering and $X\mapsto R_a X R_s^\trans$, the contraction with $X$ has only one coefficient. Indeed the commutant of the difference representation is scalar. Extend a commuting matrix by zero on the constant line. All its diagonal entries agree, as do all its off-diagonal entries. Restriction back to the difference space proves the assertion. Apply the argument to each index. Taking $\Lambda$ large compared with the mixing induced by $X$ suppresses the kinetic correction. This is one possible origin of a universal vertex.

What decides the lengths of its two images? The maps $T_1=vj^\trans,T_2=wd^\trans$ are orthonormal in the trace inner product because $j^\trans d=0$. Let $\calP$ project onto their span, write $n=\tr X^\trans X$ and choose
\begin{equation}\label{eq:alignment}
 U_X=-m^2 n+\Delta\|(I-\calP)X\|_F^2
             +\lambda n^2+\kappa\tr[(X^\trans X)^2] .
\end{equation}
The subscript $F$ denotes the Frobenius norm. Here $0<m^2<\Delta$, $\lambda,\kappa>0$ are local to this potential. The two favoured directions have equal quadratic cost. The quartic depends only on singular values, a stronger invariance than tetrahedral symmetry. If forced to stay in the preferred span, $X=aT_1+bT_2$ has
\[
            \tr[(X^\trans X)^2]=n^2-2(1-g^2)a^2b^2 .
\]
At fixed $n$ this favours equal lengths. A finite penalty poses a more interesting question. The two vectors can move to increase their angle.

\begin{theorem}[Equal lengths at finite penalty]\label{thm:align}
Every global minimum of \eqref{eq:alignment} kills the sterile line orthogonal to $j,d$. Up to independent signs its two other images have the same nonzero length. Their unit directions $v_u,w_u$ satisfy
\begin{equation}\label{eq:bisections}
    v_u+w_u=\sqrt{\frac{1+u}{1+g}}(v+w),\qquad
    v_u-w_u=\sqrt{\frac{1-u}{1-g}}(v-w),
\end{equation}
where $u=v_u^\trans w_u$ is unique and $0<u<g$.
\end{theorem}
\begin{proof}
Discard the unused sterile column. Its net quadratic coefficient is positive, while adding a positive matrix to $XX^\trans$ can only increase the trace of its square. Project the output onto the $v,w$ plane by the same argument with $X^\trans X$. The problem is now two dimensional. A small multiple of $T_1$ has negative energy, so a minimum has $n>0$.

Write the squared singular values of $X$ as $n(1\pm u)/2$, initially with $0\leq u\leq1$. The length of its projection is its largest scalar product with $aT_1+bT_2$ over $a^2+b^2=1$. The squared singular values of this latter unit matrix are $(1\pm r)/2$, with
\[
                      r^2=1-4a^2 b^2(1-g^2).
\]
Thus $g\leq r\leq1$. The largest scalar product for fixed singular values is attained by aligning the two singular frames. Indeed a two-dimensional matrix of singular values $s_1\geq s_2$ is $s_2$ times an orthogonal matrix plus $s_1-s_2$ times a unit outer product. Against the other matrix the first term is bounded by $s_2$ times the sum of its singular values and the second by the remaining weight times its largest singular value. Common ordered frames attain both bounds.

Squaring the optimised overlap and dividing by $n$ gives
\[
             \tfrac12\big(1+ur+\sqrt{1-u^2}\sqrt{1-r^2}\big).
\]
The two unit semicircle vectors are closest at $r=\max(g,u)$. The smallest fractional penalty $e(u)$ is one minus this expression at that value. At fixed $u$ the least energy is the minimum over $n\geq0$ of
\[
             -A(u)n+B(u)n^2,\qquad
 A=m^2-\Delta e(u),\qquad B=\lambda+\kappa(1+u^2)/2.
\]
We must maximise $A/\sqrt B$ where $A>0$. It decreases for $u\geq g$ and its left derivative at $g$ is negative. At zero its right derivative is positive if $A(0)>0$. Hence the maximum is interior to $(0,g)$. There $A$ is strictly concave and $\sqrt B$ strictly convex. Two distinct maximisers with positive value $c$ would force $A-c\sqrt B>0$ between them. This proves uniqueness.

Now $r=g$, so $|a|=|b|$. Choose the signs to make both positive. The two singular values in each frame are distinct and positive, so equality in the scalar product bound fixes the ordered singular lines. The right lines are along $j\pm d$ and the left lines along $v\pm w$. Recombination gives equal lengths $\sqrt{n/2}$ and precisely \eqref{eq:bisections}.
\end{proof}

The theorem preserves the plane even when the directions relax. Changing the sign of the last quartic, with $\lambda+\kappa>0$ and $\kappa<0$, favours rank one since $\tr[(X^\trans X)^2]\leq n^2$. A multiple of $T_1$ saturates that bound at zero penalty. It supplies only one light mass. Both the quartic sign and the assumed equality of the attractive costs carry physical content. The numerical reference below uses the rigid limit $u=g$. We will allow the entire interval $0\leq u\leq g$ in a separate test.

\section{Frustration on a face}\label{s:pentagon}
\index{dodecahedron!phase on a face}\index{pentagon}\index{frustration}

Take one face of a dodecahedron, or the five neighbours of a vertex of its dual icosahedron. The selection of this face is additional structure. A tetrahedral permutation has no element of order five. Place a complex scalar $z_n$ at each of its five corners and use the cyclic potential
\begin{equation}\label{eq:frustration}
        U_5=\lambda_5\sum_{n=0}^4(|z_n|^2-f^2)^2+
                          \rho\sum_{n=0}^4|z_n+z_{n+1}|^2,
                     \qquad z_5=z_0,
\end{equation}
where $\lambda_5,\rho>0$. The neighbour sum vanishes for opposite phases of equal modulus. It cannot vanish on every edge of this odd cycle except at zero.

\plate[.77]{pentagon}{The vertices on a face and the phases they carry in one of the two orientations. Visiting the vertices in order traces a star in the phase plane. Reversing the traversal gives the conjugate branch.}

With $\zeta=\exp(2\pi\ii/5)$, the vectors $\zeta^{kn}$ diagonalise the link cost. The eigenvalues are $2+2\cos(2\pi k/5)$. Their minimum $\ell_5=2+2\cos(4\pi/5)$ occurs twice, at $k=\pm2$. At fixed total squared norm the quartic is smallest when all moduli agree. One Fourier wave achieves both minima and traces the star of \fig{pentagon}. A superposition $a\zeta^{2n}+b\zeta^{-2n}$ would give an interference term of frequency four in its squared modulus. A constant modulus therefore forces $a\bar b=0$. Minimising over the remaining norm gives
\[
           z_n=F_5\ee^{\ii\theta}\zeta^{\pm 2n},\qquad
                   F_5^2=f^2-\rho\ell_5/(2\lambda_5)>0 ,
\]
where the inequality is a condition on the parameters. The common phase drops out of
\[
               \Xi=\frac1{5F_5^2}\sum_n \bar z_n z_{n+1}
                              =\ee^{\pm4\pi\ii/5}.
\]
Coupling $\Xi^*$ to the plane mass in Hypothesis~\ref{hyp:neutral} gives $\ee^{\ii\phi}=\Xi$. This choice uses an orientation. Whether conjugate vacua are physically distinct depends on which reflections remain symmetries of the full interactions.

The angle $\theta$ looks harmless. For a global symmetry it gives a massless mode. Could a cyclic polynomial of degree at most four isolate one such minimum? On either wave, shifting the labels sends $\theta$ to $\theta\pm4\pi/5$. Thus every harmonic of the restricted polynomial has frequency divisible by five. Its degree leaves only the constant. Any pure wave that minimises such a potential belongs to a whole circle of minima.

One extra complex field $a_n$ per corner suffices. For $\eta>0$ add
\[
 \eta\sum_n\big(|z_n^2-F_5a_n|^2+|a_n^2-F_5\bar z_n|^2\big).
\]
The two squares vanish on a wave precisely when $a_n=z_n^2/F_5$ and $z_n^5=F_5^5$. Ten minima remain, five per orientation. A zero direction would require $\delta a_n/a_n=2\delta z_n/z_n$ and $\overline{\delta z_n/z_n}=2\delta a_n/a_n$. Both variations vanish. The Hessian is positive definite, at the price of an extra field and a choice of scale. The phase measured by $\Xi$ is unchanged.

\section{Weighing the state in three ways}\label{s:beta}
\index{neutrino!mixing}\index{double beta decay}\index{neutrino!absolute masses}

In the charged basis take $U$ unitary with $U^\trans m_\nu U=\diag(m_1,m_2,m_3)$ and $m_i\geq0$. It enters the charged current. At high energy $E$ the expansion $\sqrt{p^2+m_i^2}=p+m_i^2/(2p)+\cdots$ gives a vacuum amplitude over distance $l$ from flavour $a$ to $b$ proportional to
\[
                  \sum_i U_{bi}U_{ai}^*\exp[-\ii m_i^2l/(2E)] .
\]
An equal shift of the squared masses contributes only a common phase. Three complementary measures of absolute mass \cite{pdgnu} are
\begin{align}
  \Sigma_m&=\sum_i m_i,\qquad
  m_\beta^2=\sum_i |U_{ei}|^2m_i^2,\notag\\
  m_{\beta\beta}&=\left|\sum_i U_{ei}^2m_i\right| .          \label{eq:beta}
\end{align}
The sum affects cosmological evolution under assumptions about the thermal populations. An unresolved beta endpoint measures an incoherent mass effect since distinct outgoing neutrinos are orthogonal. Neutrinoless double beta decay through light Majorana exchange probes a coherent sum. Other mechanisms and nuclear matrix elements affect its extraction. The column phases cancelled from the oscillation amplitude but appear doubled in the coherent quantity.

\subsection{The reference solution}

Use the common weak-scale conditions and the fit of \sect{s:fullq}. The scale $m_3^2-m_1^2=2505\,(\mathrm{meV})^2$ is supplied. The matrix in \eqref{eq:elownu} then requires $y_N=0.02664$ for the pentagonal branch. Table~\ref{tab:nufit} displays the comparison with the normal-ordering projections of a global analysis. The convention for the three sines squared is
\[
  s_{13}^2=|U_{e3}|^2,\qquad
  s_{12}^2=\frac{|U_{e2}|^2}{1-s_{13}^2},\qquad
  s_{23}^2=\frac{|U_{\mu3}|^2}{1-s_{13}^2}.
\]
Here $\delta$ is the Dirac phase of the three-angle parametrisation, with $U_{e3}=s_{13}\exp(-\ii\delta)$ before the Majorana phases. It can be recovered from the imaginary quartet as in \eqref{eq:Jq} and the modulus of $U_{\mu1}$, which fixes its cosine. For $\phi=+4\pi/5$ the quartet is $+0.002195$. Complex conjugation reverses its sign.

\begin{table}[htbp]\centering
\caption{A conditional neutrino calculation and NuFit 7.0 normal-ordering ranges \cite{nufit}, Table 2, upper atmospheric analysis. The last column gives separate three-standard-deviation projections.}\label{tab:nufit}
\begin{smalltable}
\begin{tabular}{@{}lrrr@{}}
\toprule
Quantity & Model & Best fit & Projected interval\\
\midrule
$s_{12}^2$ &0.30640&0.3038&0.2874--0.3210\\
$s_{13}^2$ &0.02281&0.02204&0.02032--0.02378\\
$s_{23}^2$ &0.53355&0.463&0.422--0.560\\
$\delta$, degrees &176.3&193&127--351\\
$\Delta m^2_{21}$, $(\mathrm{meV})^2$ &74.67&74.49&72.39--76.62\\
\bottomrule
\end{tabular}
\end{smalltable}
\end{table}

The reference spectrum gives
\begin{align}
       (m_1,m_2,m_3)&=(0,8.641,50.050)\meV,\notag\\
       (\Sigma_m,m_\beta,m_{\beta\beta})&=(58.691,8.917,1.682)\meV .
                                                       \label{eq:centralnu}
\end{align}
The zero is an exact rank statement for this plane with the retained corrections. In \eqref{eq:matchsinglet} every $N_i$ maps the source plane to itself. Charged basis changes and the one-loop diagonal rescaling preserve rank. At two loops an additional structure can lift a massless state \cite{wein2}.

The oscillation figures warrant two cautions. The upper octant for $\theta_{23}$ differs from the preferred one in the indicated projection. Separate projections cannot establish the quality of a joint fit. Also, the solar splitting changes from $75.62$ to $74.67$ in $(\mathrm{meV})^2$ when the heavy match in \eqref{eq:matchsinglet} is included at fixed atmospheric input. That difference is comparable to the measurement uncertainty. The main effect is the relative logarithm of the heavier pair. A prediction at this precision needs the threshold convention.

Instead supply $m_3^2-m_2^2=2430\,(\mathrm{meV})^2$ from the joint accelerator analysis \cite{acc}. Iterating \eqref{eq:atm} with $2430+S$, where $S=m_2^2-m_1^2$ in these units, gives $S=74.66$. JUNO reports $73.88\pm0.78$ \cite{juno}. The distinction between atmospheric splittings exceeds the correction we are testing. The accelerator analysis used prior oscillation constraints, so this second calibration need not be statistically independent.

\section{An observable for the pentagonal phase}\label{s:H}
\index{Majorana phase!two-source test}

Consider first the exact two-source form in the frame with electron direction $s$. Allow a positive rescaling $\mu$, a change in relative strength $z$ and the directions in \eqref{eq:bisections},
\[
         m_\nu=\mu C,\qquad
         C=v_u v_u^\trans+z\ee^{\ii\phi} w_u w_u^\trans .
\]
Write $x=s^\trans v_u$, $y=s^\trans w_u$, $c=\cos\phi$, $d=zy^2-x^2$. We shall work in the region $x<0<y$, $0<z<1$ and $d>0$. Setting $b=m_\beta/\mu$ and $B=m_{\beta\beta}/\mu$ gives
\begin{align}
 b^2&=\norm{Cs}^2=x^2+z^2y^2+2zuxyc,\notag\\
 B^2&=|s^\trans Cs|^2=d^2+2zx^2y^2(1+c).             \label{eq:bamps}
\end{align}
Thus $B\geq d$ for every phase. In particular destructive interference cannot completely eliminate the signal in this region.

Let the positive singular values in these units be $\sigma_2,\sigma_3$ in increasing order. The absolute determinant on the plane gives $p=\sigma_2\sigma_3=z(1-u^2)$. Taking the trace of $C^\dagger C$ gives $1+z^2+2zu^2c$. For the gap $R=\sigma_3-\sigma_2$ we obtain
\begin{equation}\label{eq:nspec}
 R=\sqrt{(1-z)^2+2zu^2(1+c)},\qquad
 \sigma_3=\frac{\sqrt{R^2+4p}+R}{2},\qquad \sigma_2=\frac p{\sigma_3}.
\end{equation}
The probability of finding the electron axis in the active plane is
\[
           P_e=\frac{x^2+y^2-2uxy}{1-u^2} .
\]
This follows by inverting the two by two Gram matrix. Since \eqref{eq:bisections} preserves the plane, $P_e$ is independent of the deflection.

\begin{theorem}[A monotone test of a phase]\label{thm:phase}
Define the scale-free combination
\begin{equation}\label{eq:HHbeta}
                  \calH_\beta=
            \frac{(m_3-m_2)m_{\beta\beta}+m_\beta^2}{m_2m_3}.
\end{equation}
At $\phi=\pi$ it equals $P_e$. At fixed directions and strength its derivative with respect to $c$ is
\begin{equation}\label{eq:Hprime}
       \frac{\dd\calH_\beta}{\dd c}=
                \frac{(uB+xyR)^2}{(1-u^2)BR}\geq0 .
\end{equation}
The increase is strict if $(1-z)xy+ud\ne0$.
\end{theorem}
\begin{proof}
In units of $\mu$ the observable is $(RB+b^2)/p$. At $c=-1$ one has $R=1-z$ and $B=d$. The numerator becomes $z(x^2+y^2-2uxy)$. Differentiating \eqref{eq:bamps} and \eqref{eq:nspec} at fixed $u,z$ gives
\[
       p\calH_\beta'=z\left(u^2B/R+x^2y^2R/B+2uxy\right).
\]
The three terms make one square. If it vanishes then $u^2B^2=x^2y^2R^2$. All terms proportional to $1+c$ cancel in this equality, leaving $u^2d^2=x^2y^2(1-z)^2$. Since $u\geq0$ and $xy<0$ this is exactly the excluded case.
\end{proof}

There is also a way to see the lower bound without the two-source formulas. For a rank-two Majorana matrix set $p_i=|U_{ei}|^2$. Then $P_e=p_2+p_3$ and
\[
 \calH_\beta-P_e=
 \frac{m_3-m_2}{m_2m_3}
       \left(m_{\beta\beta}-m_2p_2+m_3p_3\right)\geq0
\]
by the reverse triangle inequality. The derivative in \eqref{eq:Hprime} says more. In this family one could infer a unique cosine from the two beta measurements if the geometry and strength were known. Conjugate phases would still give the same answer.

\subsection{How far can the matrix move?}

An exact distinction of phases may be lost to a very small third source. Make an explicit allowance for such ignorance by taking
\begin{align}
 m_\nu&=\mu(C+E),\qquad E^\trans=E,\qquad \normop E\leq0.001,\notag\\
 z&=\xi/(4\sqrt2\,\tau),\qquad
 0.980\leq\xi\leq1.010,\quad 0.990\leq\tau\leq0.995,\notag\\
 0&\leq u\leq g,\qquad
 2400\leq (m_3^2-m_2^2)/(\mathrm{meV})^2\leq2470 .
                                                      \label{eq:budget}
\end{align}
The last interval is a calibration from \cite{acc}. The others are theoretical tolerances. The complex correction may have full rank. The norm is relative to the coefficient of the first unit outer product. For orientation, absorb $1+f_1/K$ of \eqref{eq:matchsinglet} into $\mu$ along with the common running. The relative factor of the pair at the reference point is $(K+f_2)/(K+f_1)=0.99372$. Returning the calculated mass matrix to the body frame with $U_e$ and subtracting the resulting $C$ gives a residual norm $2.97\,10^{-5}$ in these units. This numerical check covers the terms retained in the example. There is no general bound of this size on additional operators.

\begin{proposition}[A conditional separation]\label{prop:nbudget}
Throughout \eqref{eq:budget}, for the pentagonal phase, simultaneous outer bounds in meV are
\begin{align}
 0\leq m_1&<0.051,\qquad 57.89<\Sigma_m<59.95,\notag\\
    8.70&<m_\beta<10.81,\qquad 1.41<m_{\beta\beta}<1.81 .
                                                        \label{eq:betabounds}
\end{align}
The three choices $\pi,\pm4\pi/5,0$ give respectively the following disjoint outer intervals for $\calH_\beta$,
\[
                 [0.3121,0.3323],\quad [0.3336,0.4065],
                            \quad [0.4437,0.6758] .
\]
\end{proposition}

\plate[.83]{phase-test}{Outer intervals for \eqref{eq:HHbeta} allowing a general complex symmetric correction of norm at most $10^{-3}$. The circles show the three reference calculations with the same atmospheric input. The first gap is narrow.}

\begin{proof}
The narrow first gap in \fig{phase-test} needs care. Checking endpoints alone can miss an interior cancellation. The companion \texttt{intervals.py} uses only integers for the inequalities. Partition $\tau,u/g,\xi$ into $8,80,8$ equal closed subintervals, respectively. In each of the $5120$ boxes the original projections are
\[
 x_0=-\frac1{\sqrt{2(L^2+1)}},\qquad
 y_0=\frac{L-\tau}{\sqrt{2(L^2+1+2\tau+2\tau^2)}}.
\]
Use these and $g$ in the formula for $P_e$. Compute $x,y$ by applying \eqref{eq:bisections} to $x_0,y_0$. The enclosures give $x<0<y$,
\[
           d>0.01424,\quad
          (1-z)xy+ud<-0.05357,\quad
                 0.32167<P_e<0.32276 .
\]
For each of $c=-1,-(1+\sqrt5)/4,1$ compute $b,B,R,p,\sigma_2,\sigma_3$ as above. A convenient expression for the small unperturbed difference is
\begin{equation}\label{eq:Hstable}
 \calH_\beta-P_e=\frac{2(1+c)[(1-z)xy+ud]^2}
      {(1-u^2)[RB+(1-z)d-2zuxy(1+c)]}.
\end{equation}
Indeed, write $pP_e-b^2=(1-z)d-2zuxy(1+c)$. Multiply $RB-(pP_e-b^2)$ by the corresponding sum. The terms quadratic in $1+c$ cancel. This leaves the square in the numerator, times $z$.

Each singular value changes by at most $\epsilon=0.001$. This follows by the variational description as a minimum over subspaces of the maximum norm of the matrix on their unit vectors. Both $b,B$ change by at most the same quantity by the triangle inequality. Thus expand the intervals for $\sigma_2,\sigma_3,b,B$ by $\epsilon$ in both directions. Call the expanded arguments $a,t,q,r$. Evaluate
\[
               F(a,t,q,r)=\frac{(t-a)r+q^2}{at}
\]
on the box. Intersect with the unperturbed interval from \eqref{eq:Hstable} plus the sum of $[-\epsilon,\epsilon]$ times each of the following derivatives, evaluated on the expanded box,
\[
       -\frac{rt+q^2}{a^2t},\qquad
        \frac{ra-q^2}{at^2},\qquad \frac{2q}{at},\qquad\frac{t-a}{at}.
\]
The segment from the exact point to the displaced one lies inside the box. For the absolute quantities multiply $a,t,q,r$ and the lightest interval $[0,\epsilon]$ by the \emph{new} mass unit $\sqrt{[2400,2470]/(t^2-a^2)}$ in meV. This accounts for a moving atmospheric calibration.

For reproducibility use endpoints on the grid $2^{-80}\Z$. Round rationals out by integer division. For products use the least and greatest of the four endpoint products rounded out. For positive reciprocals reverse the endpoints. If $k$ is a nonnegative endpoint numerator, round its square root using the integer square root of $2^{80}k$ and the next integer if needed. All operations then enclose their exact ranges. Taking outer endpoints over the boxes gives the displayed bounds. Doubling each subdivision gives, for example, $0.33422<\calH_\beta<0.40537$ on the pentagonal branch, inside the coarser enclosure.
\end{proof}

For a future test one might replace $m_2,m_3$ in \eqref{eq:HHbeta} by $\sqrt{\Delta m^2_{21}},\sqrt{\Delta m^2_{31}}$. The difference in either mass is $m_1^2/(m_i+\sqrt{m_i^2-m_1^2})$. Over the three branches the same boxes give $m_1<0.051$, $m_2>8.18$, $m_3>49.48$, $m_\beta<10.81$ and $m_{\beta\beta}<4.49$ in meV. The mass changes are below $0.00016$ and $0.000027$ meV. The first two derivative magnitudes above are below $0.11$ and $0.01$ per meV, so $\calH_\beta$ moves by less than $0.00002$. Uncertainty in extracting $m_{\beta\beta}$ from a decay rate may be far larger.

\subsection{Can the normal remain massless?}

The same phase tests the zero in \eqref{eq:centralnu}. Write the two real rays of \eqref{eq:neutraltree} in the charged basis, retaining their names $v,w$. Let $n$ be their real unit normal and $S=\diag(u_e^2,u_\mu^2,u_\tau^2)$. Changes of the form $AC+CA^\trans$ merely move the plane to first order. The two-loop equation has a term acting on both sides at once \cite{wein2}. Isolate its leading logarithm by freezing the couplings,
\[
       C\longmapsto C-\epsilon SCS,\qquad
       \epsilon=\frac{2\log(M/M_Z)}{(16\pi^2)^2}.
\]
Put $X=(v^\trans S n)^2$, $Y=z(w^\trans S n)^2$ with $z=1/(4\sqrt2\,\tau)$. Then
\[
           m_1/\mu=\epsilon|X+\ee^{\ii\phi}Y|+O(\epsilon^2).
\]
Indeed in a basis ending in $n$ the linear change of determinant is the change of the last diagonal entry times the determinant on the plane. Divide its modulus by the two large singular values. On rotating through $-\phi/2$ the real part of the sum is $(X+Y)\cos(\phi/2)$. At the pentagonal phase cancellation thus requires $Sn$ parallel to $n$. With distinct charged masses this would make one flavour exactly massless in the neutral sector and unmixed.

For a scale estimate use \eqref{eq:leptoninput}, $\tau=0.992376$, $M=3.4\,10^{11}\GeV$ and $\mu\sigma_3=\sqrt{2505}\meV$. We find $X=1.028\,10^{-9}$ and $Y=8.04\,10^{-11}$. The term gives $8.56\,10^{-14}\eV$, far below the uncertainty allowed in \eqref{eq:budget}. It illustrates a lifting mechanism. Unknown heavy corrections could dominate it.

The pentagon contributes a value of a phase, the tetrahedron a plane and the assignment of the electron a projection onto it. An experimental distinction survives only if the couplings that give these three objects their physical meaning control the errors in \eqref{eq:budget}. The mass problem has brought us back to the strength of an interaction.
\chapter{The Weight of a Force}\label{ch:strengths}

A triangle drawn twice as large still has the same angles. A field theory with every cost doubled still has the same stationary configurations. In a classical problem those two descriptions can sometimes serve equally well. In a quantum problem doubling a cost changes the weight of a fluctuation. The question of the absolute strength of a force begins precisely where an argument by symmetry is most likely to stop.

There is a second problem. A numerical ratio extracted from a solid belongs to a particular way of asking that solid to respond. A coupling extracted from an experiment refers to a particular way of preparing particles. To compare them one has to cross the distance between those two descriptions. We will first see exactly what goes wrong if that distance is neglected.

\section{Moving the point of comparison}\label{s:gtrajectory}
\index{gauge coupling!running}\index{weak mixing angle}

For a common background field the calculation of \eqref{eq:kineticray} gave $p_i=P x_i$ at leading order, with $p_i=1/g_i^2$, $P=2\beta$ and $x_2=1$. The two measurements in \chapterref{ch:connections} give the respective directions
\[
        x_{\rm phase}=\tfrac1{45}(43,45,40),\qquad
        x_{\rm axis}=\tfrac1{45}(37,45,40).
\]
In the first, the weak block retains its common phase. In the second, two units of its response are transferred to rotations of an axis. A fraction $a$ of this transfer interpolates with $x_1=(43-6a)/45$ and $0\leq a\leq1$. This fraction differs from $\zeta$ in \eqref{eq:Czeta}, which chooses how to read an axis once the transfer has been made.

Since $g_Y^2=3g_1^2/5$, a literal equality at a common scale would give
\begin{equation}\label{eq:weakangle}
       \sin^2\theta_W=\frac{g_Y^2}{g_2^2+g_Y^2}
                      =\frac{3}{3+5x_1},\qquad
               \frac{g_3}{g_2}=\sqrt{\frac98}.
\end{equation}
The angles in the two cases have squared sines $27/70$ and $27/64$. At $M_Z$ the running inputs of \eqref{eq:fixed} instead give $g_Y=0.35727$, $e=g_2\sin\theta_W=0.31320$, $4\pi/e^2=128.11$ and $\sin^2\theta_W=0.23149$. The photon coupling defined here is a running parameter. A measurement in the limit of vanishing momentum transfer has a different conversion.

\subsection{How matter changes the comparison}

In perturbation theory a logarithm of the ratio of two energy scales arises from a shell integral of the form $\int\dd^4 k/(k^2)^2$. Its angular factor, including the Fourier measure, is $2\pi^2/(2\pi)^4=1/(8\pi^2)$. Which particles can circulate in the shell and which charges they carry determine the coefficient. For a representation $R$ define its index by $\tr_R(T_aT_b)=T(R)\delta_{ab}$. In the convention of \eqref{eq:gbetas} the perturbative input for a gauge factor is \cite{lwx}
\begin{equation}\label{eq:bcount}
    b=-\frac{11}3 C_{\rm adj}
              +\frac23\sum_{\rm Weyl}T(R)
              +\frac13\sum_{\rm complex\ scalar} T(R).
\end{equation}
The coefficients include polarisation and ghost contributions of a continuum gauge theory. We use this quantum field theory result as an input to the matching problem. The group factors can be calculated here.

For $\SU(n)$ with our normalisation $C_{\rm adj}=n$. To see the coefficient, take a diagonal traceless generator with entries $t_i$, $\sum t_i^2=1/2$. Its action on the matrix units has eigenvalues $t_i-t_j$ with total squared sum $n$. The abelian factor has zero adjoint index. In the order central, weak, colour, one chiral family has index two for each factor. For example colour counts two fundamentals in the doublet and two in the singlets, while the central sum is
\[
       \frac35\left(6\cdot\frac1{36}+3\cdot\frac49+3\cdot\frac19
                       +2\cdot\frac14+1\right)=2 .
\]
The Higgs contributes indices $(3/10,1/2,0)$. Substitution for three families gives $(41/10,-19/6,-7)$. Thus a complete family changes the three inverse squares by equal amounts in one-loop running. Its influence on their \emph{differences} begins elsewhere. For example a split threshold, at which different members cease to circulate at different scales, need not have this property.

At one loop, writing $t=\log(\mu/M_Z)$, the solution is
\begin{equation}\label{eq:affineg}
                    p_i(t)=p_i(0)-b_i\,t/(8\pi^2).
\end{equation}
If both $P$ and the point of comparison are left free, two observations can determine them. Eliminating $P$ between the central and weak equations gives
\begin{align}
  t_*&=8\pi^2\frac{p_1(0)-x_1p_2(0)}{b_1-x_1 b_2},\qquad
  P=p_2(0)-b_2t_* /(8\pi^2),\notag\\
  p_3(0)&=x_3 P+b_3t_* /(8\pi^2).                        \label{eq:gpred}
\end{align}
The last equation is a test. It assumes the same light spectrum all the way to the crossing, a sharp tree equality there, and no finite terms. This is a deliberately restrictive limit.

\begin{table}[htbp]\centering
\caption{Literal matching after transport with the light spectrum alone. The scale in GeV and both strengths are recalculated in each column group. The low strong coupling in \eqref{eq:fixed} is $1.2123\pm0.0046$ \cite{ahs}.}\label{tab:grays}
\begin{smalltable}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
&\multicolumn{3}{c}{One loop}&\multicolumn{2}{c}{Mixed two-loop}\\
\cmidrule(lr){2-4}\cmidrule(l){5-6}
Choice & $\mu_*$ & $P$ & $g_3(M_Z)$ & $\mu_*$ & $g_3(M_Z)$\\
\midrule
Phase & $5.36\,10^{13}$&3.447&1.230&$5.63\,10^{13}$&1.286\\
Axis  & $1.20\,10^{16}$&3.664&1.634&$1.23\,10^{16}$&1.841\\
Equal & $1.01\,10^{13}$&3.380&0.943&$1.06\,10^{13}$&0.961\\
\bottomrule
\end{tabular}
\end{smalltable}
\end{table}

For the second calculation in Table~\ref{tab:grays} use \sect{s:ebetas}, initial quark couplings from \sect{s:esolve} with $u_t=0.967$ and external angles from \sect{s:qinverse}. Vary $t_*,g_3(M_Z)$ until $p_1-x_1p_2=p_3-x_3p_2=0$ at the upper end. Other inputs remain fixed. Some already use strong interaction information, so this is a consistency test. The large shift on the axis branch calls for caution.

\plate[.98]{gauge-curve}{Ratios of inverse squared couplings along two light-theory evolutions starting with all three measured couplings. The arrow points towards higher energy. The short horizontal segment is the entire range of mixtures of the two proposed measurements. Open circles are the crossings of the required colour-to-weak ratio.}

The trajectories in \fig{gauge-curve} use all three inputs. Solve $p_3/p_2=8/9$ and ask for the first ratio there. At one loop the crossing occurs at $3.73\,10^{13}\GeV$ and requires $x_1=0.96507$. With the second terms it occurs near $1.47\,10^{13}\GeV$ and requires $x_1=0.99136$. Both are beyond the end $43/45$ of the segment. This central-value comparison is unaffected by any convex choice of detector within the specified family. See \texttt{forces.py}.

\section{What a threshold would have to supply}\label{s:gthreshold}
\index{matching!gauge couplings}

The heavy fields of the mass model can invalidate the assumed light spectrum long before the preceding crossings. Evaluate the light couplings instead just below $M=3.4\,10^{11}\GeV$. With the measured gauge inputs and the mixed evolution just specified, one finds
\[
                  p(M)=(3.54358,3.22634,2.66413).
\]
Write the actual match as $p=P x+\delta$. For the axis reading the required departures obey
\begin{equation}\label{eq:requiredshifts}
       \delta_1-\frac{37}{45}\delta_2=0.89081,\qquad
       \delta_3-\frac89\delta_2=-0.20372 .
\end{equation}
The phase reading changes the first right side to $0.46063$. There is no unknown absolute normalisation in either relation.

For orientation, consider the three heavy up-type and three heavy down-type Dirac quarks in \eqref{eq:qUV}. Each is a weak singlet. For a single up-type triplet the abelian index is $3(3/5)(2/3)^2=4/5$. Its colour index is $1/2$. Thus the changes of the one-loop coefficients from all three of each type are
\[
         b^{(u)}=(16/5,0,2),\qquad b^{(d)}=(4/5,0,2).
\]
In a step approximation an extra field active from mass $m$ to $\Lambda$ adds $b^{(f)}\log(\Lambda/m)/(8\pi^2)$ to the inverse squares inferred at a lower scale for fixed upper values. A nearly common threshold cannot generate large differences from these short logarithms. Indeed the mass ratios to $M$ are $\sqrt{1+r_f^2X_0^2}$. At the reference solution the larger logarithm is less than $0.0035$. Even the sum of the two coefficient magnitudes times this bound divided by $8\pi^2$ is below $0.00018$ in each component. This estimate concerns the splitting alone. The new fermions need not be the only modes near a microscopic cutoff.

\subsection{A projection that can fail}

Some contributions may come with a common adjoint coefficient, others with the equal indices of complete families. To isolate the latter, write the axis match in the form
\[
        p=P x_{\rm axis}+A(0,2,3)^\trans+F\one+r
\]
where $r$ collects every departure from these three specified patterns. The unique row killing the first two vectors and taking the value one on $\one$ is
\begin{equation}\label{eq:projectiong}
          \calD_g=(55,-111,74)/18,\qquad F=\calD_g(p-r).
\end{equation}
With $r=0$ the required coefficients are $P=2.0179$, $A=-0.3380$ and $F=1.8844$ at the chosen scale. They are the solution of three linear equations in three unknowns. Unless at least one of the coefficients can be calculated or bounded independently, there is no numerical success in solving these equations.

A massive one-layer determinant is easier to differentiate than the integral with a chiral surface. Replacing the latter by the former changes even the response to some flat joint rotations, by \chapterref{ch:frame}. We now study that simpler system in its own right. How much freedom does a specified magnetic moment leave in \eqref{eq:projectiong}?

\section{Fixing the first spin correction}\label{s:gspin}
\index{Wilson term!spin improvement}\index{magnetic moment!coefficient}

In the one-layer massless operator \eqref{eq:freeD}, use lattice units and replace momenta by covariant derivatives $\Pi_i=-\ii\partial_i+A_i$ in a smooth background. Transport is taken along straight links. Put
\[
        \Gamma\Pi=\sum_i\Gamma_i\Pi_i,\qquad
        \Sigma=(\Gamma\Pi)^2-\Pi^2
             =-\ii\sum_{i<j}\Gamma_i\Gamma_j F_{ij}.
\]
Thus $[\Pi_i,\Pi_j]=-\ii F_{ij}$. Keep the order of factors when expanding the Schur complement. A commuting dispersion relation alone would lose the term we want.

At each chamber let $n$ be the outward normal of the weight-two face. Use the zero-mean cell patterns
\[
       T_i=n_i\Gamma(n)-\Gamma_i/4,\qquad
       J_i=\Gamma_i\Gamma(n)+2n_iI .
\]
They have zero mean since the second moment of $n$ is $I/4$ and the orbit contains both signs. The weight-one normals $b$ are orthonormal and sum to $-2n$. Crossing the heavy face takes $n$ to $-n$, while crossing an ordinary one takes it to $n+b$. With $D_0=D(0)$ this implies
\begin{equation}\label{eq:closedpair}
        D_0 T_i=4T_i+J_i,\qquad D_0J_i=-16T_i+6J_i .
\end{equation}
For the first identity an ordinary step changes $T_i$ by $n_i\Gamma(b)+b_i\Gamma(n)+b_i\Gamma(b)$. Summing these changes gives $-4T_i$ and summing after left multiplication by $\Gamma(b)$ gives $J_i$. The heavy step leaves $T_i$ unchanged. For $J_i$ the ordinary change is $\Gamma_i\Gamma(b)+2b_i I$. Its sum is $-2J_i$ and the spin-weighted sum vanishes. The heavy step negates $J_i$, adding $4(I-\Gamma(n))J_i$ to the operator. Since $\Gamma(n)J_i=4T_i$ the second identity follows.

To first order the constant-to-cell block, with its constant part removed, is $2\ii T_i\Pi_i/3$. This follows by applying the first moment $I+2nn^\trans$ of the spin hopping to $\Pi$ and subtracting the mean. The opposite block has the same factor under averaging, by reversing each link. The direct second-order term on constants is $\Pi^2/12$ from the mean squared displacement. Equation \eqref{eq:closedpair} gives $D_0^{-1}T_i=(6T_i-J_i)/40$ on the complement. The two averages needed are
\[
      \langle T_i J_j\rangle=0,\qquad
      \langle T_i T_j\rangle=\frac{4\delta_{ij}I-\Gamma_i\Gamma_j}{16}.
\]
The first is odd in $n$. The second follows from $\Gamma(n)^2=I$. Including the minus sign of the Schur subtraction, the correction is
\[
       \frac49\sum_{ij}\langle T_iD_0^{-1}T_j\rangle\Pi_i\Pi_j
                     =\frac{4\Pi^2-(\Gamma\Pi)^2}{240}.
\]
The six ordinary bivectors of a chamber span all area directions. Hence the corner insertion of \eqref{eq:cspin} adds $c_{\rm s}\Sigma$. Normalising the first derivative as in \eqref{eq:slope} gives
\begin{equation}\label{eq:improved}
       2S=\ii\Gamma\Pi+\frac{23}{120}(\Gamma\Pi)^2
                  +(2c_{\rm s}-1/5)\Sigma+O(\Pi^3).
\end{equation}
Field strength here counts as two derivatives. The squared first-order operator vanishes on the leading massless equation. Thus within this class of terms $c_{\rm s}=1/10$ cancels the leading residual spin effect. This is a geometric version of on-shell improvement \cite{sw}. It fixes one tree coefficient with the stated kinetic operator. The microscopic action also allows interactions which start at two powers of the field strength and escape its test entirely.

\section{Three changes invisible to a single field}\label{s:gcontact}
\index{gauge coupling!contact terms}\index{reflection positivity!character deformations}

Consider one square on one route. Use the axis measurement with the quadrupole. There are three real character readings, the real traces of $U_3,U_2$ and $1+2\cos\varphi+2\cos2\varphi$. Write them as $R_j$ with dimensions $d_j$ and weights
\[
       d=(3,2,5),\qquad \lambda=(8/9,7/9,1/90),\quad r_4=9/2 .
\]
Let $X_{ij}/4$ be the coefficient of $\theta^2$ in $\lambda_j(d_j-R_j)$ for a unit generator of gauge factor $i$. The central fractions and weak angles in \chapterref{ch:connections} give
\begin{equation}\label{eq:responseX}
 X=\begin{pmatrix}
 16/45&7/15&0\\0&7/9&2/9\\8/9&0&0
 \end{pmatrix},\qquad X\one=x_{\rm axis},\qquad
                      \det X=112/1215 .
\end{equation}

As a test add one massive vectorlike lepton in the one-dimensional representation $\det U_2$. Its diagonal in \eqref{eq:freeD} is changed to $d_*>6$, and it uses the equal average of the four route transports. Write $B_c=\bar E_c E_c$ for its spin scalar. We ask about restrictions imposed solely by reflection factorisation, the bosonic cost, the flat quadratic operator and the vertex linear in the gauge field. The example is an extension with a massive probe, distinct from a derivation of the observed matter spectrum.

The undeformed square weight on ordinary links is
\[
       W(U)=\exp\left[-\beta r_4\sum_j\lambda_j(d_j-R_j(U))\right].
\]
Expand in irreducible characters as $W=\sum_\ell a_\ell\chi_\ell$. Every $a_\ell$ is nonnegative. Indeed each exponential expands into products of characters and their duals with nonnegative coefficients. Tensor products split orthogonally into irreducibles by unitarity. With $d_\ell=\chi_\ell(I)$ the numbers $\pi_\ell=a_\ell d_\ell$ sum to one. The expansion converges uniformly by $|\chi_\ell|\leq d_\ell$. Any fixed number of derivatives costs only a polynomial in the tensor degree, absorbed by the factorial in the exponential.

Let $s_\ell=s_{\bar\ell}$ be real with finite support where $a_\ell>0$ and $\sum\pi_\ell s_\ell=0$. Replace the local weight by
\begin{equation}\label{eq:Wdeformed}
       \sum_\ell a_\ell\chi_\ell(\calU)
                          \prod_{c\in\square}(1+s_\ell B_c),
           \qquad P_s(U)=\sum_\ell a_\ell s_\ell\chi_\ell(U).
\end{equation}
Here $\calU$ can be the decorated word \eqref{eq:spinword}, with value $U$ at zero spinors. Both cuts of the square remain admissible. In each half-path entry multiply by the two factors on its half. The reflected entry supplies the other two since $\Theta B_c=B_{\theta c}$. All outer coefficients remain nonnegative. For the massive probe alone with ordinary links, the undeformed integral on a finite reflected box is positive. The Hermitian part of its Wilson matrix is at least $(d_*-6)I$ by the link inequality, and gamma-five Hermiticity pairs all nonreal eigenvalues. Continuity suffices for strict positivity near zero deformation on that box.

At fermion degree two the additional action is exactly
\[
                         -\frac{P_s(U)}{W(U)}
                                      \sum_{c\in\square}B_c .
\]
It vanishes at identity and has zero first derivative by inversion symmetry. The purely bosonic cost is unchanged. Choose $s_\ell$ to realise
\[
               P_s(U)=-r_4\sum_j\lambda_j h_j(d_j-R_j(U))
\]
for arbitrary real $h_j$. Only the displayed characters, their duals and the trivial character are needed. All occur with positive weight. Since $W(I)=1$, dividing by $W$ leaves the quadratic term unchanged.

\begin{proposition}[Freedom of the quadratic response]\label{prop:freeg}
In the massive one-layer comparison the shift of the three inverse squares from the probe determinant at one loop is
\begin{equation}\label{eq:shiftg}
                 \Delta p=-\tfrac83 T Xh,\qquad
            T=\re\tr_{\rm spin}(D_{\rm flat}^{-1})_{cc}>0 .
\end{equation}
No nonzero linear combination is protected by the four restrictions just stated.
\end{proposition}
\begin{proof}
The trace is independent of chamber in the translation and rotation invariant free system. Positivity follows by conjugating the positive Hermitian part of $D_{\rm flat}$ with its inverse. The same lower bound on the real part gives a bounded inverse in infinite volume. The change to the quadratic fermion operator starts at second order in the background. The term in $-\re\log\det D$ is therefore just minus the trace against the zero-field inverse. The four corners shift the stiffness of reading $j$ by $-4Th_j$. Interactions of higher fermion degree do not enter this one-loop test.

There are twenty-four chambers per coordinate volume. Their six ordinary area directions constitute an orthonormal basis, and each square is shared four times. For one unit component of field strength the sum of squared projections at a chamber is one. Four routes and area $1/9$ give a cost density per unit stiffness
\[
               \frac{24}{4}\cdot 4\cdot\frac92\cdot
                           \frac1{9^2}\cdot\frac{X_{ij}}4
                        =\frac{X_{ij}}3 .
\]
The density is half the change in inverse square. This gives \eqref{eq:shiftg}. Invertibility of $X$ proves the last assertion.
\end{proof}

If all $h_j$ agree, only the overall scale changes at this order. More generally \eqref{eq:projectiong} is unchanged if $128h_1=91h_2+37h_3$, since $\calD_g X=(128,-91,-37)/27$.

\section{The cost of a small change with large curvature}\label{s:gcost}
\index{frequency!curvature bound}\index{four-fermion interaction}

Can we bound a change in stiffness by requiring the probe mass to move very little even at finite field? Let $\det U_2=\ee^{\ii t}$. The functions
\[
             P_n(U)=\frac{\Omega}{3n^2}
                       (\cos nt-\cos 2nt)
\]
are finite character combinations with zero value at identity. Each determinant power occurs in the expansion of $W$ because the determinant is the exterior square of the doublet. Hence $P_n$ can be realised in \eqref{eq:Wdeformed}. The mass change tends uniformly to zero as $n\to\infty$ since $W$ has positive minimum on the compact group. The second derivative along a circle of determinant winding one remains $\Omega$. The fine structure in \fig{winding} comes from repeated passages around a single square.

\plate[.94]{winding}{The functions $P_n$ for $\Omega=1$. Their amplitudes shrink, yet at the central point every curve has the same curvature. The large coefficients inside the character expansion of the density are invisible in this plot.}

There is a physical price. In the logarithm of \eqref{eq:Wdeformed} at flat links the new coefficient of $B_c B_{c'}$ at two distinct corners is
\begin{equation}\label{eq:gvariance}
              V_s=\sum_\ell\pi_\ell s_\ell^2
                         -\left(\sum_\ell\pi_\ell s_\ell\right)^2 .
\end{equation}
The double insertion gives the first term. The logarithm subtracts the product of the single insertions. Spin bivectors have vanishing scalar projection at each corner. The corresponding action coefficient is $-V_s$. This variance is taken on representation labels. No probability distribution of Grassmann variables has been assumed.

Restrict to a circle of period $2\pi$. Draw $\ell$ with probability $\pi_\ell$ and draw an integer weight $k$ uniformly from its weights with multiplicity. For example take $U_2=\diag(\ee^{\ii t},1)$ and $U_3=\diag(\ee^{-\ii t},1,1)$. Pairing dual representations gives
\[
        W(t)=\mathbb E\cos(kt),\qquad
                       P_s(t)=\mathbb E[s_\ell\cos(kt)].
\]
Write $\epsilon=\sup_t|P_s(t)/W(t)|$ and $\Omega=|P_s''(0)|>0$. Since $P_s(0)=0$, the latter is also the absolute curvature of the mass change. The distribution of $k$ is determined by the undeformed weight.

\begin{theorem}[Uniform mass control]\label{thm:fourcost}
Write $m_8=\mathbb E k^8$. Every such deformation satisfies
\[
                  V_s\geq\frac{9\Omega^4}{4m_8\epsilon^2}.
\]
More sharply, for every integer $N\geq1$ with $N^2\epsilon<\Omega$,
\begin{equation}\label{eq:tail}
      V_s\ \mathbb E\big[k^4\mathbf1_{|k|>N}\big]
                         \ \geq\ (\Omega-N^2\epsilon)^2 .
\end{equation}
\end{theorem}
\begin{proof}
Since $0<W(t)\leq1$, Taylor's bound for cosine gives
\[
         \Omega t^2/2\leq\epsilon+
                     \tfrac1{24}t^4\sqrt{V_s m_8}.
\]
We used $\mathbb E s_\ell=0$ and Cauchy--Schwarz. Take $t^2=4\epsilon/\Omega$ to obtain the first bound.

For the second, sample the circle at $t_j=\pi j/N$, $0\leq j<2N$. The frequencies $k$ and $k+2N$ are indistinguishable there. Let $[k]$ be a representative of smallest absolute value modulo $2N$. The sign of a tie will be immaterial. There is a linear combination of these samples recovering exactly the \emph{folded} squared frequency,
\[
       \sum_j w_j\cos(kt_j)=[k]^2,\qquad
       w_0=\frac{2N^2+1}{6},\qquad
       w_j=\frac{(-1)^j}{2\sin^2(t_j/2)}\quad(j\ne0).
\]
To see this take the negative second derivative at each node of
\[
 \frac{1+2\sum_{l=1}^{N-1}\cos(lt)+\cos(Nt)}{2N}
                        =\frac{\sin(Nt)\cot(t/2)}{2N}.
\]
Discrete orthogonality gives the first identity, counting the endpoint frequency once. The limit at zero gives $w_0$. Setting $k=N$ also proves $\sum|w_j|=N^2$, since $\cos(Nt_j)=(-1)^j$.

It follows that $|\mathbb E(s_\ell[k]^2)|\leq N^2\epsilon$. Only frequencies above $N$ can contribute to the difference between this expectation and $\mathbb E(s_\ell k^2)$. On that tail $0\leq k^2-[k]^2\leq k^2$. One more application of Cauchy--Schwarz proves \eqref{eq:tail}.
\end{proof}

For the original readings, a tensor product of $m$ factors has $|k|\leq C m$. The factorial in the exponential series gives $\mathbb E[k^4\exp(a|k|)]<\infty$ for every $a>0$. Thus the tail is at most $C_a\exp(-aN)$. Taking $N=\lfloor\sqrt{\Omega/(2\epsilon)}\rfloor\geq1$ forces at least exponential growth of $V_s$ in $1/\sqrt\epsilon$ at fixed curvature and bosonic action.

\subsection{The least cost in three directions}

Return to the discrepancy in \eqref{eq:requiredshifts}. Suppose the change in \eqref{eq:shiftg} alone must supply $\Delta p=p-Px$ with $p=p(M)$ as printed, $x=x_{\rm axis}$ and any $P=2\beta>0$. How small could the four-fermion coefficient be?

For each irreducible label $\ell$ let $c_i(\ell)$ be the mean squared charge along a unit generator of factor $i$. Invariance makes the direction immaterial. The three basic readings have vectors $\gamma_j=X_{\cdot j}/(2\lambda_j d_j)$. Put
\[
 q_j=r_4\lambda_j d_j/2,\quad A=\sum_j q_j \gamma_j \gamma_j^\trans,\quad
 B=2\diag\left(\frac{(r_4 x_i/4)^2}{D_i}\right),\quad D=(1,3,8).
\]
Under $\pi$ the charge vector has mean $P r_4 x/4$ and covariance $G=P A+P^2 B$. To verify this let $L_i$ be minus the average of the squared left derivatives over an orthonormal basis of the factor. The corresponding average of squared generators commutes with the group and its normalised trace gives its eigenvalue, so $L_i\chi_\ell=c_i(\ell)\chi_\ell$. At identity $L_i W=L_i\log W$ gives the mean. In $L_i L_j W$ the fourth derivative of $\log W$ contributes $P A_{ij}$. First derivatives vanish. One pairing of second derivatives gives the product of means. The other two require the same generator on both sides, giving $P^2 B_{ij}$.

The signed curvature of $P_s$ with its sign reversed is
\[
  w=\mathbb E[s_\ell c(\ell)]=r_4 Xh/2=-3r_4\Delta p/(16T).
\]
Here $h$ parametrises any second derivative, since $X$ is invertible. Even if higher derivatives differ, the one-loop shift is unchanged. To carry $w$ with least variance, use the projection $w^\trans G^{-1}(c-\mathbb E c)$. Its scalar products with the three centred charges agree with those of $s_\ell$. Its mean square $w^\trans G^{-1}w$ can only be smaller than or equal to $V_s$. With $z=1/P$,
\[
 T^2 V_s\geq (3r_4/16)^2(zp-x)^\trans(zA+B)^{-1}(zp-x)>0.0415 .
\]
The first bound is sharp at fixed $P$. Truncate the optimal linear combination and correct its vanishingly small moment errors using the trivial and three basic readings, paired with their duals. For the second bound replace the quadratic form by $2v^\trans(zp-x)-v^\trans(zA+B)v$, completing a square. Take $v=(0.16291,-0.00325,-0.21171)^\trans$. The slope is positive and the scaled intercept is $0.0415378\ldots$. These inequalities survive rounding each entry of $p$ within half a unit in the last place, as one can check with rational arithmetic. At $z=0.311$ the bound before replacement is below $0.0416$.

The inverse bound gives $T\leq4/(d_*-6)$, hence $V_s>0.0415(d_*-6)^2/16$. Making the test particle heavier raises the minimum cost of generating the entire discrepancy this way, even with a free normalisation. This conclusion concerns the specified probe and the one-loop comparison. The origin of the absolute strength and the actual heavy spectrum remain open.

\subsection{Can quantised flux set the scale?}
\index{gauge coupling!flux quantisation}

There is an appealing way to try to recover the missing number. The primitive pure central generator $Z=6Y=\diag(-2,-2,-2,3,3)$ is fixed by the group. Suppose we require the cost of one unit of flux to agree with its Fourier dual. We can test the idea in a single sum, a small part of the abelian duality calculation \cite{abel}.

Take a Euclidean torus with all four periods one. In one plane use a potential $\ii Z b x\,\dd y$. Passing from $x$ to $x+1$ requires a change of frame with factor $\exp(\pm\ii Zby)$. This must be periodic in $y$, so $b=2\pi l$ for integer $l$ since two and three are coprime. With $Z=\sqrt{60}\,T_1$ the cost is $K b^2/2$, where $K=60p_1$. Summing these constant fields gives
\[
  \sum_{l\in\Z}\ee^{-2\pi^2 K l^2}
   =\frac{1}{\sqrt{2\pi K}}\sum_{m\in\Z}\ee^{-m^2/(2K)} .
\]
Indeed periodise the Gaussian on the left by replacing $l$ with $l+x$. Its Fourier coefficient at $m$ is the Gaussian integral on the line, equal to the corresponding term on the right. Evaluate at $x=0$.

Equality of the two costs per squared integer would require $K=1/(2\pi)$ and $p_1=1/(120\pi)$. This gives $g_1\simeq19.4$, well outside our perturbative comparison at $M$. The equality is an extra assumption. Even the restriction to pure central flux has consequences. The allowed generator $\diag(-1,0,0,1,0)$ has central projection $Z/6$, with the remaining flux in the two simple factors. A duality of the full system would have to say what happens to these sectors and to the charged particles. The group has fixed the units in which to pose the question.
\chapter{Vacuum and Heat}\label{ch:vacuum}

A massive particle can affect a system in two quite different ways. A virtual pair can change the energy of the vacuum even when the available energy is much too small to create a single particle. In a sufficiently hot gas the particles themselves can be present. They can disappear as the gas cools and leave a charge behind.

The two calculations have a common beginning in the tetrahedron. The directions $v,w$ of \eqref{eq:nrays} enter a mass, a vacuum energy and a decay amplitude. Each of the three operations sums over unobserved states. The sums remember different things. A factor of $\ii$ can reverse a term in the mass, disappear from the leading change in the vacuum energy and help determine the sign of a charge. We shall trace this distinction all the way to a bound on the amount of charge that survives.

\section{An orbit for the Higgs field}\label{s:doublet}
\index{Higgs field!opposite edges}\index{vacuum!classical}

Opposite edges partition the vertices into two pairs. The partitions are
\[
                        12|34,\quad 13|24,\quad 14|23 .
\]
They have no preferred order. Permuting vertices induces every permutation of the three labels. In particular a matrix commuting with this action has a single diagonal entry repeated three times and a single off-diagonal entry repeated six times. For a Hermitian matrix these two numbers are real. Its eigenspaces include the constant line and the perpendicular plane. If we retain only proper tetrahedral rotations, the cyclic action alone permits the two complex characters of the plane to split.

Attach one complex weak doublet of hypercharge $1/2$ to each partition. Identify the normalised constant combination $H_0$ with the doublet in \eqref{eq:qUV}. Denote by $H_1,H_2$ any orthonormal pair of combinations in the plane. Here is a particular extension of the light theory.

\begin{hypothesis}[Radial scalar interaction]\label{hyp:radial}
Only $H_0$ couples to the fermions. At the subtraction point $M$, with $z>0$ and $\lambda_+>0$, take the potential of the three fields to be
\begin{equation}\label{eq:radial}
 V=m_0^2 |H_0|^2+z M^2(|H_1|^2+|H_2|^2)
                +\lambda_+\left(\sum_{A=0}^2 |H_A|^2\right)^2 .
\end{equation}
Set the renormalised direct scalar interactions between this sector and the other order variables to zero there.
\end{hypothesis}

In particular the couplings to the quarks can still contain the complex matrices $P_f$. The symmetry of the radial term is much larger than the symmetry of the partitions. The latter fixes the two multiplicities in the quadratic form, leaving the choice of a radial quartic open.

For $m_0^2<0$ put $b=-m_0^2/(2\lambda_+)$. Completing the square gives
\[
 V+\lambda_+ b^2
  =\lambda_+\left(\sum_A|H_A|^2-b\right)^2
            +(zM^2-m_0^2)(|H_1|^2+|H_2|^2).
\]
Thus all absolute minima have $H_1=H_2=0$, $|H_0|^2=b$. The weak group acts transitively on the unit sphere of the surviving complex doublet. There is one vacuum up to gauge transformations in this sector. The three angular directions account for the three massive vectors, the radial squared mass is $-2m_0^2$, and every transverse real scalar has squared mass $zM^2-m_0^2$. With the two separated positive cube forms of \sect{s:strong} their minima can be taken simultaneously. The discrete choices of vertex order remain.

This short proof leaves the small input $m_0^2$ exposed. Why should its magnitude be so much smaller than the squared masses of the new particles? A calculation of the term proportional to $M^2$ is especially instructive here.

\section{What the vacuum weighs}\label{s:moments}
\index{matching!Higgs mass}\index{hierarchy problem}

Use $a=|H_0|^2/M^2$ as a background coordinate. At one loop a real mode of squared mass $M^2 d(a)$ gives the following term in $K V_1/M^4$, with $K=16\pi^2$,
\[
 \tfrac14 f(d),\qquad f(d)=d^2(\log d-u-\tfrac32),\qquad
                   u=\log(\mu^2/M^2).
\]
Indeed, differentiating the Gaussian logarithm $\tfrac12\tr\log(-\partial^2+M^2d)$ gives a single propagator. Introducing a proper time $s$ performs the momentum integral as $\int_0^\infty(4\pi s)^{-D/2}\ee^{-sM^2 d}\,\dd s$. Continuing the resulting gamma function to $D=4$ and subtracting the pole in $\msbar$ gives $f'(d)/4=d(\log d-u-1)/2$ in these units \cite{cw}. A two-component fermion has the opposite sign and twice the multiplicity.

Let $D_i=M_i/M$, $G=F^\dagger F$ for \eqref{eq:ecolumns}. Use the \emph{upper} quark matrices $Y_f,Z_f$ of \eqref{eq:qYZ} and set $A_f=Y_fY_f^\dagger$, $B_f=Z_fZ_f^\dagger$. To the required accuracy the heavy masses and their positive weights are
\begin{equation}\label{eq:weightsH}
\begin{array}{lcc}
\toprule
 \text{States} & d_i & w_i \\ \midrule
 \text{Quark block of type } f & x_f & 6x_f\tr B_f\\
 \text{Neutral column }i       & D_i^2 & 2D_i^2 G_{ii}\\
\bottomrule
\end{array}
\end{equation}
For a quark the squared matrix in right-handed coordinates is
\begin{equation}\label{eq:Qmass}
 \begin{pmatrix}
 aY_f^\dagger Y_f & aY_f^\dagger Z_f\\
 aZ_f^\dagger Y_f & x_f I+aZ_f^\dagger Z_f
 \end{pmatrix}.
\end{equation}
The trace of the first heavy shift is $a\tr B_f$. The factor six comes from three colours and the derivative of $f$ for a Dirac fermion. For a neutral column use the symmetric mass matrix
\[
       \calM(a)=\begin{pmatrix}0&\sqrt a F\\
                        \sqrt a F^\trans&D\end{pmatrix},
              \qquad D=\diag(D_i).
\]
In $\calM^\dagger\calM$ the heavy diagonal shifts by $aG$. Eliminating the light block at eigenvalue $D_i^2$ adds $aG_{ii}$ again to the eigenvalue shift for an isolated state. Within a degenerate block the traces add in exactly the same way. This explains the second weight. In contrast with the sum for the Majorana mass, the two columns in the plane enter with the same sign.

The eight real components in the heavy doublets have $d(a)=z+2\lambda_+a$. Subtract the light theory, keep the leading power in $|m_0^2|/M^2$ and collect the coefficient of $|H_0|^2$. The additive change is
\begin{equation}\label{eq:massH}
 \frac{K\delta m^2}{M^2}=
       \sum_i w_i(1+u-\log d_i)-8z\lambda_+(1+u-\log z).
\end{equation}
The singlet scalar fluctuations of the separated cubes have no direct dependence on this background at tree level. To first order in the loop expansion one evaluates their correction at their tree stationary point. Moving a stationary point changes the value of the tree potential only at second order in its displacement.

\subsection{The most economical cancellation}

Consider a boundary condition on this model. Require both the constant and the explicit logarithm in \eqref{eq:massH} to vanish, holding the parameters fixed. Put
\[
                 W=\sum_i w_i,\qquad L=\frac{\sum_i w_i\log d_i}{W}.
\]
\begin{proposition}[A sharp lower quartic]\label{prop:minquartic}
For $W>0$ the unique degenerate solution is
\begin{equation}\label{eq:Hmom}
                  z=\ee^L,\qquad \lambda_+=W/(8\ee^L).
\end{equation}
Allow arbitrary positive squared masses $z_1,z_2$ in units of $M^2$ for the two heavy doublets while preserving their common radial coupling. Every solution of the two conditions satisfies
\[
                \frac W{8\ee^L}\ \le\ \lambda_+\
                              <\ \frac W{4\ee^L}.
\]
The lower endpoint is attained only for the degenerate plane.
\end{proposition}
\begin{proof}
Put $S=z_1+z_2$, $p_i=z_i/S$. The vanishing slope gives $4\lambda_+ S=W$. The intercept now requires
\[
 L=\sum_i p_i\log z_i=\log S+\sum_i p_i\log p_i.
\]
The entropy $-\sum_i p_i\log p_i$ is positive and has its unique maximum $\log 2$ at $p_1=p_2$, by differentiation. This determines $S$ for any specified partition of the squared mass. Both bounds and the equality condition follow.
\end{proof}
\index{entropy!scalar mass sharing}

For just the sterile columns write $m=4\tau$. The weights on the plane and on the line are in the ratio $m^2:1$. They give $z_N=m^{2m^2/(1+m^2)}$. At the reference solution $m>1$ and $1\le x_f<z_N$, so the positive quark weights force $1<z<z_N<m^2$. These inequalities already exclude identifying all heavy masses. It is the product of masses with particular weights that matters, and the weights themselves depend on the fermion couplings.

\section{Can one omit the top mass?}\label{s:predictop}
\index{top quark!quartic boundary}\index{Higgs field!quartic}

The top coupling has a large effect on the evolution of the quartic through the negative fourth powers in \eqref{eq:hbeta}. Once a high value of the quartic is prescribed, we can try to infer the top coupling from the other end. This puts \eqref{eq:Hmom} to a further test.

\subsection{The finite change of the quartic}

We give the calculation since the answer is small enough for its convention to matter. Write $l_x=\log x$ at $\mu=M$. The quark contribution to the coefficient of $a^2$ in $KV_1/M^4$, after light subtraction, is
\begin{equation}\label{eq:Bheavy}
 B_Q=-3\sum_f\left[l_{x_f}\tr(B_f^2)
                        +2(l_{x_f}-1)\tr(A_f B_f)\right].
\end{equation}
The first term follows by differentiating twice. The second follows by eliminating the upper block of \eqref{eq:Qmass} near $x_f$. The order-$a^2$ heavy shift has trace $\tr(A_fB_f)/x_f$. The light eigenvalues start at order $a$ with exactly the light-theory coefficients, so their $a^2\log a$ terms cancel.

For the neutral matrix put $d_i=D_i^2$ and define
\begin{align*}
 C(x,y)&=\frac{\log x-\log y}{x-y},&
 B(x,y)&=1-\log x-yC(x,y).
\end{align*}
Use $C(x,x)=1/x$, so $B(x,x)=-\log x$. The answer is
\begin{equation}\label{eq:BNheavy}
 B_N=\sum_{i,j}\left[|G_{ij}|^2 B(d_i,d_j)
         -D_iD_j\re(G_{ij}^2)C(d_i,d_j)\right].
\end{equation}
Here the phase has returned. In particular a pair of proportional columns in relative phase $\ii$ makes opposite contributions to the two contractions.

For a derivation set $t=k_E^2/M^2$ in the Euclidean integral for the determinant. In $tI+\calM^\dagger\calM$ take the Schur complement of $tI+aF^* F^\trans$. Through second order it is
\[
 tI+D^2+a(G-DG^\trans D/t)+a^2D(G^\trans)^2 D/t^2 .
\]
Expand its log determinant using $\log\det(I+X)=\tr(X-X^2/2)+O(X^3)$. Include the term $-\tr(G^2)/(2t^2)$ from the eliminated block. Combining the terms for $i,j$ and $j,i$ gives the following coefficient of $a^2$ in the logarithm,
\[
       \sum_{i,j}
       \frac{-|G_{ij}|^2+D_iD_j\re(G_{ij}^2)/t}
            {(t+d_i)(t+d_j)} .
\]
The possible double pole at the origin has cancelled. The fermion sign and measure $t\,\dd t$ give \eqref{eq:BNheavy}. Indeed $\int_0^\infty \dd t/[(t+x)(t+y)]=C(x,y)$. The integral with numerator $t$ is the divided difference of two subtracted one-propagator integrals and gives $B(x,y)$. The light neutral squared masses are of order $a^2$, too small to supply an $a^2$ potential. For one column the result is $-(1+\log d)G_{11}^2$, a useful independent check from the roots of a quadratic.

The remaining fermion correction changes the unit in which the field itself is measured. For a heavy and a massless line the subtracted two-propagator integral in these units is
\[
      I_x(s)=-\int_0^1\log[t x+t(1-t)s]\,\dd t,\qquad s=p_E^2/M^2 .
\]
The chiral numerator reduces by $2k\cdot(k+p)=k^2+(k+p)^2-p^2$ to tadpoles and the factor $x+s$ multiplying $I_x(s)$ in the inverse scalar propagator. Tadpoles are independent of $s$. At zero the derivative is $I_x(0)+x I_x'(0)=1/2-l_x$. With each coupled chiral column counted once this gives
\[
       Z_H=3\sum_f(\tfrac12-l_{x_f})\tr B_f+
                           \sum_i(\tfrac12-l_{d_i})G_{ii}.
\]
It reproduces the scalar rescaling in \eqref{eq:matchsinglet} for the neutral columns. A quartic has four external fields. Including the two heavy scalar determinants gives
\begin{equation}\label{eq:matchH}
       \lambda_-=\lambda_+
             +\frac{B_Q+B_N+4\lambda_+^2\sum_A\log z_A
                                      -2\lambda_+ Z_H}{K},
\end{equation}
where $A=1,2$. For the upper quark matrices divide the light-side matrices in \apx{app:running} by their common singlet rescaling. Effects of the resulting one-loop distinction inside a one-loop term are beyond that term's nominal accuracy.

\subsection{A comparison with five summaries}

First take the twelve-coordinate solution of \sect{s:fullq} without imposing the new quartic. It gives $W=0.024492$, $L=2.51744$ and $\sqrt z=3.52091$. The two moments followed by \eqref{eq:matchH} require $\lambda_-=0.00024755$. The light theory gives $0.00023468$. The difference is $1.29\,10^{-5}$. Proximity is interesting only in relation to the changes caused by other admissible descriptions.

Now retain just the first four mass ratios in Table~\ref{tab:edata} and $10^3|V_{cb}|$, with their covariance submatrix. Use the calculated $u_t(M_Z)$ in \eqref{eq:bconv}. The nine boundary conditions in \sect{s:esolve} still apply, and \eqref{eq:matchH} is a tenth. There are three local coordinates left to adjust to five numbers. The positive branch gives
\begin{align}
      Q_5&=0.518,\qquad
      \lambda_+=0.00024698,\quad\lambda_-=0.00024757,\notag\\
      \sqrt z&=3.52080,\qquad u_t(M_Z)=0.96500 .
                                                     \label{eq:topresult}
\end{align}
The four terms of the shift in \eqref{eq:matchH}, in order and in units of $10^{-6}$ after division by $K$, are $0.599,-0.0139,0.00778,0.00334$. The companion calculation checks the two fermion potentials separately by diagonalising the complete matrices for complex random couplings, including repeated masses. Starting the fit with the high top and quartic obtained from $0.935$ or $1.008$ at low energy recovers \eqref{eq:topresult} to the digits shown.

\plate{higgs}{On the left the twelve summaries are fitted without the extra boundary condition. The running quartic depends strongly on the truncation. On the right three determinations from five summaries are compared with the omitted running coupling. The two upper determinations differ by only $0.00021$.}

\begin{table}[htbp]\centering
\caption{Sensitivity of the conditional top result. Each row repeats the fit with one change. The shifts of the low inputs are examples, with no probability attached.}\label{tab:top}
\begin{smalltable}
\begin{tabular}{@{}lrr@{}}
\toprule
Change & $u_t(M_Z)$ & $Q_5$\\
\midrule
Set $\lambda_-=0$ at $M$ instead & 0.96521 &0.559\\
Set $\lambda_-=\lambda_+$ &0.96500&0.518\\
Split the squared masses in the ratio $9:1$ &0.96491&0.500\\
Move $M$ to $10^{11}\GeV$ &0.96662&0.749\\
Move $M$ to $10^{12}\GeV$ &0.96352&0.754\\
Decrease $g_3(M_Z)$ by $0.004$ &0.96362&0.343\\
Increase $\lambda(M_Z)$ by $0.001$ &0.96646&0.832\\
Retain only one-loop light evolution &0.94887&2.586\\
Use the rigid cube &0.96500&57.766\\
\bottomrule
\end{tabular}
\end{smalltable}
\end{table}

The input omitted from the cost, $0.967\pm0.004$, is a running parameter extracted using electroweak and strong-interaction information \cite{ahs}. The other fixed low inputs share some of that information. The match point and the model were also chosen with knowledge of the mass spectrum. This is a conditional calculation. The last row of Table~\ref{tab:top} is particularly revealing. Changing the cube damages the flavour fit while preserving the apparent success for the top. Most of the latter comes from the small upper quartic and the length of the evolution. In \fig{higgs} the two moments and a zero upper boundary are barely distinguishable.

\section{How far the vacuum argument reaches}\label{s:reach}
\index{vacuum!decay}\index{bounce action}\index{hierarchy problem!gauge correction}

A small change in a dimensionless quartic and a small change in a mass measured in units of $M$ have very different meanings. Consider the running just above $M$. The following two interactions with each heavy doublet are allowed,
\[
   u_A|H_0|^2|H_A|^2+v_A|H_0^\dagger H_A|^2.
\]
At the boundary $u_A=2\lambda_+$ and $v_A=0$. Gauge fields change them differently.

\begin{proposition}[A term which survives the cancellation]
For degenerate heavy doublets the purely electroweak term of fourth degree in gauge couplings in the iterated one-loop \emph{additive} light mass is
\begin{equation}\label{eq:masslog}
 \left.\frac{\Delta m_0^2}{M^2}\right|_{g^4 T^2}
       =\frac{3z(3g_2^4+g_Y^4)}{K^2}\,T^2,\qquad T=\log(\mu/M).
\end{equation}
\end{proposition}
\begin{proof}
Put $R=\sum |H_i|^2$, $b=\sum H_i^\dagger\vect{\sigma}H_i$. The weak, mixed and hypercharge blocks of the vector mass matrix are respectively $g_2^2 RI_3/2$, $g_2g_Y b/2$ and $g_Y^2 R/2$ by the covariant kinetic term. The trace of its square is
\[
             \tfrac14[(3g_2^4+g_Y^4)R^2+2g_2^2g_Y^2 |b|^2].
\]
The three vector polarisations multiply this by $3/(2K)$ in the one-loop quartic beta function, from the explicit logarithm \cite{cw}. For each pair the Pauli identity gives $2|H_0^\dagger H_A|^2-|H_0|^2|H_A|^2$ for the dot product of their $b$ vectors. The purely gauge parts of the derivatives are therefore
\[
 K\dot u_A=\tfrac34(3g_2^4+g_Y^4-2g_2^2g_Y^2),\qquad
 K\dot v_A=3g_2^2g_Y^2 .
\]
Four real heavy modes feel $u_A$ and two of them also feel $v_A$. Their contribution to $K\dot m_0^2$ is $zM^2(4u_A+2v_A)$ per doublet by the same scalar logarithm. Differentiate once, sum over two doublets and include the Taylor factor $1/2$. The mixed gauge powers cancel. Differentiating a mass in this formula retains a scalar coupling. Differentiating a fermion weight retains Yukawa factors. A gauge singlet has no purely gauge quartic with the doublet. This accounts for all terms of the indicated degree.
\end{proof}

The coefficient in \eqref{eq:masslog} is $4.73\,10^{-4}$ at \eqref{eq:topresult}. A weak squared mass of order $(100\GeV)^2$ would be of order $10^{-19}M^2$. Other terms could offset this coefficient at special parameter values. The point is algebraic. Equations \eqref{eq:Hmom} do not constrain the gauge couplings, so they cannot make this polynomial vanish identically. The one-loop cancellation has no such protection. Even at one loop, a common shift of the constant in \eqref{eq:massH} cancels, while a relative finite subtraction between the scalars and fermions changes the proposed boundary.

\subsection{A bound without choosing a bubble radius}

There is another question about the vacuum. Can it decay? With the mixed evolution in \apx{app:running} the reference quartic remains positive at all 401 equally spaced points in $\log\mu$ from $M_Z$ to $M$. With the one-loop refit it crosses zero near $2.26\,10^8\GeV$ and reaches $-0.01948$ at the upper end. A running parameter alone is insufficient to decide a lifetime.

For a precise comparison choose a real canonically normalised displacement $h$ from a local vacuum. On $|h|\le M$ use the illustrative potential
\[
 U(h)=\tfrac12 m_*^2 h^2+\tfrac14 \lambda_{\rm int}(|h|)h^4,
                      \qquad m_*^2>0,
\]
where $\lambda_{\rm int}$ linearly interpolates those one-loop samples in $\log|h|$, remaining constant below $M_Z$. Thus $U(h)\ge -a_* h^4/4$ for $a_*=0.0195$. All 400 slopes are negative, the least negative change per step being $-9.66\,10^{-5}$. This has a consequence even before one solves a differential equation.

Indeed, try $h_c(x)=c h(cx)$ for a nonzero Euclidean profile of finite kinetic and potential integrals strictly inside the field range. In four dimensions the kinetic integral is fixed. The positive mass term scales as $c^{-2}$, and the remaining integral becomes $\tfrac14\int\lambda_{\rm int}(c|h|)h^4$. Increasing $c$ strictly lowers the action with a nonzero one-sided slope. Thus this interpolation admits no nontrivial stationary bubble confined to the interior. One must ask about the barrier itself or specify more of the potential.

\begin{lemma}[Radial action]%
Suppose\label{lem:bubble} $U(h)\ge-a_* h^4/4$ on the field range explored. A continuous path of regular radial profiles from zero to negative Euclidean action must cross action at least $8\pi^2/(3a_*)$. The same bound holds for every nonconstant regular stationary radial bubble. Assume finite kinetic and potential integrals, continuity of the kinetic integral along the path and decay to zero at infinity.
\end{lemma}
\begin{proof}
Let $T_h=\tfrac12\int |\nabla h|^2$ and $V_h=\int U(h)$ be finite. Write $r=\ee^t$ in fixed length units, $y(t)=r h(r)$. The boundary terms vanish. Indeed $rh(r)\to0$ at infinity by Cauchy--Schwarz on $\int_r^\infty h'(s)\,\dd s$ with weight $s^3$. Then
\[
 T_h=\pi^2\int (y'^2+y^2)\,\dd t,\qquad
             \int h^4\,\dd^4x=2\pi^2 J,\quad J=\int y^4\,\dd t .
\]
Let $A=\max|y|$. On the way from zero to $A$ and back every intermediate magnitude occurs at least twice. Hence
\begin{align*}
 \int(y'^2+y^2)\,\dd t
 &\ge\int 2|y'||y|\sqrt{1-y^2/A^2}\,\dd t+J/A^2\\
 &\ge 4\int_0^A s\sqrt{1-s^2/A^2}\,\dd s+J/A^2\\
 &=4A^2/3+J/A^2\ge 4\sqrt{J/3}.
\end{align*}
Thus $\int h^4\le 3T_h^2/(8\pi^2)$. Along the path
\[
           S\ge T_h-\frac{3a_*}{32\pi^2}T_h^2 .
\]
Before reaching negative action, $T_h$ must pass the vertex of this parabola, whose height is the stated bound. For a stationary profile, dilating to $h(x/R)$ gives $R^2T_h+R^4V_h$. Stationarity at one implies $T_h=-2V_h$. Substitution gives the same conclusion.
\end{proof}

The barrier exceeds $1349$. A path to negative action exists if $U$ is negative somewhere. Fill a ball of increasing radius with that value and smooth its boundary in a layer of fixed width. Volume eventually wins over area. The estimate even holds for several canonical scalar fields if $U\ge-a_*\|h\|^4/4$, since $|(\|h\|)'|\le\|h'\|$. Compare \cite{sato}. Establishing that premise for a quantum effective action with its derivative terms and all heavy directions is a separate problem.

\section{A gas that remembers a phase}\label{s:heat}
\index{leptogenesis}\index{CP violation!neutral decays}

Turn now from a virtual pair to a population of particles. Suppose a thermal population of the lightest Majorana state decays as the universe expands. A lepton and an antilepton have opposite charges. At tree level the two decay rates are equal. An intermediate lepton and scalar in a loop can go on shell, producing an absorptive phase. Its interference with a complex coupling then distinguishes the rates. Indeed for two amplitudes with relative phases $\delta$ from propagation and $\phi$ from couplings, the difference of the interference cosines under conjugation of the couplings is $-2\sin\delta\sin\phi$.

Define $\epsilon_1$ by the rate into leptons minus that into antileptons, divided by their sum. Keep the zero-temperature one-loop amplitudes and the massless final-state limit \cite{covi}. With $F$ multiplying the two left-handed fields, the contraction is $G_{j1}^2$. Conjugating the Yukawa convention reverses the order of its indices. The formula is
\begin{align}
 \epsilon_1&=\frac{1}{8\pi G_{11}}\sum_{j=2,3}
                    \imag(G_{j1}^2)\,f(D_j^2),\notag\\
 f(x)&=\sqrt x\left[\frac1{1-x}+1-(1+x)\log(1+1/x)\right].
                                                         \label{eq:cpH}
\end{align}
The pole term is from mixing with the virtual heavy state. The remaining bracket is $-\int_0^1(1-t)/(x+t)\,\dd t$ from the vertex. Only the lightest state decays in this calculation. Its separation from the degenerate pair keeps the denominator away from zero. Using the same formula for decays within the pair would be singular.

Let $v,w$ now denote the two real unit vectors after the common rotation $U_e^\trans$ in \eqref{eq:ecolumns}. The overlap $g=v^\trans w$ is unchanged. The two imaginary parts add to
\begin{equation}\label{eq:heatI}
   \sum_{j=2,3}\imag(G_{j1}^2)
      =-y_N^4 g^2\sin\phi\,[\cos^2(\pi/8)-\sin^2(\pi/8)] .
\end{equation}
The bracket $1/\sqrt2$ is exactly the projection factor in the light mass. With the twelve-summary fit and $\phi=4\pi/5$ we obtain $g=0.17866$ and $\epsilon_1=1.470\,10^{-7}$. Conjugation of the pentagon reverses the sign and leaves the leading mass spectrum invariant.

The individual flavour fractions of this difference can exceed one. In the interference replace one factor $G_{j1}$ by $F_{\alpha j}^*F_{\alpha1}$. The other possible product, with $G_{1j}$, is real for these columns. Thus the source fractions $r_\alpha$ and the ordinary decay probabilities $p_\alpha$ are
\begin{align}
 r_\alpha&=v_\alpha w_\alpha/g,& p_\alpha&=v_\alpha^2,\notag\\
 r&=(-0.40324,\ 3.02795,\ -1.62471),&
 p&=(0.01946,\ 0.53996,\ 0.44058).                       \label{eq:prH}
\end{align}
Both sum to unity. Their difference in sign structure has a simple consequence. If the plasma distinguishes an electron from a muon, inverse decays can erase a positive contribution much more effectively than a negative one \cite{nardi}.

\subsection{A kinetic problem with a variable measurement rate}

Let $x=M/T_{\rm gas}$ and normalise the equilibrium abundance $n_0$ to one at infinite temperature. For a diagnostic keep decays and inverse decays in a radiation background \cite{bdp}. The modified Bessel functions used here can be defined by $K_j(x)=\int_0^\infty \ee^{-x\cosh t}\cosh(jt)\,\dd t$. The Boltzmann momentum integral with $|\vect p|=M\sinh t$ gives $x^2K_2(x)$ up to normalisation. Inserting the time dilation factor $M/E$ gives the ratio $K_1/K_2$. Put
\begin{align}
 n_0&=\tfrac12 x^2 K_2(x),&
 D&=k x K_1(x)/K_2(x),&
 W&=\tfrac14 k x^3 K_1(x),\notag\\
 n'&=-D(n-n_0),& n(0)&=1 .                              \label{eq:thermal}
\end{align}
Here $W=Dn_0/2$ is the inverse-decay erasure rate in this convention. The ratio of the rest width $M G_{11}/(8\pi)$ to the expansion rate at $T_{\rm gas}=M$ is approximated by
\[
           k=\frac{G_{11}(174\GeV)^2}{M(1.08\meV)}=58.51 .
\]
This choice uses the usual light-plasma benchmark \cite{bdp}. The factor $174\GeV$ sets the convention for the equilibrium mass $1.08\meV$. It does not replace the running $v$ in \eqref{eq:elownu}.

Consider a real symmetric matrix $X$ of lepton excesses in units of $\epsilon_1$. Suppose the only flavour measured by the environment is the tau, at an arbitrary nonnegative rate $\omega(x)$ per unit $x$. With $Q$ the tau projector set
\begin{align}
 P&=vv^\trans,\qquad E=(vw^\trans+wv^\trans)/(2g),\notag\\
 X'&=-n'E-\tfrac12 W(PX+XP)-\omega[Q,[Q,X]],\qquad X(0)=0 .
                                                          \label{eq:gas}
\end{align}
The last term damps exactly the entries joining tau to its complement. The anticommutator removes a population along $v$ at rate $W$ and a coherence with that line at half that rate. This reduced kinetic law isolates two terms of density-matrix descriptions \cite{bdtm}. Dispersive oscillations, additional scatterings, spectator charges and sources from the heavier pair are all omitted.

For $\omega=0$ one obtains $\tr X(\infty)=J(1)$, where
\[
       J(b)=\int_0^\infty (-n'(x))
                       \exp\left[-b\int_x^\infty W(y)\,\dd y\right]\dd x .
\]
Indeed $E$ vanishes between vectors both perpendicular to $v$ and $v^\trans E v=1$. With instantaneous projection on tau and its complement the answer is
\[
               r_\tau J(p_\tau)+(1-r_\tau)J(1-p_\tau).
\]
Numerical integration gives $0.003769$ and $0.003491$ respectively. Projecting on all three charged flavours gives $\sum r_\alpha J(p_\alpha)=-0.1680$. This last number illustrates a changed model. At the temperatures in question resolving all three flavours requires a separate rate argument. The light electron component in \eqref{eq:prH} accounts for most of the change.

\section{A bound for every tau measurement rate}\label{s:gasbound}
\index{leptogenesis!dephasing bound}

The two limiting answers do not bound an intermediate measurement. For example $\omega=0.2$ gives $0.003903$, outside their interval. Could a suitably timed measurement produce any desired excess? The two directions supply a way to answer without prescribing a time dependence.

\begin{theorem}\label{thm:heat}
Use \eqref{eq:thermal}--\eqref{eq:gas} with $k>1/2$, thermal initial abundance and any nonnegative locally integrable $\omega$. One may also allow a Hermitian $X$ and add $-\ii\Omega[Q,X]$ to its equation for any real locally integrable $\Omega$. Put
\[
 d=1-2p_\tau,\qquad
 A=\frac{1-d(1-2r_\tau)}{1-d^2},\qquad
             B=\frac{4}{(4k^2)^{1/3}-1}.
\]
Suppose $0<|d|<1$ and $0\le A\le1$. At late times the excess satisfies
\begin{equation}\label{eq:gasbound}
                -(1-A)B\le\tr X(\infty)\le B .
\end{equation}
\end{theorem}
\begin{proof}
First ask how much of a unit source injected at $x$ would be seen at some final time $x_f$. Follow the trace functional backwards. The plane generated by the tau line and the component of $v$ perpendicular to it is invariant under $P,Q$. On the remaining line $E$ has zero diagonal, and off-diagonal entries joining this line to the plane never enter the trace. In the plane choose signs so $v=(\sqrt{1-p_\tau},\sqrt{p_\tau})^\trans$.

Use backwards time $s=\int_x^{x_f}W(y)\,\dd y$. The matrix $T$ of the transported trace starts at $I_2$ and satisfies
\[
 T_s=-\tfrac12(PT+TP)-\frac{\omega}{W}[Q,[Q,T]]
                         +\ii\frac{\Omega}{W}[Q,T].
\]
It stays between zero and the identity as a quadratic form. The first evolution acts by congruence with $\exp(-P\,\delta s/2)$. The second keeps the diagonal and multiplies the off-diagonal by a number in $[0,1]$, a convex average of the identity map and conjugation by $I-2Q$. The phase term gives unitary conjugation. Alternating these evolutions and passing to the limit proves the assertion, first on compact intervals away from zero. Approximation by step functions gives the integrable case.

Write $m=\tr T/2$, $b=(T_{22}-T_{11})/2$, $V=\tr(PT)$. Then
\[
             m_s=-V/2,\qquad b_s=(dm-b)/2,\qquad 0\le V\le1 .
\]
In particular $\int V\,\dd s\le2$. From $\tr E=\tr(PE)=1$ and $E_{22}=r_\tau$ in the plane,
\[
 R(s)=\tr(ET)=A V+(1-A)J_0,\qquad J_0=m-b/d .
\]
The absence of $\omega$ from the two diagonal equations is decisive. They give
\[
            J_0(s)=\ee^{-s/2}
                  -\tfrac12\int_0^s\ee^{-(s-t)/2} V(t)\,\dd t .
\]
Consequently the positive part of $R$ is at most one with integral at most two. The negative part is at most $1-A$ with integral at most $2(1-A)$.

How much of the source can enter per unit of $s$? Put $y=n/n_0-1$. From $-n_0'=x^2K_1/2$ we get
\[
      y'=\frac{K_1}{K_2}\big[1-(kx-1)y\big],\qquad \frac{-n'}{W}=2y.
\]
Thus $y\ge0$ and $n\le1$. Also $-n_0'\le x/2$, since $xK_1$ starts at one and has derivative $-xK_0$. These Bessel identities follow by differentiating the integral and integrating by parts, with $xK_1\to1$ seen by setting $u=x\sinh t$. Up to $a=(4/k)^{1/3}<2$,
\[
       y\le \frac{1}{1-x^2/4}-1
                  \le\frac{a^2}{4-a^2}=\frac1{ka-1}.
\]
Beyond $a$ the differential equation points down at this same ceiling. The two estimates join exactly because $ka^3=4$.

Integrate $(-n')R$ in $x$. Since $|\dd s|=W\dd x$, the integral bounds on the two signs give \eqref{eq:gasbound}, uniformly in $x_f$. The trace has a limit since the source and $W$ are integrable, the homogeneous evolution is contractive in the matrix Euclidean norm and both commutators have zero trace.
\end{proof}

\Needspace{17\baselineskip}
\plate[.94]{dephasing}{Changing the initial abundance of the heavy particle. An incomplete measurement can preserve a memory almost invisible in either limit. The bound assumes the thermal initial state.}

In \fig{dephasing} we used the reference point with $A=0.50207$ and $B=0.17449$. In the usual light-plasma estimate the baryon-to-photon ratio is $-0.0096\,\epsilon_1\tr X(\infty)$. The minus sign converts a lepton excess to $B-L$, and the magnitude includes the equilibrium conversion fraction $28/79$ and photon dilution \cite{bdp}. For the stated phase a positive ratio is bounded by $1.23\,10^{-10}$. Even allowing either phase orientation gives at most $2.47\,10^{-10}$ in magnitude. For comparison a microwave background inference is about $6.1\,10^{-10}$ \cite{fields}. An arbitrary rotation about the tau axis cannot make up the difference.

This conclusion depends on the gas. Heavy quarks near $M$ can affect the energy density. The rotation symmetry of the two inert doublets in \eqref{eq:radial} protects their lightest member if no other interaction breaks it. A hot history must account for such relics.

We have compared a calculated decay rate in a local rest frame with the expansion rate of space. How is that second rate to be defined by the same matter?
\partpage{Spacetime and Evidence}{seven}
{If all our rulers are made of matter, what tells the rulers how far apart they are?}
{The map shows a sphere of directions. Its three warm centres are axes of the octahedron. The four cool centres point to vertices of the cube. Opposite directions are identified, so each appears once. A correction to the force between two masses can change sign between these two sets. We shall learn how to extract the spherical part of the force and how to ask whether the same geometry governs light.}
\chapter{Why a Metric Must Respond}\label{ch:metric}

Suppose the four marked corners of the cube send us light. The four clocks need never agree. We may choose the unit of each separately. Even so, the light carries information about the shape of the room which was missing when we measured its four diagonals. To recover it we must compare the signals in pairs.

Imagine next that one source is moved, and that we have no access to the walls, the sender or the path of its signal. Did the room change or did the sender move? The difficulty of this question is part of the content of gravitation. A proposed field of distances should be sensitive to a change in the relations among the events. It must also permit us to describe precisely the same events with different coordinates.

We shall examine the problem at three resolutions. The first is a measurement at one event, the second is a long wave and the third is a movement of a single vertex of the crystal. The equality of their answers will turn out to be a substantive physical requirement.

\section{Light from four directions}\label{s:emission}
\index{emission coordinates}\index{tetrahedron!optical measurements}

Let $u^A$, $1\le A\le4$, give the time of emission of each signal reaching an event. In a region free of caustics assume four independent, future-directed null gradients $\theta^A=\dd u^A$. This gives a local chart of the kind studied in \cite{coll}. The inverse metric in it is
\begin{equation}\label{eq:optical}
     G^{AB}=g^{\mu\nu}\theta^A_\mu\theta^B_\nu,\qquad
                        G^{AA}=0\quad\text{for each }A .
\end{equation}
In an instantaneous orthonormal frame of signature $(+---)$ write $\theta^A=\nu_A(1,-n_A)$, where $\nu_A>0$ and $|n_A|=1$. For different signals $G^{AB}=\nu_A\nu_B(1-n_A\cdot n_B)>0$. Thus the six entries are obtained from frequencies and angles locally. Inverting the matrix gives the interval of two nearby events in the emission chart.

Changing the units of the four clocks multiplies each edge $AB$ by $s_As_B$ with $s_A>0$. Three natural products compare opposite edges,
\begin{equation}\label{eq:trianglelight}
 a^2=G^{12}G^{34},\qquad b^2=G^{13}G^{24},\qquad
                               c^2=G^{14}G^{23}.
\end{equation}
The three positive square roots have a common scale. There is a reason their two ratios are especially good coordinates.

\begin{proposition}[The triangle of four signals]\label{prop:skytri}
A symmetric four by four matrix with zero diagonal and positive off-diagonal entries is a Lorentzian inverse metric of signature $(+---)$ precisely when $a,b,c$ are sides of a nondegenerate triangle. Two such matrices are related by a positive change of clock rates precisely when their labelled triangles are similar.
\end{proposition}
\begin{proof}
Expand the determinant by permutations with no fixed point. The three pairs of transpositions contribute $a^4+b^4+c^4$. The six four-cycles contribute $-2(a^2b^2+b^2c^2+c^2a^2)$. Consequently
\begin{align}
  \det G&=-(a+b+c)(-a+b+c)(a-b+c)(a+b-c).
                                                     \label{eq:skyarea}
\end{align}
Every three by three principal block has positive determinant and zero trace, so has one positive and two negative eigenvalues. By restriction to such a subspace, a negative full determinant is equivalent to signature $(+---)$. For positive $a,b,c$ at most one triangle inequality can fail. The sign of \eqref{eq:skyarea} therefore settles the first assertion.

In logarithms the map of four rates to six changes is $t\mapsto(t_A+t_B)_{A<B}$. It is injective since the three sums around a triangle determine all three rates. Comparing opposite sums supplies two independent linear forms vanishing on its range. Dimension four makes their common kernel exactly that range. This proves the second assertion.
\end{proof}

\plate[.94]{optics}{Four unit directions seen in projection. The product of the two chord lengths of one colour, divided by two, gives the side of that colour for unit frequencies. Moving one sender away from a regular arrangement changes the shape of the triangle.}

Thus $-\det G$ is sixteen times the squared area of an ordinary triangle, drawn in \fig{optics}. At fixed perimeter the largest volume of the four covectors occurs for the equilateral triangle, by the arithmetic--geometric mean inequality on the last three factors. Take for $n_A$ the unit tetrahedral directions of \eqref{eq:tetra-frame}. All six angular factors are $4/3$. Conversely an equilateral result permits rates for which all six entries coincide. A Lorentz frame with a regular tetrahedral sky can then be found by taking the sum of the four equalised null vectors as time direction. Their time projections are equal because every row sum is equal. Their spatial parts sum to zero and have equal pairwise dot products.

This recovers the solid directly from an extremum in an experiment with light. The freedom to choose four rates is essential. A preferred regular sky throughout a spacetime would exclude variations of the two shapes and with them much of the information one hoped to observe.

\section{What a coordinate wave cannot cost}\label{s:metricwave}
\index{metric!coordinate waves}\index{spin two}\index{Ward identity!metric}

Let $h$ be a small perturbation of a constant metric. Shifting the coordinates by a vector field with lowered components $\xi_\mu$ changes $h$ to first order by $\partial_\mu\xi_\nu+\partial_\nu\xi_\mu$ up to a sign. The quadratic response with two derivatives has a real symbol $B_p(h,k)$, symmetric bilinear in two symmetric perturbations and homogeneous quadratic in the covector $p$. Insensitivity to this coordinate change requires
\begin{equation}\label{eq:wardmetric}
              B_p(h,p\otimes\xi+\xi\otimes p)=0 .
\end{equation}
How much freedom is left before any rotation symmetry is imposed? There are ten components of a symmetric perturbation and ten monomials of degree two in four momenta. We start with $55\cdot10=550$ coefficients.

\begin{theorem}[Volume symbol]\label{thm:volume}
In four dimensions \eqref{eq:wardmetric} leaves exactly ten coefficients. Fix an alternating symbol $\epsilon^{1234}=1$. The general answer is
\begin{equation}\label{eq:volume}
      B_p(h,k)=C_{ab}\epsilon^{aijk}\epsilon^{blmn}
                              p_i p_l h_{jm} k_{kn},
                       \qquad C=C^\trans .
\end{equation}
No metric is needed for this statement.
\end{theorem}
\begin{proof}
We first evaluate a proposed solution on rank-one forms. Put
\[
  F(p,x,y)=B_p(x\otimes x,y\otimes y),\qquad
               z^a=\epsilon^{aijk}p_i x_j y_k .
\]
Formula \eqref{eq:volume} gives $C(z,z)$ and satisfies \eqref{eq:wardmetric} by antisymmetry. Any vector $z$ arises this way. For $z\ne0$ take a basis of its annihilator and adjust the scale of one member. Hence the ten parameters are independent.

Conversely, an admissible $F$ is separately quadratic in its three columns. Replacing $x$ by $x+t p$ does nothing by \eqref{eq:wardmetric}. Give the polynomials an auxiliary inner product for which distinct monomials are orthogonal and a monomial of multi-degree $\alpha$ has squared norm $\prod_i\alpha_i!$. The operator $E=p\cdot\partial_x$ then has adjoint $E^\dagger=x\cdot\partial_p$. Now
\[
 EF=0,\qquad [E,E^\dagger]F=
                    (p\cdot\partial_p-x\cdot\partial_x)F=0 .
\]
Thus $\norm{E^\dagger F}^2=\norm{EF}^2=0$. One can add $x$ to $p$ as freely as one can add $p$ to $x$. The same holds for $y$. Commutators give the remaining shears between $x$ and $y$. These elementary column operations generate the determinant-one group in three dimensions by Gaussian elimination.

Two independent triples with the same $z$ are bases of the same three-plane with the same volume. They therefore have the same value of $F$. A dependent triple can be taken to one with a zero column and gives zero. We have $F=f(z)$.

On any two-plane of vectors $z$, fix $p,x$ spanning its annihilator. The linear map $y\mapsto z$ is onto this plane. A linear right inverse shows that $f$ is quadratic on the plane. In particular it satisfies the parallelogram identity everywhere. The polarisation
\[
                    C(u,v)=\tfrac14[f(u+v)-f(u-v)]
\]
obeys $C(u+w,v)+C(u-w,v)=2C(u,v)$. Taking $w=u$ gives doubling and then the midpoint identity gives additivity. Homogeneity follows on the plane of $u,v$. This constructs a symmetric bilinear $C$. Rank-one squares span all symmetric matrices, completing the proof.
\end{proof}

There is an independent way to see the size of the reduction. Each of the ten components of $h$ and four of $\xi$ in \eqref{eq:wardmetric} gives coefficients of twenty cubic monomials. The resulting integer matrix has size $800$ by $550$. Substituting $p_s\xi_t+p_t\xi_s$ in column $st$ and collecting sorted triples gives rank $540$ by exact elimination in \texttt{metric.py}.

\subsection{The crystal enters}

In the Euclidean crystal take just the even sign changes and the double transpositions of four axes in \sect{s:protection}. They preserve the alternating symbol. A sign reversal on one of two distinct indices and a third index forces the corresponding off-diagonal entry of $C$ to vanish. The double transpositions are transitive on the four diagonal entries. Thus $C=c I$. A small subgroup of the solid's rotations has fixed a quadratic law with a continuous rotation symmetry.

Write $H=\tr h$. Taking $p$ along the fourth axis shows that the symbol is $c|p|^2$ times the square of the trace of the perpendicular block less its squared norm. Restoring arbitrary $p$ gives
\begin{equation}\label{eq:FP}
      B_p(h,h)=c\left[p^2(H^2-h_{\mu\nu}h_{\mu\nu})
                           -2H p^\trans h p+2|hp|^2\right].
\end{equation}
This is the massless Fierz--Pauli form with an undetermined overall coefficient. A scalar wave and the vector part of a spinor wave used precisely the same rank-two invariance. The reason it also works for a symmetric tensor is more subtle. A three-volume in four dimensions has only one free dual index.

The assumption \eqref{eq:wardmetric} did most of the work. An elastic solid can resist a shear produced by displacing its material points. A theory describing coordinate changes by such displacements must explain why the resistance to a pure coordinate change vanishes. The sign, magnitude and even the nonvanishing of $c$ also await a dynamical argument.

\section{A nonlinear law for one metric}\label{s:einstein}
\index{Einstein equation}\index{equivalence principle}\index{spin connection}

Assume a continuation with one physical time and positive kinetic energy for the propagating polarisations. With the Minkowski metric of \chapterref{ch:motion} put $\bar h_{\mu\nu}=h_{\mu\nu}-\eta_{\mu\nu}h^\rho{}_\rho/2$. Variation of the continued quadratic form gives, up to scale,
\begin{align}
 2G^{(1)}_{\mu\nu}
   ={}&-\Box\bar h_{\mu\nu}
      +\partial_\mu\partial^\rho\bar h_{\rho\nu}
      +\partial_\nu\partial^\rho\bar h_{\rho\mu}
      -\eta_{\mu\nu}\partial^\rho\partial^\sigma\bar h_{\rho\sigma}.
                                                     \label{eq:Glinear}
\end{align}
Its divergence vanishes identically. Under the coordinate change the divergence of $\bar h$ changes by $\Box\xi_\nu$, so solving four wave equations permits $\partial^\mu\bar h_{\mu\nu}=0$ locally. A free wave then has $p^2=0$. For a nonzero null wave the four divergence conditions leave six amplitudes and the four residual coordinate waves remove four. In a frame with propagation along axis three one may keep just $h_{11}=-h_{22}$ and $h_{12}=h_{21}$. Rotating the transverse axes by $\theta$ mixes these amplitudes by $2\theta$, the origin of the designation spin two.

A source coupled linearly to $h$ must be conserved by \eqref{eq:Glinear}. Matter can exchange momentum with other matter and with the wave itself. One is led to ask for a conservation law including that exchange. Self-coupling constructions approach this question by iteration \cite{deser}. We can instead make the geometric condition explicit and derive its consequences directly.

\begin{hypothesis}[One physical interval]\label{hyp:gravity}
The low-energy gravitational variable is one nondegenerate metric $g$. The coordinate algebra acts by pullback. The leading local vacuum action integrates a scalar formed from the metric alone, through two derivatives in total, with an invariant volume. The interacting fields of \eqref{eq:Lagrangian} are transported by this same geometry.
\end{hypothesis}

There is little freedom in the strength of the last assertion once an interaction connects the fields. For example let the generator acting on a scalar be $q\calL_\xi$, where $\calL_\xi f=\xi^\mu\partial_\mu f$. Then
\[
           [q\calL_\xi,q\calL_\zeta]=q^2\calL_{[\xi,\zeta]}.
\]
Representing the same algebra requires $q^2=q$. Either the field is inert or it follows the full transport. A product at a common event generally fails to follow the pullback rule if one variable moves and another varying variable remains inert. Covariant derivatives and Yukawa interactions propagate this requirement through the connected matter sector. This fixes a relative rule of transport. It leaves curvature couplings such as $R H^\dagger H$ possible.

\subsection{Building the curvature}

The torsion-free connection preserving $g$ follows by permuting the indices of $\nabla_\rho g_{\mu\nu}=0$ and using $\Gamma^\lambda_{\mu\nu}=\Gamma^\lambda_{\nu\mu}$. It is
\[
 \Gamma^\rho_{\mu\nu}=\tfrac12 g^{\rho\sigma}
  (\partial_\mu g_{\nu\sigma}+\partial_\nu g_{\mu\sigma}
                                      -\partial_\sigma g_{\mu\nu}).
\]
Its commutator on a vector is the curvature with components
\[
 R^\rho{}_{\sigma\mu\nu}
 =\partial_\mu\Gamma^\rho_{\nu\sigma}
  -\partial_\nu\Gamma^\rho_{\mu\sigma}
  +\Gamma^\rho_{\mu\lambda}\Gamma^\lambda_{\nu\sigma}
  -\Gamma^\rho_{\nu\lambda}\Gamma^\lambda_{\mu\sigma}.
\]
Write $R_{\sigma\nu}=R^\rho{}_{\sigma\rho\nu}$, $R=g^{\sigma\nu}R_{\sigma\nu}$ and $G_{\mu\nu}=R_{\mu\nu}-g_{\mu\nu}R/2$. This letter $G$ now denotes the Einstein tensor.

At a point choose normal coordinates by following the geodesics starting there, with an orthonormal initial frame. The first derivatives of the metric vanish. Its second derivatives are fixed by curvature,
\[
 \partial_\alpha\partial_\beta g_{\mu\nu}
       =-\tfrac13(R_{\mu\alpha\nu\beta}+R_{\mu\beta\nu\alpha}).
\]
To obtain this formula, use $\Gamma^\rho_{\mu\nu}(x)x^\mu x^\nu=0$ on radial geodesics. Its cubic term sets the complete symmetrisation of $\partial_\alpha\Gamma^\rho_{\mu\nu}$ to zero. The antisymmetric differences are the displayed curvature components, and metric compatibility then gives the formula.

At derivative order two only linear contractions of this curvature survive in a scalar. Antisymmetry within the first and last pairs makes the contractions with two inverse metrics zero or $\pm R$. Contraction with the volume tensor vanishes by the cyclic identity $R_{\mu[\alpha\nu\beta]}=0$, which follows from the symmetric connection. At order zero there is only a constant since all orthonormal frames give the same metric entries. This proves the claimed restriction on a leading scalar action. The stronger classification of natural divergence-free second-order tensors is given in \cite{lov}.

With $\sqrt{|g|}=\sqrt{-\det(g_{\mu\nu})}$ take
\begin{equation}\label{eq:EH}
 S=-\frac{M_{\rm P}^2}{2}\int\sqrt{|g|}(R-2\Lambda)\,\dd^4x
                                                    +S_{\rm m}[g].
\end{equation}
The sign is chosen so the transverse kinetic energy is positive. For example the quadratic action on the spatial transverse traceless components is $M_{\rm P}^2\int\partial_\rho h_{ij}\partial^\rho h_{ij}\,\dd^4x/8$, obtained by inserting \eqref{eq:Glinear} in the second variation.

\subsection{Matter in a moving frame}

Use four orthonormal vector fields $e_a{}^\mu$ locally, with dual coframe $e^a{}_\mu$ and $g_{\mu\nu}=\eta_{ab}e^a{}_\mu e^b{}_\nu$. Replace the flat matrices by $\gamma^\mu(x)=e_a{}^\mu\gamma^a$. Rotation of the local frame is measured by $\omega_{\mu ab}=e_{a\nu}\nabla_\mu e_b{}^\nu$, antisymmetric in $a,b$. The spinor derivative becomes
\[
     \nabla_\mu^{\rm m}=D_\mu+
                   \tfrac14\omega_{\mu ab}\gamma^a\gamma^b .
\]
Indeed $[\gamma^a\gamma^b,\gamma^c]=2(\eta^{bc}\gamma^a-\eta^{ac}\gamma^b)$, so this derivative makes the curved gamma matrices covariantly constant. The spin term preserves the two chiral subspaces. This formulation assumes a spin structure globally. Use the same volume in the matter integrals, raise indices with $g$, and for scalars use the covariant divergence $|g|^{-1/2}D_\mu(\sqrt{|g|}g^{\mu\nu}D_\nu)$. In a gauge curvature the connection terms on the two spacetime indices cancel by antisymmetry. These rules lift the equations of \chapterref{ch:motion} to a variable geometry with minimal coupling.

For compactly supported variations define $\delta_g S_{\rm m}=\tfrac12\int \sqrt{|g|}T_{\mu\nu}\delta g^{\mu\nu}\,\dd^4x$, varying the frame for spinors. Its local rotation part drops out on the matter equations. For example a real scalar with Lagrangian $(\partial\phi)^2/2-V$ contributes $\partial_\mu\phi\partial_\nu\phi-g_{\mu\nu}\calL$. For the metric terms,
\begin{align*}
 \delta\sqrt{|g|}&=-\tfrac12\sqrt{|g|}\,g_{\mu\nu}\delta g^{\mu\nu},\\
 \delta R_{\mu\nu}&=\nabla_\rho\delta\Gamma^\rho_{\nu\mu}
                         -\nabla_\nu\delta\Gamma^\rho_{\rho\mu}.
\end{align*}
The contraction of the second line integrates to a boundary term. We obtain the full nonlinear equations
\begin{equation}\label{eq:Einstein}
       \boxed{\quad M_{\rm P}^2(G_{\mu\nu}+\Lambda g_{\mu\nu})
                                              = T_{\mu\nu}.\quad}
\end{equation}
The Jacobi identity for three covariant derivatives gives the cyclic sum of $\nabla_\alpha R^\rho{}_{\sigma\mu\nu}$ over $\alpha,\mu,\nu$ equal to zero. Contracting twice gives $\nabla^\mu G_{\mu\nu}=0$. Independently, varying the matter action under a common infinitesimal pullback and integrating by parts gives $\nabla^\mu T_{\mu\nu}=0$ on the matter equations. A small isolated particle with stress $m\int U^\mu U^\nu\delta^{(4)}(x-X)\,\dd s/\sqrt{|g|}$ must therefore follow $U^\mu\nabla_\mu U^\nu=0$. To see it, pair the divergence with a test covector and integrate by parts along the trajectory. The mass cancels. Pressure and external forces would add their own terms to this argument.

For a slowly moving source of density $\rho$, take a locally negligible $\Lambda$ and time-independent weak field. Equation \eqref{eq:Glinear} in the divergence gauge gives $\bar h_{00}=4\Phi$, $\bar h_{ij}=0$ with
\begin{equation}\label{eq:newton}
 \nabla^2\Phi=4\pi G_{\rm N}\rho,\qquad
                   G_{\rm N}=\frac1{8\pi M_{\rm P}^2}.
\end{equation}
Thus $g_{00}=1+2\Phi$, $g_{ij}=-(1-2\Phi)\delta_{ij}$ and the geodesic acceleration is $-\nabla\Phi$. A point mass $M_s$ gives $\Phi=-G_{\rm N}M_s/r$. We have related the strength of attraction to the wave coefficient. We have yet to calculate either one in units of a matter mass.

\section{The four equations that light can hide}\label{s:streams}
\index{constraints!optical}\index{cosmological expansion}\index{radiation}

If the six optical entries specify the metric in its chart, why vary ten components in \eqref{eq:EH}? A chart can be an excellent way to represent solutions and a dangerous way to restrict variations. Put
\[
  \calE_{\mu\nu}=M_{\rm P}^2(G_{\mu\nu}+\Lambda g_{\mu\nu})-T_{\mu\nu},
                  \qquad k_A^\mu=g^{\mu\nu}\theta^A_\nu .
\]

\begin{proposition}[Unseen streams]\label{prop:streams}
Fix the four functions $u^A$. Stationarity under metric variations preserving only the four null conditions, with matter on shell, permits
\begin{equation}\label{eq:streams}
 \calE_{\mu\nu}=\sum_A\lambda_A\theta^A_\mu\theta^A_\nu,\qquad
                  \nabla_\mu(\lambda_A k_A^\mu)=0\quad\text{for each }A.
\end{equation}
All four densities vanish if they vanish initially on a spacelike section met by every ray, while the chart stays regular.
\end{proposition}
\begin{proof}
The allowed inverse metric variations annihilate four independent tensors $\theta^A\otimes\theta^A$. A linear functional vanishing on these variations must belong to their span. Equivalently a matrix paired to zero against all symmetric off-diagonal matrices is diagonal. By exactness and nullity
\[
 k_A^\mu\nabla_\mu\theta^A_\nu=k_A^\mu\nabla_\nu\theta^A_\mu
                  =\tfrac12\partial_\nu(k_A^\mu\theta^A_\mu)=0.
\]
Take the divergence and use independence of the four covectors. Each remaining equation is a first-order homogeneous equation along the corresponding ray. Conversely any such residual is invisible to the restricted variations.
\end{proof}

Consider a spatially flat expanding example,
\[
  \dd s^2=a(\eta)^2(\dd\eta^2-\dd\vect x^2),\qquad
                      u^A=\eta-n_A\cdot\vect x,
\]
with regular tetrahedral directions. Both shapes stay fixed since all off-diagonal entries are $4/(3a^2)$. Here $k_A=a^{-2}(1,n_A)$ and $\sqrt{|g|}=a^4$. For homogeneous densities choose $a^2\lambda_A=C>0$ for every direction. Summing the tetrahedral first and second moments gives
\[
                \calE_{\mu\nu}=\frac C{a^2}\diag(4,4/3,4/3,4/3).
\]
In the comoving orthonormal frame this is exactly the stress of radiation of density $4C/a^4$.

Set $T_{\mu\nu}=0$ and $\Lambda=0$. Writing $\calH=a'/a$, the nonzero Christoffel symbols are $\Gamma^0_{00}=\calH$, $\Gamma^0_{ij}=\calH\delta_{ij}$ and $\Gamma^i_{0j}=\Gamma^i_{j0}=\calH\delta^i_j$. Direct substitution gives $G_{00}=3\calH^2$, $G_{ij}=(\calH^2-2a''/a)\delta_{ij}$. Thus the restricted equations admit
\[
                         a(\eta)=a_0+\frac{2\sqrt C}{\sqrt3 M_{\rm P}}\eta
\]
wherever positive. Expansion is possible in this example with no radiation in the matter action. The trace of the equations is even correct, since each unseen stream is null. The normal constraint $\calE_{00}=0$ detects the problem immediately.

With the full equations and genuine homogeneous matter the result for proper time $\dd t=a\,\dd\eta$ at $\Lambda=0$ is $3M_{\rm P}^2(\dot a/a)^2=\rho$. Equilibrium relativistic species with $\rho=\pi^2 g_* T_{\rm gas}^4/30$ give an expansion rate proportional to $T_{\rm gas}^2$. Here $g_*$ counts bosonic degrees of freedom plus $7/8$ of the fermionic ones at the same temperature. The factor follows by subtracting twice the Bose integral with doubled argument from the ordinary Bose integral for the energy. This is the gravitational assumption behind the thermal clock in \eqref{eq:thermal}. A freely chosen $C$ would alter that clock.

\section{Moving a vertex}\label{s:move}
\index{Regge calculus}\index{deficit angle}\index{Schlafli identity@Schl\"afli identity}

A question remains about the origin of \eqref{eq:wardmetric}. Can we move the points of the proposed crystal without paying an energy for a mere relabelling of a flat space? Return to the Euclidean chambers in \eqref{eq:chamber}. The four vectors from the apex to its tetrahedral neighbours are orthonormal. Each chamber has ten independent squared lengths near the reference configuration. Take their values in fixed lattice units. Shared edges must have a single length.

A small circuit about a triangle $h$ tests curvature by the angular deficit $\eps_h=2\pi-\sum_{\sigma\supset h}\theta_{\sigma h}$ of the incident simplices, with interior dihedral angles $\theta_{\sigma h}$. The area $A_h$ weights this measurement in the Regge action \cite{regge},
\begin{equation}\label{eq:Regge}
       \calR=\sum_h A_h\eps_h,\qquad
                         \dd\calR=\sum_h\eps_h\,\dd A_h .
\end{equation}
Use a periodic region or vary only interior edges. To see the differential identity, let $n_i,V_i$ be the outward unit normals and three-volumes of the facets of a four-simplex of volume $V$. The divergence theorem gives $\sum_i V_i n_i=0$. Contract this with $\sum_i V_i\,\dd n_i$ and use $n_i\cdot n_j=-\cos\theta_{ij}$ to obtain $\sum_{i<j}V_iV_j\sin\theta_{ij}\,\dd\theta_{ij}=0$. The two heights above the common triangle give $V_iV_j\sin\theta_{ij}=4VA_{ij}/3$. This proves \eqref{eq:Regge} one simplex at a time.

Write $q_{ij}=|X_i-X_j|^2$. For a displacement $Y$ define
\[
           (W Y)_{ij}=2(X_j-X_i)\cdot(Y_j-Y_i).
\]
All small displacements of the flat embedding keep the triangles flat in the sense $\eps_h=0$. The gradient of $\calR$ therefore vanishes along this family. Its Hessian $K_{\calR}$ obeys $K_{\calR}W=0$ exactly. The lattice has a version of the desired identity.

\subsection{The sky of the apex}

There is a second action. At each apex $v$ intersect an incident chamber $\sigma$ with a unit sphere of directions centred there. Its directions form a spherical tetrahedron of three-volume $\Omega_{\sigma v}$. Write $\alpha_{hv}$ for the ordinary plane angle of $h$ at $v$. Put
\begin{equation}\label{eq:sky}
 \calC=\sum_{v\ {\rm apex}}\left(\sum_{\sigma\ni v}\Omega_{\sigma v}
              -2\pi^2+\tfrac12\sum_{h\ni v}\alpha_{hv}\eps_h\right).
\end{equation}
For a spherical tetrahedron $2\,\dd\Omega=\sum_e l_e\,\dd\theta_e$ \cite{sky}. Here is a way to see the factor two. A face on a great sphere with outward normal $n_i$ moves at normal speed $-x\cdot\dot n_i$ at the unit point $x$. On this two-sphere $\Delta x=-2x$, by tracing the acceleration of great circles in two orthogonal directions. Integrating gives $-2\int_{\rm face}x=\sum_e l_e\nu_e$ with $\nu_e$ the outward conormal. At an edge shared with face $j$ this conormal is $(n_j+n_i\cos\theta_{ij})/\sin\theta_{ij}$. Adding the two face velocities along the edge gives $l_e\dot\theta_{ij}/2$ in the volume derivative, as asserted.

The edge lengths of the spherical tetrahedron are $\alpha_{hv}$. The dihedral angles agree with those of the four-simplex. Their derivatives therefore cancel the deficit derivatives in \eqref{eq:sky}, leaving
\[
            \dd\calC=\tfrac12\sum_{v\ {\rm apex}}
                                       \sum_{h\ni v}\eps_h\,\dd\alpha_{hv}.
\]
This action also has vanishing gradient on every nearby flat embedding. Including \emph{all} vertices with equal weights would make this differential identically zero because the angles of a triangle add to $\pi$. A second coupling is available precisely because the tetrahedral vertices and the apex have different roles.

\subsection{Two experiments on the same cell}\label{s:twoedges}

For clarity we compute both Hessians. Number the apex zero and the four remaining vertices $1,\ldots,4$. Write $x_i=\delta q_{0i}$, $y_{ij}=\delta q_{ij}$. The variation of the Gram matrix of the four spokes is
\[
               Z_{ii}=x_i,\qquad Z_{ij}=(x_i+x_j-y_{ij})/2 .
\]
For a triangle $0ij$ with complementary pair $kl$, the area, plane angle at zero and interior dihedral angle change by
\[
          \delta A=(x_i+x_j)/4,\qquad
             \delta\alpha=-Z_{ij},\qquad \delta\theta=-Z_{kl}.
\]
Indeed the two normals are normalised dual basis vectors, and the inverse Gram matrix changes by $-Z$. For a triangle opposite the spoke $0l$ the corresponding expressions are
\begin{align*}
 \delta A&=\frac1{4\sqrt3}\sum_{i<j,\ i,j\ne l}y_{ij},\\
 \delta\theta&=\frac1{\sqrt3}\left[(Z\one)_l-
                              x_l/2-\one^\trans Z\one/8\right].
\end{align*}
The area follows by differentiating the triangle area formula at equal sides. For the angle, if $J$ denotes the inverse Gram matrix, its cosine is $(J\one)_l/\sqrt{J_{ll}\one^\trans J\one}$ since the facet opposite zero has normal proportional to the sum of dual vectors.

At a flat embedding the quadratic forms per chamber are $-\sum\delta A\,\delta\theta$ and $-\tfrac12\sum_{0ij}\delta\alpha\,\delta\theta$ respectively, with the first sum over all ten triangles. Collecting matrix entries gives Table~\ref{tab:sky}. The table lists the second derivative, without the Taylor factor $1/2$.

\begin{table}[htbp]\centering
\caption{All seven matrix entries up to permutation of the tetrahedron. A side joins two tetrahedral vertices.}\label{tab:sky}
\begin{smalltable}
\begin{tabular}{@{}lrr@{}}
\toprule
Edge pair & $48 K_{\calR}$ & $48 K_{\calC}$\\
\midrule
Same spoke &0&0\\
Two different spokes &12&$-12$\\
Spoke and side meeting &0&0\\
Spoke and side disjoint &$-6$&6\\
Same side &$-1$&0\\
Two sides meeting &1&0\\
Two opposite sides &3&$-6$\\
\bottomrule
\end{tabular}
\end{smalltable}
\end{table}

Take two different spokes meeting in a triangle. Four chambers contribute to their mixed entry. Take next the two opposite sides of a single tetrahedron. Only the two chambers on that tetrahedron contribute. The mixed responses for $\calR+\lambda\calC$ are therefore
\begin{equation}\label{eq:pairresponses}
                    1-\lambda,\qquad (1-2\lambda)/8 .
\end{equation}
Their ratio measures the extra coupling without knowing the overall scale, except when the first response vanishes, which itself determines $\lambda$. For $\lambda=1/2$ a pair of opposite edges transmits no direct quadratic term even though the two spokes still do. This comparison concerns entries of the action. An experiment with relaxed lengths would also involve its inverse on the physical subspace.

Within a particularly local class these two laws exhaust the possibilities. Give each chamber the same symmetric form with the seven entries $A,\ldots,G$ of the table in order. Require its assembly to annihilate $W$. Fix an output spoke from $0$ to $e_1$ and a side from $0$ to $e_2-e_1$ in lattice coordinates. Vary one vertex in one coordinate at a time. Five independent conditions are
\[
 A+3C=C=B+C+2D=D+3F+G=2E+2F+C=0 .
\]
For the spoke take the moves at $0$ along $e_1$ and at $e_1-e_2$ along $e_1,e_2$. For the side move $-e_1-e_3$ and $e_2-e_1$ along $e_1$. For example the first move changes the output squared length and the three incident sides by $-2$ in each of eight chambers. To reproduce all rows, translate each of the 48 chambers of \sect{s:chambers} by elements of $L$ to put one of its edges on the output edge in either orientation. Sum that row against $WY$. The two output edges have eight and twenty-four incident chambers respectively. The five conditions leave at most two parameters and the independent geometric laws realise both.

\subsection{When opposite edges fall silent}\label{s:improvemetric}
\index{metric!fourth-order isotropy}

The zero at $\lambda=1/2$ in \eqref{eq:pairresponses} has an unexpected meaning for a wave much longer than a cell. Perturb the Euclidean metric by $h\exp(\ii p\cdot x)$. Measure each squared length by the geodesic between its fixed endpoints. Since the flat segment is stationary, its first variation is just the integral along the original segment. For an edge from $X$ to $Y$ put $d=Y-X$ and use
\[
  (D_p h)_{XY}=d^\trans h d\int_0^1\ee^{\ii p\cdot(X+td)}\,\dd t .
\]
A coordinate wave $h=\ii(p\xi^\trans+\xi p^\trans)$ gives exactly $Wv$ for the displacement $v(x)=\xi\exp(\ii p\cdot x)$. Indeed the integral becomes an endpoint difference. Thus the length Hessian pulled back to smooth fields has the coordinate identity \eqref{eq:wardmetric} at \emph{every} momentum.

\begin{theorem}[A unique fourth-order choice]\label{thm:gravitywave}
Let $Q_\lambda(p)$ denote this pulled-back Hessian per unit volume for $\calR+\lambda\calC$. Write $F_p$ for \eqref{eq:FP} with $c=1$. For every $\lambda$ its quadratic term is $F_p/4$. Its fourth-order term is rotationally invariant precisely when opposite sides have zero mixed entry. Then
\begin{equation}\label{eq:tunedgravity}
       Q_{1/2}(p)=\tfrac14\big(1-|p|^2/18\big)F_p+O(|p|^6).
\end{equation}
\end{theorem}
\begin{proof}
Use Table~\ref{tab:sky} to form the two ten by ten matrices $K$. We give the finite calculation, including a way to check the polynomial identity with just five momenta. Centre each chamber at its apex. The four spokes come from one of three orthogonal frames of lines. These are the axes and the two sets of half-integral roots separated by the product of their signs. Take all sixteen orientations in each frame. These are the forty-eight chambers per cell since the tips are the four neighbours chosen one per line at each of the three kinds of apex.

For each chamber let $D_j$ have edge rows acting on $h$ by
\[
     \frac{d^\trans h d}{(j+1)!}
            \sum_{l=0}^j(p\cdot X)^l(p\cdot Y)^{j-l}.
\]
Thus $D_p=\sum_j\ii^j D_j$. The coefficient of even degree $r$ is
\[
  Q^{[r]}_K=\tfrac12\sum_{\rm chambers}\sum_{j=0}^r
                      (-1)^{j+r/2}D_j^\trans K D_{r-j}.
\]
The half is the inverse cell volume. Odd terms cancel between opposite orientations. The constant term vanishes since uniform strains come from affine displacements.

On the ten symmetric matrix units (both entries off the diagonal) we find
\[
   4 Q^{[2]}_{\calR}=F_p,\qquad Q^{[2]}_{\calC}=0,\qquad
   72 Q^{[4]}_{\calR}+36 Q^{[4]}_{\calC}=-|p|^2 F_p .
\]
Check $p=e_1,e_1+e_2,e_1+e_2+e_3,\one,2e_1+e_2$ with rational arithmetic (\texttt{metric.py}). Use signed permutations and group monomials by parity. Singletons determine fourth powers. On pairs, equal and unequal entries separate the two odd powers $p_i^3p_j,p_i p_j^3$ and determine $p_i^2p_j^2$. Triples then give $p_i^2p_jp_k$ and the last sign pattern gives $p_1p_2p_3p_4$. The same tests cover degree two.

Finally fix $h=\diag(0,0,1,-1)$ and turn the unit vector $e_1$ to $(e_1+e_2)/\sqrt2$, leaving $h$ unchanged. The two fourth coefficients are
\[
                   \frac5{144}-\frac{\lambda}{72},
                 \qquad \frac1{72}+\frac{\lambda}{36}.
\]
Equality requires $\lambda=1/2$. At that value the sixth coefficients differ.
\end{proof}

\subsection{Two polarisations on the same axis}

Set $p=(k,\ii E,0,0)$ and keep $\lambda=1/2$. Compare the preceding $h$ (plus) with the cross having only $h_{34}=h_{43}=1$. The cross changes sign under reversal of either transverse axis. Among the even tensors, only the plus mode up to scale changes sign on interchanging those axes. The two channels therefore decouple. Put $s=k^2-E^2$, $t=-k^2E^2$. Both responses start with $-s/2+s^2/36$.

The same edge sum at $p=e_1,e_1+e_2$ gives sixth coefficients $-1/1440$ for both on the first vector and $-1/144,-1/180$ on the second. By symmetry they are therefore $-(s^3+st)/1440$ and $-s^3/1440$. At $p=e_1+\ii e_2$ the eighth and twelfth coefficients are $1/37800$ and $-1/419126400$ for both. One can use Gaussian integers after clearing denominators in $D_j$, or interpolate each degree $r$ at $p=e_1+l e_2$ for $l=0,\ldots,r$ as in \texttt{polarisations.py}. At the complex point degree ten vanishes by exchange symmetry, since the two squared components are opposite.

The derivative with respect to $E^2$ at zero is $1/2$. Both zeros therefore satisfy $s=k^8/18900+O(k^{12})$. The eighth coefficient changes by $O(k^6s)$ off the cone. The first splitting comes entirely from the sixth term evaluated on the displaced cone,
\[
                 E_+^2-E_\times^2=-\frac{k^{12}}{13608000}+O(k^{14}).
\]
The unperturbed cone hides the splitting. These zeros concern imposed lengths. A particle interpretation would require a positive propagator.

On a curved triangulation a displacement can change deficits \cite{bahr}. Even on a flat network it may change a quantum field's vacuum energy. What would that energy tell us about gravity?
\chapter{The Vacuum as a Gravitational Source}\label{ch:induced}

A collection of oscillators has a ground energy. If we change their separations the energy can change. If we change the rate of the clock with which their frequencies are compared it can change again. For a gravitational interpretation these two changes must occur in a certain ratio. Otherwise two laboratories using the same scalar waves to measure time and distance would infer different gravitational laws.

There is an unusual opportunity here. We can make the two measurements on precisely the same set of oscillators and keep track of the coefficient of every change of unit. We shall find a negative answer to a tempting proposal for the origin of the gravitational action. In the course of finding it we shall see a part of the force between two masses that can be isolated with the seven directions of the cube and octahedron.

\section{One flat network of springs}\label{s:gravbands}
\index{vacuum!gravitational response}\index{acoustic band}\index{transfer matrix!alternating identification}

Return to the simplices of \sect{s:chambers}. Give each site one real variable. In a separate Gaussian experiment take half the sum of squared differences on all distinct spokes from apices to original vertices. We shall keep this one scalar field throughout the calculation. It is a test of what such matter can induce by itself. Its coupling to a varying metric will be specified independently of the interactions in \chapterref{ch:motion}.

In integral coordinates the original vertices have even sum. The integral apices have odd sum. There are also two classes of half-integral apices modulo $L$, according to the parity of the integral parts. All three apex classes have eight neighbours each. For an original vertex there are eight integral neighbours and sixteen half-integral ones. These are precisely the unit vectors of \sect{s:chambers} translated to that vertex.

At a half-integral site with value $y$ and neighbours $x_i$ the local sum is
\[
           \sum_{i=1}^8(x_i-y)^2=\sum_i x_i^2
                         -8\bar x^2+8(y-\bar x)^2 .
\]
Integrating over $y$ leaves a constant and an interaction between its neighbours. For a wave of four-momentum $p$ in lattice units the two sums of phases of the neighbouring tips are
\[
       8\left(\prod_{\mu=1}^4\cos(p_\mu/2)
                        \ \pm\ \prod_{\mu=1}^4\sin(p_\mu/2)\right).
\]
To see this split the sixteen signs of the displacements $(\pm1,\ldots,\pm1)/2$ by their product. The alternating product contributes $\ii^4=1$. With $c_\mu=\cos p_\mu$, the sum of the two squared phase sums divided by eight is
\[
            2\left(1+\sum_{\mu<\nu} c_\mu c_\nu+\prod_\mu c_\mu\right).
\]
Subtract this from the original diagonal 24. The other diagonal is 8 and the crossing between the two remaining types is $-2\sum_\mu c_\mu$.

\subsection{Two kinds of plane}

Choose direction four for Euclidean time. Write $p$ henceforth for the three spatial components and set $s=c_1+c_2+c_3$, $r_c=c_1c_2+c_2c_3+c_3c_1$ and $t=c_1c_2c_3$. The complete matrix is $2(D-T\cos p_4)$ where
\begin{equation}\label{eq:gravbands}
 D=\begin{pmatrix}11-r_c&-s\\-s&4\end{pmatrix},
 \qquad T=\begin{pmatrix}s+t&1\\1&0\end{pmatrix},
 \qquad B=D^{-1/2}T D^{-1/2}.
\end{equation}
The determinant of $D$ is at least 23. Using $D^{1/2}$ on each plane makes the within-plane quadratic form the identity up to its factor of two. The two eigenvalues of $B$ have opposite signs since $\det T=-1$. Both have magnitude at most one by positivity of the original sum of squares for $p_4=0,\pi$.

The two types of scalar site interchange spatial parities on consecutive planes. We use actual site positions in the Fourier phases. A spatial shift of momentum by $\pi\one$ changes the relative sign of the components. With $J=\diag(1,-1)$, it changes $B$ to $-JBJ$. Thus it exchanges the two sign labels. Define a pair of energies by $\cosh E_i=1/|\beta_i|$ where $\beta_i$ is the eigenvalue of sign $i=\pm$. Equivalently, writing
\[
        b=6s+4t,\qquad d=44-4r_c-s^2,\qquad R=\sqrt{b^2+4d},
\]
the identity $\det(D-yT)=d-by-y^2$ gives
\begin{equation}\label{eq:energybands}
              \cosh E_\pm=(R\mp b)/2 .
\end{equation}
At the origin the energies are zero and $H=\operatorname{arcosh}23$. Expanding the quadratic equation for $\cosh E_+$ gives $1+|p|^2/2+|p|^4/24+O(|p|^6)$, hence $E_+=|p|+O(|p|^5)$. The two ends in \fig{spectrum} represent a single acoustic point.

\plate{spectrum}{The two sign labels along $p=\pi t(1,1,1)$. A reciprocal translation identifies the two ends of the plot while interchanging the signs. The energies cross, but the eigenspaces of $B$ still have different eigenvalues there.}

There is a choice hidden in passing from this calculation to an energy. Let $S=\sgn B$ act as the sign on each eigenline. Use $S^j$ on the plane numbered $j$, after applying $D^{1/2}$. This alternating identification replaces $B$ in the crossing by $|B|$. For one real whitened coordinate the bond kernel is now proportional to
\[
              \exp[-(x^2+y^2)/2+xy/\cosh E] .
\]
Set $\phi=x\sqrt{\tanh E/E}$ and rescale $y$ to $\phi'$ in the same way. The unit-time kernel for $(\pi^2+E^2\phi^2)/2$ has exponent
\[
      -\frac E{2\sinh E}\left[(\phi^2+\phi'^2)\cosh E-2\phi\phi'\right].
\]
This follows by solving the heat equation with a quadratic exponent and the free small-time limit. Before the alternating change one mode had a negative first excited transfer factor. A choice of the variables identified between times has physical content.

In these canonical coordinates take, with length unit $a$,
\begin{equation}\label{eq:oscH}
       \widehat H_0=\frac1{2a}\left[\pi^\trans\pi+\phi^\trans L\phi\right],
       \qquad L=\left(\operatorname{artanh}\sqrt{I-B^2}\right)^2 .
\end{equation}
Here $\pi$ denotes the momentum conjugate to $\phi$, and $L$ in this chapter is the spatial operator. The zero oscillator can be removed in a finite box by an antiperiodic scalar boundary condition before taking the infinite-volume limit. We keep the ordinary ground energy $E/(2a)$ for each mode.

Both $S$ and $L$ have exponentially decreasing spatial matrix elements. On the compact momentum torus the smallest eigenvalue of $B^2$ is strictly positive by invertibility. Thus the series of $\operatorname{artanh}(z)/z$ in $z^2$ converges in a complex neighbourhood when applied to $z^2=I-B^2$. The square defining $L$ removes the cusp of the acoustic energy. Similarly $S=B(B^2)^{-1/2}$ is analytic there. Shifting each Fourier contour a small distance proves the decay. This gives a spatially localised, generally infinite-range, rule for a single chosen time direction.

\section{Two ways of stretching the vacuum}\label{s:stretch}
\index{lapse}\index{scalar field!metric coupling}

Use static Euclidean fields $n,u$ defined by
\[
       \dd s^2=\ee^{2n}\dd t^2+\ee^{2u}\dd\vect x^2,\qquad
                  n=\Phi+\chi,\qquad u=-\Phi .
\]
The weak field of a mass in \eqref{eq:newton} has $\chi=0$. Setting $\Phi=0$ instead changes just the lapse, the rate at which a clock advances at a fixed spatial point. We must allow both to vary before finding the field of a mass.

For reference, the spatial curvature for $h_{ij}=\ee^{2u}\delta_{ij}$ is
\[
      {}^{(3)}R=\ee^{-2u}[-4\nabla^2u-2|\nabla u|^2].
\]
It follows from $\Gamma^i_{jk}=\delta^i_j u_k+\delta^i_k u_j-\delta_{jk}u_i$ with $u_i=\partial_i u$. The remaining static curvature in $\sqrt g R$ is a spatial divergence, $-2\sqrt h\,\nabla_h^2\ee^n$. Integrating the three-curvature term by parts gives $4\nabla n\cdot\nabla u+2|\nabla u|^2$ to quadratic order. Hence the Euclidean action $-M_{\rm P}^2\int\sqrt g R/2$ per unit time, with a prescribed mass density per coordinate volume, gives
\begin{equation}\label{eq:gravstatic}
 \calE_{\rm cl}=\int\left[M_{\rm P}^2\big(|\nabla\Phi|^2+
                2\nabla\Phi\cdot\nabla\chi\big)+\rho(\Phi+\chi)\right]\dd^3x .
\end{equation}
The source comes from the proper length of a static worldline. We have kept first order in the density in the field equation. The stationary point is a saddle. Varying both scalars gives $\chi=0$ with decaying boundary conditions and reproduces the Poisson equation.

A complementary experiment has $n=0$ and $u=u(t)$. Then $R=-6\ddot u-12\dot u^2$, the integrated quadratic part of $\sqrt g R$ is $6\dot u^2$ and the corresponding Einstein coefficient is $-3M_{\rm P}^2$. These three coefficients in the ratio $1:2:-3$ are necessary for the proposed gravitational interpretation.

\subsection{Which spring constants change?}

The continuum scalar Hamiltonian weights the squared momentum by the lapse divided by spatial volume density, $\ee^{n-3u}=\ee^{4\Phi+\chi}$. Its stiffness is weighted by $\ee^{n+u}=\ee^\chi$. To implement this rule we need to say exactly where each varying multiplier is sampled.

Let $z$ be the positive unit vector proportional to $(5+\sqrt{23},1+\sqrt{23})^\trans$. Direct multiplication in \eqref{eq:gravbands} gives $B(0)z=z$. Repeat it on every cell. It is the constant zero mode of $L$. For a site multiplier $f$ define
\begin{equation}\label{eq:weighted}
              L_f=\tfrac12\left[fL+Lf-
                    \diag\left(\frac{(L f z)_x}{z_x}\right)\right].
\end{equation}
Thus $L_1=L$ and $L_f z=0$. In fact the flat form can be written as a sum over unordered pairs of $-L_{xy}z_xz_y(\phi_x/z_x-\phi_y/z_y)^2$. Multiplying each pair by the arithmetic mean of the endpoint values gives \eqref{eq:weighted}. Some individual coefficients need not be positive. Only small variations of the quadratic theory will be used.

\begin{hypothesis}[Metric coupling on the two planes]\label{hyp:planes}
Use the multiplier $\ee^{4\Phi+\chi}$ in the kinetic term of \eqref{eq:oscH} and $L_{\exp\chi}$ in its potential. Make the same assignment on the other parity of plane. Conjugate the second assignment by $S$ and average the two with equal weight. Keep the oscillator vacuum energy and subtract from its quadratic response the value at zero external momentum.
\end{hypothesis}

In Fourier space an insertion between the two sign bands now carries $\tfrac12(1+\sigma_i\sigma_j)$ where $\sigma_i,\sigma_j=\pm1$. Only the same sign survives. Use unfolded momenta for this statement, changing the sign label whenever folding across the reciprocal identification. The equal weighting, the use of canonical site variables and the absence of an independent derivative term in the subtraction are assumptions. None can be read from the flat dispersion alone.

\section{What a pair of oscillators measures}\label{s:pair}
\index{vacuum!pair response}

The expectation of a quadratic perturbation has a direct second-order term and a term from the first-order change of state. For a finite Hamiltonian with a simple ground state $0$, normalising the perturbed eigenvector to have fixed overlap with $0$ gives
\[
  [\epsilon^2]E_0(\epsilon)
   =\langle 0|H_2|0\rangle
             -\sum_{j\ne0}\frac{|\langle j|H_1|0\rangle|^2}{E_j-E_0}
\]
when $H(\epsilon)=H_0+\epsilon H_1+\epsilon^2 H_2+\cdots$. This follows by projecting the first-order eigenvalue equation on the excited states, then the second-order one on $0$. For the exponential weights the direct term samples the pointwise product of two fields at opposite momenta. It is independent of their momentum and drops out with the subtraction.

A quadratic operator can create two quanta. Let $e,e'$ be dimensionless oscillator energies. Insert $\phi=(a_0+a_0^\dagger)/\sqrt{2e}$ and $\pi=-\ii\sqrt{e/2}(a_0-a_0^\dagger)$ for each oscillator. If the kinetic and potential matrices change by $K_1,L_1$ the pair creation coefficient for an ordered pair is
\[
             \frac{(L_1)_{ij}-ee'(K_1)_{ij}}{4\sqrt{ee'}} .
\]
The two contractions in the squared norm account for a factor of two, including when both quanta coincide. Division by $e+e'$ gives the energy shift with a negative sign. This sign is fixed before we choose a geometry.

\subsection{The complete static kernel}

Let $q$ be physical wavevector, $k=a q$ and $p_\pm=p\pm k/2$. In a single band choose real unit eigenvectors $v_\pm$ and energies $e_\pm$ at these two momenta. The signs on the subscripts now refer to the ends of the pair. Define
\begin{align}
  O&=v_+^\trans v_-,\qquad S_0=1-O^2,\notag\\
  D_f(k)&=\diag\left(\frac{[L(k)z]_j}{z_j}\right),\notag\\
  U&=(e_+-e_-)^2 O-v_+^\trans D_f(k)v_- .
                                                         \label{eq:U}
\end{align}
The letter $f$ here recalls the row correction in \eqref{eq:weighted} for one Fourier multiplier. The numerator of the pair coefficient is
\[
                 -4e_+e_-O\Phi+U\chi/2 .
\]
Indeed the potential insertion before subtracting the kinetic part is $[(e_+^2+e_-^2)O-v_+^\trans D_f(k)v_-]\chi/2$. These expressions are unchanged in the energy under any choices of sign of the individual eigenvectors.

Denote an integral over a primitive spatial reciprocal cell by $\langle\cdot\rangle$ with measure $\dd^3p/(2\pi)^3$. The cell volume is half that of the ordinary cubic zone because the direct cell has two sites in volume $2a^3$. Sum explicitly over both bands. Write the scalar contribution to the static energy as
\begin{equation}\label{eq:kernel}
 \frac1{a^4}\int\frac{\dd^3q}{(2\pi)^3}
 \left[W(k)|\widetilde\Phi|^2+
 M(k)\re(\widetilde\Phi^*\widetilde\chi)+A(k)|\widetilde\chi|^2\right].
\end{equation}
One inverse power of $a$ comes from each oscillator energy and three from the spatial density of momenta. Squaring the pair numerator gives
\begin{align}
 W&=\left\langle\sum_i
     \frac{(e_+-e_-)^2/2+2e_+e_- S_0}{e_++e_-}\right\rangle,\notag\\
 M&=\left\langle\sum_i\frac{O\,U}{2(e_++e_-)}\right\rangle,\notag\\
 A&=-\left\langle\sum_i
             \frac{U^2}{32e_+e_-(e_++e_-)}\right\rangle .      \label{eq:WMA}
\end{align}
For $W$ the unsubtracted term is $-2e_+e_-O^2/(e_++e_-)$. Its value at $k=0$ can be subtracted as $+(e_++e_-)/2$ under the integral by translation. The other two already vanish at zero. Thus $W\ge0$ and $A\le0$. The mixed sign is the delicate one.

\section{A sign test before adjusting Newton's constant}\label{s:wrong}
\index{Newton constant!induced sign}\index{group velocity}

Take $k=\lambda v$ with $|v|=1$. Write primes for derivatives along $v$ and $\theta$ for the local angle of the positive eigenline of $B(p)$ in its real two-dimensional plane. The other line is orthogonal and has the same angular derivative. Put
\[
 D_f(\lambda v)=\lambda^2 D_2+O(\lambda^4),\qquad
 d_i(p)=v_i(p)^\trans D_2 v_i(p),\qquad
                 I_0=\left\langle\sum_i E_i^{-1}\right\rangle .
\]
The absence of a directional dependence in $D_2$ follows from cubic symmetry. We calculate it in \apx{app:gravity}. The only zero energy is linear near its zero, so $I_0$ is finite.

The terms of degree two in $W,M,A$ are respectively $w\lambda^2,m\lambda^2,0$, with
\begin{align}
 w&=\left\langle\sum_i
               \left(\frac{(E_i')^2}{4E_i}+E_i(\theta')^2\right)\right\rangle,
       \notag\\
 m&=\left\langle\sum_i\frac{(E_i')^2-d_i}{4E_i}\right\rangle .\label{eq:wm}
\end{align}
For example $1-O^2=\sin^2(\theta(p_+)-\theta(p_-))$. Away from the acoustic point the expansion is ordinary differentiation. In a ball of radius $2\lambda$ the measure contributes $\lambda^3$ and the pair kernel scales as $\lambda$ times a locally integrable function of $p/\lambda$. Outside that ball the second derivatives are bounded near the origin by a constant times $1/|p|$. This justifies the quadratic limit. The fourth derivative requires more care.

\begin{theorem}[Static obstruction]\label{thm:gravitysign}
For the stated scalar law $w>0$ and $m<-17 I_0/120$. If this were the sole source of a two-derivative gravitational action, after subtraction of homogeneous terms, it would give a repulsive static interaction between masses.
\end{theorem}
\begin{proof}
The first coefficient is positive because an energy varies on an open set. Two facts established by exact calculation in \apx{app:gravity} are
\[
            |\nabla E_i|\le1,\qquad D_2>\tfrac9{10} I.
\]
The first compares a group velocity with the speed of the long wave. It is sharp in the limit of vanishing acoustic momentum. For the second, the two diagonal entries are approximately $0.94133$ and $1.16760$. Average \eqref{eq:wm} over the three coordinate axes. The square of the velocity in one direction becomes $|\nabla E_i|^2/3$. Thus $m<(1/3-9/10) I_0/4$ as stated.

At two derivatives the scalar Hessian in $\Phi,\chi$ is $|q|^2/a^2$ times the matrix with rows $(2w,m)$ and $(m,0)$. The source vector is $\widetilde\rho(1,1)^\trans$. Solving both equations and adding the two potentials gives
\begin{equation}\label{eq:Gind}
 \widetilde n=-\frac{4\pi G_{\rm ind}}{|q|^2}\widetilde\rho,\qquad
          \frac{G_{\rm ind}}{a^2}=\frac{m-w}{2\pi m^2}<0 .
\end{equation}
A second mass therefore accelerates outwards.
\end{proof}

Keeping $\chi=0$ throughout the calculation would have suggested attraction because $w>0$. A premature restriction of the metric has once again lost the decisive equation.

\subsection{Can a curvature coupling repair the result?}
\index{scalar field!nonminimal coupling}

Give the scalar a dimensionless curvature coupling $\xi$. In the potential matrix add $\xi a^2\sqrt g R$ as a site multiplier with the same plane average. Use the continuum curvature through two derivatives, also to quadratic order in the fields. Denote the modified spatial coefficients by $w_\xi,m_\xi$ and the homogeneous temporal coefficient of $\dot u^2/a^2$ by $V_\xi$. This question brings the third measurement into play.

The linear static curvature is $-2\nabla^2(n+2u)$, so the pair numerator acquires $2\xi |k|^2(\chi-\Phi)O$. Interference with the zero-derivative vertex changes the energy coefficient at order $|k|^2$ by $\xi I_0(\Phi\chi-\Phi^2)$ for real amplitudes. Direct insertion of the quadratic curvature gives a further $-\xi I_0(\Phi^2/2+\Phi\chi)$ by the calculation above \eqref{eq:gravstatic} and the oscillator expectation $\langle\phi^2\rangle=1/(2E)$. Thus
\begin{equation}\label{eq:xi}
           w_\xi=w-\tfrac32\xi I_0,\qquad m_\xi=m .
\end{equation}

For a temporal wave of dimensionless frequency $y$ with $n=0$, the linear kinetic and stiffness variations have coefficients $-3$ and $1$. The numerator for an oscillator is $4E^2+6\xi y^2$. The intermediate pair lasts a Euclidean time $t$ with factor $\exp(-2E|t|)$ in lattice units. Dividing its Fourier transform by the zero-frequency integral gives $4E^2/(4E^2+y^2)$. Subtract the constant response and include the direct term from $6\dot u^2$. The result per oscillator divided by $y^2$ is
\begin{align*}
 &\frac{1}{y^2}\left[E-\frac{(4E^2+6\xi y^2)^2}{16E^3}
                  \frac{4E^2}{4E^2+y^2}\right]+\frac{3\xi}{2E}\\
 &\hspace{29mm}=\frac{(1-6\xi)(E^2+3\xi y^2/2)}{E(4E^2+y^2)} .
\end{align*}
The right side is bounded by a constant times $1/E$. Taking $y\to0$ gives $V_\xi=(1-6\xi) I_0/4$. In particular at $\xi=1/6$ this homogeneous response vanishes at every frequency. This is a statement about one channel.

\begin{corollary}[Three measurements]\label{cor:obstruct}
No real $\xi$ and no added multiple of the Einstein action give the three required ratios for the combined response with this scalar alone.
\end{corollary}
\begin{proof}
An Einstein term contributes zero to $V_\xi-w_\xi+2m_\xi$, and $\xi$ cancels from it. Its value is
\begin{align}
 \tfrac14I_0-w+2m
 &=\left\langle\sum_i
 \left[\frac{1-2d_i+|\nabla E_i|^2/3}{4E_i}
               -\frac{E_i|\nabla\theta|^2}3\right]\right\rangle
       <-\frac7{60}I_0 .                              \label{eq:badcombo}
\end{align}
Here the same two inequalities as in Theorem~\ref{thm:gravitysign} suffice.
\end{proof}

The numbers from direct quadrature are
\[
 I_0=0.4269951,\qquad w=0.0308233,\qquad m=-0.0959898 .
\]
They give $G_{\rm ind}/a^2=-2.19045$, and the combination in \eqref{eq:badcombo} is $-0.11605$. The negative sign was established before numerical integration. Other fields, a different assignment to the two planes, or independent local terms could change the response. Adding an isotropic Einstein coefficient alone shifts the three entries together in precisely the direction to which this test is blind.

\section{Seven directions and a long-range force}\label{s:seven}
\index{Newton potential!angular correction}\index{cube!spherical average}

There is still information in the next term in momentum. To extract it change the physical question. Supply the two-derivative law \eqref{eq:gravstatic} with a positive measured $G_{\rm N}$, matching the lower coefficients independently as required by \eqref{eq:badcombo}. Keep just the minimal scalar at fourth order. Assume that matching adds no directional quartic term, and that there are no other long-range fields or direct scalar charges. This defines a calculable contribution to the static potential. Graviton loops and the classical nonlinear corrections in powers of the mass are outside this calculation.

A cubic invariant of degree four in a vector $q$ is a combination of $\sum_i q_i^4$ and $|q|^4$, by sign reversal and permutation. The first has a spherical part $3|q|^4/5$ since each coordinate of a uniform unit vector in three dimensions is uniform on $[-1,1]$. The remainder
\begin{equation}\label{eq:H4}
       H_4(q)=\sum_i q_i^4-\frac35 |q|^4
\end{equation}
is harmonic, as one verifies by taking its Laplacian. This is the function on the sphere at the opening of Part V.

For a function $F$ even under reversal average it on the three axes of an octahedron and on the four unoriented body diagonals of its dual cube, writing the means as $F_{\rm a},F_{\rm d}$. Both sets have second moment $I/3$. On the two sets $H_4$ is respectively $2/5$ and $-4/15$. Thus for $F(v)=A+B H_4(v)$ on the unit sphere
\begin{equation}\label{eq:seven}
           A=(2 F_{\rm a}+3 F_{\rm d})/5,\qquad
           B=\calD F=\tfrac32(F_{\rm a}-F_{\rm d}).
\end{equation}
The difference kills \emph{every} quadratic form before any angular integration over a loop. The weighted average also integrates every polynomial of degree at most four exactly when antipodes are included equally. Indeed sign and permutation averaging leaves only constants and $H_4$ on the sphere at those degrees.

\subsection{The part insensitive to the axes}

At the acoustic crossing the eigenvector is $z+O(|p|^2)$ and $z^\trans D_f(k)z=z^\trans L(k)z=|k|^2+O(|k|^4)$. Retaining the leading homogeneous part of the pair integral produces a logarithm. Its derivation in \apx{app:gravity} gives the following term in the energy integrand in physical units, for real amplitudes and a subtraction scale $\mu$,
\begin{equation}\label{eq:gravlog}
 \frac{|q|^4\log(|q|/\mu)}{1440\pi^2}
                   \left[(n-u)^2+5(n+2u)^2\right].
\end{equation}
The two terms are the squared responses of a quadrupole and a constant in the angle of the internal wave. A curvature coupling replaces the coefficient five by $5(1-6\xi)^2$. The minimal result gives coefficients $9,-6,6$ for $\Phi^2,\Phi\chi,\chi^2$ inside the brackets.

The additional quartic terms are ordinary polynomials. Write their directional part as
\[
           H_4(q)(b_4\Phi^2+e_4\Phi\chi+f_4\chi^2).
\]
From \eqref{eq:WMA} and \eqref{eq:seven},
\begin{equation}\label{eq:Qvalues}
 \begin{split}
 (b_4,e_4,f_4)&=\lim_{\lambda\downarrow0}\lambda^{-4}
       \calD_v\big(W,M,A\big)(\lambda v)\\
 &\simeq(-0.00138298,\ 0.00297819,\ 0.000007983).
 \end{split}
\end{equation}
In this expression the symbol $b_4$ has no relation to the band variable $b$ in \eqref{eq:energybands}. The logarithm cancels from the directional difference. The calculation in the appendix takes the limit in two ways. The problem of measuring an extremely small effect is simplified when the large terms disappear identically from the experiment.

\subsection{What two separated sources see}

The classical inverse Hessian in $\Phi,\chi$ from \eqref{eq:gravstatic} is
\[
             \frac{4\pi G_{\rm N}}{|q|^2}
                      \begin{pmatrix}0&1\\1&-1\end{pmatrix}.
\]
Multiply the classical field $(-4\pi G_{\rm N}\widetilde\rho/|q|^2,0)^\trans$ by the scalar Hessian, then by the negative of this inverse. To first order the directional part gives
\[
 \binom{\delta\widetilde\Phi}{\delta\widetilde\chi}
    =(4\pi G_{\rm N})^2 \widetilde\rho\,
                    \frac{H_4(q)}{|q|^4}\binom{e_4}{2b_4-e_4}.
\]
The term $f_4$ cannot act on a classical field with $\chi=0$. A polynomial multiple of $|q|^4$ instead would leave a local contact after the two inverse operators. The directional polynomial divided by $|q|^4$ retains information at separated points.

Use inverse transforms with measure $\dd^3q/(2\pi)^3$. Away from the source,
\begin{align*}
 \calF^{-1}[\log(|q|/\mu)]&=-\frac1{4\pi r^3},&
 \calF^{-1}[H_4(q)/|q|^4]&=\frac{15\,H_4(\widehat r)}{8\pi r^3}.
\end{align*}
For the first identity integrate over angles and differentiate
\[
  \int_0^\infty q^{1+s}\ee^{-\delta q}\sin(qr)\,\dd q
                  =\imag[\Gamma(2+s)(\delta-\ii r)^{-2-s}]
\]
at $s=0$, then let $\delta\downarrow0$. For the second, $-\nabla^2(-r/(8\pi))=1/(4\pi r)$. Apply $H_4(-\ii\nabla)$ to $-r/(8\pi)$ and use $\sum_i\partial_i^4r=(9-15\sum_i\widehat r_i^4)/r^3$. These identities give the leading distant terms with a smooth high-momentum cutoff equal to one near zero.

Combine the angular result with \eqref{eq:gravlog} for a point mass $M_s$,
\begin{align}
  \frac{r^3\,\delta n}{G_{\rm N}^2 M_s}
         &=-\frac1{20\pi}+60\pi b_4 H_4(\widehat r),\notag\\
  \frac{r^3\,\delta(n-u)}{G_{\rm N}^2 M_s}
         &=-\frac1{30\pi}+30\pi(2b_4+e_4)H_4(\widehat r).
                                                        \label{eq:gravobs}
\end{align}
The clock potential is $n$. For light in the corresponding Lorentzian metric the travel time per unit coordinate distance is $\exp(u-n)$. A deflection involves a transverse derivative and an integral along the path. The second line gives the potential combination entering that problem. The spherical clock term agrees with the static minimal scalar calculation in the continuum \cite{mp}.

\begin{table}[htbp]\centering
\caption{One scalar contribution to the metric of a point mass, in the units of \eqref{eq:gravobs}. Only the correction is displayed.}\label{tab:grav}
\begin{smalltable}
\begin{tabular}{@{}lrrr@{}}
\toprule
Direction & $H_4$ & Clock & Light combination\\
\midrule
Axis & $2/5$ & $-0.120190$ & $-0.002610$\\
Face diagonal & $-1/10$ & $0.010153$ & $-0.012610$\\
Body diagonal & $-4/15$ & $0.053601$ & $-0.015944$\\
Spherical mean & $0$ & $-0.015915$ & $-0.010610$\\
\bottomrule
\end{tabular}
\end{smalltable}
\end{table}

The scalar correction to the clock changes sign. The leading field $-G_{\rm N}M_s/r$ remains attractive in its range of validity. Taking the two weighted means in \eqref{eq:seven} recovers the spherical value without ever observing a continuous sphere. Conversely the seven directions can detect a local term in the metric action which a purely spherical experiment would miss. In particular a separate allowed $H_4$ counterterm changes Table~\ref{tab:grav}. The numbers belong to the specified microscopic rule and matching prescription.

\subsection{How much would it cost to remove the direction?}

This question admits a short geometrical calculation. Approximate a spatial second derivative with a sum of centred differences along unit vectors $v$, normalising the leading symbol to $|k|^2$. With the three axes equally weighted one gets
\[
 6\langle1-\cos(k\cdot v)\rangle_{\rm a}
                      =|k|^2-\sum_i k_i^4/12+O(|k|^6).
\]
Its $H_4$ coefficient is $-1/12$. A cube diagonal step on the integral grid has length $\sqrt3$. For those four steps use $2\langle1-\cos(\sqrt3\, k\cdot v)\rangle_{\rm d}$. The fourth term is
\[
       -\tfrac1{12}\left(\sum_i k_i^4+6\sum_{i<j}k_i^2k_j^2\right),
\]
of $H_4$ coefficient $1/6$. A mixture with one third of the latter stencil has zero angular fourth coefficient. The weights differ from \eqref{eq:seven} because the two physical step lengths differ.

Suppose further that the \emph{same} second derivative stencil, with angular coefficient $c$, supplies the local corrections in both the $\Phi^2$ and $\Phi\chi$ channels. Set $\alpha=a^2 M_{\rm P}^2$. To restore the two-derivative law and remove the directional corrections in both mass potentials requires
\[
        b_4+(\alpha-w)c=0,\qquad
                   e_4+(2\alpha-m)c=0.
\]
Eliminating $c$ gives $\alpha=(b_4 m-e_4 w)/(2b_4-e_4)$. With \eqref{eq:Qvalues} this is approximately $-0.00713$. Hence even allowing a common stencil of arbitrary range would fail this numerical test for a positive Einstein coefficient. Independent fourth-order local terms evade the restriction. The obstruction concerns the economy of using one and the same difference law twice.

\subsection{A comparison protected by the entire crystal}\label{s:traceprotected}
\index{metric!trace response}

The static experiment chose one time direction. Suppose that the local terms we can adjust at fourth order must respect the symmetry of the original four-dimensional crystal, including its changes of clock. Suppose also that they obey \eqref{eq:wardmetric} on smooth perturbations. Can we remove both directional effects now?

\begin{proposition}[Trace test]\label{prop:traceblind}
Every homogeneous fourth-degree polynomial metric symbol with these two properties changes $b_4,e_4,f_4$ in the ratio $4:4:1$ or leaves all three unchanged.
\end{proposition}
\begin{proof}
Pair the symbol with the pure trace polarisation in one slot. Write $Q_p(I,h)=\tr(T(p)h)$. Then $T$ is symmetric and $Tp=0$. Put $s=p^\trans p$ and $t=\sum_{i=1}^4p_i^4$. By signed permutations the only possible entries are
\[
 T_{ii}=a p_i^4+b p_i^2 s+c s^2+d t,\qquad
 T_{ij}=p_i p_j\big[e(p_i^2+p_j^2)+f s\big]\quad(i\ne j).
\]
Indeed the other squared coordinates enter symmetrically. In $(Tp)_i/p_i$ compare the four polynomials $p_i^4,p_i^2s,s^2,t$. This gives
\[
              a=2e,\qquad b=f-e,\qquad c=-f,\qquad d=-e.
\]
Thus $\tr T=-2et-(3f+e)s^2$. A symmetry sending $e_1$ to a half-integral unit root changes $t$ while preserving $s$. Invariance of the trace forces $e=0$. The entire contraction $T=f s(pp^\trans-sI)$ is rotationally invariant.

For $p_4=0$ the metric variation is $2uI+2(n-u)e_4e_4^\trans$. Every term containing $I$ is spherical in spatial momentum. Hence the angular polynomial must be proportional to $H_4(p)(n-u)^2=H_4(p)(2\Phi+\chi)^2$.
\end{proof}

For example, inserting these two diagonal variations in the edge sum of \sect{s:improvemetric} gives exactly $ (1-2\lambda)H_4(p)(n-u)^2/48$ in the quadratic energy of $\calR+\lambda\calC$, including the Taylor half. More generally the seven-direction difference of twice the light combination less three times the clock in \eqref{eq:gravobs} is
\[
                 60\pi(e_4-b_4)\simeq 0.82206.
\]
No counterterm in the proposition changes this number. In particular such terms cannot cancel both responses of this scalar. A further matter contribution, or a term remembering which axis was used to define the Hamiltonian, could change it. The comparison tests precisely the loss of that memory.

\section{A constant that the calculation discarded}\label{s:cosmo}
\index{cosmological constant}

Our subtraction of the homogeneous response deserves a final look. With the normalisation of \eqref{eq:oscH} the flat zero-point density is $\langle\sum_i E_i\rangle/(2a^4)$. A constant lapse multiplies the Hamiltonian by that lapse. A constant ruler change at fixed coordinate grid has frequencies multiplied by $\exp(-u)$, since the kinetic and potential weights at $n=0$ are $\exp(-3u)$ and $\exp u$. The coordinate energy density of the same modes therefore scales as $\exp(n-u)$. A local cosmological term scales as $\exp(n+3u)$. Even the dependence of the constant energy on a change of rulers reveals which quantity was held fixed in counting the modes.

A physical cutoff tied to proper lengths, a varying number of sites or an independent adjustment of the homogeneous terms would give a different problem. The calculation supplies neither the observed cosmological constant nor the magnitude of $G_{\rm N}$. It does supply three tests of an attempted derivation. A change of coordinates, a change in the rate of a clock and a change of separation need to agree on which distances are physical. A law can pass the first test at a flat classical configuration, fail the second in its quantum vacuum and still give the expected spherical logarithm. It matters greatly which observation we use to judge it.
\chapter{An Experiment That Can Say No}\label{ch:test}

A charged kaon enters a detector and a charged pion leaves it. If one knows both four-momenta, one can calculate the squared mass of everything that has escaped. A single unseen particle of definite mass produces a peak. Two almost massless particles need have no definite mass together. For energies $E_1,E_2$ and an angle $\theta$ between them their squared mass is
\[
                        2E_1E_2(1-\cos\theta).
\]
In the search for a pion and two neutrinos it is useful to discard whole intervals of this quantity, precisely where other processes give the most conspicuous peaks.

Suppose that, after the backgrounds have been estimated, we know how often this decay occurs. What have we learnt about the geometry of three families? Taken alone the answer can be very little. A change in the length of a complex amplitude can conceal a change in its direction. There is a second experiment in which a long-lived neutral kaon decays to a neutral pion and the same invisible pair. To a good approximation the second experiment measures the square of a height in the diagram of the first.

We shall draw that diagram twice, once for each solution of a mass problem. Then we shall let the most important length in the diagram vary freely. There remains a region into which neither solution can move.

\section{An angle withheld from the fit}\label{s:hold}
\index{kaons!withheld observables}\index{Cabibbo--Kobayashi--Maskawa matrix!two solutions}

Repeat the calculation in \sect{s:esolve} using just six entries of Table~\ref{tab:edata}. Retain the four lattice mass ratios, the top coupling and $|V_{cb}|$. Keep the nine boundary conditions. The lepton inputs, the heavy scale and the rule connecting the two scalar responses still enter. Recompute the covariance of the selected rows. In particular withhold $|V_{us}|$, the neutral $B$ asymmetry and all four interference coordinates. No kaon event will enter the minimisation.

There are now six measurements for four local parameters. To see the near ambiguity, first consider the tree relation \eqref{eq:twobranches}. The slopes $q,p$ determine the mass ratios, and changing $\psi$ leaves them fixed. The one available mixing modulus intersects a circle in two points. Running causes the spectra to depend slightly on this choice. We follow the two local solutions obtained from opposite signs of $\psi$, keeping the factor $\ii$ on the first row in \eqref{eq:treeckm}. Call the solutions A and B.

\begin{table}[htbp]\centering
\caption{Fits restricted to six observations. The first three rows describe the boundary. The last four are calculated at the weak scale and have been withheld.}\label{tab:branches}
\begin{smalltable}
\begin{tabular}{@{}lrr@{}}
\toprule
Quantity & A & B\\
\midrule
$q$ &0.00905903&0.00905903\\
$p$ &0.04972068&0.04972082\\
$\psi$ in radians &0.088349&$-0.087821$\\
Squared residual &0.75764&0.75749\\
\addlinespace
$|V_{us}|$ &0.225039&0.223302\\
$\sin(2\beta_{\rm CKM})$ &0.74829&$-0.08834$\\
$\gamma$ in degrees &59.981&$-19.117$\\
$10^5 J$ &2.978&$-0.322$\\
\bottomrule
\end{tabular}
\end{smalltable}
\end{table}

The difference between the two costs in Table~\ref{tab:branches} is about $0.00015$. In contrast, the determination of $\sin(2\beta_{\rm CKM})$ in \cite{sbet} gives $0.735$ with combined width $0.0255$. Solution B fails this comparison very badly. Its usefulness is to reveal what the six observations alone have left undetermined. Solution A has a cost of its own. Its prediction of $|V_{us}|$ is on the high side of the determination in \cite{us}. The full fit of \chapterref{ch:quarks} makes a compromise.

\subsection{The narrow triangle}

Replace the $b$ column in the triangle construction by the $s$ column. Write $l=|V_{us}|$ and
\begin{equation}\label{eq:kphase}
 w_i=V_{is}^*V_{id},\qquad (u,c,t)=
                   (w_u,w_c,w_t)\frac{w_u^*}{|w_u|}.
\end{equation}
The letters $u,c,t$ here label complex products of mixing entries. We assume $w_u\ne0$. All three are invariant under rephasing. We have fixed the common phase by making $u$ real and positive. Unitarity gives $u+c+t=0$. The two sides of lengths $u$ and $|c|$ almost coincide when drawn from a common origin with one reversed. The third side is about one seven-hundredth as long as either.

On the branches of interest $\re t<0$. Define $\phi$ to be the acute angle between $t$ and the negative real axis. There are two ways to calculate it,
\begin{equation}\label{eq:phik}
 \tan\phi=\frac{|\imag t|}{-\re t}
         =\frac{2|J|}{u^2+|t|^2-|c|^2}.
\end{equation}
Indeed, $|c|^2=|u+t|^2$, and $u\,\imag t=J$ by the signed quartet identity in \sect{s:triangle}. The first expression avoids subtracting two almost equal squared lengths. In units of $10^{-4}$ the complex side $t$ is respectively
\[
          -2.87740+1.35803\,\ii,\qquad
          -3.20077-0.14801\,\ii .
\]
Thus $\phi$ is $25.266^\circ$ or $2.648^\circ$. It is an angle in the $ds$ triangle. The angle $\beta_{\rm CKM}$ refers to the $db$ triangle.

\section{A circle cut by two rays}\label{s:karc}
\index{kaons!short-distance amplitudes}\index{CP violation!neutral kaons}

Why should the small third side matter? At a charged weak vertex an up-type quark of any family can be exchanged. Two vertices bring in the product $w_i$. A sum $\sum_i w_i F(m_i^2)$ vanishes for equal masses. Subtracting the value of the function on the up quark leaves just a charm difference and a top difference. The small coefficient of the latter multiplies a much larger loop function. Both terms must be kept.

For the comparison adopt the Standard Model effective Hamiltonian for the light fields \cite{bgs}. With the up term subtracted its leading left-handed operator has the form
\begin{align}
 \calH_{\rm eff}={}&\frac{4G_F}{\sqrt2}\frac{\alpha_{\rm em}}{2\pi\sin^2\theta_W}
   \sum_{\ell} (w_c C_\ell+w_t X)
              (\bar s_L\gamma_\mu d_L)
              (\bar\nu_{\ell L}\gamma^\mu\nu_{\ell L})+\hc .
                                                         \label{eq:kheff}
\end{align}
Here $G_F$ uses the current convention of \eqref{eq:fermi} and the sum runs over the three lepton flavours. We include the long-distance correction in an effective charm coefficient for this observable. This is a physical assumption about the low-energy operators. A new light invisible state or a flavour-changing neutral current from a new heavy interaction could change the test.

First use a common real coefficient $C$ and a real $X>C$. Absorb the conventional power of $l$ in the matrix element into the amplitude by choosing $l_0=0.225$. The dimensionless reduced amplitude is
\begin{align}
 \calA&=\frac{c C+t X}{l\,l_0^4}
       =\frac{t(X-C)-uC}{l\,l_0^4}=-(P+b)+\ii a ,\notag\\
 P&=\frac{u C}{l\,l_0^4},\qquad
        b-\ii a=\frac{-t(X-C)}{l\,l_0^4}.                \label{eq:kampl}
\end{align}
There is a useful exact cancellation here. Giving charm its small imaginary part changes the length of the variable ray and the position of its origin. The angle remains precisely $\phi$.

Let $B_+$ and $B_L$ denote branching fractions in units of $10^{-11}$ for $K^+\to\pi^+\nu\bar\nu$ and $K_L\to\pi^0\nu\bar\nu$. Write $B_D$ for the neutral result if the long-lived state is taken to be purely CP odd. In the leading operator with massless neutrinos of matching flavour the final state selected by the interaction is CP even \cite{gn}. Choose phases so that the two conjugate neutral amplitudes have reduced values $\calA,\calA^*$, neglecting relative absorptive phases. The CP odd combination selects their difference and the CP even combination their sum. With $x=P+b$ the formulas become
\begin{equation}\label{eq:krates}
                  B_+=k_+(x^2+a^2),\qquad B_D=k_L a^2.
\end{equation}
The constants include the different lifetimes, isospin factors, matrix elements and phase space. The hadronic part is accessible through semileptonic kaon decays \cite{mes}. Extracting a weak angle by combining the two modes has a long history \cite{buch}.

\plate[.94]{kaon-rays}{A charged reading of 8 fixes the radius about zero. The top contribution travels from $P$ along one of two rays. For clarity both origins have been drawn at $P=0.393$. A large difference in height survives even at exactly the same radius.}

\begin{proposition}[Elimination of the top coefficient]\label{prop:ray}
Suppose $0<\phi<\pi/2$, $P>0$ and $U=B_+/k_+>P^2$. With $X-C$ allowed any positive value, the unique possible height in absolute value is
\begin{equation}\label{eq:height}
 H(U,P,\phi)=\sin\phi\big(\sqrt{U-P^2\sin^2\phi}-P\cos\phi\big).
\end{equation}
It increases with $U$ and $\phi$ and decreases with $P$. Thus $B_D=k_L H^2$ with no knowledge of the magnitude of the top contribution.
\end{proposition}
\begin{proof}
Put $b=\rho\cos\phi,$ $|a|=\rho\sin\phi$. The circle in \fig{kaon-rays} obeys
\[
                U=P^2+2P\rho\cos\phi+\rho^2 .
\]
Its right side starts below $U$ at zero and increases strictly for positive $\rho$. The positive root gives \eqref{eq:height}. Increasing $P$ increases the right side at fixed $\rho$. Increasing $\phi$ decreases it, and increases the sine factor in the height.
\end{proof}

Conversely, from $V=B_D/k_L$ and a value of $P$ one obtains
\[
             \tan\phi=\frac{\sqrt V}{\sqrt{U-V}-P}
\]
provided $\sqrt{U-V}>P$. Two rates can in this way measure a shape independently of an overall loop strength. They cannot recover the sign of the height. This elementary loss of information matters whenever a phase is to be inferred from rates.

\section{How small is the uncertainty?}\label{s:kerror}
\index{kaons!conditional precision}\index{covariance!rare decays}

Use the numerical loop and normalisation inputs of \cite{bgs,bbk}. In the convention of \eqref{eq:kampl} these read
\begin{align}
 X&=1.462,\qquad C=p_c(0.2255)^4+\delta l^4,\notag\\
 p_c&=0.3604,\qquad \delta=0.04,\notag\\
 f&=\left(\frac{0.231}{0.23141}\frac{127.9}{127.952}\right)^2,\notag\\
 k_+&=5.173(1-0.003)f=5.13505,\qquad
 k_L=22.31 f=22.21295 .                                  \label{eq:kinputs}
\end{align}
For example, the usual formula for the top amplitude has $l^5$ in its denominator and a factor $(l/l_0)^8$ multiplying the rate. Moving the square root of this factor into the amplitude gives $l\,l_0^4$ in its denominator. The charm term must be transformed at the same time. Holding $l$ fixed at an external measured value in just one of these places would inject information that we intended to withhold.

These coefficients are external inputs. We do not compute strong matrix elements from the lattice of \chapterref{ch:crystal}. We keep the short-distance numbers fixed in the first propagation of errors. In particular we omit the correlation of $X$ with the fitted top coupling.

\begin{table}[htbp]\centering
\caption{Two solutions of the restricted problem. Widths in parentheses are local errors from the six fitted data only, applied to the last digits. The final row illustrates a choice of indirect CP amplitude.}\label{tab:krate}
\begin{smalltable}
\begin{tabular}{@{}lrr@{}}
\toprule
Quantity & A & B\\
\midrule
$\phi$ in degrees &25.266(255)&2.648(278)\\
$P$ &0.39329(20)&0.39226(20)\\
$a$ &0.3440(140)&$-0.03778(217)$\\
$b$ &0.7289(379)&0.8171(410)\\
$B_+$ &7.074(487)&7.518(509)\\
$B_D$ &2.629(215)&0.03171(365)\\
$B_L$ from \eqref{eq:kmixed} &2.602&0.03499\\
\bottomrule
\end{tabular}
\end{smalltable}
\end{table}

Dropping $\imag c$ just in the charm amplitude gives $7.0748$ and $2.6324$ for the first two rates on A. This is the small approximation implicit in using only $\imag t$ in the imaginary part of the conventional expression. Keeping the common charm term complex through its CKM factor costs almost nothing.

\subsection{An impurity in the long-lived state}

Take the long-lived state proportional to the CP odd state plus $\epsilon$ times the CP even state. In the phase convention just specified,
\begin{equation}\label{eq:kmixed}
 B_L=k_L\,\frac{|\ii a-\epsilon x|^2}{1+|\epsilon|^2}
     =k_L\,\frac{a^2-2ax\,\imag\epsilon+x^2|\epsilon|^2}{1+|\epsilon|^2}.
\end{equation}
For an illustration identify $\epsilon$ in this convention with $0.002228\exp(\ii\,43.5^\circ)$, using the scale and phase of the observed indirect violation \cite{bgs}. The identification neglects the weak phase of the reference two-pion decay and further small corrections. A rephasing of the kaons would require changing the mixing parameter as well. The last row of Table~\ref{tab:krate} is conditional on this convention and approximation. It would be inconsistent to predict a new mixing phase on branch B while borrowing the observed one as a test of that prediction.

A correction of order two parts in a thousand in an amplitude can be large in the ratio $B_L/B_D$. On B the leading amplitude is itself small. Dividing by $a^2$ before estimating the correction obscures this fact. Below we retain an absolute error in amplitude and allow its phase to be arbitrary.

\subsection{Two errors almost in one direction}

Let $F=(B_+,B_D)^\trans$. At either solution the derivative from independent normalised input displacements to the two outputs is
\[
             L_F=\frac{\partial F}{\partial x_{\rm fit}}\,
                        N(DN)^+
\]
in the notation of \eqref{eq:fitstep}. Here $x_{\rm fit}$ denotes the entire vector of boundary coordinates. The two rows almost coincide in direction on A. In detail the covariance $L_F L_F^\trans$ there is
\begin{equation}\label{eq:kerr}
    \begin{pmatrix}0.237157 & 0.104334\\
                    0.104334 & 0.046015\end{pmatrix}
              \quad\text{with correlation }0.99876 .
\end{equation}
The last column of $L_F$, from $|V_{cb}|$ alone, is $(0.48694,0.21436)^\trans$. The orthogonal projection of the second row on the first gives the combination
\[
                     B_D-0.43994\,B_+
\]
with estimated width $0.01070$. On B the correlation is $-0.906$. Increasing the measured modulus makes the smaller angle shrink sufficiently to reverse the sign. As a numerical check one can move the input centre by $\pm0.025$ of each column of its covariance square root and refit. The changes from the linear sensitivities for either rate, in Euclidean row norm, are below $0.00004$.

The precision of the difference has a simple limit. Vary $X,p_c,\delta$ independently over $[1.42,1.50]$, $[0.34,0.38]$, $[0,0.08]$, with $k_+,k_L$ allowed to vary by one and two per cent. Keep the mixing matrix on A fixed. In this box the charged rate increases with $C$, since $\re c<0$ and the gain in $x^2$ dominates the tiny loss in $a^2$. Explicitly its derivative has the sign of $-x\re c-a\imag t>0$. The direct rate decreases with $C$. Both increase with $X$. Evaluating the corners gives
\[
             6.089<B_+<8.106,\qquad 2.429<B_D<2.824 .
\]
These are ranges for the adopted box. They have no assigned probability. Varying the charged normalisation alone by one per cent changes the projected combination by about $0.031$, three times its small conditional width.

\begin{table}[htbp]\centering
\caption{Repeating the fit to six observations after changing one premise. The last two rows replace the input centre for $|V_{cb}|$ by one displaced by a quoted error.}\label{tab:kvariants}
\begin{smalltable}
\begin{tabular}{@{}lrrr@{}}
\toprule
Change & $\phi_{\rm A}$ in degrees & $\phi_{\rm B}$ in degrees & $B_{+,\rm A}$\\
\midrule
Bottom released &25.312&2.601&7.071\\
One-loop flow &25.251&2.667&7.078\\
Independent mass errors &25.265&2.651&7.074\\
Free strength $\eta$ &25.263&2.654&7.076\\
$M=10^{10}\GeV$ &25.409&2.480&7.046\\
$M=10^{12}\GeV$ &25.227&2.693&7.082\\
$10^3|V_{cb}|=39.7$ &25.518&2.922&6.600\\
$10^3|V_{cb}|=41.5$ &25.019&2.380&7.575\\
\bottomrule
\end{tabular}
\end{smalltable}
\end{table}

Table~\ref{tab:kvariants} illustrates a different source of variation. Releasing the scalar strength $\eta$ has remarkably little effect on the angle. Even the rigid cube gives $25.318^\circ$ on A, although its six-observation residual is about $56$. Mass ratios and the rare rates are testing quite different aspects of the construction. A kaon experiment cannot establish the scalar response merely by agreeing with the angle.

\section{A region inaccessible to both solutions}\label{s:kbound}
\index{kaons!exclusion region}\index{falsifiability}

Let us formulate a restriction that a pair of experiments can actually contradict. It will cover a neighbourhood of either solution and permit arbitrary positive radial strength. The following intervals are part of the hypothesis. They are wider than the variations in angle in Table~\ref{tab:kvariants}. A proof concerning every possible stationary point of the mass fit would require a global analysis of that fit.

\begin{hypothesis}[Two allowed angles]%
In\label{hyp:kangular} degrees take $23\leq\phi\leq27$ on A and $0.5\leq\phi\leq4.5$ on B. In both cases take $0.32\leq P\leq0.47$. Let $k_+$ and $k_L$ be within one and two per cent respectively of the unrounded values in \eqref{eq:kinputs}. The mean amplitude has the form \eqref{eq:kampl} with $X>C$.
\end{hypothesis}

In addition allow the three lepton flavours to have different amplitudes. Use the norm $\|z\|^2=\sum_\ell |z_\ell|^2/3$. Write the three amplitudes as $\calA\one+\xi$, where $\sum_\ell\xi_\ell=0$, $\|\xi\|\leq d=0.04$. Thus deviations can have independent phases subject to their mean. Use the same normalisations for all flavours. Assume
\begin{align}
 U=B_+/k_+ &= x^2+a^2+\|\xi\|^2,\notag\\
 B_L/k_L &=\|\ii(a\one+\imag\xi)+z\|^2/h^2,\notag\\
 \|z\|&\leq e\sqrt U,\quad 1\leq h\leq\sqrt{1+e^2},
                     \qquad e=0.0024 .                   \label{eq:kassumptions}
\end{align}
For example an impurity of size at most $e$ adds $z=\epsilon(-x\one+\re\xi)$. Allowing a general $z$ at that size removes the need to know its phase. The tolerance on $\xi$ is an explicit choice of how far to extend the test. The cancellation of its linear contribution to the charged rate uses the incoherent sum over the final flavours.

\begin{theorem}[A forbidden rectangle]\label{thm:kaon}
Under Hypothesis~\ref{hyp:kangular} and \eqref{eq:kassumptions}, the following two conditions cannot hold together,
\begin{equation}\label{eq:rectangle}
           6\leq B_+\leq 12,\qquad 0.261<B_L<1.276 .
\end{equation}
\end{theorem}
\begin{proof}
Use superscripts $-,+$ for the lower and upper ends of an interval, and put $U_-=6/k_+^+$, $U_+=12/k_+^-$. For fixed $U$ write $s=\|\xi\|^2$. The circle of the mean has squared radius $U-s>P^2$, so $|a|=H(U-s,P,\phi)$. Its imaginary part is perpendicular to $\imag\xi$. The squared norm of the sum is between $a^2$ and $a^2+s$, with equality for a real or a purely imaginary deviation respectively.

How much should we spend on that deviation? Write $\rho$ for the ray length. Implicit differentiation of the circle gives
\[
  \frac{\partial H^2}{\partial U}
       =\frac{\rho\sin^2\phi}{\rho+P\cos\phi}<1 .
\]
Thus $a^2$ decreases with $s$ but $a^2+s$ increases. Both extremes use the entire allowance $d^2$. Moreover $H(U-d^2,P,\phi)-e\sqrt U$ increases with $U$, since $\partial_U H\ge\sin\phi/(2\sqrt U)$ at the reduced radius and $\sin\phi>e$. Put
\[
     H_-=H(U_--d^2,0.47,\phi^-),\quad
     H_+=H(U_+-d^2,0.32,\phi^+).
\]
Proposition~\ref{prop:ray} and the triangle inequality give
\begin{equation}\label{eq:kpad}
 \frac{k_L^-}{1+e^2}(H_--e\sqrt{U_-})_+^2\le B_L\le
    k_L^+\left(\sqrt{H_+^2+d^2}+e\sqrt{U_+}\right)^2 ,
\end{equation}
where the subscript $+$ denotes the positive part. The lower expression on A is $1.2766495\ldots$. The upper one on B is $0.2603070\ldots$. Rounding into the gap gives the claimed open interval.
\end{proof}

These endpoints are sharp when the intervals and errors in the amplitude problem can vary independently. Use a deviation proportional to $(1,-1,0)$ with the indicated phase. Choose $z$ parallel or antiparallel to the imaginary contribution and $h$ at the appropriate endpoint. In fact one can increase the radius $d$ from $0.04$ to $0.205$ and still retain a gap, though a narrower one. The two extreme rates meet at $d=0.20562\ldots$, found by bisection since the lower endpoint decreases and the upper one increases.

\plate{kaon-window}{Bounds \eqref{eq:kpad} evaluated at each charged rate, on a logarithmic vertical scale. The points mark the two reference solutions. The horizontal strip is excluded throughout the charged interval. The cross can be attained by a general unitary matrix. Both rates are in units of $10^{-11}$.}

The cross in \fig{kaon-window} checks that the exclusion has content beyond three by three unitarity. Use the rotation convention of \sect{s:qinverse}. Set
\[
 \begin{split}
 s_{13}&=0.001968824,\qquad \delta_{\rm CKM}=1.16145883,\\
 s_{12}&=0.225/c_{13},\qquad s_{23}=0.0406/c_{13}.
 \end{split}
\]
Direct substitution into \eqref{eq:kphase}, \eqref{eq:kampl} and \eqref{eq:kmixed} gives $\phi=12.447^\circ$ and $(B_+,B_L)=(8.00,0.750)$. This example has $\sin(2\beta_{\rm CKM})=0.403$. Its purpose is purely geometric. It would be a poor explanation of all the weak data.

A joint experimental confidence region wholly within the rectangle would exclude the stated hypotheses at its coverage level, provided the experiments describe the same inclusive rates. A central point in the rectangle with errors extending outside would require the full joint analysis. Conversely, an observation outside the rectangle can still fail the narrower constraints at its particular charged rate. The rectangle is a sufficient test for rejection.

\section{Counting the events}\label{s:events}
\index{kaons!event counts}\index{Poisson distribution}\index{testing!minimum error}

How much can be learnt already? Consider just the six charged-pion momentum categories of the NA62 analysis for 2023--2024 \cite{na62}. Use the central values in its Table~3. For this calculation hold the backgrounds and efficiencies fixed. With independent Poisson counts the means at charged rate $B$ are
\[
                        \mu_i=b_i+s_i B/8.4 .
\]
This choice of the reference value $8.4$ simply reproduces the signal calibration of that table.

\begin{smalltable}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Lower momentum in $\GeV/c$ &15&20&25&30&35&40\\
\midrule
Observed $n_i$&6&4&5&10&4&4\\
Signal $s_i$&2.57&5.12&5.66&4.77&2.92&1.88\\
Background $b_i$&1.60&2.19&1.74&2.37&2.10&2.34\\
\bottomrule
\end{tabular}
\end{smalltable}

Each range has width $5\GeV/c$. In this fixed experiment the maximum likelihood rate solves $\sum_i s_i(n_i/\mu_i-1)=0$. The left side decreases with $B$ and its zero is at $7.39$. The larger analysis of the 2016--2024 data gives $9.6^{+1.9}_{-1.8}$ \cite{na62}. It contains these six categories. We use the two determinations separately.

\subsection{An exact sum of probabilities}

For a prescribed rate define the deviance against six unrestricted means,
\[
  D(n)=\sum_i d(n_i,\mu_i),\qquad
  d(n,m)=2[n\log(n/m)-n+m],
\]
where the logarithmic term is zero at $n=0$. This is twice the difference between maximised and specified log likelihoods. A direct sum gives the probability of a deviance at least as large as observed. The complement is particularly easy. Each summand is nonnegative, so any count with $d(n_i,\mu_i)\geq D_{\rm obs}$ may be discarded. Above the mean the summand grows without bound. There are only finitely many remaining counts and one can stop building a tuple whenever its partial sum reaches the observed value.

\begin{smalltable}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Solution & $\sum_i\mu_i$ & $D_{\rm obs}$ & Tuples below & Upper probability\\
\midrule
A &31.642&4.4331&58\,856&0.6413\\
B &32.852&4.4140&65\,026&0.6421\\
\bottomrule
\end{tabular}
\end{smalltable}

Each retained tuple has weight $\prod_i\ee^{-\mu_i}\mu_i^{n_i}/n_i!$. The sum was evaluated numerically, checking separately all ties to $10^{-10}$ in total deviance. Only the data themselves occur in the tie interval for either set of means. No parameter was estimated from the counts in these two tests. The likelihood ratio of A to B for the observed six entries is $0.991$. The collaboration's treatment of nuisance parameters and its full event sample are outside this calculation.

\subsection{Could another statistic do better?}

Suppose the two fixed hypotheses have equal prior probabilities. At every count tuple the optimal decision selects the greater probability mass. Summing the smaller one with weight $1/2$ gives the minimum error $P_{\rm err}=(1-\mathrm{TV})/2$, where $\mathrm{TV}=\frac12\sum|p-q|$ is the total variation distance. Let $R=\sum\sqrt{pq}$. Factor $p-q$ as a difference of squares. Cauchy--Schwarz gives
\[
          \mathrm{TV}\leq\tfrac12\sqrt{(2-2R)(2+2R)}.
\]
For two Poisson laws of means $m,m'$ the sum defining $R$ is an exponential series, $\exp[-(\sqrt m-\sqrt{m'})^2/2]$. Products of independent laws multiply these sums. Consequently
\begin{equation}\label{eq:kpower}
 P_{\rm err}\geq\frac{1-\sqrt{1-\ee^{-T}}}{2},\qquad
 T=\sum_i\left(\sqrt{\mu_{i,\rm A}}-\sqrt{\mu_{i,\rm B}}\right)^2 .
\end{equation}
Here $T=0.01165$ and the lower bound is $0.446$. Even a decision rule designed specifically to distinguish these two points must make frequent mistakes. Scaling signal and background by the same exposure factor multiplies $T$ by that factor. An error below five per cent would require more than $142$ times the exposure of these six bins, even with perfectly known means and unchanged efficiencies.

The neutral experiment asks a different question. In the 2021 KOTO search the sensitivity corresponding to one signal event was $93.3$ in our rate units, with expected background $0.252$. There were zero events in the signal region and the quoted upper limit at $90\%$ confidence was $220$ \cite{koto}. On A the nominal expectation for signal alone is $0.0279$ events. Including background, a zero has probability $0.756$. There is little leverage at that exposure.

We can specify what would suffice in an idealised future experiment. Condition on the charged rate lying in $[6,12]$. Let one expected neutral signal event correspond to $0.05$ and the total expected background lie anywhere between zero and one. Theorem~\ref{thm:kaon} and its separate bounds put the total Poisson mean above $25.52$ on A and below $6.22$ on B. Choose A for at least fourteen events. Writing
\[
                 F_{13}(m)=\ee^{-m}\sum_{j=0}^{13}\frac{m^j}{j!},
\]
the two worst errors are bounded by $F_{13}(25.52)<0.00494$ and $1-F_{13}(6.22)<0.00493$, since $F_{13}'(m)=-\ee^{-m}m^{13}/13!$. This is an experimental specification. It assumes the stated sensitivity is known, and makes no forecast of how soon it can be achieved. The rule chooses between two alternatives even if both are false. A test of their common premises must also permit rejection of both.

\subsection{An experiment that can reject both rays}

For that purpose suppose one neutral event corresponds to $0.02$, with the same background allowance. Require the charged experiment to report a confidence set of coverage at least $99\%$. Fix the following rule before observing either sample.

\insight{Reject both solutions exactly when the entire nonempty charged confidence set lies in $[6,12]$ and the neutral count is between 24 and 45 inclusive.}

For a true charged rate outside $[6,12]$ rejection requires a failure of coverage. For a true rate inside it, solution A gives a mean above $63.8$ and solution B one below $14.05$. Extending $F_{13}$ to other upper indices, the respective probabilities of rejection are at most
\[
              F_{45}(63.8)<0.00833,\qquad
              1-F_{23}(14.05)<0.00971 .
\]
The false rejection probability is therefore at most one per cent over the whole hypothesis. No independence of the experiments is needed. The cases refer to mutually exclusive values of the true rate, so their errors need not be added.

At the cross in \fig{kaon-window} the neutral mean would lie between $37.5$ and $38.5$. Its probability of passing the rejection count alone is at least $0.864$. Indeed $F_{45}-F_{23}$ has at most one interior extremum, a maximum, by the formula for the derivative. We can now specify the charged experiment too.

In place of the confidence set condition require a charged count from $353$ to $543$ inclusive. Take one signal per $0.02$ and a Poisson mean $50B_++b$ with $0\le b\le10$. Outside the charged interval the pass probability is at most $1-F_{352}(310)<0.00888$ or $F_{543}(600)<0.00971$. At $B_+=8$ it is at least $F_{543}(410)-F_{352}(400)>0.992$, by bounding each tail separately. Hence the joint probability of rejecting both solutions at the cross exceeds $0.992+0.864-1=0.856$, even for dependent counts. The two laboratories need never fit the radial strength.

\section{Returning to the room}\label{s:roomfinal}
\index{explanation!scope of the construction}

It is worth following one number all the way back. Where, in the five solids, was the height $0.344$ of the first solution? Clearly no edge of a regular body has been measured to that length. The height is a component of a weak amplitude. Its direction is the direction of the short side in \eqref{eq:kphase}. The side is an overlap of eigenvectors, and those eigenvectors depend on a small entry between $s$ and $h$. That entry came from a double use of the same exchange. Its coefficient was the displacement of an axial mode of a cube. The stiffness of that mode was inferred from the three charged lepton masses. In making this journey we can name both the experiments that supplied the numbers and the steps at which a different physical rule could have changed the answer.

\subsection{Why these solids?}

The tetrahedron has the fewest vertices that can enclose a volume. In its centred regular realisation their four position vectors add to zero. The same relation is obeyed by the net receipts of any conserved transfer between them. Once the marked ends and their partners are specified, Theorem~\ref{thm:relmass} counts three light combinations. In the crystal the smallest nonconstant symmetric translation labelling independently recovers four marks, by Theorem~\ref{thm:paint}. Theorem~\ref{thm:tetrawaves} goes further. Asking for zero sum on every elementary tetrahedron forces the three waves even without assuming periodicity. Their values are the three differences, so the count is made only once. Establishing that precisely these waves survive as light chiral particles in the interacting state is a further dynamical requirement.

The cube contains the tetrahedron and its inverse. Looking along its diagonals loses some information about a quadratic displacement. The split into three visible components and two invisible ones allows a quite different use of the same directions. If every connected exchange can carry a continuously variable return phase with the compensating action on the other band, the exact group is $\GG$. The anomaly tests give the same least family $\Lambda^2 E\oplus E^*$ by two routes. In the first we keep complete multiplets of the five modes. In the second we require a faithful matter action and one chiral multiplet sensing both nonabelian forces. The three colours are acted on locally, the three families are compared by their masses. Identifying the two triplets as a single physical index would destroy this account.

The octahedron supplies the missing axes. In \chapterref{ch:induced} we used the axes and the diagonals together to separate a spherical effect from a directional one. The last dual pair, icosahedron and dodecahedron, enters differently. It makes a fifth root of unity a natural choice for a relative phase. The neutral construction tests that choice against alternatives. Its two light sources of mass leave one null direction, and a definite splitting ratio and electron projection follow once their strengths and phase are related. For the stated match the two nonzero masses are $8.64$ and $50.05\meV$, with the atmospheric difference supplied. A third independent source could lift the zero. No symmetry of the regular pentagon alone places that phase in a neutrino matrix.

\subsection{Which law is being tested?}

One can write down a law of motion for every field in \eqref{eq:Lagrangian}. Gauge covariance, the kinetic terms and variation give \eqref{eq:YM}--\eqref{eq:chiralright} and \eqref{eq:Hmotion}. A trajectory follows as a limit of wave propagation. A common dynamical interval, a two-derivative metric action and universal coupling give the nonlinear gravitational equation \eqref{eq:Einstein}. The values of the three gauge kinetic coefficients and of Newton's constant still require independent information. The trace of a representation provides one possible preparation of the force fields. Its simplest direct matching fails. The specified scalar vacuum, left to induce gravity on its own, even gives the wrong static sign.

The distinction between the equations of motion and the measure on histories is equally consequential. The chamber construction permits four positive reflections and a state at fixed spacing. In that construction the return through an extra dimension provides a frame against which a surface change is visible. Theorem~\ref{thm:frame} counts forty-eight responses in the free experiment. Their correlations fall as the inverse tenth power in \eqref{eq:tenth}, which requires spectral weight arbitrarily close to zero energy. The same geometrical redundancy that originally led to a family space of dimension three has left an extra comparison open to measurement.

For the microscopic and macroscopic descriptions to be the same theory, a low-energy observer must lose access to that extra comparison while retaining the chiral poles and the ordinary gauge currents. A useful way to express the requirement is to take two widely separated sources, first coupled to the common frame change and then to a physical current. In a limit in which a fixed physical separation contains more and more cells, the first response should disappear in physical units if that change is to be unobservable. The second must retain the normalisation used in extracting the force. A vanishing response to both would settle nothing. A charged two-point function with the desired winding could still have a zero where a particle was expected. One must examine its residue.

The conditional mass calculations use an effective description past this unresolved step. They also require protection against new interactions at a heavy threshold. A scalar potential with a stable minimum at tree level can have a very sensitive mass parameter, as \chapterref{ch:vacuum} illustrates. Neither a lifetime for the full quantum vacuum nor the observed matter excess follows from the present assumptions. A common microscopic origin of all these laws remains a conjecture. The specific failures tell us which consequences a successful origin will have to avoid.

\medskip
Return finally to the room with four rulers. The agreement of the four readings was exact. All the error was in the inference drawn from it. Now place the fifth ruler along an edge and watch the walls move. One can tell which wall has moved in the example of the Preface because one has understood the deformation to which the other four instruments were blind.

There is a quiet advantage in starting a physical theory with an object one can hold in one's hands. We can turn it, choose a different set of marks and count again. In doing so we learn to ask of each proposed symmetry what change it hides and what comparison would reveal the change. The distance from a tetrahedron to a kaon is considerable. The question survives the journey.
\monoappendices
\chapter{From Finite Matrices to Winding}\label{app:matrix}

There are two ways to follow a subspace that changes with momentum. Choose a basis and follow the vectors, or form the orthogonal projection and follow its entries. A smooth projection can exist even when a single smooth basis on the whole momentum torus is impossible. In this appendix we establish a result used to diagnose propagation from a freely chosen reference operator. A real analytic projection with rational entries in the four cell phases cannot carry the integer of \eqref{eq:chern} if that integer is nonzero.

\section{Compression, elimination and singular values}
\index{Schur complement}\index{singular value}\index{exterior power}

If $U^\dagger U=I$, then $UU^\dagger$ projects onto the measured subspace. The matrix $U^\dagger D U$ simply evaluates $D$ between these states. There is a second natural procedure. Set a source only in this subspace and let every component respond. In a basis beginning with $U$,
\[
  D=\begin{pmatrix}A&B\\C&F\end{pmatrix}
    =\begin{pmatrix}I&BF^{-1}\\0&I\end{pmatrix}
     \begin{pmatrix}A-BF^{-1}C&0\\0&F\end{pmatrix}
     \begin{pmatrix}I&0\\F^{-1}C&I\end{pmatrix}.
\]
Assume $F$ invertible. Multiplication verifies the identity and gives the determinant of $D$ as $\det F$ times the determinant of the Schur complement $S=A-BF^{-1}C$. When $S$ is invertible, $U^\dagger D^{-1} U=S^{-1}$. In particular, if $B,C$ vanish at a base point, the first derivative of the effective operator $S$ agrees with that of $A$. Its second derivative can remember all the unobserved states.

For a complex matrix $D$ take an orthonormal eigenbasis $v_i$ of $D^\dagger D$ with nonnegative eigenvalues $s_i^2$. For $s_i>0$ the vectors $Dv_i/s_i$ are orthonormal. Completing them gives $D=U_s\Sigma V_s^\dagger$ with $\Sigma$ rectangular diagonal. The $s_i$ in decreasing order are the singular values. On an $r$-dimensional subspace of the domain there is a unit vector orthogonal to the first $r-1$ right singular vectors. Its image has norm at most $s_r$. Choosing precisely the span of the first $r$ attains this bound for the minimum. Thus
\[
             s_r(D)=\max_{\dim W=r}\ \min_{\substack{v\in W\\\norm v=1}}\norm{Dv}.
\]
This proves $|s_r(D+E)-s_r(D)|\leq\normop E$ without a differentiability assumption at a degeneracy. For square invertible $D$ the smallest singular value is $1/\normop{D^{-1}}$.

The $r$th exterior power acts on alternating products by sending each factor to its image. In the increasing-index basis of exterior products the entries of $\Lambda^r D$ are its order-$r$ minors, by the alternating expansion. A unitary matrix acts unitarily on this basis since inner products of exterior products are determinants of the matrix of pairwise inner products. Applying the singular value decomposition now gives
\[
                      \normop{\Lambda^r D}=s_1\cdots s_r .
\]
When $D$ is a generator, its infinitesimal action on a product is the \emph{sum} of its actions on the separate factors. Hence the weights in \sect{s:branching} add, whereas the singular values in the minor estimate multiply.

\section{Following a projection}
\index{polar decomposition}\index{projection!analytic family}

On the nonsingular square matrices the polar decomposition is
\[
             D=V|D|,\qquad |D|=(D^\dagger D)^{1/2},\qquad
             V=U_s V_s^\dagger .
\]
The positive square root is unique by the spectral theorem. In \eqref{eq:H} the square $H^2$ equals $Z^\dagger Z$. It follows that $Z=J\sgn(H)|Z|$. To see the analytic dependence of a spectral subspace, suppose $A(p)$ is Hermitian for real $p$ and a contour $\gamma$ surrounds a group of eigenvalues without meeting the spectrum. In a neighbourhood of this momentum the projection onto the group is
\[
                 P(p)=\frac{1}{2\pi\ii}
                      \int_\gamma (zI-A(p))^{-1}\,\dd z .
\]
Diagonalisation and the integral of a simple pole prove the formula. When the entries of $A$ are analytic, the inverse in the integrand stays analytic for small complex displacements. The formula can then be differentiated under the integral. The same proof with a scalar analytic weight in the integrand gives that function of the selected eigenvalues. In particular it provides the inverse square roots of positive Gram matrices.

If $X_0$ is an orthonormal basis for $\im P(p_0)$, written as a matrix of columns, an analytic orthonormal frame on a real neighbourhood of $p_0$ is
\begin{equation}\label{eq:localframe}
             X(p)=P(p)X_0
                      [X_0^\dagger P(p) X_0]^{-1/2}.
\end{equation}
The Gram matrix starts at the identity. Multiplying out gives $X^\dagger X=I$ and $XX^\dagger=P$ there. It is the extension of such a basis around the whole torus that can fail.

\subsection{Two properties of the integral}

The quantity $\nu(P)$ in \eqref{eq:chern} adds under direct sums because the trace adds. It is invariant under smooth deformations, by the closed-form calculation of \sect{s:winding} on a cylinder. In particular it vanishes on a projection with a global smooth orthonormal frame $X$. To verify the last assertion directly, enlarge the ambient space and follow the columns
\[
                  X_t=\binom{\cos t\,X}{\sin t\,I},
                              \qquad 0\leq t\leq\pi/2.
\]
They remain orthonormal and end at a constant frame. Thus the same vanishing holds whenever the image becomes globally trivial after adding a fixed vector space. This is the precise form of stable triviality needed below.
\index{stable triviality}

\section{Why rational projections have zero winding}\label{s:syz}
\index{projection!rational obstruction}\index{syzygy}

\begin{proposition}\label{prop:rational}
Let $P(k)$ be a real analytic orthogonal projection on the four-torus. If its entries on any nonempty open set are rational functions of $z_\mu=\exp(\ii k_\mu)$, then $\nu(P)=0$.
\end{proposition}

The idea is to turn polynomial columns spanning the image into a finite list of free spaces by keeping track of their relations, then relations among those relations. This use of polynomial generators in band topology is developed in \cite{dr,read}. We include the algebra needed for this particular assertion.

\subsection{Removing denominators on the torus}

Write a scalar entry as $f/g$ with $f,g$ coprime complex polynomials, clearing negative powers first. The identity $gP_{ij}=f$ holds everywhere on the real torus by analytic continuation. At any torus point it extends holomorphically to a small complex neighbourhood in the $z$ coordinates, since each phase admits a local logarithm. A power series identity on a real open box gives the corresponding complex identity by equality of its derivatives.

Suppose $g$ vanishes at a torus point. Take local affine coordinates $(y,t)$ with origin there such that $g(0,t)$ is not identically zero. This is possible by choosing a line on which the first nonzero homogeneous part is nonzero. On a sufficiently small circle in $t$ enclosing zero, $g(0,t)$ does not vanish. For all small $y$ the number of roots inside is unchanged, since the argument change of the boundary values is unchanged. At each such root $f$ also vanishes by the holomorphic identity.

Over the rational function field in $y$ the two polynomials in $t$ are coprime. Indeed a common factor of positive $t$-degree could be cleared of denominators and made primitive by removing the common factors of its coefficients. Primitive products stay primitive, as is seen by reducing modulo each prime in the coefficient ring. This is Gauss' lemma, applied successively in the variables. Euclidean division over that field and clearing denominators would therefore give
\[
                         A f+B g=q(y)\ne0
\]
for polynomials $A,B$ and a nonzero polynomial $q$. At the common roots $q$ vanishes for all small $y$, a contradiction. Taking a common denominator over the entries now writes $P=F/q_0$ with $F$ a polynomial matrix and $q_0$ nowhere zero on the torus.

\subsection{A finite calculation with relations}

Let $R=\C[z_1,\ldots,z_d]$. A list of polynomial columns generates a module, the set of all polynomial combinations of the columns. The relations form another module, the kernel of the map from the formal list of coefficients. We explain why the procedure of taking kernels can be arranged to stop with an independent list.

Order monomials with a basis index by total degree, then lexicographically, then by basis index. The order has no infinite strictly descending sequence and is compatible with multiplication by a fixed monomial. For any submodule of $R^n$ choose columns whose leading monomials generate all its leading monomials by divisibility, with the same basis index. A finite list suffices. Indeed an infinite list of exponent vectors would contain an earlier vector bounded coordinatewise by a later one. To see this, pass to an infinite nondecreasing subsequence in the first coordinate, then in each successive coordinate. In a single coordinate either a value occurs infinitely often or an increasing subsequence exists. This proves finiteness of the minimal exponents for each index. Normalise the columns to leading coefficient one. Cancelling a divisible leading term strictly decreases the order and therefore expresses every column of the submodule in the chosen list.

Let $g_i$ be these generators, with leading monomials $m_i e_{a_i}$. Order the list within each $a_i$ by increasing exponent of $z_d$ in $m_i$. Order terms $u e_i$ in the relation space by the leading monomial of $u g_i$, with ties decided by the larger list index. This again has the two required order properties. For $i<j$ with $a_i=a_j$ let $m$ be the least common multiple of $m_i,m_j$. The two leading terms in
\[
                         (m/m_j)g_j-(m/m_i)g_i
\]
cancel. Reduce the remainder by the chosen list. The resulting relation has leading monomial $(m/m_j)e_j$. It contains no $z_d$ in that monomial. Every relation has a leading monomial divisible by one of these. Indeed its largest image term must cancel with another contribution to the same term with a smaller list index. The displayed pair then supplies the divisor.

These relations consequently generate the entire kernel by the same decreasing reduction. Their leading monomials avoid one variable. At the next step order by the exponent of $z_{d-1}$, using the induced term order for reductions. The new leading monomials avoid both variables. Continuing leaves only constant leading monomials. Keeping one generator for each distinct leading basis index gives an independent list because no largest image term can cancel. This proves the required finite free resolution, a version of the Hilbert syzygy argument.

\subsection{Returning to the physical torus}

Apply this construction to the module generated by the columns of $F$. Allow denominators which are powers of $q_0$ at each step. The sequence remains exact, since a relation among fractions can first be multiplied by a common denominator. The final image is now the image of the projection $P$ over that ring. The polynomial identity $F^2=q_0 F$ holds identically by continuation, so the projection splits the ambient free space into image and kernel.

Each surjection in the resolution onto this image splits. Project the ambient basis to the image and choose a preimage of each projected basis vector, extending linearly and restricting to the image. This gives a right inverse. The new kernel is again a direct summand of a free space. Repeat the argument up the finite sequence. Substitution of torus phases preserves all these splitting identities. After substitution the spaces and maps are smooth because $q_0$ never vanishes there. The direct sums of the free spaces in alternate places of the sequence therefore identify the image plus a fixed vector space with a fixed vector space. To see the cancellation, write each free term as its outgoing image plus the next kernel and group the even and odd terms separately. Orthonormalise the resulting global basis by its positive Gram matrix. The preceding deformation by $X_t$ proves $\nu(P)=0$, completing Proposition~\ref{prop:rational}.

\subsection{The cost of demanding an exact projection}

The distinction admits a sharp bound. For the analytic $\widehat P$ of \sect{s:winding} and \emph{every} real analytic orthogonal projection $Q$ rational in the cell phases,
\[
                 \max_k\normop{\widehat P(k)-Q(k)}=1 .
\]
The norm cannot exceed one since the expectation of the difference on a unit vector lies between $-1$ and one. If it were everywhere smaller, $Q$ would be injective on the image of $\widehat P$ and conversely. The ranks would agree. For $0\le t\le1$ the map
\[
                   A_t=(1-t)I+tQ
\]
remains injective on that image, by taking its inner product with the input vector. Apply $A_t$ to a local frame $X$ for $\widehat P$. With $Y=A_tX$ the projection $Y(Y^\dagger Y)^{-1}Y^\dagger$ is independent of the chosen frame. These projections fit together to give a smooth deformation from $\widehat P$ to $Q$. Their winding would agree, contrary to Proposition~\ref{prop:rational}.

The finite strip illustrates how to come closer. The rational Hermitian matrix $(I+e_N(H))/2$ differs from $\widehat P$ by at most $(8/11)^N$ in operator norm. It also fails the projection identity by at most this much, since for each eigenvalue $a\in[0,1]$ we have $a(1-a)\le\min(a,1-a)$. Projecting exactly onto its eigenvalues above one half returns $\widehat P$ itself and loses rationality.
\chapter{Geometry of the Free Resolvent}\label{app:free}

The free symbol $D(p)$ of \eqref{eq:freeD} is a $192$ by $192$ matrix on the momentum torus. Two assertions require more than a Taylor expansion at zero. The first is a uniform gap for $D-I$. The second rules out a compensating pair of extra zeros after the nonlinear operation of taking a matrix sign. We give the details separately, since a signed topological count would leave the second question open.

\section{A cell that can be reconstructed with integers}\label{s:cellint}

Store an incentre as the integer vector $u=6c$ and a normal as $v=2n$. Start with $u=(5,1,1,1)$. From the twenty-four choices for $v$ retain those with
\[
                          v\cdot u\equiv-2\pmod{12}.
\]
This says the distance to the next mirror in that signed direction is $1/6$. There are exactly five such $v$ in the starting chamber. Congruence of chambers carries the test to every other centre. The neighbours are $u+v$. Write $u=6t+r$ with $0\leq r_i<6$. The pair $(r,\sum_i t_i\bmod 2)$ identifies the translation class. Keep one representative for each new pair and repeat from it until no more occur. There are forty-eight by the volume argument. Among the five candidate normals at a centre the central one has nonzero inner product with all the others.

The real part $A(p)=(D(p)+D(p)^\dagger)/2$ is the scalar weighted Laplacian with four identical spin copies. A change of basis by phases at representative centres changes a neighbour factor $\exp(\ii p\cdot v/6)$ into $\exp(\ii p\cdot\ell)$, where $\ell=(u+v-u')/6$ and $u'$ represents the target. At $p=0$ and $p=\pi(e_1+e_2)$ the scalar matrices are integral. The other two nonconstant characters are related by permutations. With $x$ the polynomial variable, the two characteristic polynomials on the forty-eight centres are
\begin{align*}
 P_0(x)={}&x(x-12)(x-8)^9(x-6)^8(x-4)^9\\
           &\quad{}\times(x^2-12x+24)^{10},\\
 P_1(x)={}&(x-10)^4(x-8)^{14}(x-4)^{14}(x-2)^4\\
           &\quad{}\times(x^2-16x+56)^3(x^2-8x+8)^3 .
\end{align*}
One exact way to verify the factorizations is to start with $b_0=1$ and form $b_k=-\sum_{j=1}^k b_{k-j}\tr A^j/k$ up to $48$ using the scalar matrix. This recurrence follows by a logarithmic derivative of $\det(I-tA)$. The coefficients in descending order are $b_k$. The calculation in \texttt{gap.py} uses a direct integer characteristic polynomial. The two numbers we need are the gap $6-2\sqrt3$ above the constants at zero and the minimum $4-2\sqrt2>1$ at the alternating point.
\index{spectral gap!chamber operator}

\section{The neighbourhood of the crossing}\label{s:gapball}

\begin{theorem}\label{thm:gap}
For real $p$ one has $\sigma_{\min}(D(p)-I)>3/8$. In the full range $0\leq M\leq1$ a zero of $D(p)-MI$ occurs only at $M=0$ and the zero momentum class.
\end{theorem}

Let $U$ insert the constant spinor with factor $1/\sqrt{48}$, $P=UU^\dagger$ and $r=|p|$. We first prove the crossing assertion for $r\leq4/5$. An entrywise bound on a phase difference gives the scalar row sum estimate
\[
 \sum_d w_{cd}|n_{cd}\cdot p|/3
      \leq\frac{\sqrt6}{3}
          \left(\sum_d w_{cd}(n_{cd}\cdot p)^2\right)^{1/2}
      \leq\sqrt2\,r .
\]
The column estimate agrees. The complementary block of $D(p)-MI$ therefore has Hermitian part greater than $2I/5$, since $6-2\sqrt3-1-4\sqrt2/5>2/5$. Its inverse has norm at most $5/2$.

Write $D(p)=D(0)+D'(p)+E(p)$ with $D'$ linear. The exact first-order row on a constant spinor is $\ii\Gamma((I+2n_*n_*^\trans)p)/3$ before division by $\sqrt{48}$. Its mean square over the chambers is $r^2/3$, since the square of the matrix in parentheses is $I+8n_*n_*^\trans$ and the average of $n_*n_*^\trans$ is $I/4$. Subtract the squared mean $r^2/4$ to obtain
\[
   U^\dagger D'U=\tfrac{\ii}{2}\Gamma(p),\qquad
                  \normop{(I-P)D'U}=r/\sqrt{12}.
\]

Here is a bound that retains the factor gained by averaging. Put $B_{cd}=w_{cd}(I-\Gamma(n_{cd}))\geq0$ and $a_{cd}=(n_{cd}\cdot p)^2/18$. The phase remainder $z_{cd}$ has absolute value at most $a_{cd}$ by the integral Taylor formula. At any centre
\[
         M_c=\sum_d a_{cd}B_{cd}\leq r^2I/3,\qquad
         \frac1{48}\sum_c M_c=r^2 I/12 .
\]
The first bound uses $I-\Gamma(n)\leq2I$ and \eqref{eq:balance}. In the average the spin contributions cancel on reversed links. For spinors $u,v$, Cauchy--Schwarz after factoring the square roots of $B_{cd}$ gives
\[
  \left|u^\dagger\sum_d z_{cd} B_{cd}v\right|^2
                      \leq(u^\dagger M_c u)(v^\dagger M_c v).
\]
Average the unsquared bound to estimate the constant block. For the output norm maximise over unit $u$ at each site before averaging the squared bound. This yields
\[
                \normop{U^\dagger E U}\leq r^2/12,\qquad
                \normop{EU}\leq r^2/6 .
\]
The adjoint estimates agree by $\Gamma_5$-Hermiticity. Thus eliminating the complement changes $-MI+\ii\Gamma(p)/2$ by at most
\[
              r^2\left[\frac1{12}+\frac52
                          \left(\frac1{\sqrt{12}}+\frac r6\right)^2\right]
                    <0.54r^2
                  \qquad(0<r\leq4/5).
\]
This is smaller than $r/2$, a lower bound on the leading smallest singular value. At $r=0$ the blocks decouple. This proves the claimed exclusion in the ball.

\section{Covering the rest of the torus}\label{s:gapcertificate}
\index{numerical certificate!free spectrum}

Choose a shortest momentum representative, so $|p_i|\leq\pi$ by the axial periods. Use the point group to maximise the first coordinate, then make the others nonnegative and decreasing. A half-sum of the four coordinates is a component in the orbit of the first axis. Thus it cannot exceed $p_1$ and we need only
\[
           0\leq p_4\leq p_3\leq p_2,\qquad
                   p_2+p_3+p_4\leq p_1\leq\pi .
\]
The singular values have this symmetry because a reflection of the graph is accompanied by a unitary spin change, given up to phase by $\Gamma_5\Gamma(n)$ for a mirror normal $n$. Conjugation by this matrix implements the reflected Clifford vector. Changing momentum representative is likewise a unitary change on cell components.

For all $p,q$,
\begin{equation}\label{eq:LipD}
                         \normop{D(p)-D(q)}\leq 2|p-q| .
\end{equation}
Use $|n_{cd}\cdot(p-q)|/3$ to majorise each phase difference and factor $B_{cd}$ on the two ends of a bond. Cauchy--Schwarz over directed bonds gives a first squared factor bounded by $6\norm u^2$, since $\sum_d B_{cd}=6I$. The second is bounded by $6|p-q|^2\norm v^2/9$ by the second moment in \eqref{eq:balance}. Column reversal does not affect that bound. The product gives \eqref{eq:LipD}.

Divide $[0,\pi]^4$ into boxes of side $\pi/N$ and index the intervals from zero. A box indexed by $k$ has centre $\pi s/(2N)$, $s_i=2k_i+1$ and Euclidean radius $\pi/N$. Retain $k_1\geq k_2\geq k_3\geq k_4$ with $k_2+k_3+k_4\leq k_1+1$. These closed boxes cover the stated region. At $N=12$ test $M=1$ on every retained box. For the interpolation in $M$ test the same centres at $M=0$ if $s^\trans s\geq120$. For the others divide each edge in two and keep the children obeying the index conditions. Omit a child if
\[
                   \frac{355}{113}\frac{\sqrt{s^\trans s}+2}{48}
                         \leq\frac45 .
\]
It then lies inside the analytic ball. Test the rest at both endpoints. The table gives conservative lower bounds $K_M$ for the squared smallest singular values of the \emph{rounded centre matrices} defined next.

\begin{table}[htbp]\centering
\caption{Coverage and rational lower bounds. The row at $N=24$ concerns only the children required for interpolation.}
\label{tab:gap}
\begin{smalltable}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$N$ & $M$ & Centres & $K_M$ & Verified bound above\\
\midrule
12&0&402&$9/25$&0.3644\\
12&1&428&$9/10$&0.9046\\
24&0&173&$3/32$&0.0982\\
24&1&173&$9/10$&0.9046\\
\bottomrule
\end{tabular}
\end{smalltable}
\end{table}

\subsection{Integer verification}

Use $355/113$ in place of $\pi$ and evaluate the Taylor sum for $\exp(\ii t)$ through degree twenty-two with rational arithmetic, where $t=(355/113)(v\cdot s)/(12N)$. Round the two components to multiples of $2^{-18}$. The error in $\pi$ is less than $1/3000000$, for example by the alternating series for $16\arctan(1/5)-4\arctan(1/239)$. Since $|t|<2.1$, the phase error is at most
\[
                 10^{-6}+\frac{2.1^{23}}{23!}+2^{-18}.
\]
An integral remainder along the real axis bounds the Taylor tail. The same bond factorisation as above multiplies the maximum phase error by at most six. We use the looser operator error $10^{-3}$.

Let $s_0=2^{19}$. Twice each unphased hopping block has Gaussian integer entries in our Clifford basis. The rounded $D-MI$ multiplied by $s_0$ is thus a matrix $A$ of Gaussian integers. We need a second Gaussian integer matrix $C$ for which $R=A^\dagger A-C C^\dagger$ obeys
\begin{equation}\label{eq:dominance}
 R_{ii}-\sum_{j\ne i}(|\re R_{ij}|+|\imag R_{ij}|)
                                      >s_0^2 K_M \quad\text{for every }i .
\end{equation}
The inequality implies $R>s_0^2 K_M I$ by bounding each off-diagonal pair in its quadratic form with $2|z_i z_j|\leq|z_i|^2+|z_j|^2$. Since $CC^\dagger\ge0$ this proves the required bound.

For reproducibility the rule proposing $C$ is to take the lower Cholesky factor of $A^\dagger A/s_0^2-(K_M+0.006)I$, multiply by $s_0$ and round both components. The numerical factorisation is used only to propose the witness. The finite inequalities \eqref{eq:dominance} are checked by integer additions and products. In \texttt{gap.py} the option \texttt{--integer} performs even the inner products directly in signed integer arithmetic. The entry bound $8s_0$ checked on both matrices gives the conservative bound $8(192\cdot8s_0)^2<2^{63}$ for the sums of absolute components in a residual row. Comparisons with rational thresholds use unbounded integers. The last column of Table~\ref{tab:gap} rounds down the smallest verified left side divided by $s_0^2$ in each set.

\subsection{Why the finite test covers a continuum}

At a fixed rounded centre and for a unit vector $u$ the squared norm of $(\widetilde D-MI)u$ differs from interpolation of its two endpoint values by exactly $-M(1-M)$. It is at least
\[
          (1-M)K_0+M K_1-M(1-M)
                  \ \geq\ K_0-\tfrac14(K_0+1-K_1)^2 .
\]
For each value of $N$ in the table the square root of the final bound exceeds $2\pi/N+10^{-3}$. This covers the full box by \eqref{eq:LipD} and the rounding error. The omitted children were treated analytically. At $M=1$ alone all coarse centres were tested, giving everywhere
\[
     \sigma_{\min}(D-I)\geq\sqrt{9/10}-2\pi/12-10^{-3}>3/8.
\]
Together with the ball calculation this proves Theorem~\ref{thm:gap}. The strict estimate refers to the free, translation-invariant symbol. It provides no uniform bound for arbitrary link backgrounds.

\section{How to exclude an additional pole}\label{s:linelemma}
\index{endpoint covariance!pole exclusion}

In the notation of \chapterref{ch:edge}, put $J=\Gamma_5$ and use
\[
 \begin{gathered}
  Z=(D-I)(D+I)^{-1},\qquad H=JZ,\\
  d=\tfrac12(I+J\sgn H),\quad
  S_m=[mI+(1-m)d]^{-1}(I-d)
 \end{gathered}
\]
for a single chamber species and $0<m\leq1$. The uniform gap makes the entries of $d$ real analytic in $p$. Indeed positive and negative spectral parts can be enclosed by disjoint contours at each real momentum. Small complex changes of momentum preserve invertibility on them, and finitely many neighbourhoods cover the compact torus. By the same argument $S_m$ is real analytic for each $m>0$ and its Fourier coefficients decrease exponentially. We use both $\normop{mS_m}\leq1$ and the positive two-step translations proved in \sect{s:freeOS}.

\begin{lemma}\label{lem:line}
If $d(p)$ is singular and $\exp(2\ii n\cdot p)\ne1$ for a short normal $n$, then $d$ is singular on the full line $p+\R n$.
\end{lemma}
\begin{proof}
Use a temporal cell of height two. The sublattice $(L\cap n^\perp)\oplus2\Z n$ has index two in $L$, since $n\cdot L=\Z$. Its cell has representatives in the slab $0<n\cdot x<2$. No centre lies on either boundary. Use $k$ for transverse momentum and $\theta=2n\cdot p$ for the temporal angle. In this description the covariance folds together $p$ and $p+\pi n$, both on the same line. This is a unitary change of Fourier basis, obtained by resolving the two cosets into their sum and difference with the appropriate phase.

Let $S_{m,r}(k)$ be the coefficient at signed slab separation $r$ in that basis. For $r\geq0$ the reflected two-point function of a field in the initial slab and a second translated by $2rn$ is the coefficient at separation $r+1$, up to transpose and fixed unitary factors. Indeed the reflection of a centre $x_i$ has the form $x_{i'}-2n+\ell_i$ with transverse lattice translation $\ell_i$. The factors permute the centres, multiply by transverse phases and apply the spin reflection of \eqref{eq:OSspin}. They do not depend on $r$. Thus by \eqref{eq:moments} the reflected ordering gives a positive matrix-valued measure $\mu_k$ on $[0,1]$ with moments of order $r$ equal to these reflected matrices. One may first take transverse wave packets and then narrow them about $k$. Each moment converges by continuity, and the total masses are bounded by the zeroth moments. Compactness gives a limiting measure.

For $\theta\ne0$ modulo $2\pi$ put $b(\theta)=\min_{0\leq t\leq1}|1-t\ee^{\ii\theta}|>0$. Summing the positive-separation moments gives the scalar kernel $\ee^{\ii\theta}/(1-t\ee^{\ii\theta})$ against this measure, up to the Fourier sign. For a positive matrix measure the norm of the integral is bounded by the supremum of the scalar multiplier times the norm of the total mass. This follows by Cauchy--Schwarz on the associated positive form, first on simple functions. Equivalently one can damp the series geometrically and then remove the damping. Negative separations have the same bound by $J$-Hermiticity. The full folded covariance obeys
\begin{equation}\label{eq:anglebound}
 \normop{S_m(k,\theta)}\leq
    \normop{S_{m,0}(k)}+2\normop{S_{m,1}(k)}/b(\theta) .
\end{equation}

If the line were not identically singular, its zero set would have one-dimensional measure zero by analyticity. Folding adds only a translate of that set. Thus $m S_m(k,\theta)$ would converge to zero almost everywhere and be bounded in norm by one. Integration in $\theta$ gives $mS_{m,0},m S_{m,1}\to0$. Multiplying \eqref{eq:anglebound} by $m$ forces convergence to zero at the proposed singular point too. But there the original matrix $m S_m$ acts as the identity on the kernel of $d$, contradicting the bound after the unitary folding.
\end{proof}

\begin{proposition}\label{prop:onepole}
The only real singularity of $d$ for one species is the constant spinor at the zero momentum class.
\end{proposition}
\begin{proof}
Call a short normal active if $\exp(2\ii n\cdot p)\ne1$. If $n$ is active, take any short $u$ with $n\cdot u=1/2$. Then $u-n$ is also short. At least one of $u,u-n$ must be active since their phases differ by that of $n$. Thus the active span contains $u$. For $n=e_1$ the eight partners with first coordinate $1/2$ span all of $\R^4$. This works for every $n$ by the point symmetry. At a singular point with an active normal choose four independent active directions. They remain active in a neighbourhood. Applying Lemma~\ref{lem:line} successively in these directions would give an open set of zeros. The determinant would vanish identically.

When no normal is active, $p\in\pi L$ since the $2n$ generate $2L^*$. There are four classes modulo $2\pi L^*$. At any nonconstant one the smallest scalar eigenvalue is $4-2\sqrt2>1$ by \sect{s:cellint}. At zero the restriction to the complement of the constants has real part at least $6-2\sqrt3>1$. These spaces reduce the operator. On any such block
\[
       \re Z=(I+D)^{-\dagger}(D^\dagger D-I)(I+D)^{-1}>0 ,
\]
where the real part means the Hermitian part. Its unitary polar factor $V=J\sgn H$ cannot have eigenvalue $-1$. Indeed $Z=V|Z|$ and $Vv=-v$ would imply $v^\dagger Zv=-v^\dagger |Z|v<0$. This excludes every nonconstant class and also rules out an identically vanishing determinant. On the constant block at zero $D=0$, $V=-I$ and $d=0$ as required.
\end{proof}

\subsection{How many clocks are needed?}

One can dispense with the eight oblique clocks in this proof. With just the four coordinate tests, any active coordinate of a singular point can be changed arbitrarily by Lemma~\ref{lem:line}. Each other active coordinate stays active until we change it. By setting the active coordinates successively to zero or $\pi$ we can reach a nonconstant member of $\pi\Z^4$ modulo $2\pi L^*$. Indeed the only constant patterns are all zero and all one, and changing a single bit interchanges neither of these with the other.

Up to permutation and complement there is just one extra point to check, $\pi e_1$. The scalar bound alone fails here. Use \eqref{eq:dominance} at $M=0$, $K_M=2$ with cell phases $(-1)^{\ell_1}$, so there is no rounding of phases. The least left side divided by $s_0^2$ is
\[
                        \frac{275509157451}{137438953472}>2
\]
for the rounded factor in \texttt{single\_axis} of \texttt{gap.py}. Thus $D^\dagger D>I$ and the same polar argument applies. The four axial tests suffice when supplemented by this one check.

\section{Singularities of interacting correlations}\label{s:subtori}

We prove Theorem~\ref{thm:subtori}. The argument no longer requires a Gaussian covariance or a mass regulator. The four axial contractions of Theorem~\ref{thm:surface} and the local bounds of \apx{app:measure} will suffice.

Choose a coordinate as time. Write $j\in\Z$ for cell separation along it and $x\in\Z^3$ for transverse separation. At sufficiently large positive $j$, the correlation is of the form
\[
                        (u,T^{j-j_0}U_x v)_+ .
\]
Indeed translate the earlier field strictly into the negative half and reflect it to define $u$. Translate the later one into the positive half at separation $j_0$ to define $v$. The translations $U_x$ parallel to the mirror are unitary and commute with $T$. For negative $j$ exchange the fields with the parity sign. The finitely many intermediate coefficients are bounded uniformly in $x$ by \eqref{eq:chess}.

At temporal angle $\theta\ne0$ the sum of the positive tail is given by
\[
          \ee^{\ii j_0\theta}(u,(I-\ee^{\ii\theta}T)^{-1}U_x v)_+ ,
\]
using one Fourier sign convention. A geometric damping justifies this identity on distributions by taking the limit away from zero. The other tail has the opposite angle. Since the spectrum is in $[0,1]$, the partial transform $f_x(\theta)$ is holomorphic near every compact subinterval of $(0,2\pi)$, uniformly bounded there for all $x$. The same holds for any fixed number of derivatives on smaller neighbourhoods.

First take a point with all angles nonzero. Multiply the full transform by a product of four smooth cutoffs avoiding zero in their respective variables. Its Fourier coefficients decrease faster than any power of the largest index. To see this, choose the direction of that index as time, integrate by parts arbitrarily often in the time angle, and convolve in the other indices with the absolutely summable coefficients of the three remaining cutoffs. The resulting Fourier series and all its derivatives converge uniformly. This proves smoothness there.

Now fix a transverse momentum $k'$ and suppose the correlation is smooth near $(\theta_0,k')$ for one nonzero $\theta_0$. Multiply by a transverse cutoff $\chi$ supported in that neighbourhood's transverse section and equal to one near $k'$. The resulting coefficients
\[
                 g_x(\theta)=\sum_y\widehat\chi(x-y) f_y(\theta)
\]
retain the uniform complex bounds. On a real interval about $\theta_0$ they decrease faster than every power of $|x|$, by transverse integration by parts. We show that this decay propagates.

On a complex disc of radius $4a$ centred on the interval, let $B$ bound all $g_x$ and let $b_x$ be the supremum on the central real segment of half-length $a/2$. Interpolate there at $N+1$ equally spaced nodes. On the disc of radius $a$ the resulting estimate is
\[
                  |g_x|\leq (3\mathrm e)^N b_x+
                         \tfrac43 B(3/7)^{N+1} .
\]
For node $j$ the Lagrange denominator has magnitude $(a/N)^N j!(N-j)!$. Each numerator factor has modulus at most $3a/2$. Summing these bounds and using $N!\geq(N/\mathrm e)^N$ gives the first term. The contour remainder follows by applying the residue formula to $g_x(w)/[(w-z)\prod_j(w-z_j)]$ on the outer circle and multiplying by $\prod_j(z-z_j)$. Each node distance on the contour is at least $7a/2$.

For any desired power take $N$ a sufficiently large multiple of $\log(2+|x|)$ rounded up. The first term still decays rapidly and the second attains that power. Overlapping discs propagate this conclusion along any compact subinterval of $(0,2\pi)$, with derivatives controlled by Cauchy's formula. Fourier inversion gives smoothness at the same $k'$ for every nonzero angle.

Consequently a singularity at one such angle forces the whole coordinate circle into the singular support, including zero by closedness. Repeat for each nonzero component of a singular point. The resulting coordinate subtorus is proper by the first step, and there are only finitely many choices. This proves the theorem.

\subsection{An extended set and a way to remove it}

Take a four-dimensional cubic lattice. On each slice at fixed fourth coordinate put an independent centred Gaussian field with the massless nearest-neighbour covariance. In momentum variables this gives
\[
                        \frac{1}{\sum_{j=1}^3(2-2\cos k_j)} .
\]
The singularity is locally integrable in the three displayed variables. The fourth angle is completely free, giving an entire singular circle. Positivity on the three axes of a slice follows by the calculation of \sect{s:scalarpos}, first with a positive squared mass and then by convergence of the covariance integrals. In the fourth direction the open halves are independent. Summing four independent copies with different slice directions restores permutation symmetry and gives four circles. This example tests what follows from the four positive translations alone.

For a sharper conclusion return to the translation lattice $N=2H$ of the labelled theory and use momentum $p$ modulo $\pi L$. Suppose the same state admits positive translations also in a frame of orthogonal half-sign vectors $u_j$. Then the only possible singular support is the origin of this torus.

Indeed, $2\Z^4$ has index two in $N$, as does the lattice generated by the $2u_j$. In either frame split the coefficients into the two cosets, translating one of the local tests for the second coset. The sum and difference with the appropriate phase recover the two lifted transforms. This invertible smooth change of basis means that a projected momentum is singular for some coset exactly when one of its two lifts is singular.

If a singular point had a nonzero axial angle, the whole axial circle would be singular for one coset by the theorem. On its two lifts each half-sign angle $2u_j\cdot p$ varies with nonzero slope. Away from finitely many points all four angles on both lifts are nonzero, contradicting smoothness in that frame. Hence $p\in\pi\Z^4$. The odd-sum class has all four half-sign angles equal to $\pi$ modulo $2\pi$ and is excluded too. The hypothesis concerning the same state is discussed in \sect{s:boxes}.
\chapter{Bounds for the Quantum Measure}\label{app:measure}

This appendix proves Theorem~\ref{thm:surface}. A lower estimate on a partition function must survive division into a local correlation. The natural price of the first estimate is exponential in the volume. Our task in the last step will be to pay that price only near a measurement.

\section{A polynomial outside its interval}\label{s:poly}
\index{polynomial extrapolation}\index{reflection positivity!vertex estimate}

Write $V=M^4$ for the four-volume. For the moment let $\calI$ be any of the unnormalised reflected functionals of \chapterref{ch:surface}. If $f$ is a bounded real function on the radius interval with $|f|\leq1$, then for every subset $S$ of original vertices
\begin{equation}\label{eq:vertices}
               \left|\calI\left(\prod_{x\in S} f(r_x)\right)\right|
                      \leq\calI(1).
\end{equation}
This inequality might look like the elementary bound for an integral with a probability measure. Such an argument would assume a sign that we have not proved.

Take the largest modulus over all subsets and select a maximiser of smallest size. If nonempty, use a coordinate mirror through a selected vertex, with the opposite cut. Write the product as $f_0(\Theta F)G$ with all factors on the two cuts in $f_0$. Reflected Cauchy--Schwarz gives
\[
  |\calI(f_0(\Theta F)G)|^2
  \leq\calI(f_0^2(\Theta F)F)\calI((\Theta G)G)
  \leq\calI((\Theta F)F)\calI((\Theta G)G).
\]
The second inequality inserts $\sqrt{1-f_0^2}$ on the cut. For a positive maximum both copied subsets must also maximise, while their total size is strictly smaller than twice the original size. The contradiction proves \eqref{eq:vertices}, the zero maximum being trivial.

Before integrating the radii, the partition integral of \eqref{eq:surfaceI} is a polynomial in each $r_x$. We give a degree count with a small saving from chirality. At a chamber the attachment uses $P_+\psi$ and $\bar\psi P_-$, with $2\cdot2\cdot3\cdot16=192$ generators. Each factor $\ell_c$ costs one such generator and has degree one in a given radius. The other hand occurs in $S_Y$ through $F_c\chi$ and its barred version. Varying radius $r_i$ introduces only the family combination $b_i^\trans\chi$, by \eqref{eq:Fr}. Use a family basis with this as one direction for the count at that vertex. There are at most $2\cdot2\cdot16=64$ independent generators in these combinations. Each power of the chosen radius in the pairing uses one. The spin insertions and $D_W$ are independent of radii. Since $24V$ chambers with four original corners are distributed transitively over $V/2$ vertices, the separate degree obeys
\begin{equation}\label{eq:raddeg}
                       d\leq 192(192+64)=49152 .
\end{equation}
It suffices to do the change of family basis separately for the estimate at each vertex. Even the count using every barred and unbarred variable would give a bound independent of volume.

Let $P_j$ now denote the degree-$j$ Legendre polynomial normalised by $P_j(1)=1$. With $s=(2r-a-b)/(b-a)$ and $s_0=-(a+b)/(b-a)$ put
\[
             k_d(r)=\sum_{j=0}^d(2j+1)P_j(s_0)P_j(s),\qquad
             C_d=\sup_{a\leq r\leq b}|k_d(r)| .
\]
Orthogonality gives $\int_a^b k_d(r)p(r)\,\dd r/(b-a)=p(0)$ for every polynomial of degree at most $d$. For completeness use Rodrigues' formula
\[
       P_j(s)=\frac{1}{2^j j!}\frac{\dd^j}{\dd s^j}(s^2-1)^j .
\]
The zeros at the endpoints allow $j$ integrations by parts, proving orthogonality to lower powers. The leading coefficient is $(2j)!/[2^j(j!)^2]$. Integrating against $P_j$ itself and using $\int_{-1}^1(1-s^2)^j\dd s=2^{2j+1}(j!)^2/(2j+1)!$ gives squared norm $2/(2j+1)$, as needed. The last integral follows by one integration by parts and induction starting at two.

For example, on $[1,2]$ evaluation at zero for a linear polynomial uses $k_1=1-9s$. Large degrees can make the supremum enormous. The calculation is an existence estimate, and requires only its finiteness. Apply \eqref{eq:vertices} to $k_d/C_d$ and use polynomial evaluation in every variable. If $Z_M^{(0)}$ denotes formal substitution of zero for every radius, then
\begin{equation}\label{eq:evalzero}
                        |Z_M^{(0)}|\leq C_d^{V/2} Z_M .
\end{equation}
No configuration of the physical integration domain has a vanishing radius.

\section{A detached surface with spin}\label{s:detached}
\index{spin insertion!detached surface}

At zero radii $F_c=L_r=0$, so \eqref{eq:surfaceI} gives
\[
            Z_M^{(0)}=(\det E)\,Z_M^\circ,\qquad
 Z_M^\circ=\int\dd\mu'\,\dd\bar\psi\,\dd\psi\,
                 \ee^{-S_b-\bar\psi D_W\psi-S_{\rm s}}
\]
with $\mu'$ omitting the radii. The determinant estimate will be given in \sect{s:traceM}. To bound $Z_M^\circ$, start by absorbing the diagonal terms of the scalar hopping into the single-chamber probability
\[
    \dd\nu(H)=Z_\nu^{-1}
            \ee^{-(m_H^2+24t)|H|^2-\lambda|H|^4}\dd^4H .
\]
Four routes and weighted degree six explain the shift. The fixed positive normalisation ratio per chamber will be counted at the end. When a bond is removed we keep this very same scalar law.

For a bond of weight $w$ let $Y=(H,V_1,\ldots,V_4)$ denote one end, $\sigma$ its reference probability including the four Haar variables, and $W_i=V_i V_i'{}^\dagger$. The complete comparison and scalar kernel is
\begin{align*}
 \calB_w(Y,Y')=\exp\bigg(&-\kappa\sum_{i<j}
                 \calC_{\rm rel}(W_i W_j^{-1})\\
                  &+2tw\sum_i \re H^\dagger\rho_H(W_i)H'\bigg).
\end{align*}
It is positive semidefinite as a kernel by the half-link argument of Theorem~\ref{thm:RPfull}. For the central bond of weight two define
\[
  f(H)=\int \calB_2(Y,Y')\,\dd\sigma(Y'),\qquad
                          N_f=\int f(H)\,\dd\nu(H).
\]
At fixed $V_i$ the primed half links make the $W_i$ independent Haar variables, so $f$ is independent of the four unprimed half links. The integrands are strictly positive. A quadratic exponential bound in the doublets and the quartic tail give $0<N_f<\infty$. Moreover
\begin{equation}\label{eq:scalarproj}
             \calB_2(Y,Y')-\frac{f(H)f(H')}{N_f}\succeq0
\end{equation}
as a kernel. To see this, test $\calB_2$ against a finite linear combination of point masses minus a multiple of $\sigma$ and minimise over the multiple. Approximation by finite sums is justified by continuity and the exponential bound. Equivalently, project any feature representation of the kernel on the vector obtained by averaging its features.

\subsection{Opening the four coordinate directions}

Use the expansion at a pair of opposed axial mirrors. Keep the identity in the crossed fermion hopping weights. In each crossed polygon weight keep the constant from the trace expansion with its positive dimension prefactor. On each ordinary crossing keep the constant scalar and comparison channels, again with the positive comparison prefactor. On each central crossing keep the rank-one term of \eqref{eq:scalarproj}. All the omitted combinations have nonnegative integrals by the same reflected-product calculation. In particular no pointwise ordering of different fermionic determinants enters.

The retained term is a positive constant times the modulus squared of the integral on an open slab. A cut central bond leaves a factor $f(H)$ at its exposed centre. The antiperiodic seam in this direction has disappeared. Halve the slab again at its midpoint. The locations and types of the exposed faces are interchanged by that mirror, so the two boundary patterns are still reflected. Continue to width one. In each of the other directions use first the two periodic cuts with their own seam and then successive midpoint cuts. All earlier boundary data respect the new reflections. A nonnegative lower estimate at the end can be squared back up this tree. It remains to examine one open unit cube.

\subsection{The sixteen centres of the inner star}
\index{cross-polytope!unit cube}

For the cube $(0,1)^4$ put $o=(1,1,1,1)/2$ and take the four half-sign vectors $u_j$ with first sign positive and product of signs positive. They form an orthonormal frame. The points $o\pm u_j$ are exactly the eight even corners. Their convex hull is a cross-polytope. Taking $o$ and one point from each opposite pair gives sixteen chambers with centres
\begin{equation}\label{eq:star}
           o+\tfrac16\sum_{j=1}^4\varepsilon_j u_j,\qquad
                                 \varepsilon_j=\pm1 .
\end{equation}
The other eight chambers have one odd corner as apex and its four nearest even corners as the central face. They occupy exactly the remaining volume by the chamber decomposition. We will call them leaves, since their four ordinary faces lie on coordinate walls and only one bond remains in the open cube.

Ordinary adjacency in \eqref{eq:star} changes one sign. Thus the inner graph in \fig{star} is a four-cube, with thirty-two edges and twenty-four squares. Its central faces are of two kinds. Eight lie in coordinate walls, where a factor $f(H)$ is already present. The other eight meet the leaves. In fact $\sum_j\varepsilon_j u_j$ is either a signed double coordinate vector or a vector of four signs. These alternatives give the two kinds. No complete hexagon remains, since a hexagon alternates the ordinary and central types and a leaf cannot lie on a circuit.

\plate[.94]{star}{The inner star as a drawing of a four-cube. The four nested squares are indexed by two of the signs in \eqref{eq:star}. Dashes join squares in a cycle. Left, eight central faces have a boundary factor (rings) and eight are connected to leaves. Right, after leaf integration every centre carries the same factor.}

At a fixed leaf link take the Schur complement on its spinor. There is no corner insertion at the leaf. The sole possible return to the adjacent central chamber contains
\[
           (I-\Gamma(n))(I+\Gamma(n))\otimes R_{cd}R_{dc}=0 .
\]
This vanishes before using a single property of the gauge field. The spinor contributes $6^{192}$ from its diagonal. The scalar and link integrate to $f(H)$ at the neighbouring centre. This equality is why the precise projection \eqref{eq:scalarproj} was retained at the other eight faces.

All sixteen centres now have identical scalar weight $f(H)\dd\nu(H)$. Reflect successively through the planes normal to $u_j$ through $o$. They are allowed mirrors because $u_j\cdot o$ is integral. They preserve the corner labels and cut one sign coordinate of the graph at a time. Every remaining edge is ordinary and every crossing square has the factorisation of \sect{s:fullRP}. Keeping only the constant crossing channels leaves at the last centre the positive integral $6^{192}N_f$. The induction towards the original torus is now strict.

With the replication implicit in squaring the halves, each original polygon and edge has been deleted at most once. There are $24V$ chambers, $60V$ edges, $36V$ squares and $16V$ hexagons, before counting the fixed number of routes. Each removal, scalar normalisation, leaf integration and terminal integral costs at most a fixed factor in either direction. Thus $Z_M^\circ\geq\exp(-C_0 V)$. Charging a full volume at every subdivision would have introduced an unnecessary $\log M$.

\section{The trace norm pays for the peak}\label{s:traceM}
\index{trace norm!free surface}

For a matrix $A$ let $\norm A_1=\tr|A|$ be its trace norm. By \eqref{eq:fullpole}, $\normop{E(p)}\leq C(1+1/r)$ with $r$ the distance to the zero character. Antiperiodicity puts the nearest grid point a distance of order $1/M$ away. The number of points at radius between $2^j/M$ and $2^{j+1}/M$ is at most $C'2^{4j}$, by surrounding the grid points by disjoint boxes. Summing the bound up to $2^j$ of order $M$ and using the fixed fibre dimension gives
\begin{equation}\label{eq:tracenorm}
              \norm E_1+\norm K_1+\norm{E^{-1}}_1\leq C_1 V .
\end{equation}
Indeed $K=P_-E P_+$ and $E^{-1}=D_0-K$. The maximum over modes alone would give an extra factor of $M$.

For any square minor of $A$ of order $q$, the absolute value is at most the product of its $q$ largest singular values. This is the operator norm of the $q$th exterior power, as seen in a singular value decomposition. The product is bounded by $\exp(\norm A_1)$, since $\log^+s\leq s$. Apply this to $E$ and its inverse. Positivity of the determinant gives
\[
                         \ee^{-C_1V}\leq\det E\leq\ee^{C_1V}.
\]
Together with \eqref{eq:evalzero} and the detached bound this proves the required lower estimate for $Z_M$.

For a polynomial in the ordered Grassmann generators let $\norm P_{\rm sum}$ be the sum of absolute coefficients at fixed bosons and $\norm P_2$ their Euclidean norm. The former is submultiplicative. The Gaussian with matrix $D_W-L_r K L_r$ has coefficients which are signed minors. The matrix has trace norm $O(V)$ by the boundedness of $L_r$, the fixed local degree of $D_W$ and \eqref{eq:tracenorm}. There are at most exponentially many minors. Its exponential as a Grassmann weight therefore has coefficient sum at most $\exp(C_2V)$. Each decorated square has fixed size, with a bounded coefficient sum by compactness of the links and finite degree of the exponentials. The cost for all $S_{\rm s}$ terms is thus another exponential in $V$. The same estimate for $S_Y$ includes an extra $\exp(K_0\sum_c |H_c|)$ since a vertex contains at most one doublet factor in each bilinear.

The bosonic cost $S_b$ is nonnegative. Tilt the original single-doublet reference law by $\exp(K_0 |H|)$ and normalise, giving a new product law $\mu_*$. The normalisation costs only a fixed factor per chamber. Cauchy--Schwarz on the coefficient list exchanges the sum norm for the Euclidean norm at an exponential price. In particular
\[
      |\calI_M(P)|\leq \ee^{C_3V}\int\dd\mu_*\,\norm P_2 .
\]
This proves the upper bound. Division by the lower bound gives the same inequality for $\omega_M=\calI_M/Z_M$ with a larger constant $C_4$.

\section{From an extensive bound to a local bound}\label{s:board}
\index{chessboard estimate}

Partition the torus into cubes of dyadic side $r$ dividing $M$ with any integral offset. Assign a half link to its chamber. Only the radii on the cube walls are shared. For a test in cube $Q$ use
\[
       B_Q(P)=\int\dd\mu_{*,Q}^{\rm private}
                        \sup_{\text{wall radii}}\norm P_2 .
\]
For continuous functions of the shared radii this is an ordinary measurable supremum. These tests suffice here. The norm is invariant under reflection because the spin matrix on the generators is unitary, hence so are its exterior powers. Reordering and seam signs preserve it too.

\begin{lemma}\label{lem:board}
For definite-parity insertions in any set $S$ of distinct cubes,
\begin{equation}\label{eq:chess}
      \left|\omega_M\Big(\prod_{Q\in S}P_Q\Big)\right|
                 \leq\prod_{Q\in S}\ee^{C_4 r^4} B_Q(P_Q) .
\end{equation}
\end{lemma}
\begin{proof}
For all cubes occupied, disjoint generators give multiplication of the Euclidean coefficient norms. The wall suprema leave independent integrals over private variables. The extensive estimate proves \eqref{eq:chess} in this case. It holds for the empty board by normalisation.

For each pattern $S$ let $A(S)$ be the supremum of the left side over definite-parity insertions with $B_Q\leq1$, multiplied by $\exp(-C_4r^4|S|)$. It is finite by the extensive estimate. Cut the board at a cube wall and at the opposite wall. Make two new patterns $S_+,S_-$, each by keeping one half and reflecting it to fill the board. Regrouping the test by halves costs at most a sign. Reflected Cauchy--Schwarz gives
\[
                 A(S)^2\leq A(S_+)A(S_-)
\]
since $|S_+|+|S_-|=2|S|$. Shared radii are allowed on a cut.

If the maximum over patterns exceeded one, every copy of a maximising pattern would maximise. Start from any occupied cube in it. A cut at the end of a filled interval doubles that interval by reflection of the half containing it. Double along one axis to fill the period, then along each remaining axis. All lengths are powers of two, so each required interval fits in the source half. We obtain a fully occupied maximiser, a contradiction. This is the chessboard argument \cite{chess} in a form allowing shared radii.
\end{proof}

An arbitrary local polynomial splits into its two parities. Any fixed finite list of variables is in the strict interior of a sufficiently large cube with suitable offset. No supremum over its radii is then needed. The coefficient space on the list embeds in a finite sum of ordinary separable $L^1(\mu_*)$ spaces. The uniform bound \eqref{eq:chess} permits successive extraction on countable dense subsets and a diagonal choice on an exhaustion. This yields a single normalised functional $\omega$ on all local polynomials of scalar polynomial growth. Its restrictions are consistent on overlaps. Products are taken before passing to the limit. The seam can be placed outside each fixed region for large $M$. Reflection inequalities and translations by two survive.

For a preparation $F$ in a coordinate half-space consider $a_j=(F,\tau^j F)_+$. For a dyadic cube of side $r$ large enough to hold $F$, the displacement $2^{k+1}j$ is a multiple of $r$ at large $k$. The reflected and translated tests then fit in two distinct cubes, with the reflection plane as a wall. Estimate \eqref{eq:chess} bounds $a_{2^k j}$ independently of $k$ after first taking the volume limit at fixed separation. This is precisely the bound used in the proof of Lemma~\ref{lem:contraction}. It proves the last assertion of Theorem~\ref{thm:surface}.

The constants need not remain bounded when the radius interval shrinks, the lattice spacing is removed or the polygon strength tends to zero. The coefficients are held fixed in the following refinement.

\section{Taking depth and volume together}\label{s:depth}

For Proposition~\ref{prop:depth} put $q=(8/11)^{N-1}$. Equations \eqref{eq:eN} and \eqref{eq:Db} with the gap $3/19$ give $\normop{d_{N-1}-d}\le q$. At distance $u$ from the free pole, $\normop{d^{-1}}\le C/u$ by \eqref{eq:wallpole}. Since $u\ge c/M$ and $Mq\to0$, inversion by a geometric series yields $\normop{K_N(p)-K(p)}\le C'q/u^2$. Each dyadic shell in \sect{s:traceM} contributes at most $C'' M^4 q^2$ to the squared Frobenius norm. In the position basis, writing $A=K_N-K$, Cauchy--Schwarz on the entries gives
\[
        \sum_{ij}|A_{ij}|\le O(M^4)\norm A_{\rm F}
                                =O(\delta_{M,N}).
\]

In a normalised integral the free determinants cancel. Thus $\omega_{M,N}(P)=\omega_M(P\ee^X)/\omega_M(\ee^X)$ with $X=\bar\Psi A\Psi$. Fix a cube size containing $P$ strictly inside one cube. Each term of $PX^k$ occupies at most $2k+1$ cubes. A field $\Psi_i$ lies in its chamber's cube, including wall radii. Multiplication by one Grassmann generator cannot increase the coefficient norm and its radius factor is at most $b^3$. Group factors by cube and use \eqref{eq:chess} on each monomial. Summing gives $|\omega_M(PX^k)|\le C_P(C\sum|A_{ij}|)^k$ with constants independent of $M,N,k$. Hence $\omega_M(P\ee^X)=\omega_M(P)+O_P(\delta_{M,N})$, also for $P=1$. The free prefactors are positive, so this proves both assertions.

\section{Can one box test all the clocks?}\label{s:boxes}
\index{reflection positivity!choice of period lattice}

The limiting state above is invariant under every translation in $N=2H$, not only the axial steps. Each such translation preserves every corner label. On the finite torus move the seams by the corresponding spinor sign change and then translate. For each fixed local identity the seams can be kept outside the observation region as $M$ grows. This proves the assertion needed at the end of \sect{s:subtori}.

Why keep four mirrors when there are twelve? Consider a torus with any full period lattice $\Lambda$ commensurable with $L$. Write $h_n$ for the least positive height $n\cdot\ell$ of a period. A cut at zero and the opposite cut at $h_n/2$ have the pointwise reflection used in Theorem~\ref{thm:RPfull} only if $h_n n\in\Lambda$. Indeed a point on the second cut is moved by precisely this vector up to sign.

If two directions $n,m$ with $n\cdot m=1/2$ both obeyed this requirement, the period $h_n n$ would have $m$-height $h_n/2$. Hence $h_n/2\geq h_m$. The reverse inequality $h_m/2\geq h_n$ is impossible. A spinor seam changes a sign and cannot undo a tangential displacement. This rules out a simultaneous construction by these particular pointwise cuts.

One can instead rotate the entire box. Compose the half-sum reflection of \eqref{eq:half-reflection} with the first sign flip. This proper rotation preserves each corner label and cycles the three orthogonal frames of short axes. Its spin lift preserves the alternating tensors in \eqref{eq:SY}. The bonds, polygons, radius laws and insertions are transported with the box. All the preceding estimates therefore hold in each of the three orientations.

If a single limiting state occurs for all three orientations it has all twelve positive clocks. Invariance of an axial limit under this one rotation would suffice. These are additional conditions. An average of limits, each positive on its own four axes, has no automatic positivity on the other axes. For the restriction on singularities at the end of \sect{s:subtori}, two frames already suffice.
\chapter{The Tail of the First Bond}\label{app:slice}

The massless state has zero amplitude on the first bond at rest. How rapidly does this amplitude grow with momentum? The answer determines both the tail of \eqref{eq:lam} and the rank in \sect{s:strict}.
\index{bond covariance!asymptotic power}\index{pole!surface wave}

\section{An inverse on the half-line}\label{s:dslice}

Use $J=\Gamma_5$ and let $D(p)$ denote one copy of \eqref{eq:freeD} in the centre convention. Take the operator $\calK(p)$ of \eqref{eq:wall} on square-summable sequences of layers $s\geq1$. With $U$ the normalised constant insertion and $e_s$ insertion at layer $s$, write
\[
 R_0=e_1 U P_-,\quad L_0=e_1 U P_+,\qquad
 A=P_- e_2^\dagger+P_+ e_1^\dagger,\quad
 B=P_- e_1^\dagger+P_+ e_2^\dagger .
\]
In $R_0,L_0$ the domain is just the indicated two-component space. The bond fields of \eqref{eq:Ibond} are $A\psi,\bar\psi B^\dagger$.

At zero the right and left kernels are $R_0,L_0$. Between their orthogonal complements $\calK(0)$ has inverse norm at most one. Indeed on chamber constants the remaining shifts are isometric bijections. On nonconstants the inverse of $D(0)$ has norm at most $1/(6-2\sqrt3)$ by \sect{s:cellint}. Subtracting a shift of norm one leaves an inverse of norm at most $1/(5-2\sqrt3)<1$ by a geometric series.

Extend the analytic complementary inverse $W(p)$ by zero on the omitted spaces. With
\begin{align*}
 R(p)&=(I-W\calK)R_0,\qquad
 L(p)^\dagger=L_0^\dagger(I-\calK W),
\end{align*}
block elimination with $H=L_0^\dagger\calK R$ gives
\begin{equation}\label{eq:halfline}
 \calK(p)^{-1}=W(p)+R(p)H(p)^{-1}L(p)^\dagger,\qquad
 H(p)=\tfrac12 C(p)+O(|p|^3)
\end{equation}
on a small punctured ball, where $C=P_+\ii\Gamma(p)P_-$. The linear term follows from \eqref{eq:slope}. Inversion of chamber centres with spin matrix $J$ acts with opposite signs on $R_0,L_0$. Hence $H$ is odd. The two singular values of $C$ equal $|p|$ for real $p$, proving the local invertibility.

To identify this inverse with the depth limit, fix a real momentum in that ball. The closed inverse of \eqref{eq:closed} is uniformly bounded in depth by compactness of the internal frequency circle. Reopening the link changes it by the rank update preceding \eqref{eq:EN}, bounded at this momentum since $d_N^{-1}\to d^{-1}$. For any source supported on finitely many layers the finite solutions extended by zero are therefore uniformly square summable. Any weak subsequential limit solves the half-line equations, by testing one row at a time. Uniqueness by \eqref{eq:halfline} identifies all their fixed entries. Thus $A_{\rm b}=A\calK^{-1}B^\dagger$. Away from zero these entries are smooth by \eqref{eq:bondcov} and \eqref{eq:Eseam}. Mixed entries with layer one are smooth there as well, by the conditional means used in \sect{s:bond}.

\section{The first displacement into the bond}\label{s:firstbond}
\index{chamber!internal modes}

At chamber $c$ write $n=n_c$ for the outward central normal. Use two zero-mean patterns linear in $p$,
\[
   T=(n\cdot p)\Gamma(n)-\Gamma(p)/4,\qquad
   Y=\Gamma(p)\Gamma(n)+2(n\cdot p)I .
\]
By the calculation in \eqref{eq:closedpair},
\[
          D(0)T=4T+Y,\qquad D(0)Y=-16T+6Y .
\]
The nonconstant linear term in $\calK(p)R_0$ is $2\ii T P_-/(3\sqrt{48})$ on layer one. Only $T$ reverses spin chirality. For the linear part of $R$ set
\[
   R_s^{(1)}=-\frac{2\ii}{3\sqrt{48}}(a_s T+b_s Y)P_- .
\]
Inserting this expression in the complementary equation gives
\[
         4a_s-16b_s-a_{s-1}=\delta_{s1},\qquad
                  a_s+6b_s-b_{s+1}=0,\qquad a_0=0 .
\]
For $s\geq1$ the square-summable solution is
\begin{equation}\label{eq:root41}
      a_s=t^s,\qquad b_s=-\frac{t^s}{6-t},\qquad
      t=\frac{41-\sqrt{1585}}8,\qquad 4t^2-41t+6=0.
\end{equation}
Direct substitution verifies it and the inverse bound gives uniqueness. For the left columns $L_s^{(1)}$ replace $-\ii$ by $\ii$, $b_s$ by $-b_s$ and $P_-$ by $P_+$. Indeed the adjoint exchanges the shifts and $D^\dagger=JDJ$ changes the signs of the two off-diagonal pattern coefficients.

Both $A R_0$ and $B L_0$ vanish. Thus the leading nonanalytic term of $A_{\rm b}$ comes from the two first derivatives with $2C^{-1}$ between them. Use $Y=4(n\cdot p)I-\Gamma(n)\Gamma(p)$. Any term containing an inner $\Gamma(p)$ next to $C^{-1}$ cancels its denominator and contributes only a polynomial. Write
\[
                     a=t,\quad b=4b_2=-4t^2/(6-t),\qquad
                     N_c^\pm=a\Gamma(n_c)\pm b I .
\]
In chamber block $c,d$ the remaining term is
\begin{equation}\label{eq:bondangular}
  \frac{\ii}{54}\frac{(n_c\cdot p)(n_d\cdot p)}{|p|^2}\,
                         N_c^+ P_- \Gamma(p)P_+ N_d^- .
\end{equation}
Here $(-2\ii)^2/(9\cdot48)$ comes from the two patterns and $-2\ii$ from the inverse. The remainder beyond smooth terms is of order $|p|^2$, with its derivatives of order $k$ bounded by $C_k|p|^{2-k}$. To see the derivative bounds set $p=r u$ with $|u|=1$. The matrix $H(ru)/r$ is analytic and invertible for small $r$ uniformly on the sphere. Taylor expansion in $r$ then has smooth angular coefficients, and each Cartesian derivative costs at most one power of $r$.

\section{Returning to position space}\label{s:longtail}

For a smooth cutoff equal to one near zero the leading transform of $1/|p|^2$, in the convention $\ee^{\ii p\cdot z}\dd^4p/(2\pi)^4$, is $1/(4\pi^2 |z|^2)$. Indeed replace the cutoff by $\exp(-|p|^2)$. The difference after division is smooth and rapidly decreasing. Integrate the Gaussian transform
$(\,4\pi u\,)^{-2}\exp(-|z|^2/(4u))$ over $1\leq u<\infty$ to obtain the stated term times $1-\exp(-|z|^2/4)$. Polynomial numerators act by replacing $p_j$ with $-\ii\partial_j$. The scalar normalisation of the lattice transform has the additional factor two from the volume of a cell of $L$.

A cutoff remainder of order $r^m$ with the derivative bounds above, $m\geq0$, transforms as $O(|z|^{-4-m})$. Split into smooth annuli of radii $s=2^{-j}$ by differences of rescaled cutoffs. The bound on a single annulus is
$C_k s^{4+m}(1+s|z|)^{-k}$, by integrating by parts $k$ times along the largest coordinate of $z$ when $s|z|>1$. Sum the two geometric series on either side of $s|z|=1$ with $k>4+m$. Outside the singular region use a periodic cell basis and integration by parts. The centre phases just restore the actual displacement in the local transform.

For the pair of \sect{s:twostars}, put $r_j=2j+1/3$. The normals are
$2n_x=(-1,1,1,1)$ and $2n_y=(-1,1,1,-1)$. In particular
\[
  \left.(n_x\cdot\nabla)(n_y\cdot\nabla)\nabla |z|^{-2}
                       \right|_{z=r_j e_4}=12e_4/r_j^5 .
\]
This follows by differentiating $\partial_i\partial_k |z|^{-2}
=-2\delta_{ik}|z|^{-4}+8z_i z_k|z|^{-6}$. Equation \eqref{eq:bondangular} therefore gives
\begin{align*}
 X_j&=-\frac{N_x^+ P_- \Gamma_4 P_+ N_y^-}{9\pi^2 r_j^5}
                                               +O(r_j^{-6}),\\
 Y_j&=\phantom{-}\frac{N_y^+ P_- \Gamma_4 P_+ N_x^-}{9\pi^2 r_j^5}
                                               +O(r_j^{-6}) .
\end{align*}
The opposite sign comes from reversing three derivatives. In the trace of \eqref{eq:lam} use
\[
 P_+N_c^- J N_c^+ P_-=-2ab P_+\Gamma(n_c)P_-,
                \qquad \Gamma_4\Gamma(n_y)\Gamma_4=-\Gamma(n_x).
\]
The remaining trace of $P_-$ is two. We obtain
\begin{equation}\label{eq:tenth}
           \lambda_j=\frac{8a^2 b^2}{81\pi^4 r_j^{10}}+O(r_j^{-11}).
\end{equation}
\section{Why no component is null}\label{s:dinverse}
\index{reflection positivity!strict rank}

The leading matrix of $X_j$ has rank only two. To test all four components of the reflected column, pair it with the \emph{whole} first layer across the mirror. If a row $v^\dagger$ made $v^\dagger\chi_{x_1}$ null at the mirror of height one, Cauchy--Schwarz would give
\[
                   v^\dagger\langle\chi_{x_1}\bar\psi_{1,c}\rangle=0
\]
for every chamber $c$ strictly below the mirror. In particular take translates of the same chamber class as $x_1$. All sufficiently long displacements in any closed cone strictly inside the positive time half-space are available. The relevant symbol from \eqref{eq:halfline}, apart from a smooth matrix, is
\[
       v^\dagger (A R(p))_x\, H(p)^{-1}
                  \big(L(p)^\dagger e_1\big)_x .
\]
The last factor starts at $P_+/\sqrt{48}$. Write $A_1(p),A_2(p)$ for the linear and quadratic terms of $(AR(p))_x$, with the Taylor factorials included.

The two homogeneous polynomials
\begin{equation}\label{eq:divtest}
                v^\dagger A_i(p)P_-\Gamma(p)P_+,
                                  \qquad i=1,2 ,
\end{equation}
must each be divisible by $p\cdot p$. To see this for $i=1$, the leading nonsmooth candidate is a nonzero constant times the displayed numerator divided by $|p|^2$. For a homogeneous numerator $Q$ of degree $d$ its transform away from the origin is proportional to $Q(\nabla)|z|^{-2}$ to leading order. The remainder is one power smaller by the annulus estimate. Vanishing along all lattice rays in an open cone forces this leading angular function to vanish there, by density of the lattice directions. After multiplication by $|z|^{2+2d}$ the result is a polynomial. Modulo $z\cdot z$ it equals $(-2)^d d!\, Q(z)$, since a derivative landing on a numerator instead of the radial denominator leaves an extra $|z|^2$. The polynomial vanishes identically, proving divisibility. The first term now contributes only smooth terms even after multiplication by the last factor. Since $H^{-1}=2C^{-1}+O(|p|)$, the same argument isolates $i=2$ at the next order.

\subsection{Two directions suffice}

Evaluate these polynomial identities at $z_\pm=e_1\pm\ii e_2$. On the first two spin coordinates, those of $P_-$, the images of $P_-\Gamma(z_\pm)P_+$ are spanned respectively by $\xi_+=(1,0)^\trans$ and $\xi_-=(0,1)^\trans$. Thus $v$ must be orthogonal to the four columns
\begin{equation}\label{eq:fourcol}
          \sqrt{48}\, A_i(z_\sigma)\xi_\sigma,
                   \qquad i=1,2,\quad \sigma=+,- .
\end{equation}
For a null linear combination of barred fields take the adjoint of the reversed mixed correlation. This replaces $\calK$ by its adjoint for real momentum, $A$ by $B$, and negative by positive spin. The same proof uses the last two spin coordinates. Complex directions are substituted into the Taylor coefficients \emph{after} taking the adjoint on real momentum.

To check the four columns, write $K_0,K_1,K_2$ for the first three Taylor coefficients of the strip along the chosen direction, including the factorials. Start $v_0$ on layer one at every chamber with spinor $\xi_\sigma$ in the indicated hand. Solve
\begin{equation}\label{eq:twojet}
  K_0 v_1=-K_1v_0,\qquad K_0 v_2=-K_2v_0-K_1v_1
\end{equation}
orthogonally to the right kernel, or use the adjoint version throughout. There is no missing constant on the right. The first coefficient of $H$ kills $\xi_\sigma$ at $z_\sigma$ and the quadratic coefficient is zero. Applying $A$ at $x$ to these solutions gives \eqref{eq:fourcol}.

For each solve take trial vectors on fourteen layers and zero elsewhere. On nonconstant chamber components iterate $u\mapsto D(0)^{-1}(f+\mathcal S u)$ from zero 32 times, with $\mathcal S$ the two shifts subtracted in $K_0$, compressed to these layers. On constants undo the shifts directly. Round real and imaginary parts to multiples of $2^{-30}$ after forming both trials. For both signs and both choices of hand \texttt{tail.py} gives residuals and kernel projections below $10^{-6}$ in norm. Each four-column matrix has Frobenius norm below $0.13$ and determinant of modulus above $5\cdot10^{-7}$.
For exact verification multiply each $K_i$ by 144. The resulting entries are Gaussian integers since the hop exponential has linear coefficient $\ii v\cdot z_\sigma/6$ with $v=2n$ and the spin matrices on hops are half-integral. Check both residuals through layer fifteen with common denominator $144\cdot2^{30}$. For the kernel test sum the indicated spin components on the first layer before dividing by $\sqrt{48}$. The determinant uses just 24 signed products.

The inverse bound at zero gives errors below $2\cdot10^{-6}$ on $v_1$ and $8\cdot10^{-6}$ on $v_2$, since $\normop{K_1}\leq2\sqrt2<3$ by the bond estimate of \eqref{eq:LipD}. Thus the four-column error is below $2\cdot10^{-5}$. The smallest trial singular value exceeds $5\cdot10^{-7}/0.13^3>2\cdot10^{-4}$ by the determinant. Both exact sets span, forcing $v=0$. This proves strict positivity of the two linear Gram blocks used in \sect{s:strict}.
\chapter{Mass and Mixing Calculations}\label{app:running}

Each mass test in this book has three distinct operations. A matrix is prescribed where a new degree of freedom can be resolved. The heavy field is eliminated and the couplings in the resulting theory are transported to a common scale. Finally a map from running parameters to measured quantities has to be chosen. This appendix specifies all three operations for the flavour comparison. It also gives the numbers needed to repeat it without a database. The accompanying routines \texttt{path\_model.py}, \texttt{running.py}, \texttt{fit.py} and \texttt{inverse.py} implement the formulas below.

\section{A boundary with two sides}\label{s:ematch}
\index{matching!heavy singlets}\index{Weinberg operator!matching}

Write $M$ for the common subtraction point, $M_Z=91.1876\GeV$ and $K=16\pi^2$. A plus or minus subscript means the full or reduced theory at the same value of the subtraction scale. We use $M=3.4\,10^{11}\GeV$ as a reference choice. This proximity to a possible gauge threshold is a hypothesis about scales. An equality of two physical heavy masses would require an additional calculation.

The light theory has one doublet, the Standard Model charges and a Majorana operator of dimension five. Our quartic $\lambda$ multiplies $(H^\dagger H)^2$. Our $g_1$ has $g_Y^2=3g_1^2/5$. At $M_Z$ impose \eqref{eq:leptoninput} and the values in \cite{ahs},
\begin{align}
 (g_1,g_2,g_3)&=(0.461228,0.65096,1.2123),\notag\\
 \lambda&=0.55853/4,\quad v=248.401\GeV,\quad u_b=0.01630 .
                                                       \label{eq:fixed}
\end{align}
The value $v$ is used in the map from the neutrino operator to masses. It is the running quantity in this convention. The bottom coupling selects a slice which can be released. None of the numbers in \eqref{eq:fixed} has a Gaussian cost in the reference calculation.

\subsection{Neutral columns at the match}

Let $F_i$ be the three dimensionless coupling columns in a basis with positive heavy masses $M_i$ and diagonal high charged leptons. To make the recipe explicit, define
\[
  v_1=\frac{Lh-j}{\norm{Lh-j}},\qquad
  v_2=\frac{(1+\tau)h-\tau k+Lj}{\norm{(1+\tau)h-\tau k+Lj}} .
\]
For $\phi=4\pi/5$ put $w=\exp(\ii\phi/2)v_2$. With $U_e$ from \eqref{eq:eaxes} and a positive strength $y_N$ use
\begin{align}
      F&=y_N U_e^\trans\big(v_1,\ w\cos(\pi/8),\
                                   -\ii w\sin(\pi/8)\big),\notag\\
             (M_1,M_2,M_3)&=M(1,4\tau,4\tau).
                                                      \label{eq:ecolumns}
\end{align}
The columns refer to the coefficient of a bilinear of two left-handed fields. With the four-component conventions of \eqref{eq:Yuk}, $F$ is the complex conjugate of the corresponding Dirac Yukawa matrix in the positive heavy basis. An overall minus sign of the low Majorana matrix can be absorbed in a common phase.

Set $L_i=\log(M^2/M_i^2)$, $N_i=F_iF_i^\dagger$, $C_i=F_iF_i^\trans/M_i$ and $C=\sum_i C_i$. The following terms are kept in the one-loop match \cite{zz},
\begin{align*}
 A&=\sum_i(1+2L_i)\tr N_i,\\
 B_N&=\sum_i(3+2L_i)N_i,\qquad
 D_N=\sum_i(5+6L_i)N_i,\\
 f_i&=2\lambda(1+L_i)+\tfrac14(g_Y^2+g_2^2)(1+3L_i).
\end{align*}
Then
\begin{align}
 K(C_--C)&=\sum_i f_i C_i-\tfrac12 AC
                         -\tfrac18(B_N C+CB_N^\trans),\notag\\
 K(Y_{e,-}-Y_{e,+})&=(D_N/8-AI/4)Y_{e,+},\notag\\
 K(Y_{f,-}-Y_{f,+})&=-AY_{f,+}/4\qquad(f=u,d).    \label{eq:matchsinglet}
\end{align}
Only leading inverse-mass order is kept in each operator. The logarithm of the heavier pair is included here. Adding a separate evolution for it with the same logarithm would count that term twice. Use the light-side quartic and gauge couplings inside $f_i$. Their one-loop discontinuities there affect the next order. The matrices $N_i$ are real for \eqref{eq:ecolumns}. A real left orthogonal singular frame $O$ rediagonalises $Y_{e,-}$. Replace $C_-$ by $O^\trans C_-O$ before running in this basis. The quark factor is universal and absorbed into the two high normalisations. Numerically the code stores $MC_-$ to avoid small dimensional entries.

The extra charged mediators enter the reference calculation at tree level. Quoting one-loop corrections from the neutral singlets does not supply finite corrections from all the particles in a possible unified theory. The neutrino and charged matches have deliberately different accuracies.

\section{Between the two scales}\label{s:ebetas}
\index{renormalisation group!flavour}\index{renormalisation group!quartic}

Here are the differential equations in full for the truncation used. A dot means $\dd/\dd\log\mu$. Let $U=Y_uY_u^\dagger$, $D=Y_dY_d^\dagger$ and $e_i$ be the three positive charged lepton couplings. Define
\begin{align*}
 T_q&=3\tr(U+D),\qquad T=T_q+\sum e_i^2,\\
 T_4&=3\tr(U^2+D^2)+\sum e_i^4,\\
 (a,b,c)&=(g_1^2,g_2^2,g_3^2),\quad z=\lambda_{\max}(U),\\
 c_u&=\tfrac{17}{20}a+\tfrac94 b+8c,\qquad
 c_d=\tfrac14a+\tfrac94 b+8c .
\end{align*}
Thus $z$ is the squared top coupling calculated from the evolving matrix. Each right-hand side for $K\dot X$ consists of a term of degree one in the loop expansion plus the stated second term divided by $K$. The variant called one loop drops all the second terms while keeping \eqref{eq:matchsinglet}.

For the gauge couplings the equation is \cite{buttazzo}
\begin{align}
 K\dot g_i&=g_i^3\left[b_i+\frac{\sum_j A_{ij}g_j^2-d_i z}{K}\right],
                                                        \label{eq:gbetas}\\
 (b_i)&=(41/10,-19/6,-7),\qquad
 (d_i)=(17/10,3/2,2),\notag\\
 A&=\begin{pmatrix}
 199/50&27/10&44/5\\9/10&35/6&12\\11/10&9/2&-26
 \end{pmatrix} .\notag
\end{align}
In particular $1/g_i^2$ is affine in $\log\mu$ at one loop, an elementary check on signs.

For the quarks the left index comes first. This reverses products under conversion from the convention in \cite{lx}. We use
\begin{align}
 K\dot Y_u&=\big[\tfrac32(U-D)+(T-c_u)I+P_u/K\big]Y_u,\notag\\
 K\dot Y_d&=\big[\tfrac32(D-U)+(T-c_d)I+P_d/K\big]Y_d .
                                                        \label{eq:qbeta}
\end{align}
The symbols $P_u,P_d$ here are polynomials, unrelated to constant row phases. Introduce
\begin{align*}
 a_0&=-12\lambda+135b/16+16c-9T_q/4,\\
 a_1&=9b/16-16c+5T_q/4,\\
 j&=6\lambda^2-\tfrac{27}4\tr(U^2+D^2)+\tfrac32\tr(UD)\\
  &\quad+\tfrac52\tr(c_u U+c_dD)-23b^2/4+9bc-108c^2,\\
 j_u&=j+a(1187a/600-9b/20+19c/15),\\
 j_d&=j+a(-127a/600-27b/20+31c/15).
\end{align*}
Then, retaining the quark terms at this order,
\begin{align*}
 P_u={}&j_u I+(a_0+223a/80)U+(a_1-43a/80)D\\
       &+\tfrac32 U^2+\tfrac{11}4 D^2-DU-\tfrac14 UD,\\
 P_d={}&j_d I+(a_0+187a/80)D+(a_1-79a/80)U\\
       &+\tfrac32 D^2+\tfrac{11}4 U^2-UD-\tfrac14 DU .
\end{align*}
For example, the coefficient of $z^2$ in $P_u$ on a single nonzero top line, with gauge and quartic couplings switched off, is $-27/4-27/4+3/2=-12$.

The quartic evolution \cite{buttazzo} is
\begin{align}
 K\dot\lambda={}&24\lambda^2+(4T-9b-9a/5)\lambda-2T_4\notag\\
          &+\tfrac38[2b^2+(b+3a/5)^2]+P_H/K.             \label{eq:hbeta}
\end{align}
For $P_H=\sum_{i=0}^3 c_i\lambda^i$ the coefficients in the top approximation are
\begin{align*}
 c_3={}&-312,\qquad c_2=108(b+a/5)-144z,\\
 c_1={}&1887a^2/200+117ab/20-73b^2/8\\
       &+z(80c+45b/2+17a/2)-3z^2,\\
 c_0={}&305b^3/16-289ab^2/80-1677a^2b/400-3411a^3/2000\\
       &-z(9b^2/4-63ab/10+171a^2/100)\\
       &-z^2(32c+8a/5)+30z^3 .
\end{align*}
The lepton and dimension-five equations are kept to one loop \cite{weinrg,wein2},
\begin{align}
 K\,\dot e_i/e_i&=\tfrac32e_i^2+T-\tfrac94(a+b),\notag\\
 K\,\dot C_{ij}&=\left[2T+4\lambda-3b
                      -\tfrac32(e_i^2+e_j^2)\right]C_{ij}.
                                                   \label{eq:leptonicrun}
\end{align}
The first equation preserves a real diagonal charged matrix. For the second, define
\begin{align*}
 D_i&=\exp\left[\frac3{2K}\int_{M_Z}^M e_i^2\,\dd\log\mu\right],\\
 I_0&=\exp\left[-\frac1K\int_{M_Z}^M
                               (2T+4\lambda-3b)\,\dd\log\mu\right].
\end{align*}
With $D_e=\diag(D_i)$ the matrix of light masses at the weak scale is
\begin{equation}\label{eq:elownu}
              m_\nu=\tfrac12 v^2 I_0\,D_e O^\trans C_- O D_e .
\end{equation}
This expression uses the original $C_-$ of \eqref{eq:matchsinglet}, before the change of basis. A GeV is $10^{12}$ meV. The low masses are identified with the oscillation masses to this accuracy. Threshold corrections below the weak scale are outside this prescription.

\section{What the twelve numbers measure}\label{s:cov}
\index{covariance!quark data}\index{Cabibbo--Kobayashi--Maskawa matrix!fit}

The first four coordinates of Table~\ref{tab:edata} are correlated lattice mass ratios. The bottom-to-charm ratio is particularly precise. It would be inconsistent to equate every ratio at low energy to a ratio in the full electroweak theory with no statement about that conversion.

Take the top-dependent relative correction to the bottom mass from \cite{mar}. Define $t=y^2v^2/2$, $w=g_2^2v^2/4$, $u=(t-w)/w$ with $y=0.967$ held fixed in this conversion. The factor taking the bottom relative to a lighter down-type quark from the full to the reduced theory at $M_Z$ is approximated by
\begin{equation}\label{eq:bconv}
 b_0=1+\frac{3y^2}{4K}
           \left[\frac56-\log\frac{t}{M_Z^2}
                      +\frac{\log(1+u)-u}{u^2}\right]=0.99744103 .
\end{equation}
The would-be pole at $u=0$ is removable, with final term $-1/2$ there. For running singular values $u_i$ at $M_Z$ use the convention
\begin{equation}\label{eq:lattice}
 B_q=\frac{u_b}{f_b u_c},\quad S_q=\frac{u_s B_q}{u_b b_0},\quad
 D_q=\frac{u_d S_q}{u_s},\quad U_q=\frac{u_u}{u_c}.
\end{equation}
It gives $S_q/B_q=(u_s/u_b)/b_0$ in the direction required by decoupling. We use $f_b=1$ and vary it. A full treatment would match both charge sectors including QED, conventions for lattice masses and their common theory errors. The test deliberately retains this conversion uncertainty.

\begin{table}[htbp]\centering
\caption{Centres and marginal widths used in the conditional quark comparison. For the last four entries the three error components are shown separately in the order statistical, experimental systematic and strong phase.}\label{tab:edata}
\begin{smalltable}
\begin{tabular}{@{}lrrl@{}}
\toprule
Coordinate & Centre & Widths & Source\\
\midrule
$B_q$&4.578&0.008&\cite{lat}\\
$S_q$&0.08487&0.00018&\cite{lat}\\
$D_q$&0.004291&0.000039&\cite{lat}\\
$U_q$&0.001955&0.000037&\cite{lat}\\
$u_t$&0.967&0.004&\cite{ahs}\\
$|V_{us}|$&0.2230&0.0011&\cite{us}\\
$10^3|V_{cb}|$&40.6&0.9&\cite{cb}\\
$\sin(2\beta_{\rm CKM})$&0.735&0.023, 0.011&\cite{sbet}\\
$10^2 x_-$&4.81&0.88, 0.20, 0.23&\cite{lh}\\
$10^2 y_-$&6.70&1.26, 0.44, 0.56&\cite{lh}\\
$10^2 x_+$&$-7.63$&0.88, 0.28, 0.15&\cite{lh}\\
$10^2 y_+$&$-1.20$&1.34, 0.35, 0.44&\cite{lh}\\
\bottomrule
\end{tabular}
\end{smalltable}
\end{table}

The input for $|V_{cb}|$ uses the Belle exclusive determination with its series expansion of the form factors. The input for $|V_{us}|$ uses a particular lattice normalisation for semileptonic kaon decay. Other choices are possible. The top coupling is an extracted running parameter. Dependences between this extraction and fixed electroweak inputs are omitted. No world-average value of a unitarity triangle angle is additionally imposed.

We use a block diagonal covariance $\Sigma$ with successive block sizes $4,1,1,1,1,4$. In a block with marginal errors $s_i$ and correlation matrix $R$, the entries are $\Sigma_{ij}=s_i R_{ij}s_j$ in local indices. Each $R$ is symmetric with ones on the diagonal. For the first block use, in order $(12,13,14,23,24,34)$,
\begin{align*}
 (&0.45502225,\ 0.04855992,\ 0.23627864,\\
  &0.43609054,\ 0.47252309,\ -0.32724921).
\end{align*}
For the last block form three such matrices and add them, using the corresponding rows here in the same pair order \cite{lh},
\[
\begin{pmatrix}
 -.183&-.034& .024&-.041&-.052& .105\\
  .009& .271&-.321&-.585& .609&-.353\\
 -.112&-.235& .617& .049& .054& .127
\end{pmatrix}.
\]
The two errors on $\sin(2\beta_{\rm CKM})$ are added in quadrature. This prescription is a local Gaussian model of the published summaries. Its zeros between blocks are assumptions.

\subsection{Eliminating a hadronic magnitude and phase}

In the last four coordinates the observed quantities come from two interfering routes to the same final state. In units of $10^{-2}$ write their amplitude ratios as $x_\pm+\ii y_\pm=r_B\exp[\ii(\delta_B\pm\gamma)]$, with the factor of a hundred absorbed into $r_B$ here. The reversal of the weak phase means that the second pair is a rotation through $2\gamma$ of the first. With $R$ the ordinary positive plane rotation, define
\[
           A_\gamma=\binom{I_2}{R(2\gamma)},\qquad
           L_\gamma=\big(-R(2\gamma),\,I_2\big).
\]
Write $z$ for the last four data and $S$ for their covariance. Minimising over the unknown first pair $a$ gives
\[
            \hat a=(A_\gamma^\trans S^{-1}A_\gamma)^{-1}
                                  A_\gamma^\trans S^{-1}z .
\]
Equivalently the squared residual after this elimination is
\begin{equation}\label{eq:profile}
       (L_\gamma z)^\trans(L_\gamma S L_\gamma^\trans)^{-1}L_\gamma z .
\end{equation}
Indeed, among residuals $v$ with $L_\gamma v=L_\gamma z$ the minimiser of $v^\trans S^{-1}v$ is $S L_\gamma^\trans(L_\gamma S L_\gamma^\trans)^{-1}L_\gamma z$ by a Lagrange multiplier. The null space of $L_\gamma$ is the range of $A_\gamma$. Both procedures therefore give the same cost. A fit to an independently quoted reconstruction of $\gamma$ from these events as well would repeat information.

\section{A constrained numerical experiment}\label{s:esolve}
\index{least squares!equality constraints}

At the high boundary select three gauge couplings and the quartic just below the match, the three charged lepton couplings just above it, $y_N$, two quark slopes $q,p$, a phase $\psi$ and the two largest quark couplings just below the match. These are thirteen real coordinates. For the two quark matrices divide the prescribed dimensionless matrices by their largest singular values and multiply by the corresponding target. Compute $\tau$ anew at each point. To float $\eta$ add a fourteenth coordinate.

Given a trial point, use \eqref{eq:matchsinglet} and integrate the light theory from $M$ to $M_Z$. Impose \eqref{eq:fixed} for the three gauge couplings, quartic and bottom coupling, \eqref{eq:leptoninput} for the three charged leptons, and
\begin{equation}\label{eq:atm}
                 m_3^2-m_1^2=2505\,(\mathrm{meV})^2
\end{equation}
as a normal-ordering input. The value of $v$ is a fixed conversion in \eqref{eq:elownu}, with no separate integration variable. These nine equations leave four local coordinates. Hadronic profiling uses two further coordinates from the twelve summaries. Thus there are six nominal residual dimensions. This count cannot correct for selecting a particular force law after looking at the data.

Use logarithms of all positive coordinates, retaining the quartic itself and a fixed sign for the phase on each branch. The boundary errors $b(x)$ are logarithms of calculated to target ratios except for an ordinary difference of quartics. Factor $\Sigma=LL^\trans$ with positive diagonal. If $y(x)$ denotes the twelve predictions including $A_\gamma\hat a$, set
\[
               r(x)=L^{-1}(y(x)-y_{\rm obs}),\qquad Q_q=r^\trans r .
\]
For a subset, restrict the covariance to the selected rows and columns, then refactor it. Removing entries \emph{after} applying $L^{-1}$ can retain information from the omitted rows.

Let $D=\partial r/\partial x$ and $H=\partial b/\partial x$. Choose orthonormal columns $N$ spanning $\ker H$. With a superscript $+$ denoting the Moore--Penrose inverse, the minimum-norm step for the linearised constrained problem is
\begin{align}
            d&=-H^+ b,\qquad
            \delta x=d-N(DN)^+(r+Dd) .                   \label{eq:fitstep}
\end{align}
First satisfy the boundary equations, then minimise over their tangent space. When the equations are independent and $DN$ has full column rank this gives a unique step. For a quantity $w$ independent of the profiled hadronic amplitudes the local Gauss--Newton estimate of its variance is
\[
                      \norm{(\partial w/\partial x)N(DN)^+}^2 .
\]
This treats the profiled residual in fixed whitened coordinates and neglects curvature terms in the Hessian. It does not propagate changes in the inputs held fixed.

For initial values evolve diagonal quarks from $M_Z$ with $u_t=0.965$, $u_b=0.01630$, $u_c=0.00356$ and $u_s=0.000306$, $u_u=7.04\,10^{-6}$, $u_d=1.54\,10^{-5}$. Use the resulting high gauge, quartic, lepton and largest quark couplings. Start $q,p,|\psi|$ at $0.009,0.05,0.089$ and $y_N$ at $0.0266\sqrt{M/(3.4\,10^{11}\GeV)}$. A free $\eta$ starts at $2.72$.

The integration uses an explicit eighth-order Dormand--Prince method with relative tolerance $4\,10^{-10}$ and absolute tolerance $8\,10^{-18}$. Central differences in \eqref{eq:fitstep} use step $5\,10^{-6}$. The reference solution has maximum boundary error below $3\,10^{-11}$, and the singular values of $DN$ in the stated coordinates are approximately $1059,522,104,32.6$. Repeating the final integration at relative tolerance $2\,10^{-12}$ changes the score by less than $5\,10^{-5}$. As an independent check, \texttt{running\_check.py} evolves logarithms of singular values and the mixing matrix in their instantaneous bases by 192 fourth-order Runge--Kutta steps. Relative quark errors against the refined solution are below $2\cdot10^{-10}$. These tests concern numerical evolution alone.

\subsection{A check of the local curvature}
\index{least squares!curvature}

Differentiate the profiled cost, allowing the hadronic plane to rotate. The boundary equations also contribute to the curvature. At the stationary point choose the multiplier $l$ by $H^\trans l=-D^\trans r$ and define
\[
                  \calL(x)=Q_q(x)/2+l^\trans b(x) .
\]
Along a feasible curve of initial velocity $v$ the second derivative of $Q_q/2$ is $v^\trans\nabla^2\calL\,v$. The multiplier term vanishes identically on the curve and $\nabla\calL=0$ initially removes the acceleration.

Write the thin singular value decomposition $DN=U S V^\trans$ and take $W=NV S^{-1}$. In these coordinates the Gauss--Newton matrix is the identity. With $A=W^\trans\nabla^2\calL\,W$ and $g=(\partial w/\partial x)W$ the local squared width becomes $gA^{-1}g^\trans$. In \texttt{phase.py} we evaluate centred second differences along columns of $W$ and their pairwise sums and differences. Halving the step from $0.08$ changes $A$ in operator norm by less than $6\cdot10^{-6}$ in all three fits. Cancel the quadratic error with $(4A_{0.04}-A_{0.08})/3$.

The reference curvature eigenvalues lie between $0.9990$ and $1.0075$. The width on $|V_{ub}/V_{cb}|$ becomes $0.0009614$ in place of $0.0009646$. Freeing the first phase $\vartheta$, initially $\pi/2$, gives its width as $1.5595^\circ$ or $1.7496^\circ$ if $\eta$ is also free.

\subsection{Repeating the experiment}\label{s:resample}
\index{least squares!simulated experiments}

Set $y_{\rm obs}=\hat y+Lz$ with $\hat y$ the twelve fitted predictions and $z$ twelve independent standard normals. Starting at the fit, reimpose all nine conditions and refit the hadronic pair. Fix the positive $\psi$ branch, covariance and external inputs. Use NumPy's PCG64 with seed $314159$ as in \texttt{replicas.py}.

For a six-dimensional affine model in whitened coordinates, the residual has six independent standard normal components in its own frame. Integrating their radial density $r^5\ee^{-r^2/2}/8$ above $\sqrt{Q_q}$ gives $\ee^{-h}(1+h+h^2/2)=0.443$ for $h=5.82976/2$. In $2048$ nonlinear refits the mean cost was $6.165$ and $941$ reached or exceeded the observed cost, a fraction $f=0.459$ with estimated standard error $\sqrt{f(1-f)/2048}=0.011$.

The sample standard deviation of $|V_{ub}/V_{cb}|$ was $0.000979$. In $1373$ trials the refitted value lay within $0.0009614$ of the generating value $0.09491535$. This compares the curvature width with repeated measurements at one point. No correction for selecting the model is included.
\chapter{An Angular Integral for Gravity}\label{app:gravity}

Three facts about the scalar response require some care. A velocity is bounded everywhere on a zone although the formula for the energy contains a square root at each end. The substitution of a linear dispersion is legitimate for one coefficient of the gravitational response and would erase another coefficient altogether. Finally, the shape of the small region excluded at the origin matters in a numerical integral. Here we give the details and two independent ways to compute the directional coefficients.

\section{An exact bound on propagation}\label{s:velocity}
\index{group velocity!exact bound}

Use $b,d,R,s,r_c,t$ of \eqref{eq:energybands}. To avoid subtraction near the acoustic point put $x_i=1-c_i$, $h=\sum x_i$. For $C=\cosh E_+$ and $J=\cosh E_-$,
\begin{align}
 (C-1)(1+J)&=d-b-1\notag\\
   &=24h-h^2-8\sum_{i<j}x_ix_j+4x_1x_2x_3 \notag\\
   &\ge h(24-11h/3).                                      \label{eq:gapF}
\end{align}
The pair sum is at most $h^2/3$ and $0\le h\le6$. Thus $C>1$ except at $c_i=1$ for all $i$. The opposite endpoint follows by reversing the three cosines. This also proves the acoustic multiplicity used in \sect{s:gravbands}.

\begin{proposition}\label{prop:velocity}
On either band the group velocity has magnitude strictly less than one wherever its energy is positive. One is the sharp upper bound.
\end{proposition}
\begin{proof}
Write $Y$ for either root $C,-J$ of $Y^2+bY=d$. Define
\[
      A_i=6s-4c_i,\qquad B_i=6+4c_j c_k,\qquad
                         \{i,j,k\}=\{1,2,3\}.
\]
Differentiate the quadratic. Since $\partial d/\partial c_i=-A_i$ and $\partial b/\partial c_i=B_i$, and $|2Y+b|=R$, the squared speed is
\[
   \frac{\sum_i(1-c_i^2)(A_i+B_iY)^2}{R^2(Y^2-1)} .
\]
We have to show positivity of the denominator minus the numerator. In the quotient by the quadratic this difference equals $U+VY$ where
\begin{align*}
 U&=R^2(d-1)-\sum_i(1-c_i^2)(A_i^2+d B_i^2),\\
 V&=-bR^2-\sum_i(1-c_i^2)(2A_iB_i-bB_i^2).
\end{align*}
The product of the differences on the two roots is therefore the polynomial
\begin{equation}\label{eq:speedprod}
                        P=U^2-bUV-dV^2 .
\end{equation}
This removes both square roots. The degree in each $c_i$ is at most eight.

Here is a finite coefficient certificate for the sign of $P$. For nonnegative $u_i$ substitute $c_i=(1-u_i)/(1+u_i)$. Multiply by $2^{-18}\prod_i(1+u_i)^8$. All 729 coefficients of the result are nonnegative integers. The zeros are precisely the exponent triples of total degree at most two, the permutations of $(3,0,0)$, and the complements of these triples in $(8,8,8)$. The table gives intermediate checks. For each degree take the smallest strictly positive coefficient among the triples with ordered exponents. The other half follows from complementation.
\begin{smalltable}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
Degree & Ordered & Minimum & Degree & Ordered & Minimum\\
\midrule
3&3&1782&8&10&297\\
4&4&1089&9&11&2376\\
5&5&1980&10&12&8325\\
6&7&1386&11&12&16668\\
7&8&756&12&13&20844\\
\bottomrule
\end{tabular}
\end{smalltable}

For reproducibility the entire finite expansion can be performed as follows. Store polynomials as arrays indexed from zero in each variable and multiply by ordinary convolution, keeping all degrees until \eqref{eq:speedprod} has been formed. Pad it to a $9\times9\times9$ array. For each coordinate in turn replace every line $a_0,\ldots,a_8$ parallel to that coordinate by the nine entries
\[
   a'_j=\sum_{m=0}^8 a_m\sum_{i=0}^m
               (-1)^i\binom mi\binom{8-m}{j-i},
\]
with binomial coefficients outside range equal to zero. This is expansion of $(1-u)^m(1+u)^{8-m}$. Divide once by $2^{18}$ after the last direction. For example the central entry is $6990026$. The accompanying \texttt{speed.py} checks every coefficient using integers.

Equivalently, on the closed cosine cube each coefficient multiplies the product of $[(1-c_i)/2]^{j_i}[(1+c_i)/2]^{8-j_i}$, with the common factor $2^{18}$ restored. At a face choose exponent zero or eight for the fixed coordinate as appropriate. For a free interior coordinate choose four. At least one strictly positive term remains except at the two all-equal extreme corners. The open cube with its boundary except those two points is connected. Both factors in \eqref{eq:speedprod} are positive at the centre, so both stay positive. At each exceptional corner the other, gapped band has zero velocity. The acoustic limit follows from $E_+=|p|+O(|p|^5)$ with its differentiable expansion on rays.
\end{proof}

This bound is about the group velocity of a particular Hamiltonian. Spatial exponential decay of its coefficients allows couplings over arbitrarily many sites. The bound by itself is insufficient to establish exact vanishing of a commutator outside a light cone.

\subsection{The coefficient of the row correction}

A positive multiple of $D^{-1/2}$ is the matrix
\[
      \begin{pmatrix}h&s\\s&l\end{pmatrix},
      \qquad h=4+\sqrt d,\qquad l=11-r_c+\sqrt d ,
\]
by the two by two characteristic equation. The difference of the diagonal entries and twice the off-diagonal entry of its product with $T$ and itself are
\[
 X=(s+t)(h^2-s^2)+2s(h-l),\qquad
 Y=2[(s+t)hs+hl+s^2] .
\]
Thus $2\theta=\arg(X+\ii Y)$ for the eigenline of positive sign. Write $P_-=I-v_+v_+^\trans$. At $k=\lambda v$,
\[
 L(k)z=E_+^2z+(E_-^2-E_+^2)P_-(k)z .
\]
Since $P_-(0)z=0$, the first correction from the second summand uses only $H^2$ and the coefficient of $\lambda^2$ in $P_-z$. Put $a_0=\sqrt{23}$. Substituting $c_1=1-\lambda^2/2$, $c_2=c_3=1$ and using $2\,\dd\theta=(X\,\dd Y-Y\,\dd X)/(X^2+Y^2)$ gives
\begin{equation}\label{eq:rowF}
 \diag D_2=
 \binom11+H^2
  \begin{pmatrix}
    -289/156+461a_0/1196\\
     19/1716+a_0/13156
  \end{pmatrix}.
\end{equation}
Here $\diag$ applied to a diagonal matrix extracts its two entries. Already $a_0>4.795$ and $H<4$ prove the lower bound $0.93$ on both.

For the fourth term put $N=(-z_2,z_1)^\trans$ and expand $\theta(k)-\theta(0)=\lambda^2 t_1+\lambda^4 t_2(v)+O(\lambda^6)$. Then
\[
 P_-(k)z=-\lambda^2 t_1 N+
                      \lambda^4(t_1^2 z-t_2(v)N)+O(\lambda^6).
\]
The term $t_1$ and the quadratic coefficient of $E_-^2$ are independent of direction. Consequently if $D_c=\calD_v[\lambda^4]D_f(\lambda v)$ then
\[
        (D_c)_{jj}=-H^2(\calD_v t_2)\,N_j/z_j .
\]
The numerical entries are $0.04254949$ and $-0.12154733$. This term affects the mixed force measurement even at nonzero separation.

\section{Why the logarithm is spherical}\label{s:logF}
\index{vacuum!acoustic logarithm}

For this calculation take one end of the pair at $p$ and the other at $p+k$. Let $r=|p|$, $s=|p+k|$ and $\lambda=|k|$. Near the acoustic point the leading squared matrix element divided by the energy gap, before the overall negative sign, is
\begin{equation}\label{eq:homF}
 \frac{P^2}{8rs(r+s)},\qquad
 P=4urs+\tfrac12(n+u)[(s-r)^2-\lambda^2]+2\xi(n+2u)\lambda^2 .
\end{equation}
The expression follows from \eqref{eq:U}, since $z^\trans D_f(k)z=|k|^2+O(|k|^4)$ and the two unit vectors approach $z$ quadratically. Direct, local second variations supply only analytic terms.

Multiply \eqref{eq:homF} by a smooth radial cutoff equal to one near zero and supported in a ball contained in the zone. We first justify computing the logarithm from this part alone. For $r\le2\lambda$ the difference of the exact and approximate numerators before squaring is $O(\lambda^4)$. After rescaling $p=\lambda y$ the singular factor
\[
           1/(|y|\,|y+\widehat k|(|y|+|y+\widehat k|))
\]
is locally integrable in three dimensions. The integral of the difference on this ball is $O(\lambda^6)$. In $2\lambda<r<\delta$ write $p=r\omega$ and $k=rv$. The two energies divided by $r$ have smooth expansions for $|v|\le1/2$. The same holds for the two projectors, with the first correction of order $r^2$. Hence the difference of the integrands is $O(r^3)$, and each of its first five external derivatives costs at most one factor $1/r$. Taylor expansion through degree four leaves an integrable remainder bounded in integral by a constant times $\lambda^5$. Each Taylor term extended into the inner ball costs $O(\lambda^6)$. Outside the small neighbourhood use analyticity. Thus the remainder contributes an ordinary polynomial through degree four. Inversion removes the odd terms. The argument works with centred momenta as well, moving the cutoff away from its constant interior only by a smooth change.

For $r>\lambda$ replace the cosine of the loop angle by $t=(s-r)/\lambda$. Since $s^2=r^2+2r\lambda\cos\theta+\lambda^2$, the new interval is $[-1,1]$ with $\dd\cos\theta=s\,\dd t/r$. The angular average is
\[
 \int_{-1}^1\frac{(A r^2+B r\lambda+C\lambda^2)^2}
                 {32r^3[1+t\lambda/(2r)]}\,\dd t ,
\]
where $A=4u$, $B=4ut$ and $C=(n+u)(t^2-1)/2+2\xi(n+2u)$. The coefficient of $\lambda^4$ in the numerator times the inverse bracket is a square,
\begin{align}
  (C-tB/2+t^2 A/4)^2
   &=\left[\frac{n-u}2\left(t^2-\frac13\right)
                    -\frac{1-6\xi}3(n+2u)\right]^2.          \label{eq:squareF}
\end{align}
The mean of $t^2-1/3$ is zero and its mean square is $4/45$. Multiplying by $r^2\,\dd r/(2\pi^2)$ now gives the factor of $\lambda^4\,\dd r/r$ quoted in \eqref{eq:gravlog}. The region $r\le\lambda$ contributes a finite multiple of $\lambda^4$ by scaling. Above $\lambda$ the geometric series has ratio of magnitude at most $1/2$. Terms beyond the fourth have a convergent radial integral in the scaled variable $r/\lambda$ at infinity and contribute a further isotropic fourth-order constant. Finally the pair enters the energy with a minus sign. Thus $-\log(1/\lambda)$ gives $+\log(|q|/\mu)$ after an isotropic local subtraction. A logarithm of the lattice unit changes only that subtraction.

\section{Taking the directional difference}\label{s:directionF}
\index{angular integration}\index{quadrature!gravity}

For $k=\lambda v$ return to centred momenta. At a regular point of one band set
\[
 E=E_i(p),\quad g=\theta',\quad j=\theta''',\quad
      T=\frac{E'E'''}{48E}-\frac{(E')^2E''}{32E^2}.
\]
A prime means the directional derivative at fixed $p$ along $v$. Let $\calD$ denote the seven-direction difference \eqref{eq:seven}. Before the band sum and integration, the three required fourth coefficients are
\begin{align}
 B_4={}&\calD\left[T+E\left(\frac{gj}{12}-\frac{g^4}3\right)
               +\left(\frac{E''}8-\frac{(E')^2}{4E}\right)g^2\right],
                    \notag\\
 M_4={}&\calD\left[T-\frac{(E')^2g^2}{4E}\right]
                  -\frac{v_i^\trans D_c v_i}{4E},\notag\\
 A_4={}&-\calD\left[\frac{(E')^4}{64E^3}\right].
                                                        \label{eq:directF}
\end{align}
Indeed $e_+-e_-=\lambda E'+\lambda^3 E'''/24+\cdots$ and $e_++e_-=2E+\lambda^2 E''/4+\cdots$. Their difference squared divided by twice their sum has fourth coefficient $T$. The angle difference is $\lambda g+\lambda^3 j/24+\cdots$. Squaring its sine gives $\lambda^2 g^2+\lambda^4(gj/12-g^4/3)+\cdots$. The remaining energy factor for $W$ is $2e_+e_-/(e_++e_-)=E+\lambda^2(E''/8-(E')^2/(4E))+\cdots$. In $M$ and $A$ the leading $D_2$ multiplies forms of degree at most two in the unit direction, all killed by $\calD$. These observations give \eqref{eq:directF} without integration by parts at the acoustic point.

\subsection{An exclusion of fixed physical shape}

Both bands together on a folded cell are equivalent to the positive band on the whole three-torus. Translate by $\pi\one$ for the second half. The seven-direction average permits sorting the absolute momenta. Use
\[
             p=\pi x(1,y,yz),\qquad 0<x,y,z<1 .
\]
The Jacobian including all 48 wedges and the Fourier convention is $6x^2y$. It integrates to one. In this paragraph $z$ is an integration variable.

Put $Z=\sum_i\widehat p_i^4$ and $R_*=r/x$. Replacing $E$ by $r$ and the eigenvector by its limit gives the singular part of \eqref{eq:directF},
\[
          I(p)=\frac{5Z-3}{6r^3}\left(\frac3{32},\frac3{32},-\frac1{64}\right).
\]
In fact $\calD(\widehat p\cdot v)^4=(5Z-3)/6$. For a radial energy the term $T$ is $3[(\widehat p\cdot v)^4-(\widehat p\cdot v)^2]/(32r^3)$. The other lower-degree terms vanish in the difference. At each fixed physical radius the angular integral of $I$ is zero. Since $R_*$ depends on angle, excluding $0<x<\epsilon$ would generally leave a spurious finite term.

For the correct prescription subtract $I(p)$ pointwise and add back its integral from $r=1$ to $r=R_*$. Every wedge extends beyond one. With measure $6x^2 y\,\dd x\,\dd y\,\dd z$ the resulting integrand is simply
\begin{equation}\label{eq:repaired}
          (B_4,M_4,A_4)+(x\log R_*-1)I(p).
\end{equation}
Indeed $x^3 I(p)$ is independent of $x$. The estimates in \sect{s:logF} show that the remaining singularity is integrable. They also show that the excluded homogeneous integral contributes no directional coefficient of its own for a radial cutoff.

\begin{table}[htbp]\centering
\caption{Tensor-product Gauss--Legendre integration of \eqref{eq:repaired}. The first column counts nodes in each variable.}\label{tab:gravint}
\begin{smalltable}
\begin{tabular}{@{}rrrr@{}}
\toprule
Nodes & $10^3 b_4$ & $10^3 e_4$ & $10^6 f_4$\\
\midrule
8& $-1.387374$ &2.977858&7.986\\
12& $-1.383040$ &2.978187&7.983\\
16& $-1.382985$ &2.978188&7.983\\
24& $-1.382984$ &2.978188&7.983\\
32& $-1.382984$ &2.978188&7.983\\
\bottomrule
\end{tabular}
\end{smalltable}
\end{table}

The program \texttt{gravity.py} propagates ordinary power series to third order, differentiating the angle through the imaginary part of $\log(X+\ii Y)$. A second calculation evaluates \eqref{eq:WMA} directly at finite momentum. Before integration subtract the same expressions with energies $|p\pm k/2|$, $O=1$ and $v_+^\trans D_f v_-=|k|^2$, multiplied by $\exp[-r^2/(\pi^2-r^2)]$ inside $r<\pi$ and by zero outside. This radial subtraction integrates to zero after $\calD$. It resolves the moving acoustic points without dividing a noisy estimate of the full integral by $\lambda^4$.

At $\lambda=0.04$ the direct quotient for $b_4$ is $-0.001382838$. Halving $\lambda$ gives $-0.001382948$. Taking four times the second minus the first and dividing by three gives $-0.001382984$. With 24 nodes per coordinate and a radial split at $x=\lambda/\pi$ the extrapolated triple agrees with Table~\ref{tab:gravint} within $10^{-8}$. This last comparison is a convergence check. The signs proved from the band polynomial do not depend on these numerical estimates.
\monoback

\clearpage\phantomsection\addcontentsline{toc}{chapter}{Index}\begin{theindex}

  \item acoustic band, \hyperpage{209}
  \item action
    \subitem continuum, \hyperpage{68}
    \subitem microscopic, \hyperpage{102}
  \item alignment
    \subitem matrix potential, \hyperpage{162}
  \item angular deficit, \hyperpage{2}
  \item angular integration, \hyperpage{275}
  \item anomaly
    \subitem local, \hyperpage{52}
    \subitem minimum with two forces, \hyperpage{58}
    \subitem mixed gravitational, \hyperpage{52}
    \subitem weak parity, \hyperpage{57}
  \item attachment to the free layers, \hyperpage{101}

  \indexspace

  \item Berezin integral, \hyperpage{86}
  \item Bianchi identity, \hyperpage{62}
  \item binary tetrahedral group, \hyperpage{34}
  \item bivector, \hyperpage{77}
  \item Bloch wave, \hyperpage{78}
  \item bond covariance, \hyperpage{123}
    \subitem asymptotic power, \hyperpage{258}
  \item bounce action, \hyperpage{188}
  \item boundary operator, \hyperpage{20}

  \indexspace

  \item Cabibbo--Kobayashi--Maskawa matrix
    \subitem fit, \hyperpage{266}
    \subitem two solutions, \hyperpage{222}
  \item Cayley transform, \hyperpage{93}
  \item centre
    \subitem of gauge group, \hyperpage{49}
  \item chamber, \hyperpage{74}
    \subitem internal modes, \hyperpage{259}
  \item character
    \subitem of a translation, \hyperpage{40}
    \subitem orthogonality, \hyperpage{54}
    \subitem weak rotation, \hyperpage{65}
  \item charged current, \hyperpage{72}
  \item charged leptons
    \subitem inverse problem, \hyperpage{142}
  \item Chern character, \hyperpage{97}
  \item chessboard estimate, \hyperpage{255}
  \item chiral index, \hyperpage{20}
  \item chirality
    \subitem and conjugation, \hyperpage{52}
    \subitem opposite cone, \hyperpage{31}
    \subitem separation at ends, \hyperpage{92}
    \subitem winding number, \hyperpage{97}
  \item circulation, \hyperpage{18}
  \item clock
    \subitem moving wave, \hyperpage{33}
  \item colour
    \subitem and family, \hyperpage{25}
  \item commutant, \hyperpage{15}
  \item commutator
    \subitem quaternionic, \hyperpage{36}
  \item compression
    \subitem diagonal matrix, \hyperpage{16}
  \item connection
    \subitem restriction from one projector, \hyperpage{62}
  \item constraints
    \subitem optical, \hyperpage{203}
  \item cosmological constant, \hyperpage{221}
  \item cosmological expansion, \hyperpage{203}
  \item Coulomb potential, \hyperpage{64}
  \item counterterm
    \subitem finite range, \hyperpage{126}
  \item coupling ratio, \hyperpage{65}
  \item covariance
    \subitem quark data, \hyperpage{266}
    \subitem rare decays, \hyperpage{226}
  \item covariant derivative, \hyperpage{61}
  \item CP violation
    \subitem neutral decays, \hyperpage{190}
    \subitem neutral kaons, \hyperpage{224}
    \subitem polynomial corrections, \hyperpage{159}
    \subitem strong, \hyperpage{158}
    \subitem weak, \hyperpage{154}
  \item cross-polytope
    \subitem unit cube, \hyperpage{253}
  \item cube, \hyperpage{4}
    \subitem harmonics, \hyperpage{9}
    \subitem orthogonal scalar sectors, \hyperpage{158}
    \subitem scalar response, \hyperpage{144}
    \subitem spherical average, \hyperpage{217}
  \item current conservation, \hyperpage{69}
  \item curvature
    \subitem gauge field, \hyperpage{61}

  \indexspace

  \item $D_4$ lattice, \hyperpage{36}
  \item deficit angle, \hyperpage{204}
  \item Dirac equation, \hyperpage{67}
  \item Dirac operator
    \subitem chambers, \hyperpage{78}
  \item dispersion relation
    \subitem massive step, \hyperpage{33}
    \subitem tetrahedral step, \hyperpage{31}
  \item dodecahedron, \hyperpage{4}
    \subitem phase on a face, \hyperpage{163}
  \item domain wall
    \subitem localised mode, \hyperpage{73}
  \item domain-wall fermion, \hyperpage{92}
  \item double beta decay, \hyperpage{165}
  \item duality
    \subitem regular solids, \hyperpage{5}

  \indexspace

  \item edge
    \subitem transmission, \hyperpage{140}
  \item Einstein equation, \hyperpage{200}
  \item electric charge, \hyperpage{55}
  \item emission coordinates, \hyperpage{196}
  \item endpoint covariance, \hyperpage{93}
    \subitem full surface, \hyperpage{99}
    \subitem pole exclusion, \hyperpage{245}
  \item entropy
    \subitem scalar mass sharing, \hyperpage{185}
  \item equations of motion, \hyperpage{69}
  \item equivalence principle, \hyperpage{200}
  \item explanation
    \subitem scope of the construction, \hyperpage{233}
  \item exterior power, \hyperpage{51}, \hyperpage{236}
    \subitem even sector, \hyperpage{56}

  \indexspace

  \item falsifiability, \hyperpage{228}
  \item Fermi constant, \hyperpage{72}
  \item flux
    \subitem polygon, \hyperpage{76}
    \subitem stationarity, \hyperpage{77}
  \item four-fermion interaction, \hyperpage{178}
  \item frame
    \subitem finite rotation, \hyperpage{126}
    \subitem flat relative change, \hyperpage{121}
    \subitem independent flat transport, \hyperpage{102}
    \subitem minimal redundant, \hyperpage{14}
  \item frequency
    \subitem curvature bound, \hyperpage{178}
  \item frustration, \hyperpage{163}

  \indexspace

  \item gamma matrices, \hyperpage{67}
  \item gauge coupling, \hyperpage{63}
    \subitem contact terms, \hyperpage{176}
    \subitem flux quantisation, \hyperpage{181}
    \subitem running, \hyperpage{171}
  \item gauge group
    \subitem generation, \hyperpage{47}
  \item gauge transformation, \hyperpage{60}
  \item generation, \hyperpage{18}
  \item geometric phase, \hyperpage{45}
  \item Ginsparg--Wilson relation, \hyperpage{96}
  \item global form of the gauge group, \hyperpage{50}
  \item golden ratio, \hyperpage{4}
    \subitem exchange control, \hyperpage{49}
  \item Gram matrix, \hyperpage{10}
  \item graph Laplacian, \hyperpage{9}
  \item Grassmann variable, \hyperpage{86}
  \item Green function
    \subitem inverse correction, \hyperpage{115}
    \subitem zero, \hyperpage{114}
  \item group algebra, \hyperpage{15}
  \item group velocity, \hyperpage{215}
    \subitem exact bound, \hyperpage{271}

  \indexspace

  \item Haar measure, \hyperpage{102}
  \item Hankel matrix, \hyperpage{112}
  \item harmonic polynomial, \hyperpage{15}
  \item hierarchy problem, \hyperpage{183}
    \subitem gauge correction, \hyperpage{188}
  \item Higgs field
    \subitem opposite edges, \hyperpage{182}
    \subitem potential, \hyperpage{69}
    \subitem quartic, \hyperpage{185}
    \subitem vacuum, \hyperpage{71}
  \item Hodge star, \hyperpage{80}
  \item holonomy, \hyperpage{47}
  \item Hurwitz integers, \hyperpage{35}
  \item hypercharge
    \subitem from exchanges, \hyperpage{49}
    \subitem primitive family, \hyperpage{58}

  \indexspace

  \item icosahedron, \hyperpage{4}
  \item incentre, \hyperpage{75}
  \item incidence matrix, \hyperpage{18}
  \item interference, \hyperpage{26}
  \item isotropy, \hyperpage{14}

  \indexspace

  \item Jarlskog invariant, \hyperpage{154}

  \indexspace

  \item kaons
    \subitem conditional precision, \hyperpage{226}
    \subitem event counts, \hyperpage{231}
    \subitem exclusion region, \hyperpage{228}
    \subitem short-distance amplitudes, \hyperpage{224}
    \subitem withheld observables, \hyperpage{222}
  \item Klein four group, \hyperpage{6}

  \indexspace

  \item lapse, \hyperpage{212}
  \item lattice
    \subitem even, \hyperpage{36}
    \subitem point group, \hyperpage{37}
    \subitem second shell, \hyperpage{41}
    \subitem short mirrors, \hyperpage{74}
  \item least squares
    \subitem curvature, \hyperpage{270}
    \subitem equality constraints, \hyperpage{268}
    \subitem simulated experiments, \hyperpage{270}
  \item leptogenesis, \hyperpage{190}
    \subitem dephasing bound, \hyperpage{192}
  \item lepton, \hyperpage{55}
  \item light cone, \hyperpage{30}
  \item link variable, \hyperpage{60}
  \item locality
    \subitem on a simplex, \hyperpage{22}
    \subitem spectral gap, \hyperpage{95}
    \subitem weak curvature, \hyperpage{100}
  \item logarithmic convexity, \hyperpage{85}
  \item Lorentz force, \hyperpage{72}
  \item Lorentz transformation, \hyperpage{30}

  \indexspace

  \item magnetic moment, \hyperpage{73}
    \subitem coefficient, \hyperpage{175}
    \subitem square insertion, \hyperpage{104}
  \item Majorana mass, \hyperpage{69}, \hyperpage{160}
  \item Majorana phase
    \subitem two-source test, \hyperpage{167}
  \item mass
    \subitem pairing, \hyperpage{20}
  \item mass matrix
    \subitem diagonal compression, \hyperpage{130}
  \item matching
    \subitem gauge couplings, \hyperpage{174}
    \subitem heavy singlets, \hyperpage{263}
    \subitem Higgs mass, \hyperpage{183}
  \item matrix sign function, \hyperpage{94}
  \item metric
    \subitem coordinate waves, \hyperpage{198}
    \subitem fourth-order isotropy, \hyperpage{207}
    \subitem trace response, \hyperpage{220}
  \item mixing
    \subitem quark, \hyperpage{72}
  \item momentum
    \subitem fine and reduced, \hyperpage{40}
  \item multiplet
    \subitem complete, \hyperpage{51}
  \item multiplicity space, \hyperpage{18}

  \indexspace

  \item neutrino
    \subitem absolute masses, \hyperpage{165}
    \subitem mixing, \hyperpage{165}
    \subitem seesaw, \hyperpage{160}
  \item Newton constant
    \subitem induced sign, \hyperpage{215}
  \item Newton potential
    \subitem angular correction, \hyperpage{217}
  \item normalisation
    \subitem hypercharge, \hyperpage{63}
  \item numerical certificate
    \subitem free spectrum, \hyperpage{243}

  \indexspace

  \item octahedron, \hyperpage{4}
  \item order parameter
    \subitem cubic interpolation, \hyperpage{137}
    \subitem stability, \hyperpage{136}
  \item oscillator
    \subitem complex amplitudes, \hyperpage{44}

  \indexspace

  \item parallel transport
    \subitem of a projector, \hyperpage{45}
  \item Pauli matrices, \hyperpage{28}
  \item pentagon, \hyperpage{163}
  \item permutation group, \hyperpage{6}
  \item photon, \hyperpage{71}
    \subitem polarisations, \hyperpage{78}
  \item Poisson distribution, \hyperpage{231}
  \item polar decomposition, \hyperpage{237}
  \item pole
    \subitem surface wave, \hyperpage{258}
  \item polynomial extrapolation, \hyperpage{250}
  \item positive cone, \hyperpage{29}
  \item projection
    \subitem analytic family, \hyperpage{237}
    \subitem rational obstruction, \hyperpage{238}
  \item projector
    \subitem zero sum, \hyperpage{11}

  \indexspace

  \item quadrature
    \subitem gravity, \hyperpage{275}
  \item quadrupole, \hyperpage{15}
  \item quantum walk, \hyperpage{31}
  \item quark, \hyperpage{55}
  \item quark masses
    \subitem cubic hierarchy, \hyperpage{151}
    \subitem exchange mechanism, \hyperpage{149}
    \subitem inverse test, \hyperpage{152}
    \subitem joint comparison, \hyperpage{156}
  \item quark mixing
    \subitem exclusion of a vertex law, \hyperpage{132}
    \subitem quarter turn, \hyperpage{157}
  \item quaternion, \hyperpage{28}
    \subitem discrete sums, \hyperpage{34}

  \indexspace

  \item radiation, \hyperpage{203}
  \item radiative stability, \hyperpage{137}
  \item rapidity, \hyperpage{30}
  \item reciprocity, \hyperpage{144}
  \item reflection positivity, \hyperpage{84}
    \subitem character deformations, \hyperpage{176}
    \subitem choice of period lattice, \hyperpage{257}
    \subitem free endpoint, \hyperpage{94}
    \subitem open chambers, \hyperpage{91}
    \subitem spin interaction, \hyperpage{104}
    \subitem split sites, \hyperpage{87}
    \subitem strict rank, \hyperpage{260}
    \subitem strictness from the bond, \hyperpage{124}
    \subitem thermodynamic limit, \hyperpage{107}
    \subitem vertex estimate, \hyperpage{250}
  \item Regge calculus, \hyperpage{204}
  \item regular polyhedron, \hyperpage{2}
  \item relative homology, \hyperpage{20}
  \item renormalisation group
    \subitem flavour, \hyperpage{264}
    \subitem quartic, \hyperpage{264}
  \item representation
    \subitem irreducible, \hyperpage{7}
  \item residue
    \subitem Weyl pole, \hyperpage{96}
  \item rotation group
    \subitem cube, \hyperpage{6}
  \item rotational symmetry
    \subitem after family breaking, \hyperpage{80}
  \item route
    \subitem four paths, \hyperpage{76}
  \item route transport
    \subitem reconstruction, \hyperpage{119}

  \indexspace

  \item scalar field
    \subitem metric coupling, \hyperpage{212}
    \subitem nonminimal coupling, \hyperpage{216}
  \item scalar mediator, \hyperpage{146}
  \item Schl\"afli identity, \hyperpage{204}
  \item Schur complement, \hyperpage{79}, \hyperpage{236}
  \item Schur's lemma, \hyperpage{16}
  \item Schwinger--Dyson identity, \hyperpage{109}
    \subitem four surface correlations, \hyperpage{110}
  \item singular support
    \subitem coordinate subtori, \hyperpage{112}
  \item singular value, \hyperpage{236}
    \subitem of the measurement, \hyperpage{12}
  \item spatial dimension, \hyperpage{26}
  \item spectral gap
    \subitem chamber operator, \hyperpage{242}
    \subitem interacting probes, \hyperpage{114}
    \subitem under subdivision, \hyperpage{23}
  \item spectral measure, \hyperpage{85}
    \subitem infinite support, \hyperpage{112}
    \subitem low energies, \hyperpage{127}
  \item spectral representation
    \subitem scalar exchange, \hyperpage{146}
  \item spin
    \subitem weight ladder, \hyperpage{27}
  \item spin connection, \hyperpage{200}
  \item spin insertion
    \subitem detached surface, \hyperpage{251}
  \item spin two, \hyperpage{198}
  \item spinor, \hyperpage{28}
  \item spontaneous symmetry breaking, \hyperpage{134}
  \item stable triviality, \hyperpage{238}
  \item stiffness, \hyperpage{140}
  \item strain, \hyperpage{10}
    \subitem feasible readings, \hyperpage{13}
  \item surface action, \hyperpage{107}
    \subitem finite depth, \hyperpage{108}
  \item syzygy, \hyperpage{238}

  \indexspace

  \item testing
    \subitem minimum error, \hyperpage{231}
  \item tetrahedral frame, \hyperpage{11}
  \item tetrahedral measurement, \hyperpage{29}
  \item tetrahedron, \hyperpage{4}
    \subitem local constraint, \hyperpage{41}
    \subitem optical measurements, \hyperpage{196}
    \subitem ordered path, \hyperpage{134}
    \subitem radial deformation, \hyperpage{101}
  \item top quark
    \subitem quartic boundary, \hyperpage{185}
  \item trace norm
    \subitem free surface, \hyperpage{254}
  \item transfer matrix
    \subitem alternating identification, \hyperpage{209}
  \item transfer operator, \hyperpage{84}
  \item translation
    \subitem compensated, \hyperpage{59}
    \subitem quotient, \hyperpage{37}
  \item triality, \hyperpage{39}

  \indexspace

  \item unitarity triangle, \hyperpage{154}

  \indexspace

  \item vacuum
    \subitem acoustic logarithm, \hyperpage{274}
    \subitem classical, \hyperpage{182}
    \subitem decay, \hyperpage{188}
    \subitem gravitational response, \hyperpage{209}
    \subitem pair response, \hyperpage{213}
  \item vectorlike pair, \hyperpage{52}
  \item vectorlike quarks, \hyperpage{149}

  \indexspace

  \item Ward identity
    \subitem metric, \hyperpage{198}
  \item weak mixing angle, \hyperpage{71}, \hyperpage{171}
  \item weight
    \subitem of a representation, \hyperpage{54}
  \item Weinberg operator, \hyperpage{160}
    \subitem matching, \hyperpage{263}
  \item Weyl equation, \hyperpage{31}
  \item Weyl group
    \subitem type $F_4$, \hyperpage{39}
  \item Wilson loop, \hyperpage{60}
  \item Wilson term
    \subitem spin improvement, \hyperpage{175}

  \indexspace

  \item Yukawa coupling
    \subitem charged leptons, \hyperpage{142}
  \item Yukawa matrix, \hyperpage{68}

\end{theindex}

\ifdefined\interioronly
\clearpage\thispagestyle{empty}\null
\else
\clearpage\thispagestyle{empty}\pdfbookmark[-1]{Back cover}{rearcover}
\begin{tikzpicture}[remember picture,overlay,x=1bp,y=1bp,inner sep=0pt,outer sep=0pt]
\begin{scope}[shift={(current page.south west)}]
\paneldrawing{rear}
\begin{scope}[xshift=\typeoffset,yshift=\typeoffset]
\node[anchor=base west,text=Surf] at (42,614){\sffamily\fontsize{12.2}{14}\selectfont\bookname};
\draw[Gold,line width=1.2bp] (42,589)--(80,589);
\node[anchor=base west,text=Pearl] at (41,542){\fontsize{21.6}{25}\selectfont What can four points tell us};
\node[anchor=base west,text=Pearl] at (41,515){\fontsize{21.6}{25}\selectfont about the families of matter?};
\node[anchor=north west,text=Pearl] at (42,483){\begin{minipage}{354bp}
\linespread{1.018}\fontsize{11.35}{15.5}\selectfont\raggedright
Mark alternate corners of a cube. Join them to make a tetrahedron. Send a quantity along each of its six edges and record the net gain at each corner. Just three independent numbers remain.\par
\vspace{10pt}
Could those three differences have anything to do with the three families of quarks and leptons? Daniele Corradetti follows this question from the geometry of the regular solids to the charges of elementary particles, the equations of motion and the origin of mass. Along the way a clock is built from a spinor, a hidden frame becomes observable and a quantum vacuum is asked to gravitate.\par
\vspace{10pt}
The final test turns on a pair of rare kaon decays. A drawing of a circle and two rays reveals which combinations of observations would rule out the proposed relation between masses and mixing.\par
\end{minipage}};
\end{scope}
\end{scope}
\end{tikzpicture}\null
\fi
\end{document}